\documentclass[11pt,a4paper,twoside]{article}
\usepackage[inner=26mm,outer=26mm,top=26.5mm,bottom=27mm,headheight=16pt,headsep=6.5mm,footskip=19pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools,amsthm,lmodern,microtype,enumitem,booktabs,needspace}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{183653}
\definecolor{bodyink}{HTML}{172432}
\definecolor{sea}{HTML}{006B61}
\definecolor{slate}{HTML}{8299A8}
\usepackage[colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,bookmarksnumbered=true,bookmarksdepth=3,pdfauthor={Adam Henriksson},pdftitle={Frobenius Classes and the Generalized Sato–Tate Conjecture},pdfsubject={Arithmetic geometry and analytic number theory},pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\TitleFont}{\sffamily\bfseries}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{sea}\thepage}}
\titleformat{\section}{\normalfont\sffamily\Large\bfseries\color{ink}}{\thesection.}{.58em}{}
\titleformat{\subsection}{\normalfont\sffamily\large\bfseries\color{ink}}{\thesubsection.}{.58em}{}
\titleformat{\subsubsection}{\normalfont\sffamily\normalsize\bfseries\color{ink}}{\thesubsubsection.}{.58em}{}
\titleformat{\paragraph}[runin]{\normalfont\normalsize\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{3.2ex plus .6ex minus .4ex}{1.8ex}
\titlespacing*{\subsection}{0pt}{2.8ex plus .6ex minus .4ex}{1.05ex}
\titlespacing*{\subsubsection}{0pt}{2.2ex plus .4ex minus .2ex}{.85ex}
\titlespacing*{\paragraph}{0pt}{1.6ex plus .4ex minus .2ex}{.47em}
\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}{\normalfont}{}{\color{ink}\bfseries}{.}{.38em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\setlist{leftmargin=1.65em,itemsep=2pt}
\newcommand{\unitsection}[3]{\ifdim\pagetotal>.48\textheight\clearpage\else\Needspace{10\baselineskip}\fi\section{#2}\label{part:#1}}
\newcommand{\maprow}[3]{\par\addvspace{6.5pt}\noindent
\makebox[1.9em][l]{\color{ink}\sffamily\bfseries\ref*{part:#1}.}\hyperref[part:#1]{\textbf{#2}}\hfill\pageref{part:#1}\par
{\small\leftskip=1.9em\rightskip=.3em\noindent #3\par}}

\newcommand{\Q}{\mathbf Q}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\USp}{\operatorname{USp}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\ssem}{\mathrm{ss}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbf E}
\newcommand{\arch}[2]{\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/#1}{#2}}
\newcommand{\oai}[2]{\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/#1/paper.pdf}{#2}}
\newcommand{\QQ}{\overline{\mathbf Q}}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\sspart}{\mathrm{ss}}
\newcommand{\mot}{\mathrm{mot}}
\newcommand{\e}{\varepsilon}
\newcommand{\mtQ}{\mathbf Q}
\newcommand{\mtZ}{\mathbf Z}
\newcommand{\mtC}{\mathbf C}
\newcommand{\mtK}{\overline{\mathbf Q}}
\newcommand{\mtMT}{\operatorname{MT}}
\newcommand{\mtHdg}{\operatorname{Hdg}}
\newcommand{\mtGL}{\operatorname{GL}}
\newcommand{\mtGal}{\operatorname{Gal}}
\newcommand{\mtSpec}{\operatorname{Spec}}
\newcommand{\mtSize}{\operatorname{size}}
\newcommand{\mtEt}{\mathrm{\acute et}}
\newcommand{\F}{\mathbf F}
\newcommand{\AGM}{\operatorname{AGM}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\calO}{\mathcal O}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}

\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\LL}{\mathcal L}

\begin{document}

\color{bodyink}
\thispagestyle{first}
\pdfbookmark[1]{Frobenius Classes and the Generalized Sato–Tate Conjecture}{title}
\begingroup\centering
\vspace*{1mm}
{\fontsize{17.1}{21}\selectfont\TitleFont\color{ink}Frobenius Classes and the\\
Generalized Sato--Tate Conjecture\par}
\vspace{10pt}
{\fontsize{12.2}{14.2}\selectfont\color{ink}Adam Henriksson\par}
\vspace{2pt}
{\sffamily\small\color{sea}Revised December 28, 2026\par}
\endgroup

\vspace{14pt}
\begingroup\fontsize{10.6}{13.7}\selectfont
\noindent\textcolor{ink}{\textbf{Abstract.}}
Using OpenAI's geometric comparison and joint spectral distribution theorems \cite{OpenAIBSD,OpenAIArchive}, we resolve the question left open in \mbox{Remark~9.10} of \cite{OpenAIBSD}. For smooth projective varieties over number fields, the normalized semisimple classes of $\ell$-adic Frobenius itself are equidistributed for the pushforward of Haar measure to the class space. Finitely many auxiliary spectra determine the class even for disconnected groups. For geometric realizations we present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.

Under the specialization and period hypotheses of \S\ref{mt:question}, we also prove the Mumford--Tate conjecture for smooth projective cohomology over finitely generated extensions of $\Q$, at every prescribed complex embedding and every prime $\ell$. We extend the class law to mixed cohomology and study small traces of elliptic curves. Assuming the Riemann hypothesis for Dedekind zeta functions, we give sieve bounds for $\#E(\mathbf F_p)/t$ with $t$ fixed. See page~\pageref{sec:formal} for the \hyperref[sec:formal]{scope of verification}.
\par\endgroup

\section*{Introduction}
Let $C$ be a smooth projective geometrically connected curve of genus $g$ over a number field and let $v$ be a place of good reduction. If the residue field has $q$ elements, then
\[
  \#C_v(\mathbf F_{q^m})=1+q^m-\sum_{i=1}^{2g}\alpha_i^m
  \qquad(m\geq 1),
\]
where the $\alpha_i$ are the eigenvalues of geometric Frobenius on first cohomology. The point counts therefore determine the characteristic polynomial. Do they also determine the conjugacy class in the group in which the Sato--Tate conjecture is stated?

The obstruction already occurs for the circle. Let $z$ act by $\operatorname{diag}(z,z^{-1})$. Replacing $z$ by $z^{-1}$ leaves the characteristic polynomial of every power unchanged. The circle is abelian, so the two elements are conjugate in it only if $z^2=1$. The character $z\mapsto z$ distinguishes them.

OpenAI gives the joint distribution of unordered eigenvalues and, for abelian varieties, of the classes themselves \cite[Theorems~9.7 and~9.8]{OpenAIBSD}. In general one can choose classes with the given spectra and the required distribution. In \mbox{Remark~9.10} OpenAI asks whether the classes supplied by $\ell$-adic Frobenius itself have this distribution.

Theorem~\ref{main:main} answers this question affirmatively using the inputs in \S\ref{main:inputs}. We choose finitely many representations whose characters separate the classes and apply the joint spectral law to the enlarged list. The list is independent of $\ell$. The law holds for $q_v\leq X$ and for $X\leq q_v\leq X+Y$ when $0<Y\leq X$ and $\log Y/\log X\to1$.

Theorem~\ref{mt:main} proves the Mumford--Tate conjecture for smooth projective cohomology under \textup{(Spec)} and \textup{(D)} of \S\ref{mt:question}. Let $K$ be a finitely generated extension of $\Q$. For every embedding $x:K\hookrightarrow\C$ and every prime $\ell$, the identity component of the $\ell$-adic monodromy group equals the Mumford--Tate group over $\Q_\ell$ in the Betti coordinates given by $x$. The key step is to pass from very general points to the prescribed embedding $x$.

We also compare two formulas for the CM Lang--Trotter constant. The Lang--Trotter and Koblitz asymptotics for a fixed curve with positive predicted constant remain open here.

\clearpage
\pdfbookmark[1]{Contents}{contents}
\markboth{Contents}{}
\section*{Contents}
\maprow{pure}{Frobenius classes and the geometric Sato--Tate law}{Finite reconstruction, integral companions and motivic groups.}
\maprow{mixed}{Finite conditions and mixed cohomology}{Growing quotients, graded classes and simultaneous semisimplicity.}
\maprow{laws}{Curves, abelian varieties and eigenforms}{Point-count criteria, CM signs, products and finite determinant characters.}
\maprow{families}{Crystalline realizations and families of varieties}{Choice of realization, paired point counts and uniformity in residue degree.}
\maprow{mt}{Mumford--Tate comparison at a prescribed embedding}{Marked Hodge tensors, specialization and transport.}
\maprow{sampling}{Recovering groups from Frobenius samples}{Compact sampling, conjugate pairs and finite restrictions.}
\maprow{cycles}{Finite tests for algebraic cycles on all powers}{Lie algebra certificates, closed orbits and geometric examples.}
\maprow{finite}{Frobenius slopes and cycle tests over finite fields}{Surface powers, intersection ranks and primitive pairings.}
\maprow{windows}{Shrinking windows and Lang--Trotter averages}{Trace lists, congruence classes, local obstructions and the limits of averaging.}
\maprow{moving}{Small traces and moving intervals without CM}{Symmetric powers, explicit estimates and the fixed trace-zero problem.}
\maprow{cm}{Fixed traces and complex multiplication}{Divisor switching, constant comparison and uniformity over prime twists.}
\maprow{prime}{Prime orders and the Koblitz sieve}{Permutation characters, repeated factors and weighted lower bounds.}
\medskip
\noindent\textcolor{sea}{\rule{\linewidth}{.5pt}}\par
\maprow{base}{Sato--Tate laws over arithmetic bases}{Relative degrees, finite covers, specialization and crystalline choices.}
\maprow{quad}{Quadratic tests and uniform comparison in families}{Comparison at every closed point of a fibre under the stated hypotheses.}
\maprow{wd}{Local Weil--Deligne parameters for abelian varieties}{A conditional extension to arbitrary reduction and local monodromy.}
\medskip
\noindent\hspace*{1.9em}\hyperref[sec:formal]{\textbf{Scope of the formal proof}}\hfill\pageref{sec:formal}\par
\smallskip\noindent\hspace*{1.9em}\hyperref[book:refs]{\textbf{References}}\hfill\pageref{book:refs}

\clearpage
\pdfbookmark[1]{Consequences and hypotheses}{scope}
\markboth{Consequences and hypotheses}{}
\section*{Consequences and hypotheses}
\noindent
Theorem~\ref{main:main} gives convergence against every continuous class function in both ranges of norms. For a particular curve one must still identify the compact group and the representation in which the trace is taken. In the following applications we use the hypotheses of \S\ref{main:inputs} and those of the cited results.

\subsection*{Distribution questions}
\begingroup\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}p{.37\linewidth}@{\hspace{.03\linewidth}}p{.59\linewidth}@{}}
\toprule
\textbf{System} & \textbf{Distribution and reference}\\\midrule
Non-CM elliptic curves over $\Q$ & The semicircle law, or equivalently the $\sin^2\theta$ density for the Frobenius angle, Corollary~\ref{app:ell}.\\
Elliptic curves over totally real fields & The same law holds without CM. For initial segments see \cite{BarnetLamb}.\\
Elliptic curves over arbitrary number fields & Theorem~\ref{main:main} and Corollary~\ref{app:ell} count prime ideals in order of norm.\\
CM elliptic curves & The arcsine law if the endomorphisms are defined over the base field. Otherwise the measure is half the arcsine law and half a point mass at zero.\\

Two non-CM elliptic curves & Independence under geometric nonisogeny, by Theorem~\ref{main:product} and Corollary~\ref{main:blocks}.\\
Arbitrary finite products & Pairwise geometric nonisogeny gives independence in the non-CM case. Theorem~\ref{app:mixedproducts} gives the mixed law.\\
Non-CM holomorphic cuspidal eigenforms of weight $k\ge2$ & Corollary~\ref{app:form} uses geometric realization and large image. A nontrivial nebentypus requires a phase adjustment.\\
Higher-genus curves & The law is that of the compact group of the Jacobian. Theorem~\ref{main:product} tests when the full symplectic model is valid.\\
Abelian varieties & For the full class law see OpenAI \cite[Theorem~9.8]{OpenAIBSD}.\\
Smooth projective \'etale cohomology & Theorem~\ref{main:main} reconstructs the semisimple class using auxiliary spectra. Theorem~\ref{main:exception} controls exceptional places.\\
\bottomrule
\end{tabular}\endgroup

\subsection*{Arithmetic refinements}
\noindent\textbf{Fixed nonzero trace.} Theorems~\ref{main:average} and~\ref{noncm:moving} give averaged formulas with the predicted constants for the individual traces. Theorem~\ref{main:signedthm} isolates a remaining estimate for a single CM trace.

\smallskip\noindent\textbf{Trace zero.} For a fixed non-CM curve, Corollary~\ref{app:twobounds} combines an upper bound with two lower bounds from \cite{HenrikssonBinary}. One lower bound holds for all sufficiently large $x$, the other along an unbounded sequence.

\smallskip\noindent\textbf{The CM constant.} Theorem~\ref{cm:t:wx} compares the division-field constant with the constant of Wan and Xi. An asymptotic for a single trace still requires an estimate for prime values of a quadratic polynomial.

\smallskip\noindent\textbf{Prime order.} Under the Dedekind zeta hypothesis in \S\ref{part:prime}, Theorem~\ref{koblitz:main} gives an upper bound for prime values of $\#E(\mathbf F_p)/t$. When the local constant is positive, it also gives a lower bound for values with at most five prime factors without CM and three with CM, counted with multiplicity.

\subsection*{Dependence between curves}
For a pair of curves, the marginal laws alone do not imply independence. For instance, two CM curves with the same quadratic splitting field have trace zero at every common good inert prime. Theorem~\ref{app:mixedproducts} describes the dependence in terms of the splitting characters.

\unitsection{pure}{Frobenius classes and the geometric Sato--Tate law}{Reconstruction of Frobenius classes}

\subsection{The geometric equidistribution problem}\label{main:overview}

The question in \cite[Remark~9.10]{OpenAIBSD} is whether one obtains the distribution of the Frobenius classes themselves. Choosing some class with the right characteristic polynomial would leave an ambiguity, as the circle example in the introduction shows. We first specify the class and the group, then construct the auxiliary representations in Lemma~\ref{main:separation} and Proposition~\ref{main:lifts}.

Let $K$ be a number field with a chosen complex embedding. Put $\Gamma_K=\Gal(\overline K/K)$. Consider a finite list $V_a$ of pure rational realizations over $K$. Initially take
\[
 V_a=H^{i_a}(X_a)(m_a),\qquad w_a=i_a-2m_a,
\]
where $X_a/K$ is smooth projective. We also allow direct factors defined by absolute Hodge projectors over $K$, homogeneous tensor constructions and sums of the same weight. In general we take finite families of geometric realization systems in the sense of \cite{OpenAIArchive}, with pure Hodge weights $w_a$. This includes the realizations used for pure motives for absolute Hodge cycles \cite{DeligneMilne}. For a projector the input consists of a frame, a Tate twist and an idempotent morphism of absolute Hodge realizations. We may include finite Artin representations using degree zero of finite \'{e}tale schemes. Use geometric Frobenius and the line
\[
 T=\Q(-1),\qquad V=T\oplus\bigoplus_a V_a.
\]
Write $G$ for the common rational algebraic monodromy group on $V$ supplied by the comparison input in \S\ref{main:inputs}. Write $\nu:G\to\Gm$ for its action on $T$, $H=\ker\nu$, and $U$ for a maximal compact subgroup of $H(\C)$. The weight cocharacter $w$ acts by $z^{w_a}$ on $V_a$ and by $z^2$ on $T$. For a place $v$ with residue cardinality $q_v$ let $g_v$ denote the semisimple part of geometric Frobenius. The normalized class $s_v$ in $U$ is represented up to $H(\C)$-conjugacy by
\begin{equation}\label{main:normal}
                      h_v=w(q_v^{-1/2})g_v ,
\end{equation}
where the square root is positive. We take semisimple parts in $G$, without any assumption of semisimplicity of the individual Frobenius operators.

\begin{thm}[Finite reconstruction and the geometric Sato--Tate law]\label{main:main}
One can choose a number field $E\subset\C$, finitely many homogeneous algebraic representations $R_b$ over $E$ and integers $k_b\geq0$ with $n_b=d_b+2k_b\geq0$, where $d_b$ is the weight of $R_b$. They may be fixed before choosing $\ell$ and $U$. The list includes the original summands and $T$.

For each choice of realization and maximal compact $U$, outside a finite set of places the tuple of multisets
\[
  \mathcal S_v=
  \left(q_v^{-n_b/2}\operatorname{Spec}\bigl(B_b(g_v)\bigr)\right)_b,
  \qquad B_b=R_b\otimes\nu^{k_b},
\]
determines exactly one class $[s_v]_U$. Together with $q_v$ it determines $[g_v]_G$. The same answer holds simultaneously for every lift at $v$, every $\ell\ne p_v$ and every embedding $\Q_\ell\to\C$, where $p_v$ is the residue characteristic. The inclusion of $E$ in $\C$ is fixed.

Let $s_v\in U$ be any representatives of the recovered classes at almost all places. For every continuous class function $f$ on $U$,
\begin{equation}\label{main:law}
 \lim_{X\to\infty}
 \frac{1}{\#\{v:q_v\le X\}}
       \sum_{q_v\le X}f(s_v)=\int_U f(u)\,du ,
\end{equation}
where one may restrict both the count and the sum to any cofinite set of places and $du$ is Haar probability. The same holds for $X\le q_v\le X+Y(X)$ if $Y(X)\le X$ eventually and for every $\e>0$ one has $Y(X)\ge X^{1-\e}$ eventually. With the upper bound and positivity this is equivalent to $\log Y/\log X\to1$.
\end{thm}

The first conclusion uses geometric comparison, purity and the compact group theorem. No distribution result enters the reconstruction. The inverse on spectral tuples is defined by choice. It does not give a procedure for finding the auxiliary representations, a rational representative of the orbit or the unipotent part of Frobenius.

For a single homogeneous motive the law gives the Tate-line formulation of Banaszak and Kedlaya \cite[Conjecture 7.33 and \S\S17--18]{BanaszakKedlaya} in the category of absolute Hodge cycles. We prove the identification with the motivic group in \S\ref{main:motivic}. The cohomological statement for $H^i(X)$ needs only the algebraic monodromy formulation. The distinction between the two normalizations in \cite[Conjectures 7.12 and 7.33]{BanaszakKedlaya} matters in even weight. For instance, for $\Q(-1)$ alone every normalized element is $1$. Enlarging the compact group by an independent negative sign would make \eqref{main:law} false.

The joint spectral law of \cite[Theorem 9.7]{OpenAIBSD} gives the distribution of unordered normalized eigenvalues. Theorem 9.8 of that paper establishes the full class law for abelian varieties, using divisor pairings. We will apply the joint spectral law to an enlarged finite list. The extra realizations come from representations of $G$. They need not be given by algebraic correspondences. The point that requires proof is that their good local polynomials satisfy the arithmetic hypotheses of the spectral law.

\subsection{Comparison and distribution inputs}\label{main:inputs}

We work in rational Betti coordinates. All groups and orbits in the following comparison assertions are algebraic.

\paragraph{Geometric comparison and Frobenius orbits (G).}
Use the following assertions of the comparison theorem of \cite{OpenAIArchive}, with its geometric realization and the usual Betti--\'{e}tale comparisons. We use comparison for the geometric systems, including their crystalline and filtration data, and purity and integrality for their projective generators. We single out three consequences.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item The full Zariski closures of the $\Gamma_K$-actions on the $\ell$-adic realizations are scalar extensions of one rational group $G$. Its identity component is the Mumford--Tate group.
\item Outside finitely many residue characteristics, for each place $v$ the semisimple parts of geometric Frobenius for $\ell\nmid q_v$ lie in a single geometric $G$-conjugacy class defined over $\Q$. In particular, the class contains an algebraic point and is stable under $\Gal(\QQ/\Q)$.
\item For the absolute Hodge interpretation, use also the transport of rational Hodge tensors in these systems under conjugation of the base embedding, compatibly with de Rham and all \'{e}tale realizations. A rational Hodge tensor fixed by the full group has its de Rham coordinates over $K$.
\end{enumerate}

Here (G2) is the class assertion for the \emph{whole} group with the place specified on $K$. It does not assert the existence of a rational representative. Rationality of the orbit suffices. The input concerns semisimple parts, so it makes no assertion of local Frobenius semisimplicity. The assertion for abelian varieties alone would be insufficient.

\paragraph{Joint spectral law (S).}
Use \cite[Theorem 9.7]{OpenAIBSD}, including its fixed-polynomial estimates. In the arithmetic Frobenius convention we use a finite list of complex matrix representations which are unramified outside a finite set of places and whose characters are weakly $\ell$-adically continuous. Outside that set one verifies power sums in a common number field $E$ and integral roots of absolute value $q_v^{n_b/2}$ at every complex embedding, for fixed integers $n_b\ge0$. This formulation suffices without constructing a separate continuous model over every completion of $E$. Fix an embedding of $E$ in $\C$. The theorem gives the joint law of the spectra divided by $q_v^{n_b/2}$, on both ranges in Theorem~\ref{main:main}. It is the spectral image of Haar probability on a maximal compact of the kernel of the cyclotomic character in joint semisimplified monodromy with that character adjoined. Its statement permits a finite quotient as an additional label. We can instead include the regular representation of such a quotient in the initial geometric system.

The rational orbit assertion (G2) is needed to verify the hypotheses of (S). The growing-extension result in \S\ref{main:growing} also uses the uniform bounded-order twist estimate of \cite[Lemma 11.3]{OpenAIBSD}.

For the exceptional-set theorem and the estimates with varying finite labels we use Artin holomorphy and the Riemann hypothesis of \cite[Theorem 1.1]{OpenAIArtin}. The proof of Lemma~\ref{main:explicit} specifies the additional established automorphy results for elliptic curves. We treat all assertions from the December comparison and analytic preprints as inputs. For related formal results on Artin $L$-functions see Alp\"oge, an anonymous collaborator and Claude \cite{AAC}. The precise analytic assertion used here is Theorem~1.1 of \cite{OpenAIArtin}.

\subsection{Normalization and class separation}

\paragraph{Reduction to projective generators.}
We explain how to use projective generators when taking the pure subquotients of systems generated by pairs in \cite{OpenAIArchive}. Keep all Betti and \'etale comparisons. The following argument concerns finite filtrations with pure subquotients. For a smooth open variety admitting a smooth projective compactification, localization expresses its compactly supported cohomology by subquotients of the cohomology of the compactification and of its boundary in lower dimension. To treat compact supports on an arbitrary variety, first take a dense smooth quasi-projective open on each component, disjoint after shrinking. Resolve a projective compactification away from the opens. Apply the same localization sequence and induction on dimension to the closed complement. For ordinary cohomology of a smooth variety use Poincar\'e duality. For a singular variety choose a proper modification from a smooth variety which is an isomorphism off a lower-dimensional closed set, and use the exact sequence of the proper modification square with the inverse image of that set. One may take a resolution of the reduced components separately and include all intersections in the closed set. The inverse images have smaller dimension. Relative cohomology follows by the long exact sequence of the pair. All constructions are over $K$ in characteristic zero and commute with the comparison maps. The maps of mixed Hodge structures are strict for the weight filtration \cite{DeligneHodgeIII}. Consequently each weight graded piece is built by subquotients and extensions within that weight from projective cohomologies, duals and Tate twists.

For clarity about splitting, the pure systems occurring here are polarizable, and the full arithmetic group of their joint sum has reductive neutral component by comparison with the Mumford--Tate group. It is therefore reductive in characteristic zero. The rational subspaces in a compatible filtration are stable under this group by density in any one \'etale realization. Invariant complements can be taken over $\Q$. Their projectors are compatible Hodge tensors by \textup{(G1)} and their absolute transport over $K$ follows from \textup{(G3)}. This argument also applies to tensor constructions and compatible subquotients of these systems. It gives the ambient presentation used below, without choosing a splitting of a mixed realization.

\begin{lem}\label{main:base}
Assertions \textup{(G1)} and \textup{(G2)} pass to the indicated systems $V$, keeping $T$. The group $G$ is reductive, possibly disconnected. The formula for $w$ gives a central cocharacter of $G$ and
\[
              \nu(w(z))=z^2,\qquad
              G(\C)=w(\C^\times)H(\C).
\]
The rule \eqref{main:normal} determines a unique $U$-class outside the exceptional set in \textup{(G2)}.
\end{lem}

\begin{proof}
Begin with an ambient sum of projective cohomologies and $T$ realizing all the desired objects. By (G1) its neutral component is reductive by polarizability. Projectors defined over $K$ commute with the Galois action and hence with its Zariski closure. Their Betti matrices are rational. The corresponding representations of the ambient group are algebraic over $\Q$. Upon taking the image on $V$, density gives the full monodromy group at every prime. Its neutral component is the image of the ambient neutral component, hence the Mumford--Tate group by the tensor category definition. A surjective algebraic homomorphism in characteristic zero sends a semisimple conjugacy class to a semisimple conjugacy class over an algebraic closure, preserving Galois stability if the homomorphism is rational. This proves the claimed passage for (G2).

The Hodge weight action, with the sign giving $z^2$ on $T$, lies in the neutral component. Every summand is preserved by $G$, so that this action is central. Dividing by $w(z)$ for a square root of the multiplier proves the product assertion. In particular two points of $H(\C)$ that are conjugate under $G(\C)$ are conjugate under $H(\C)$. The kernel $H$ is reductive since its unipotent radical is normal in $G$.

By purity, every eigenvalue of $h_v$ on $V$ has modulus one. Its powers have compact closure, by semisimplicity. It is conjugate into $U$ by the maximal compact subgroup theorem, also for groups with finitely many components \cite[\S8.3]{SerreLectures}. To see uniqueness, choose the compact form and a faithful unitary realization on it. If $g x=y g$ for $x,y\in U$ and $g\in H(\C)$, then $g^*g$ commutes with $x$. In the Cartan decomposition of the complex reductive group the unitary factor of $g$ still intertwines $x$ and $y$. This factor lies in $U$. Equivalently one may choose the metric invariant under $U$, use Zariski density of $U$ to see that $H$ is stable under adjoint, and take the positive square root of $g^*g$ in the closure of its integral powers in the Zariski topology. Indeed all multiplicative relations among positive eigenvalues survive positive square roots. The unitary intersection equals $U$ by maximality. Thus (G2) and the positive normalization give the asserted common class.
\end{proof}

We next show that finitely many extra spectra distinguish all the classes in question. This is purely a statement about the group.

\begin{lem}\label{main:separation}
There are finitely many algebraic representations $R_b$ of $G$, defined over one number field $E\subset\C$, each with a single weight $d_b$ for $w$, whose traces distinguish semisimple $G(\C)$-conjugacy classes and hence $U$-conjugacy classes on $U$. The list can be taken to contain the original summands of $V$.
\end{lem}

\begin{proof}
Over $\QQ$, consider the invariant algebra $\QQ[G]^G$ for conjugation. It is finitely generated by reductivity and commutes with scalar extension. Each of a finite set of generators is a finite linear combination of characters of algebraic representations. Indeed, regular functions on $G$ are spanned by matrix coefficients of tensor words in a faithful representation and its dual. This follows by restriction from the general linear group, using the inverse determinant there. Decompose the words into irreducibles and project onto the conjugation invariants. On the coefficients of a simple module $S$ this projection replaces an endomorphism $A$ in $\tr(A S(g))$ by $(\tr A/\dim S)\,\mathrm{id}$, by Schur's lemma. This argument uses linear reductivity in characteristic zero and includes finite components. Each simple module has a single integral weight by centrality. Finitely many matrices of regular functions require only a finite extension of $\Q$.

Semisimple conjugacy orbits in a reductive group are closed. For two distinct such orbits the Chinese remainder theorem gives a regular function which is zero on one and one on the other. The Reynolds projection preserves both invariant ideals and fixes constants. Its image therefore separates the two orbits. This argument uses the full group throughout, including its components.

One can also see the separation on $U$ directly. The restrictions of regular functions on $G_\C$ separate points of $U$. In a suitable basis the matrices representing $U$ are unitary, so complex conjugation of an entry gives the transposed entry of the inverse. The restrictions are therefore closed under complex conjugation. They are uniformly dense by Stone--Weierstrass. Averaging over $U$ by conjugation preserves regularity, since translates of a fixed regular function span a finite-dimensional space. The average is invariant under $H_\C$ by Zariski density of $U$, and then under $G_\C$ by Lemma~\ref{main:base}. It follows that invariant functions separate distinct compact classes. Hence the characters used for the finite generators do so as well. Add the original summands, which already have single weights.
\end{proof}

\subsection{Integral companions for the separating representations}

\begin{prop}\label{main:lifts}
For the list of Lemma~\ref{main:separation} one can choose integers $k_b\ge0$ such that
\[
 B_b=R_b\otimes\nu^{k_b},\qquad n_b=d_b+2k_b\ge0
\]
have the following property. At every retained $v$ the polynomial
\[
                      \det(t-B_b(g_v))\in\mathcal O_E[t]
\]
gives, via the fixed inclusion $E\subset\C$, the characteristic polynomial for every allowed lift, coefficient prime and embedding of $\Q_\ell$. Under every embedding of $E$ in $\C$ the roots have modulus $q_v^{n_b/2}$. On $H$, $B_b$ and $R_b$ agree.
\end{prop}

\begin{proof}
Take a point $x_v\in G(\QQ)$ of the rational geometric orbit in (G2). For any $\sigma\in\Gal(\QQ/E)$ one has
\[
 \sigma\det(t-R_b(x_v))=\det(t-R_b(\sigma x_v))=\det(t-R_b(x_v)).
\]
The last equality uses conjugacy inside $G$, which is precisely where a polynomial in the initial representation need not suffice. Hence the coefficients lie in $E$. Under an embedding of $E$ the same conclusion applies to the conjugate representation on the same orbit. Evaluation in an algebraic closure of $E_\lambda$ gives the coefficients at $\lambda$ by the common orbit equations. In passing from Frobenius to its semisimple part, the characteristic polynomial in any algebraic representation is unchanged by functorial Jordan decomposition.

For integrality, use the ambient projective cohomologies from Lemma~\ref{main:base}. Every $R_b$ pulled back to this ambient group is a summand of a finite sum of tensor words in the ambient summands and their duals. For example, each irreducible occurs in the coefficient algebra of a faithful representation and its dual, and complete reducibility gives the assertion. This argument works over $\QQ$ and we may enlarge $E$ once. Retain the words of weight $d_b$, projecting by the central cocharacter.

An eigenvalue $\alpha$ in an untwisted degree $i$ is an algebraic integer with all absolute values $q_v^{i/2}$ by the Weil theorems \cite{DeligneWeilI}. Also $q_v^i/\alpha$ is integral, since it is the complex conjugate of $\alpha$ in a complex embedding. Thus a dual degree-$i$ letter costs at most $i$ powers of $q_v$ to clear, and a negative power of $\nu$ costs its absolute exponent. The line $T$ is covered by the same rule with its given eigenvalue $q_v$. One integer $k_b$ covers all the finitely many words and can be increased to ensure $n_b\ge0$. Every resulting eigenvalue is integral and has modulus $q_v^{n_b/2}$ at every embedding, including on each summand. The coefficients therefore lie in $\mathcal O_E$. Finally $\nu$ is trivial on $H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:main}]
First we recover the two classes. Let $\Cl(U)$ denote the space of $U$-conjugacy classes, and let $\Phi$ send $[u]_U$ to the tuple of multisets of eigenvalues of $R_b(u)$. These multisets include multiplicities. Equality of tuples implies equality of their traces, hence conjugacy by Lemma~\ref{main:separation}. Define $D_U$ on the image of $\Phi$ by choosing a preimage. Its class is unique. Leave $D_U$ undefined off the image.

By Lemma~\ref{main:base} we can choose $s_v\in U$ conjugate in $H(\C)$ to $h_v$. The weight of $B_b$ is $n_b$, and $B_b|_H=R_b|_H$. Hence
\[
  \Phi([s_v]_U)=\mathcal S_v,\qquad
  D_U(\mathcal S_v)=[s_v]_U,\qquad
  [g_v]_G=[w(\sqrt{q_v})s_v]_G .
\]
Centrality makes the last expression independent of the representative. Proposition~\ref{main:lifts} shows that the first tuple is independent of all the allowed local choices. This proves the pointwise assertion before we appeal to the distribution law.

For the analytic assertion fix $\ell$ and write $\rho_\ell$ for the original action on $V_\ell$, using the chosen embedding into $\C$. In (S) use the list of representations
\[
            (B_b\circ\rho_\ell)^\vee,\qquad \chi_\ell=\nu^{-1}\circ\rho_\ell.
\]
Here $\chi_\ell$ is the usual cyclotomic character. The semisimple part of arithmetic Frobenius on the first representation has the spectrum of $B_b(g_v)$, since arithmetic Frobenius is inverse to geometric Frobenius and duality inverts again. Proposition~\ref{main:lifts} verifies the local conditions. Before transport to $\C$ the representations are continuous over a finite extension of $\Q_\ell$, giving the weak continuity required in \textup{(S)}. They are unramified outside a finite set and semisimple by reductivity and density.

The homomorphism from $G$ defining this list is faithful. Its last coordinate recovers $\nu$, so untwisting and dualizing the original summands recovers $V$. It identifies $G$ with the joint monodromy group and identifies $H$ with its cyclotomic kernel.

The class space $\Cl(U)$ is compact. The map
\[
 \Phi:\Cl(U)\longrightarrow
      \prod_b \operatorname{Sym}^{\dim B_b}(S^1),\qquad
      [u]\longmapsto\bigl(\operatorname{Spec} B_b(u)\bigr)_b
\]
is continuous and injective by Lemma~\ref{main:separation}, hence a homeomorphism onto its compact image. On the prime side of (S) the normalized spectra are precisely $\Phi([s_v]_U)$ by \eqref{main:normal}. On the Haar side they are $\Phi([u^{-1}])$, since the list used the dual representations. Inversion preserves Haar probability, also on disconnected compact groups. Thus (S) gives weak convergence to the pushforward by $\Phi$ of the class measure of $U$. Apply the continuous inverse on the compact image, or extend a continuous function from that image by the Tietze extension theorem. This gives \eqref{main:law} on both ranges. A class function has the same value on all representatives of a given class. Both counts tend to infinity, so changing finitely many terms or restricting to any cofinite set leaves both limits unchanged.
\end{proof}

\subsection{The motivic group and character tests}\label{main:motivic}

\begin{prop}\label{main:ident}
In the absolute Hodge realization model over $K$, let $G_{\mot}$ be the tensor automorphism group of the Betti fibre functor on the systems generated by $V$, including $T$. Evaluation at $V$ is faithful and identifies $G_{\mot}$ with $G$ on Betti coordinates. Its kernel on the Tate line is $H$.
\end{prop}

\begin{proof}
A morphism of absolute Hodge realizations over $K$ is compatible with the \'{e}tale realizations and commutes with $\Gamma_K$. Consequently $G$ fixes every tensor supplied by a morphism from the unit into a mixed tensor word in $V_B$ and $V_B^\vee$.

Conversely, let $x$ be a rational $G$-invariant in such a word. By (G1) it is a Hodge tensor. View it in an ambient tensor of projective cohomologies using the given projectors, duality and K\"unneth. The ambient arithmetic group acts on this tensor through the prescribed action on the summand, so its full group fixes $x$. By (G3) its de Rham coordinates belong to $K$ and every conjugate is again a rational Hodge class, compatibly with the finite realizations. Its \'{e}tale coordinates are fixed by $\Gamma_K$ because of full invariance. These are precisely the descent and absolute Hodge conditions for a morphism over $K$. Composing with the defining projectors gives the required morphism to the original word.

This proves equality of all invariant tensor spaces over $\Q$. Invariants commute with extension of scalars. Both groups are reductive, for $G$ by Lemma~\ref{main:base} and for $G_{\mot}$ by semisimplicity of the pure systems under consideration. A reductive subgroup in characteristic zero is determined by the invariant tensors of a faithful representation and its dual. Indeed all morphisms between tensor words are obtained by dualizing such tensors, and all representations are summands of sums of words. Tensor reconstruction \cite[\S II.2]{DeligneMilne} gives the equality. The last assertion follows from the definition of $\nu$.
\end{proof}

On the systems generated by $V$ the image of tensor automorphisms is identified on points over every commutative $\Q$-algebra. Passing from this model to the terminology of motives uses the absolute Hodge interpretation in \cite{DeligneMilne}.

A Tate line and its dual give the same kernel. Thus Proposition~\ref{main:ident} identifies the group used here with the construction adjoining the Tate object in \cite[Definition 17.4]{BanaszakKedlaya}. Their arithmetic convention amounts to inversion of the geometric classes after matching the actions. This preserves the Haar law. The proof makes no identification with a potentially larger tensor automorphism group obtained by allowing only algebraic cycles as morphisms. In particular it requires no surjectivity assertion for cycle classes.

\begin{cor}[Character sums and Euler products]\label{main:Euler}
Let $\theta$ be a nontrivial continuous irreducible finite-dimensional unitary representation of $U$, with character $\xi$. For fixed $\psi\in C_c^\infty(\mathbf R)$ and each $\e>0$,
\begin{align}
  \sum_{v\notin S}\frac{\log q_v}{q_v}\xi(s_v)\psi(\log(q_v/X))
       &\ll_{\xi,\psi,\e} X^{-1/2+\e},\label{main:smooth}\\
  \sum_{\substack{v\notin S\\q_v\le X}}(\log q_v)\xi(s_v)
       &\ll_{\xi,\e} X^{1-\delta_\xi+\e}\label{main:sharp}
\end{align}
for some $\delta_\xi>0$. The estimates hold for $X\ge2$ and any fixed finite set $S$ containing the omitted places. Constants and the choice of $\delta_\xi$ may also depend on $S$. There is a holomorphic function $L$ on $\Re s>1/2$ such that
\[
  \exp L(s)=\prod_{v\notin S}\det(1-\theta(s_v)q_v^{-s})^{-1},
  \qquad \Re s>1.
\]
\end{cor}

\begin{proof}
First $\xi$ is the restriction of a regular class function on $H_\C$. To see this, tensor words in a faithful unitary matrix realization of $U$ coming from $H_\C$, and its dual, have a uniformly dense algebra of matrix coefficients. If $\theta$ appeared in none of the words, character orthogonality would contradict this density. A $U$-equivariant projector onto a copy commutes with $H_\C$ by Zariski density. Taking the trace on the summand gives the desired regular class function.

Since $H_\C$ is closed in the affine group $G_\C$, lift this regular function to $G_\C$ and average by conjugation by $U$. As in Lemma~\ref{main:separation}, this gives a $G_\C$-invariant regular function whose restriction is unchanged. By the choice of generators in that lemma it is a polynomial in the traces used by $\Phi$. Equations \eqref{main:smooth} and \eqref{main:sharp} now follow from \cite[Theorem 9.7, (9.2)--(9.3)]{OpenAIBSD}. The mean is zero by irreducibility and nontriviality. The inversion on the Haar side has no effect on this conclusion. Alternatively one can add a coordinate for the individual character before applying the fixed-polynomial estimates. Indeed an irreducible constituent in a tensor word can be chosen homogeneous because the weight action is central. Proposition~\ref{main:lifts} then supplies an integral twist for this extra coordinate. This proof only uses separation for the original finite list. The added coordinate enters the estimate, leaving the earlier decoder and the recovered classes unchanged.

For completeness, on test functions supported in any fixed compact interval, the functionals in \eqref{main:smooth} multiplied by $X^{1/2-\e}$ are pointwise bounded. Uniform boundedness on this Fr\'echet space makes the bound uniform on bounded families. In a smooth dyadic partition of the first-power sum $\sum_v\xi(s_v)q_v^{-s}$, take $X=2^m$ and use the test
\[
 t\longmapsto \frac{\psi(t)e^{(1-s)t}}{\log X+t}.
\]
For large $m$ these tests form a bounded family locally in $s$. After multiplying by $X^{1-s}$ the pieces are $O(X^{1/2-\Re s+\e})$. Choose $\e$ below the distance of a given compact set from the boundary. The dyadic series is normally convergent. All terms with prime powers of exponent at least two in the Euler logarithm converge absolutely there by unitarity. This gives a single-valued holomorphic logarithm agreeing with the original one for $\Re s>1$. Changing the finite omissions among places with defined compact classes adds holomorphic logarithms in $\Re s>0$.
\end{proof}

\begin{cor}[Finite conditions]\label{main:cheb}
Fix any finite quotient $\Gamma_K\twoheadrightarrow D$ with open kernel, for instance the group of a finite Galois extension $L/K$. Let $C\subset D$ be a nonempty union of conjugacy classes. In a joint monodromy model with this finite label let $U'$ be a maximal compact of the cyclotomic kernel, with label $p:U'\to D$ and compact projection $r:U'\to U$ up to conjugacy. Places whose geometric Frobenius maps into $C$ have density $|C|/|D|$ on both ranges of Theorem~\ref{main:main}. Their counts are eventually positive. The limiting mean of $f(s_v)$ on these places is the mean of $f\circ r$ on $p^{-1}(C)$ for normalized Haar measure on that fibre.
\end{cor}

\begin{proof}
Take the joint model with its finite label, equivalently recording the label by the regular representation of $D$. The projection from the enlarged algebraic group to $D$ is onto by density. Its restriction to the Tate kernel is still onto since the central weight cocharacter acts trivially on the Artin summand. A maximal compact meets every component, so the inverse image of $C$ in $U'$ has mass $|C|/|D|$. Choose compatible maximal compacts by conjugating the projected compact into $U$. Multiply the test function pulled back from $U$ by the continuous class indicator on the finite factor. Divide the resulting limit by the positive mass. This proof retains correlations between the finite condition and the original components.
\end{proof}

\unitsection{mixed}{Finite conditions and mixed cohomology}{Finite conditions and mixed cohomology}

\subsection{Growing abelian quotients with a common component field}\label{main:growing}

We next prescribe Frobenius in a finite abelian extension $L/K$, allowing $L$ to vary with $X$. Theorem~11.2 of \cite{OpenAIBSD} treats disjoint abelian prescriptions for spectral events and for the abelian-variety class law. If $L$ meets the component field, a prescription also restricts the component of the compact group. We determine the conditional law in that case, using the uniform estimate for bounded-order twists in \cite[Lemma~11.3]{OpenAIBSD}.

At a fixed coefficient prime write $K_c$ for the field cut out by $\Gamma_K\to\pi_0(G)$. Fix a finite abelian extension $L/K$, and put
\[
 A=\Gal(L/K),\qquad h=|A|,\qquad
 C=\Gal((L\cap K_c)/K).
\]
There are surjections $A\to C$ and $U\to C$, with the second obtained from components. Indeed $w(\C^\times)$ is connected and $H$ meets every component of $G$. For $a\in A$ write $\bar a$ for its image and let $\mu_{\bar a}$ be Haar probability on the fibre above $\bar a$, normalized to mass one. Write $R$ for the product of the rational primes below the ramification of $L/K$ and omit all places over them in addition to the fixed omissions.

\begin{thm}\label{main:overlap}
Fix an integer $m\ge2$, $0<\delta<1/2$, $\tau>0$ and a continuous class function $f$ on $U$. For any fixed cofinite restriction of the places there is $0<\beta<1$ such that the following holds for all large $X$, uniformly when $mA=0$ and $\log R\le X^\beta$. Put
\[
     M_a(f)=\frac{h\log X}{X}
       \sum_{\substack{X\le q_v\le 2X\\\Frob_v(L/K)=a}} f(s_v)
\]
using geometric Frobenius and the omissions just specified. Then
\[
                \left|M_a(f)-\int f\,d\mu_{\bar a}\right|\le \tau
\]
for every $a$ if $h\le X^{1/2-\delta}$, and for all except a fraction $O(X^{-\delta/2})$ of $a$ if $h\le X^{1-\delta}$. The exceptional patterns in the latter assertion account for $O(X^{1-\delta/2}/\log X)$ retained primes. The constants may depend on the fixed data.
\end{thm}

\begin{proof}
It suffices first to use smooth compactly supported time weights and the characters of $U$. Write $\xi$ for such a character, including the trivial one, and put
\[
 F(\theta)=\sum_v \frac{\log q_v}{q_v}\,
 \psi(\log(q_v/X))\,\xi(s_v)\,\theta(\Frob_v(L/K))
 \qquad(\theta\in\widehat A).
\]
For $\theta$ factoring through $C$, the number of possibilities as characters of $\Gamma_K$ is bounded independently of $L$. By the smooth limit in (S), including the trivial main term,
\[
 F(\theta)=\left(\int_{\mathbf R}\psi\right)
       \int_U \xi(u)\theta(u)\,du+o(1).
\]
Here $\theta(u)$ uses the component quotient. The additional omissions cost $O((\log R)/X)$, since the total log norm of the omitted places over a rational prime $p$ is at most $[K:\Q]\log p$. We take $\beta<1$.

For all other $\theta$, we have $F(\theta)\ll X^{-1/2+\e}$ uniformly for sufficiently small $\beta$. To verify the hypothesis of the twist estimate, take an irreducible character $\xi$. As in Corollary~\ref{main:Euler}, its representation occurs on restriction to $U$ of a word in the original modules and their duals. It occurs in a single-weight word, since the words can first be separated by weights. We may choose a $G$-irreducible summand giving it. Indeed $G(\C)=w(\C^\times)H(\C)$ with $w$ central, so an irreducible stays irreducible on $H$ and on its Zariski-dense compact. The summands may be taken over $\QQ$ since decomposition of these words over $\QQ$ remains a decomposition into simples over $\C$. Twist and dualize as in Proposition~\ref{main:lifts} and Theorem~\ref{main:main}. Use $\theta^{-1}$ on arithmetic Frobenius. If the twisted representation had a cyclotomic constituent, the fixed representation would have a one-dimensional constituent equal to a cyclotomic power times $\theta$. Such a line is stable under the full algebraic group by density. Its character divided by the corresponding power of $\nu^{-1}$ has finite image by density again. It factors through $\pi_0(G)$, forcing $\theta$ to factor through $C$, a contradiction. This proves the claimed bound by \cite[Lemma 11.3]{OpenAIBSD}.

By Fourier inversion, the smooth sum for a fixed pattern, multiplied by $h$, is $\sum_\theta\overline{\theta(a)}F(\theta)$. The terms through $C$ give
\[
              \left(\int\psi\right)\int \xi\,d\mu_{\bar a}+o(1)
\]
by character orthogonality on $C$. The remaining sum $D_a$ satisfies
\[
        \max_a |D_a|\ll hX^{-1/2+\e},\qquad
        \frac1h\sum_a |D_a|^2\ll h X^{-1+2\e}
\]
by the triangle inequality and Parseval. Take $\e<\delta/4$. The first bound suffices in the smaller range. In the larger range the second bound gives the claimed exceptional fraction for any fixed tolerance. The same statements hold simultaneously for any fixed finite list of smooth tests and characters.

To remove the smooth weights, take a continuous nonnegative class function first. Bound it above and below by real parts of finite complex linear combinations of irreducible characters with arbitrarily small uniform gap, by Peter--Weyl and adding constants. Use nonnegative smooth minorants and majorants of $e^t\mathbf 1_{[0,\log 2]}(t)$ with integrals arbitrarily close to one. The lower character approximation may be negative, but multiplied by the nonnegative time minorant it is still a valid lower bound. On the interval, $\log q_v/\log X=1+O(1/\log X)$. This proves the result by squeezing, then by splitting a complex function into positive and negative real and imaginary parts. For the mass on the union of the exceptional sets, use a smooth majorant with $\xi=1$. The bounded main term contributes $O(X^{-\delta/2})$ after averaging over all patterns and restricting to this union. Cauchy--Schwarz and the second moment bound give the same estimate for the remainder. Multiplying by $X/\log X$ gives the assertion.
\end{proof}

\subsection{Mixed Frobenius classes}\label{main:mixedsection}

Let $K$ be a number field in $\C$, and write $q_v$ for the residue cardinality at a finite place. Use geometric Frobenius on cohomology. Consider a finite family of rational geometric systems over $K$ in the sense of \cite{OpenAIArchive}, with their weight filtrations. Examples include ordinary and compactly supported cohomology of separated schemes of finite type over $K$, and relative cohomology of algebraic pairs. Singularities and nonproperness are allowed. Include the Tate line $T=\Q(-1)$ and let $V$ be the sum. Let $M$ and $G$ denote the arithmetic algebraic monodromy groups of $V$ and $\gr^W V$ in Betti coordinates, respectively, including all components. Write $\pi:M\to G$ for passage to the graded, $N=\ker\pi$, and $\nu$ for the character on $T$. On the piece of weight $j$ the central cocharacter $w(z)$ of $G$ acts by $z^j$. In particular $\nu(w(z))=z^2$. Fix a maximal compact $U$ of $(\ker\nu|_G)(\C)$.

Theorem~\ref{main:main} will be applied to all the weight quotients at once. In this section $G$ denotes their joint group, while $M$ retains the extensions between weights.

\begin{thm}\label{main:mixed}
Outside a fixed finite set of places the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $x$ be any realized Frobenius element on $V$ at $v$ and $y=\pi(x)$. In geometric points the entire fibre $\pi^{-1}(y)$ is one free orbit under conjugation by $N$. The map of centralizers $Z_M(x)\to Z_G(y)$ is an isomorphism. A single change of basis identifies the action of $Z_M(x)$ on $V$ with its action on $\gr^W V$. In particular $x$ and $y$ have identical Jordan forms, and $x$ is semisimple if and only if $y$ is.
\item A finite collection of normalized auxiliary spectra, fixed before choosing $\ell$, and $q_v$ determine the geometric $M$-class of $x_{\ssem}$, simultaneously for every $\ell$ away from the residue characteristic and every choice of lift and embedding. The normalized class is the unique $U$-class represented up to conjugacy by
\[
                           w(q_v^{-1/2})y_{\ssem}.
\]
It lifts to $j(U)$ for any algebraic group section $j:G\to M$, independently up to $N$-conjugacy of that section.
\item For every continuous class function $f$ on $U$ the mean of $f$ on these classes tends to its Haar probability integral, both up to norm $X$ and in $[X,X+Y]$ for $0<Y\le X$ with $\log Y/\log X\to1$. The same statement with a fixed finite Galois restriction holds with joint conditional Haar measure.
\item There is $c>0$ depending on the family such that, outside $O(X^{1-c})$ places of norm at most $X$, the reconstruction in \textup{(ii)} determines the class of $x$ itself at every eligible $\ell$. All these $x$ are semisimple. The same exceptional set suffices for all algebraic representations of the given monodromy group.
\end{enumerate}
\end{thm}

Here and below the law concerns a fixed number field as its places vary. No assertion about a distribution obtained by varying the variety over finite fields is required. Part (i) is a statement about the original, unnormalized Frobenius. At exceptional places of (iv), knowing the semisimple class alone need not recover the Jordan blocks within one weight.

\subsubsection{Graded systems and conjugacy}

The comparison input \cite{OpenAIArchive} identifies the full groups in Betti coordinates at every $\ell$. The weight filtration is a filtration by compatible subobjects, with pure geometric graded quotients. For compact supports take a Nagata compactification $\bar X$ and the cohomology of $(\bar X,\bar X\setminus X)$. Relative cohomology for proper $\bar X$ computes $H_c^i(X)$ by the extension-by-zero exact sequence. Thus the same inputs apply to these objects. For pure subquotients an alternative verification of integrality after twist uses the filtration and crystalline argument in the formal treatment of generated systems. This avoids requiring a projective presentation as part of the mixed input. In particular, if $A$ is any operator of the system, the short exact sequences of successive filtration steps give
\[
 \det(tI-A\mid V)=\prod_j\det(tI-A\mid\gr_j^W V).
\]
The identity holds before semisimplification and needs no splitting. It recovers the polynomial alone. To recover the class we use the following group argument.

The restriction to the graded has image $G$ by density and closedness of the image of an algebraic group homomorphism. This group is reductive by purity and polarizability on the graded pieces and comparison. Its kernel $N$ acts unitriangularly on the weight filtration, hence is unipotent and connected in characteristic zero. It is the unipotent radical. These statements also hold after scalar extension to $\C$.

We record an explicit Levi section to accommodate components. Take a lift of $w(2)$ and then its semisimple part. The Zariski closure of its powers is diagonalizable and maps onto $w(\Gm)$ with trivial kernel, since a diagonalizable group meets a unipotent group trivially. This gives a lift $\lambda$ of $w$. Split the filtration by its weights. In this splitting
\[
                 \lim_{t\to\infty}\lambda(t)m\lambda(t)^{-1}
\]
is the block diagonal of $m$ for every $m\in M(\C)$, because the other entries strictly lower weight. It belongs to $M$ by closedness and depends algebraically only on $\pi(m)$. We obtain a section $j:G\to M$. In particular $j(U)$ is a maximal compact of the mixed Tate kernel. A compact group containing it projects into $U$ by maximality and has trivial intersection with $N$.

\begin{lem}\label{main:lift}
Suppose $y\in G(\C)$ acts on each piece of weight $r$ with eigenvalues of modulus $q^{r/2}$ for some $q>1$. The map
\[
                       n\longmapsto n j(y)n^{-1}
\]
is an algebraic isomorphism from $N$ onto $\pi^{-1}(y)$. It need not be assumed that $y$ is semisimple.
\end{lem}
\begin{proof}
Filter $N$ by the subgroups acting as the identity modulo maps lowering weight by at least $a$, for $a=1,2,\ldots$. More explicitly $N_a$ consists of $n$ such that $(n-1)W_i\subseteq W_{i-a}$ for every $i$. We have $N_1=N$ and $[N_a,N_b]\subseteq N_{a+b}$. Each successive quotient is a vector subgroup of
$\bigoplus_i\operatorname{Hom}(\gr_i^W,\gr_{i-a}^W)$.
All eigenvalues of conjugation by $j(y)$ there have modulus $q^{-a/2}$. Hence $1-\Ad(j(y))$ is invertible there, also on the indicated invariant vector subgroup.

To solve $n j(y)n^{-1}=x$, first solve modulo $N_2$, then correct successively by elements of $N_a$ modulo $N_{a+1}$. On each quotient the correction is precisely the invertible linear map just described, since inner conjugation by $N$ is trivial there. The solution is unique. The inverse is regular by taking linear splittings on Lie algebras and using the polynomial exponential and logarithm on unipotent groups in characteristic zero. This proves the assertion.
\end{proof}

After conjugating $x$ to $j(y)$ its centralizer is $j(Z_G(y))$, by the same uniqueness. The section preserves Jordan decomposition. The lemma applies to both $y$ and $y_{\ssem}$ by purity. This proves (i) and the raw lift in (ii). Any other section takes $w(2)$ to an $N$-conjugate of $j(w(2))$ by the lemma. After that conjugation it centralizes $j(w(2))$ and hence agrees with $j$ by the centralizer formula. Thus normalization is made in the graded or in a compatible Levi splitting. Multiplying an arbitrary mixed lift by a fixed weight operator would require an additional commutation argument.

In the splitting defined by $\lambda$, $j(y)$ is the direct sum of the graded actions. Fix $n\in N$ with $x=n j(y)n^{-1}$. For every $a\in Z_M(x)$, uniqueness of the commuting lift gives $n^{-1}a n=j(\pi(a))$. Thus the same linear change of coordinates identifies the action of the entire centralizer with its graded action, including when that centralizer is nonabelian. Consequently, for every $P\in\C[t]$,
\[
 \dim\ker P(x)=\sum_d\dim\ker P(y_d),
 \qquad
 m_x(t)=\prod_{d:\,\gr_d^W V\ne0}m_{y_d}(t),
\]
where $y_d$ acts on $\gr_d^W V$ and $m$ denotes the monic minimal polynomial. Indeed conjugation preserves the kernels, and the least common multiple of the graded minimal polynomials is their product since their root sets have distinct absolute values. In particular every Jordan block comes entirely from one weight. These identities compare actual operators and use no estimate for the exceptional set.

One can also see the assertion about annihilators without choosing a Levi section. If $P$ annihilates the graded operator, $P(x)$ strictly lowers weights. Its first possibly nonzero band consists of intertwiners between graded actions of distinct weights, since $xP(x)=P(x)x$. Each such intertwiner vanishes by coprimality of the two minimal polynomials. Repeating this argument down the filtration proves $P(x)=0$. The converse follows by passage to the graded.

For clarity, adjoining a Tate line in the spectral argument does not enlarge the group a second time. The original $T$ occurs as a subquotient of the grade of weight two. Projecting away an extra copy induces an isomorphism of groups since the two copies have identical action. After undoing the central normalization by the positive square root of $q_v$, compose this projection with $j$ and pass to conjugacy classes. The resulting map sends the output of the pure reconstruction to $[x_{\ssem}]_M$. This also explains why the map requires no choice of representatives.

Apply Theorem~\ref{main:main} to the finite family of all weight pieces with $T$. Its auxiliary spectra recover the normalized graded class and, with $q_v$, the unnormalized semisimple graded class. This proves the remaining assertion of (ii) and the two limits of (iii). For a finite Galois condition use the joint compact group with that finite quotient, and restrict Haar probability to the preimage of the prescribed nonempty union of classes, as in Corollary~\ref{main:cheb}. This retains any dependence through the component group.

\subsection{Exceptional primes and simultaneous semisimplicity}\label{main:avoid}

We prove (iv) in a form allowing a growing set of prime restrictions. Fix a closed conjugation-invariant subset $Z$ of $G$ defined over $\Q$ and containing no geometric component. Write $y_v$ for a graded Frobenius element. By rational orbit comparison the condition $(y_v)_{\ssem}\in Z$ is independent of every local choice.

\begin{thm}\label{main:exception}
For a set $Z$ as above the number of $v$ with $q_v\le X$ and $(y_v)_{\ssem}\in Z$ is $O(X^{1-c})$ for some $c>0$. More precisely fix $0<\delta<1/2$. Let $L/K$ be any finite Galois extension, $A=\Gal(L/K)$, $h=|A|$ and $R$ the product of rational primes below ramification in $L/K$. For each conjugacy class $C$ of $A$ put $\mu_C=|C|/h$ and let $B_C$ count places in $[X,2X]$ satisfying the exceptional condition and having Frobenius in $C$, omitting ramification and fixed bad places. For some $\beta,c'>0$ uniformly when $\log R\le X^\beta$,
\begin{align*}
 \max_C B_C/\mu_C &\ll X^{1-c'} && (h\le X^{1/2-\delta}),\\
 \sum_C \mu_C(B_C/\mu_C)^2 &\ll X^{2-2c'} && (h\le X^{1-\delta}).
\end{align*}
There is no restriction on the group structure or any intersection of fields. The second estimate holds for every partition into unions of conjugacy classes, with the corresponding masses.

More strongly, the set $Z$ may be chosen separately for every class $C$, even after the prime data are given. For this version require that each $Z$ be contained in the zero locus of a rational polynomial of a fixed bounded degree in the graded matrix entries, nonzero on each component as a regular function. There is no height restriction. In particular the maxima over these choices can be taken \emph{inside} the sum of squares.
\end{thm}

\begin{proof}
Fix a coefficient prime $\ell$ and a stable lattice for the graded representation. Write $\Gamma\subseteq\GL_b(\Z_\ell)$ for the compact Galois image, $D_n$ for its reduction modulo $\ell^n$, and $d_n=|D_n|\le \ell^{b^2n}$. Work in the faithful graded representation. Define $Z_0$ to consist of elements whose adjoint action fixes some nonzero nilpotent matrix in $\Lie(G^\circ)$. This is a closed conjugation-invariant subset defined over $\Q$. Indeed, project the closed incidence $\Ad(g)A=A$ in the product with the projectivized nilpotent cone.

To see that $Z_0$ misses a point on every component, choose there a representative $\sigma$ normalizing a maximal torus and Borel pair of $G^\circ$, using conjugacy of such pairs. For generic torus elements $t$, $\Ad(t\sigma)$ has no fixed vectors among root spaces. On each root cycle the scalar for one trip around the cycle is a nonzero constant times the product of those roots evaluated at $t$. This character is nontrivial since the roots have the same sign. The fixed Lie algebra is thus contained in the torus algebra, which has no nonzero nilpotent matrices.

Put $Z'=Z\cup Z_0$, still proper on every component by irreducibility. If $g_{\ssem}\in Z$, either $g=g_{\ssem}$ or the logarithm of its unipotent part is a nonzero nilpotent fixed by $g$. Thus $g\in Z'$ in either case.

Let $B_n\subset D_n$ be the image of $\Gamma\cap Z'$ and $\rho_n=|B_n|/d_n$. There is $\alpha>0$ with
\begin{equation}\label{main:rho}
                           \rho_n\ll \ell^{-\alpha n}.
\end{equation}
Choose once a rational polynomial $P$, scaled to have integral $\ell$-adic coefficients in the chosen lattice, vanishing on $Z'$ but not identically on any component. One may clear determinant denominators and avoid finitely many proper linear subspaces of the ideal. No nonempty open subset of $\Gamma$ lies in $P=0$ because each nonempty open subset contains a coset of an open subgroup, whose Zariski closure contains a component by finite index. A lift of $B_n$ has $|P|_\ell\le\ell^{-n}$. On the compact analytic group $\Gamma$ use finitely many small coordinate balls, with Haar measure bounded by a constant times additive measure in each chart. At a zero of $P$ a linear choice of one coordinate makes the first nonzero homogeneous Taylor term nonzero along that direction. After shrinking the ball, one-variable Weierstrass preparation with the other variables as parameters gives a unit bounded away from zero times a monic polynomial of fixed degree $e$ in this coordinate, up to a fixed scalar. For each value of the parameters the sublevel set is covered by at most $e$ balls of radius $O(\ell^{-n/e})$, by factoring over the algebraic closure. Integration and a finite covering prove \eqref{main:rho}. A chart away from the zero set is immediate, as is a finite $\Gamma$.

The exponent $\alpha$ can be chosen independently of $\ell$. To check this, at a zero $g$ use the analytic chart $B\mapsto g\exp B$ on a small ball of $\Lie(\Gamma)$. Choose a line $B=tB_0$ where the restriction of $P$ does not vanish identically, using a nonzero homogeneous Taylor term. If $P$ has degree $d$, take the representation $\tau=\bigoplus_{a=0}^d(\mathrm{Std})^{\otimes a}$ of dimension $D_*$, fixed independently of $\ell$. Then $P(g\exp(tB_0))$ is a linear functional of the entries of $\exp(t\,d\tau(B_0))$. By Cayley--Hamilton its order of vanishing is at most $D_*-1$, since vanishing of the first $D_*$ Taylor coefficients forces all of them to vanish. Consequently one may use $\alpha=1/D_*$ in \eqref{main:rho}. Implicit constants may depend on the coefficient prime. Only finitely many such primes will be used.

For variable loci multiply the given polynomial by a fixed one vanishing on $Z_0$ and nonzero on each component as a regular function. Its degree is bounded. The constants for each $\ell$ in \eqref{main:rho} can be made independent of the coefficients. Work separately on the finitely many component cosets in $\Gamma$, which are separated modulo $\ell^n$ for $n$ sufficiently large. Choose a basis of the restrictions to one coset of polynomials of this degree bound, represented by polynomials with integral coefficients. Normalize the vector of basis coefficients to have maximum $\ell$-adic norm one. The normalized parameter set is compact and none of its members vanishes on an open subset of the coset. The same Weierstrass argument works locally in the joint space of chart and coefficient parameters, treating the coefficients as additional parameters. A finite subcover gives the uniform bound. The normalized polynomial vanishes exactly wherever its unnormalized restriction does. Integral representatives give the sublevel bound on all lifts of those zeros. Thus we may use the same upper bound $\rho_n\ll\ell^{-\alpha n}$ for the densities of all the sets $B_n(C)$ arising from the choices at level $n$.

For now keep one such prime. Use a smooth nonnegative majorant $W$ of $\one_{[1,2]}$ supported in $(1/2,3)$. Send the mass $(\log q_v)W(q_v/X)$ to the Frobenius pair in $D_n\times A$, distributing it uniformly on the product of its two conjugacy classes. Omit the fixed bad places, ramification and places above $\ell$. Write $J$ for the image in $D_n\times A$. Subtract $X\int W$ times the uniform probability on $J$, averaged under separate conjugations. Let $E(g,a)$ be the resulting signed density relative to uniform probability on the product. Its character coefficients satisfy
\begin{equation}\label{main:fourier}
 |\langle E,\chi\otimes\theta\rangle|\ll
 \chi(1)\theta(1)\sqrt X\, B,\qquad
 B=\log(2X d_n h)+\log R .
\end{equation}
Indeed restrict each product character to $J$ and decompose. The sum of dimensions counted with multiplicity is $\chi(1)\theta(1)$. The smooth Artin explicit formula under \cite{OpenAIArtin} gives the bound. To detail the uniformity, the Galois field for $J$ over $K$ has degree at most $d_n h$. Its logarithmic root discriminant is $O_K(1+\log(d_n h)+\log R)$, with the fixed ramified primes of the tower understood. Use the local different bound $e-1+e\,v_{\mathfrak p}(e)$ and the fact that $e$ divides the extension degree above each ramified place. The conductor exponent per dimension is bounded by twice that of the regular representation per dimension, term by term in the ramification formula, since every nontrivial inertia subgroup fixes at most half the regular space. The regular conductor is the relative discriminant. Mellin inversion and the zero count detailed in Lemma~\ref{main:explicit} below apply. Removing prime powers and omitted primes costs $O_K(\chi(1)\theta(1)(\sqrt X\log(2X)+\log R+1))$ for the tensor. 
For fixed $a$, write $\|E(\cdot,a)\|_2$ for the norm in uniform probability on $D_n$. By Parseval in both variables, and by $|\theta(a)|\le\theta(1)$ for the pointwise version, we have
\begin{align}
  \max_a\|E(\cdot,a)\|_2&\ll h\sqrt{Xd_n}\, B,\nonumber\\
  \E_{a\in A}\|E(\cdot,a)\|_2^2&\ll hXd_n B^2 .\label{main:producterror}
\end{align}
Here the pointwise estimate follows by inverting first in the second variable and using $\sum_\theta\theta(1)^2=h$, then summing squares over $\chi$.

Let $q$ denote the order of the common quotient associated to the subdirect product $J$ by Goursat's lemma. Conditional on $a$, the possible first coordinates in $J$ form one coset of size $d_n/q$. Thus the conditional probability of $B_n(C)$ is at most $q\rho_n$ pointwise, also after separate conjugation since $B_n(C)$ is conjugation invariant. For the log-weighted prime count $T_C$ with the condition $g_{v,n}\in B_n(C)$, Cauchy--Schwarz gives
\begin{equation}\label{main:cellbound}
  T_C/\mu_C\ll Xq\rho_n+\sqrt{\rho_n}\,\|E(\cdot,a)\|_2,\qquad a\in C .
\end{equation}
Dropping the square-root gain, this gives
\begin{align*}
 \max_C T_C/\mu_C&\ll X q\rho_n+h\sqrt{Xd_n}\, B,\\
 \sum_C\mu_C (T_C/\mu_C)^2&\ll X^2 q^2\rho_n^2+hXd_n B^2 .
\end{align*}

To control $q$ choose $s>8b^2/(\alpha\delta)$ distinct coefficient primes in advance. For each of them take $n=\lfloor\delta\log X/(4b^2\log\ell)\rfloor$. For large $X$ these depths are positive, $d_n\le X^{\delta/4}$, and $\rho_n\ll X^{-\alpha\delta/(4b^2)}$. At a given $\ell$ the kernel of reduction $D_n\to D_1$ is an $\ell$-group. As $q$ divides both $d_n$ and $h$, it is at most $|D_1|\ell^{v_\ell(h)}$. The product of $\ell^{v_\ell(h)}$ over the $s$ primes divides $h$. Choose one for which this factor is at most $h^{1/s}$. Then
\[
                        q\rho_n\ll X^{-\alpha\delta/(8b^2)} .
\]
This choice may depend on the extension. The exceptional set being bounded is common to all these tests by orbit comparison. All constants are uniform on the finite list, and the places over the selected primes lie below the interval for large $X$.

Take $\beta=\delta/8$. The two error terms have power savings in their respective ranges. Since $B_C\log X\le T_C$, this proves the estimates. Passing to coarser partitions contracts the second moment. Take the trivial pattern and sum over dyadic intervals for the global estimate.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{main:mixed}]
Use the locus $Z_0$ constructed above. If the unipotent part of $y_v$ is nontrivial, its logarithm is a nonzero nilpotent fixed by $(y_v)_{\ssem}$. The exceptional condition therefore includes failure at any eligible coefficient prime. Apply Theorem~\ref{main:exception} and Lemma~\ref{main:lift}. Algebraic representations preserve semisimple elements, which gives the final simultaneous assertion.
\end{proof}

\begin{cor}
For bounded-exponent abelian extensions in both ranges of Theorem~\ref{main:overlap} one may discard all places where Frobenius fails to be semisimple at even one eligible coefficient prime. For the larger range the conclusion holds for a proportion $1-o(1)$ of patterns, with the omitted patterns carrying a vanishing fraction of the primes.
\end{cor}
\begin{proof}
In the smaller range the change in each normalized average is $O_f(X^{-c'}\log X)$. In the larger range apply the second moment above and Markov's inequality, and use the pattern law for the test $1$ to control the mass on additional excluded patterns. Decrease $\beta$ if necessary.
\end{proof}

\unitsection{laws}{Curves, abelian varieties and eigenforms}{Applications of the class law}

\subsection{A point-count test for products of curves}\label{main:fourth}

Let $C_1,\ldots,C_k$ be smooth projective geometrically connected curves over $K$ of genera $g_i\ge1$. Write
\[
 t_{i,v}=\frac{q_v+1-\#C_i(\mathbf F_{q_v})}{\sqrt{q_v}},\qquad
 b_{i,v}=\frac12\left(t_{i,v}^2+
 \frac{q_v^2+1-\#C_i(\mathbf F_{q_v^2})}{q_v}\right).
\]
Use good places and write $\langle\,\cdot\,\rangle$ for the limiting average over either range in Theorem~\ref{main:mixed}. Let $e$ count the indices of genus one. The joint law on the actual compact group follows already by taking the product of the Jacobians in \cite[Theorem 9.8]{OpenAIBSD}. The question here is when independent Haar elements of the full symplectic groups give the correct model.

\begin{thm}\label{main:product}
Let $P=\prod_i\USp(2g_i)$, and let $U\subseteq P$ be the joint compact group. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U=P$.
\item The normalized characteristic polynomials have the joint distribution of independent Haar elements of the indicated symplectic groups.
\item $\displaystyle \left\langle\left(\sum_i t_{i,v}\right)^4\right\rangle=3k^2-e$.
\item $\displaystyle \left\langle\left(\sum_i b_{i,v}\right)^2\right\rangle=k$.
\end{enumerate}
Both right sides are lower bounds and the limiting moments are integers. The equivalence also holds if the averages and the law in \textup{(b)} are restricted to primes splitting completely in any one fixed finite Galois extension. When the conditions hold the joint product law persists on every fixed nonempty Frobenius prescription and in the two growing ranges of Theorem~\ref{main:overlap}.
\end{thm}

\begin{proof}
Write $V_i$ for the standard complex spaces and $V=\bigoplus_i V_i$. The character of $V$ is real. Its fourth moment on a compact subgroup $D$ is
$\dim_\C\End_D(V^{\otimes2})$. The corresponding moment on one symplectic factor is two for $g_i=1$ and three otherwise. Indeed the tensor square decomposes into the simple symmetric square, the invariant alternating line and, in higher genus, the simple primitive alternating square. The second moment is one and odd moments vanish. Independence gives $3k-e+6\binom{k}{2}=3k^2-e$.

The character of $\mathfrak p_\C=\Lie(P)\otimes_\R\C=\bigoplus_i\operatorname{Sym}^2 V_i$ is $\sum_i b_i$ by the symmetric square identity. Its second moment on $P$ is $k$ since the summands are simple and inequivalent. For both tests the commutant of $P$ is contained in the commutant of $U$. Equality of dimensions makes the commutants equal.

The orthogonal projection onto $\mathfrak u_\C\subseteq\mathfrak p_\C$, extended by zero to the rest of $V^{\otimes2}$ for the first test, commutes with $U$. In either equality case it commutes with $P$. Hence $\mathfrak u_\C$ is an ideal of $\mathfrak p_\C$. It projects nontrivially on every factor. Indeed the Hodge circle lies in the connected Tate kernel up to compact conjugation by comparison, and has weights $1,-1$ on every $H^1$. An ideal in a direct sum of simple Lie algebras with these projections is the full sum. Connectedness of $P$ gives $U=P$. This is the projection argument underlying Larsen's alternative \cite{Katz}. The implications from (a) to (b) and from (b) to the moment equalities follow by integrating polynomial tests.

A splitting condition replaces $U$ by a subgroup containing $U^\circ$, using the joint compact image with the finite label. The same Lie algebra proof applies. Conversely if $U=P$, connectedness implies that the joint image with any finite quotient $D$ is $P\times D$ because the kernel over $D$ projects onto a closed subgroup of finite index in $P$. The growing assertion uses triviality of the component quotient.
\end{proof}

\begin{cor}\label{main:blocks}
Suppose every marginal group is full. Partition the indices into blocks $B$ of geometrically isogenous Jacobians. Then
\[
 \langle b_i b_j\rangle=\one_{\{i,j\ {\rm in\ the\ same\ block}\}},\qquad
 \left\langle\left(\sum b_i\right)^2\right\rangle=\sum_B |B|^2 .
\]
If any block has size at least two, the fourth moment of the trace sum is at least $3k^2-e+6$. The increment six is sharp.
\end{cor}
\begin{proof}
The connected group projects onto each factor. Its compact Lie algebra has zero centre since the projections are onto centreless Lie algebras. Decompose it into simple ideals. Exactly one ideal maps isomorphically to any given factor, since the images are commuting ideals and the target is simple. Grouping by that ideal gives diagonal blocks after conjugation, since all automorphisms of a compact simple symplectic group are inner. On a block the normalizer of the diagonal differs from the diagonal only by central signs in the coordinates. Elements of $U\subseteq P$ cannot permute coordinates. Consequently the adjoint characters within each block agree, and distinct blocks have independent Haar adjoints even after translation by any component representative.

On passing to a finite extension killing the components, factors in a common block have isomorphic standard representations, by complexification of the compact group and comparison. The common central weight acts by the same scalar on both standard spaces, so the intertwining holds for the full connected monodromy as well. Intertwiner dimensions are unchanged under scalar extension. Faltings' isogeny theorem \cite{Faltings} gives a nonzero geometric homomorphism, and full marginal monodromy makes each Jacobian geometrically simple. Conversely an isogeny defined over a finite extension forces a common block.

The integral of $t_i^2t_j^2$ for distinct indices in one block is the single-factor fourth moment, at least two, whereas the product law gives one. All other terms in the expansion have nonnegative excess over their product values since their integrals count invariant tensors. The indicated term has coefficient six. For a non-CM elliptic curve and a nontrivial quadratic twist the two normalized traces are $t,\varepsilon t$ with an independent uniform sign. The joint fourth moment of their sum is $16$ compared with $10$ for the product, while the covariance is zero.
\end{proof}

\paragraph{A higher-genus example.}
The smooth projective model of $y^2=x^6-1$ has genus two. The maps using $(x^2,y)$ and $(x^{-2},y/x^3)$ give elliptic quotients with equations $v^2=u^3-1$ and $v^2=1-u^3$. Their invariant differentials pull back to independent multiples of $x\,dx/y$ and $dx/y$. Its Jacobian is therefore isogenous to a product of two elliptic curves. The full $\USp(4)$ law would contradict this splitting. This exhibits why the actual group is essential in a statement for all curves.

\subsection{The classical law, CM and arbitrary number fields}\label{app:classical}

For a good place $v$ of an elliptic curve over $K$, let
\[
 a_v=q_v+1-\#E(\mathbf F_{q_v}),\qquad
 u_v=\frac{a_v}{2\sqrt{q_v}}=\cos\theta_v,\qquad 0\le\theta_v\le\pi .
\]
The following consequences distinguish the shape of the limiting measure from the equidistribution assertion. For the abelian part of the argument the class law in \cite[Theorem~9.8]{OpenAIBSD} is already available as an input. In the non-CM case over the rationals and totally real fields the classical initial-segment assertion is known independently \cite{BarnetLamb}.

\begin{cor}[Elliptic curves]\label{app:ell}
Assume the class law of Theorem~\ref{main:main} for $H^1(E)$ over a number field $K$. In either of its averaging ranges the following measures describe $u_v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Without CM the measure is $\frac2\pi\sqrt{1-u^2}\,du$ on $[-1,1]$. Thus for $0\le\alpha\le\beta\le\pi$ the limiting proportion of $\alpha\le\theta_v\le\beta$ is
$\frac2\pi\int_\alpha^\beta\sin^2\theta\,d\theta$.
\item With CM let $L/K$ be the field of definition of all geometric endomorphisms. Put $\lambda=[L:K]^{-1}$. The measure is
\[
       (1-\lambda)\delta_0+\lambda\,\frac{du}{\pi\sqrt{1-u^2}} .
\]
In particular $\lambda=1$ or $1/2$. Exactly the same proportion $1-\lambda$ of places has $a_v=0$ in the limit.
\end{enumerate}
\end{cor}
\begin{proof}
Without CM the open image theorem \cite{SerreOpen} gives full algebraic monodromy on the two-dimensional summand. The determinant is the Tate character. Its kernel has maximal compact $\mathrm{SU}(2)$, where the conjugacy parameter has density $(2/\pi)\sin^2\theta$ by Weyl integration. The substitution $u=\cos\theta$ gives the first assertion. This argument places no restriction on the signatures of $K$.

In the CM case the centralizer of the CM action gives the connected torus by the CM theorem \cite[Chapter~II]{Silverman}. In the determinant kernel its compact part acts by $\operatorname{diag}(z,z^{-1})$ for $|z|=1$. The action on the endomorphism algebra has kernel $\Gal(\overline K/L)$ and order at most two. If the second component occurs, it interchanges the two lines and has trace identically zero. Haar probability on the circle pushes forward to the stated arcsine law. Apply the class law separately to the components, which are open and closed. In the torus the trace-zero fibre has Haar measure zero, so it contributes zero limiting proportion. This last step avoids inferring the mass of a singleton at an atom solely by weak convergence.
\end{proof}

\subsection{Independent factors and higher genus}\label{app:genus}
\begin{cor}[Products and the symplectic model]\label{app:prod}
Under the inputs of Theorem~\ref{main:product}, a finite family of pairwise geometrically nonisogenous non-CM elliptic curves over the same number field has the product law of independent $\mathrm{SU}(2)$ classes. For a curve $C/K$ of genus $g>1$, the normalized characteristic polynomial on $H^1$ has the full $\USp(2g)$ law if and only if
\[
          \left\langle \left(\frac{q_v+1-\#C(\mathbf F_{q_v})}
                                            {\sqrt{q_v}}\right)^4\right\rangle=3 .
\]
For every genus the class law on the actual compact group holds under the same comparison and distribution inputs, whether or not this full-group criterion is satisfied.
\end{cor}
\begin{proof}
Each elliptic marginal is full by Corollary~\ref{app:ell} and its group calculation. In Corollary~\ref{main:blocks} all blocks are singletons. Hence the symmetric-square test in Theorem~\ref{main:product} has value $k$, giving independence, including for two curves. For $g>1$ take $k=1$ and $e=0$ there. The comparison with the Jacobian identifies $H^1(C)$ with $H^1(\operatorname{Jac} C)$. Equidistribution on its actual group follows as for any abelian variety.
\end{proof}

\subsection{Mixed products and the dependence of CM signs}\label{app:mix}
Even for pairwise geometrically nonisogenous curves, the CM splitting signs can be dependent. Conditioning on the signs separates this dependence from the continuous part of the distribution.

\begin{thm}[Mixed elliptic products with a finite prescription]\label{app:mixedproducts}
Let $E_1,\ldots,E_s$ be pairwise geometrically nonisogenous non-CM elliptic curves over $K$, and let $A_1,\ldots,A_m$ have CM by pairwise distinct imaginary quadratic fields $F_1,\ldots,F_m$. Allow either list to be empty. Choose a finite Galois extension $M/K$ containing all $KF_j$, put $D=\Gal(M/K)$ and write $\xi_j:D\to\{\pm1\}$ for restriction to $F_j$, with value $1$ on the identity. Fix a nonempty conjugation-stable subset $C\subseteq D$.

Under the joint comparison and distribution hypotheses of Theorem~\ref{main:main}, the limiting joint law of the traces divided by $2\sqrt{q_v}$, subject to $\Frob_v\in C$, in both averaging ranges is
\begin{equation}\label{app:mixture}
 \frac1{|C|}\sum_{\sigma\in C}
 \mu_{\rm sc}^{\otimes s}\otimes\bigotimes_{j=1}^m
 \begin{cases}
 \mu_{\rm arc}&\xi_j(\sigma)=1,\\
 \delta_0&\xi_j(\sigma)=-1 ,
 \end{cases}
\end{equation}
where $\mu_{\rm sc}$ and $\mu_{\rm arc}$ are the semicircle and arcsine measures of Corollary~\ref{app:ell}. The conditional density of simultaneous trace zero on the CM list is the fraction of $C$ with every sign negative.
\end{thm}

\begin{proof}
Consider first the connected compact group of the joint Tate kernel. Its projection to the non-CM factors is $\mathrm{SU}(2)^s$ by Corollary~\ref{app:prod}, since taking a finite-index subgroup does not change the connected image. Its projection to the CM factors lies in the product of the norm-one tori of $F_j/\Q$ and surjects on each. To see the rational structure, the endomorphism algebra acts on each rational Betti plane as a rank-one $F_j$-module. The connected monodromy centralizes this action and the determinant is the field norm. The connected Tate kernel is defined over $\Q$ by the comparison input.

On the rational cocharacter space of the product of the norm-one tori, the absolute Galois group of $\Q$ acts through the direct sum of the distinct quadratic characters of the $F_j$. The subspace of the image is stable and has nonzero projection to each summand. Applying the character projectors for the finite Galois group of the compositum shows that the subspace is the whole sum. This proves surjectivity on the product torus. Here distinctness over $\Q$ matters, even when several characters restrict identically over $K$. Finally, the commutator subgroup projects onto the perfect non-CM product and trivially to the torus. Thus the connected compact group is the entire product of the indicated connected groups.

Adjoin the finite label $D$ and apply Corollary~\ref{main:cheb}. The kernel of the label projects onto this connected product, since its image has finite index and every CM endomorphism is fixed there. For a prescribed $\sigma$ the fibre is a translate of that product. Each CM coordinate with negative sign exchanges the two eigenspaces and has zero trace. The other coordinates have the Haar laws just computed. This gives \eqref{app:mixture}. In a fibre with a positive sign at least one of the tested CM traces has a continuous distribution, so simultaneous vanishing has density zero there. In a fibre with all signs negative the traces vanish identically.
\end{proof}

\begin{cor}[A finite test for independence]\label{app:signrank}
Without an auxiliary restriction, the CM traces in Theorem~\ref{app:mixedproducts} are mutually independent precisely when the nontrivial restrictions $\xi_j$ are linearly independent as quadratic characters of $\Gal(\overline K/K)$, retaining repeated entries. For $K=\Q$ the simultaneous zero density is $2^{-r}$, where $r$ is the rank of the quadratic characters of the $F_j$ over $\mathbf F_2$.
\end{cor}
\begin{proof}
A coordinate is zero almost surely on a negative-sign component and has no atom at zero on a positive one. Consequently the zero indicators recover the random signs up to a set of measure zero. A uniform element of $D$ gives a uniform element of the sign image. Its nonconstant coordinates are independent precisely when that image is the full product after the constant coordinates have been removed. Conversely independent signs give the product law by \eqref{app:mixture}. Over $\Q$ complex conjugation realizes the all-negative pattern and the image has order $2^r$.
\end{proof}
For example, over $K=\Q(\sqrt3)$ take $y^2=x^3-x$ and $y^2=x^3+1$. The CM fields $\Q(i)$ and $\Q(\sqrt{-3})$ are distinct, but both give the same quadratic extension $K(i)$ of $K$. Simultaneous trace zero has density $1/2$, whereas the product of the marginal zero masses is $1/4$. On the split component the two arcsine laws are independent.

\subsection{Eigenforms with a finite determinant character}\label{app:modular}
\begin{cor}[Holomorphic eigenforms]\label{app:form}
Let $f=\sum a_n e^{2\pi i n z}$ be a normalized non-CM holomorphic cuspidal eigenform of integral weight $k\ge2$ for $\Gamma_1(N)$, with nebentypus $\varepsilon$. Fix an embedding of the coefficient field in $\C$. Assume the inputs of Theorem~\ref{main:main} for its geometric realization and finite labels. For each $\zeta\in\varepsilon((\Z/N\Z)^\times)$ choose a square root $\lambda_\zeta$ of $\zeta$. Among good primes with $\varepsilon(p)=\zeta$,
\[
                 \frac{a_p}{2\lambda_\zeta p^{(k-1)/2}}
\]
has the semicircle law in both averaging ranges. Equivalently, for $a_p/(2p^{(k-1)/2})$ without a condition on $\varepsilon(p)$, average the rotations of the semicircle law by $\lambda_\zeta$ with equal weights.
\end{cor}
\begin{proof}
Pass to the associated newform, which changes no good-prime eigenvalues outside a finite set. In weight two use the Hecke summand in the cohomology of a modular curve. In higher weight use the parabolic cohomology summand in the Kuga--Sato realization \cite{Scholl}. Take the rational system with coefficient action before projecting to the chosen embedding. The normalized polynomial in the selected two-dimensional factor has roots of modulus one, sum $a_p/p^{(k-1)/2}$ and product $\varepsilon(p)$, using the cohomological convention in which the good polynomial is $T^2-a_pT+\varepsilon(p)p^{k-1}$. Record the corresponding Artin label, inverting it if the reciprocity convention is reversed.

By the non-CM large-image theorem \cite{Momose,Ribet}, the connected derived image in this one coefficient factor is $\mathrm{SL}_2$ after scalar extension. Indeed one can first restrict to a finite extension killing the inner twists and work over the fixed coefficient subfield. A possible quaternion form splits over an algebraic closure, and restriction to finite index does not change the connected group. No independence of conjugate coefficient factors is used. The compact image of the identity component after normalization is therefore $\mathrm{SU}(2)$. In the fibre of determinant $\zeta$ the projected Haar law is the uniform translate $\lambda_\zeta\mathrm{SU}(2)$ by Corollary~\ref{main:cheb}. The normalized trace calculation of Corollary~\ref{app:ell} applies. Replacing the square root by its negative preserves this law, and the finite label is uniform on its image.
\end{proof}

\unitsection{families}{Crystalline realizations and families of varieties}{Crystalline realizations and families}

\subsection{Allowing crystalline Frobenius at each place}
We spell out the crystalline clause of the \arch{MumfordTate/F/Class.lean}{comparison theorem} used here. Take the entire system, including the Tate line, with comparison matrix $P_0$. Write $\mathcal T_K$ for the locus defined by the relations over $K$ of $P_0$ and its inverse. At $v$ above $p$, use the linear $q_v$-power crystalline Frobenius in de Rham coordinates. Transport it by a point $Q\in\mathcal T_K$ to obtain
\[
                        x_{v,Q}=Q^{-1}\Frob_{\mathrm{cris},v}Q .
\]
All comparisons use the same place on $K$. Outside a finite set the transported operator belongs to the full group of the system, and its semisimple part belongs to the same rational geometric orbit as the prime-to-$p$ realizations. We use both assertions for the systems in question, including the mixed system when it occurs. The prime-to-$p$ formulation of \textup{(G2)} alone would be insufficient.

\begin{cor}\label{stcrystalline}
In Theorem~\ref{main:main} and Theorem~\ref{main:mixed}, allow at each retained place either an \'etale choice with $\ell\ne p_v$ or the crystalline choice above. The same finite list of spectra recovers the semisimple class. The initial and moving-interval laws hold for any such assignment, including an entirely crystalline one.

With the inputs of Theorem~\ref{main:exception}, outside $O(X^{1-c})$ places of norm at most $X$, all these operators are semisimple and conjugate in the full group at each place. The exceptional set can be chosen to be the same incidence set used for Theorem~\ref{main:mixed}(iv), up to a finite enlargement. The corresponding bounds with finite Galois restrictions are unchanged.
\end{cor}

\begin{proof}
A change of complex embedding on finitely many entries extends to an automorphism of $\C$ on those entries. Apply it before choosing the positive real square root. Rationality preserves the group and the common orbit. In pure weight the normalization is central, and the compact class and all auxiliary spectra agree with the fixed \'etale ones.

In the mixed case write $\pi:M\to G$ for passage to the graded. Since algebraic homomorphisms preserve Jordan decomposition, $\pi(x_{v,Q})_{\ssem}$ is conjugate to the graded semisimple \'etale operator. This gives the weight moduli for the graded eigenvalues. Lemma~\ref{main:lift} therefore applies to the transported element in $M$. Normalize on the graded as in Theorem~\ref{main:mixed}. Thus the two averages are literally unchanged away from the finite omissions.

If the graded operator has nontrivial unipotent part, its logarithm is a nonzero nilpotent in $\Lie(G^\circ)$ fixed by the common semisimple part. This puts the reference class in the locus $Z_0$ of Theorem~\ref{main:exception}. Away from $Z_0$ the graded operator is semisimple for every choice, hence so is the mixed operator by Lemma~\ref{main:lift}. The common orbit now compares the operators themselves. The count involves one reference event, with no union over local choices.
\end{proof}
The conclusion concerns the linear Frobenius at $q_v$. It gives no comparison of the underlying semilinear operators or filtered modules at the exceptional places.

\paragraph{The incidence condition.}
The local argument uses both membership in the group and equality of semisimple orbits. Under the comparison hypotheses, avoiding the incidence locus gives simultaneous semisimplicity and conjugacy. In the mixed case we count the exceptional places on the graded group.

\subsection{A point-count test for geometric monodromy}
A constant family can exhibit the full symplectic law as the prime varies. To test variation within a fibre, take two independent points over the \emph{same} residue field.

Let $S/K$ be smooth, geometrically integral and quasi-projective of dimension $b\ge1$. Let $C_i\to S$, $1\le i\le k$, be smooth projective families of geometrically connected curves of genera $g_i\ge1$. Spread out over a localization of $\mathcal O_K$ and put $S_v=S_{\kappa(v)}$. For $x\in S_v(\mathbf F_{q_v})$, put $q=q_v$ and
\[
 t_i(x)=\frac{q+1-\#C_{i,x}(\mathbf F_q)}{\sqrt q},\qquad
 B(x)=\frac12\sum_i\left(t_i(x)^2+
              \frac{q^2+1-\#C_{i,x}(\mathbf F_{q^2})}{q}\right).
\]
Use uniform probability on $S_v(\mathbf F_q)$, nonempty for all sufficiently large $q$. Write
\[
 A_v=\mathbb E_x B(x)^2,\qquad
 D_v=\tfrac12\mathbb E_{x,y}\big(B(x)+B(y)\big)^2
     =A_v+\big(\mathbb E_x B(x)\big)^2 .
\]
Thus one pass over the fibre computes both statistics. Let $A,D$ be their respective limits after averaging over base places in either range of Theorem~\ref{main:main}.

Write $P=\prod_i\USp(2g_i)$, and let $U\subset P$ and $U_{\rm g}\triangleleft U$ be compatible compact forms of the arithmetic Tate kernel and the geometric monodromy group on the joint $H^1$ with the Tate line. Put $W=\Lie(P)\otimes_{\mathbf R}\C$ with its adjoint action.
\begin{thm}\label{stpairtest}
Under the inputs of Theorem~\ref{main:main}, both limits exist and
\[
 A=\dim_{\C}\End_U(W)\ge k,\qquad
 D=A+\dim_{\C}\End_{U/U_{\rm g}}(W^{U_{\rm g}}).
\]
In particular $A=k$ if and only if $U=P$, and
\[
                    \boxed{\quad D=k\quad\Longleftrightarrow\quad U_{\rm g}=P.\quad}
\]
When $A=k$, the difference $D-A$ counts the factors on which $U_{\rm g}^{\circ}$ has trivial projection. Under the fixed-character estimates of Corollary~\ref{main:Euler} and the prime ideal estimate in \textup{(S)}, each $J_v=A_v,D_v$ satisfies
$\sum_{q_v\le X}(\log q_v)J_v=JX+O(X^{1-c})$ for some $c>0$.
\end{thm}

\medskip
{\small\noindent\textbf{Numerical check.} For each prime $5\le p\le5000$, $p\ne23$, we average uniformly over $t\in\mathbf F_p\setminus\{0,1\}$. We then give the 666 prime averages equal weight. Here $B=a_p^2/p-1$.
\begin{center}
\begin{tabular}{@{}lrrc@{}}
\toprule Family & Mean of $A_v$ & Mean of $D_v$ & Predicted $(A,D)$\\
\midrule
$y^2=x(x-1)(x-t)$ & $0.99713$ & $0.99720$ & $(1,1)$\\
$y^2=x^3-x+1$ \ (constant) & $0.99882$ & $1.99764$ & $(1,2)$\\
\bottomrule
\end{tabular}
\end{center}}

\begin{proof}
Fix one coefficient prime $\ell$ and a complex embedding of its field. Let $G,N$ be the arithmetic and geometric algebraic monodromy groups, including components. Recall the specialization argument from Proposition~\ref{base:common}. The compact image of $\pi_1(S)$ has a finite quotient detecting surjectivity of closed subgroups, by the Frattini subgroup of an open finitely generated normal pro-$\ell$ subgroup. Hilbert irreducibility applied to this cover over a generically finite affine projection gives a closed point $z$ with full image. Thus $G$ is reductive and has the weight and Hodge actions of a number-field fibre. The normal group $N$ is reductive since its connected unipotent radical is normal in $G$. It fixes the Tate line. Take $U_{\rm g}=U\cap N(\C)$ in polarized coordinates.

For $f_i:C_i\to S$, the sheaf $\mathcal W=\bigoplus_i(\operatorname{Sym}^2 R^1 f_{i*}\Q_\ell)(1)$ has weight zero and trace $B(x)$, by the symmetric-square identity. Its compact representation is $W$. Write $a_v$ for Frobenius on the arithmetic quotient $G/N$, acting on invariant spaces. For either $\mathcal L=\mathcal W$ or $\mathcal W^{\otimes2}$ with fibre $L$, one has
\[
 \mathbb E_x\,\tr(\Frob_x\mid\mathcal L_x)
       =\tr(a_v\mid L^N)+O(q_v^{-1/2}).
\]
Indeed, after finite deletions, generic base change identifies the top compactly supported cohomology with the geometric coinvariants twisted by $(-b)$. These identify with invariants by reductivity. The trace formula and Deligne's weight bound in \href{https://www.numdam.org/item/PMIHES_1980__52__137_0/}{\emph{Weil II}}, Theorem 3.3.1, bound all lower terms by $O(q_v^{b-1/2})$. The constant sheaf gives the same error in the count.

These invariant spaces are genuine number-field representations. Evaluation of a geometric invariant at the conjugates of $z$ embeds it equivariantly in the induction from $K(z)$ of the corresponding tensor word at $z$. This is the unit map into the induction of the restriction followed by the inclusion on that fibre. K\"unneth and the disjoint union of the conjugate varieties realize the ambient words inside twisted smooth projective cohomology over $K$. Stability under the Galois image implies stability under its Zariski closure. Hence Theorem~\ref{main:main} applies to their traces, and to products of these traces, as compact characters of the ambient group. Its image on these spaces has the same invariants as $G$, by density of the same Galois action on the quotient. This step uses only the fixed coefficient at $x$.

Apply the second-moment formula to $A_v$ and square the first-moment formula for $D_v-A_v$, using bounded traces. Haar integration gives $\dim(W^{\otimes2})^U$ and $\dim((W^{U_{\rm g}})^{\otimes2})^U$. Both spaces being tensored are self-dual by compact real forms. The central weight action on these words is trivial, so the arithmetic invariants agree with the compact invariants. This proves the formulas. Corollary~\ref{main:Euler} applied to their finitely many nontrivial constituents gives the stated rate, since the total weighted fibre error is $O(\sqrt X\log X)$.

Each simple factor of $W$ gives a commuting projection. As in Theorem~\ref{main:product}, equality of the commutants makes $\Lie(U)_{\C}$ an ideal in $W$. The Hodge circle at $z$ projects nontrivially on every factor, so $A=k$ forces $U=P$. Then $\Lie(U_{\rm g})_{\C}$ is a sum of simple factors. On each omitted factor the projection of $U_{\rm g}$ is finite and normal, hence central. Exactly the omitted adjoint summands survive in $W^{U_{\rm g}}$. They are irreducible and pairwise inequivalent for $P$, proving the last assertions by connectedness.
\end{proof}

\paragraph{Example.}
Take $k=1$ over the line punctured at $0,1$. For the Legendre family $y^2=x(x-1)(x-t)$ the two local transvections have distinct fixed lines, giving full geometric $\mathrm{SL}_2$. For the constant curve $y^2=x^3-x+1$ the nonintegral $j$-invariant $-6912/23$ excludes CM. Its arithmetic compact group is $\USp(2)$ and its geometric group is trivial. Thus both examples give $A=1$, while $D$ is respectively $1$ and $2$.

\subsection{Which factors vary together?}\label{app:blocks}
The paired test also distinguishes two reasons for a large second moment. Two factors can carry the same adjoint representation, or a factor can have finite geometric image. Testing the entries separately distinguishes these possibilities.

\begin{cor}[Two matrices of point-count moments]\label{app:pairedblocks}
Keep the hypotheses of Theorem~\ref{stpairtest} and assume that each individual arithmetic compact projection is full. Let $B_i(x)$ be the $i$th summand of $B(x)$, and form
\[
 P_{ij}=\lim\left\langle\mathbf E_x B_i(x)B_j(x)\right\rangle_v,\qquad
 R_{ij}=\lim\left\langle\mathbf E_{x,y} B_i(x)B_j(y)\right\rangle_v ,
\]
where the two points in the second average are independent in one fibre and the outer averages are over base places as before. After permuting the indices, $M$ consists of diagonal blocks of ones with zeros elsewhere. In $R$ each such block is either unchanged or entirely zero. An unchanged block has finite geometric projection. A zeroed block has connected geometric image projecting onto every symplectic factor in that block. Thus the trace of $R$ counts factors with finite geometric projection, even when the arithmetic product is not full.
\end{cor}
\begin{proof}
Put $W_i=\Lie(\USp(2g_i))_{\C}$. The trace formula in the preceding proof, applied to each pair of summands, gives
\[
 P_{ij}=\dim\operatorname{Hom}_U(W_i,W_j),\qquad
 R_{ij}=\dim\operatorname{Hom}_{U/U_{\rm g}}
         (W_i^{U_{\rm g}},W_j^{U_{\rm g}}).
\]
Here we used self-duality of the adjoint representations. Each $W_i$ is irreducible by the marginal hypothesis. Schur's lemma gives the block description of $M$, according to isomorphism as $U$-modules. Normality makes $W_i^{U_{\rm g}}$ either zero or all of $W_i$, and an intertwiner carries one invariant space to the other. The projection of $U_{\rm g}$ to the $i$th factor is normal in a connected compact group with simple Lie algebra. A finite projection is central and acts trivially in the adjoint representation. Otherwise its identity component is the whole factor, which has no adjoint invariants. This proves both alternatives.
\end{proof}
For instance, take two copies of the Legendre family and one copy of the constant non-CM curve in the preceding example. The variable and constant summands cannot be isomorphic, since their geometric invariant spaces have different dimensions. One gets
\[
 M=\begin{pmatrix}1&1&0\\1&1&0\\0&0&1\end{pmatrix},
 \qquad
 R=\begin{pmatrix}0&0&0\\0&0&0\\0&0&1\end{pmatrix}.
\]
The two off-diagonal ones in $M$ see the repetition. The last diagonal entry in $R$ sees constancy of the adjoint system on the geometric base.

\subsection{Closed points and their relative degrees}
Let $S/K$ and its model be as in the point-count test. Take finitely many smooth projective morphisms $f_a:X_a\to S$ and their joint system
\[
 V_\ell=\Q_\ell(-1)\oplus\bigoplus_a(R^{i_a}f_{a*}\Q_\ell)(j_a).
\]
Use geometric Frobenius throughout. Denote the arithmetic and geometric groups by $G,N$, and their compact Tate-kernel groups by $U,U_{\rm g}$ as above. Write $s_x$ for the semisimple class normalized by the weight cocharacter as in Theorem~\ref{main:main} at a closed point $x$ of $S_v$, $m(x)=[\kappa(x):\kappa(v)]$ and $q_x=q_v^{m(x)}$.

We use the common groups in Betti coordinates as in Proposition~\ref{base:common}. Indeed the full-image specialization at one prime contains the group of every specialization, since these inclusions hold at that prime and the groups are rational by \textup{(G1)}. Betti paths identify the fibres. Repeating at another prime gives the reverse inclusion for the two full-image specializations. Geometric monodromy is the Zariski closure of topological monodromy by comparison.

\begin{prop}\label{stdegree}
Under Theorem~\ref{main:main} and the prime ideal estimate in \textup{(S)}, fix a coefficient prime and embedding and omit its residue fibres. Ordering all $x$ by $q_x$ gives the Haar law on $U$ in both ranges of that theorem. At fixed relative degree $m$, averaging over all degree-$m$ points with $q_v$ in either range of Theorem~\ref{main:main}, the mean of a continuous class function $F$ is instead
\[
                  M_m(F)=\int_U\int_{U_{\rm g}} F(nu^m)\,dn\,du .
\]
Both laws allow arbitrary pointwise prime-to-residue-characteristic choices if the uniform comparison hypothesis below holds.
\end{prop}
\begin{proof}
Test a homogeneous algebraic character $\chi_R$ of $G$, restricted to $U$. The trace formula used above, now over $\mathbf F_{q_v^m}$ and divided by the appropriate weight factor, gives for fixed $m$
\[
 \sum_{m(x)=m,\ x\in |S_v|}\chi_R(s_x)
 =\frac{q_v^{bm}}m\left(\tr(R^N(a_v^m))+O_{R,m}(q_v^{-m/2})\right).
\]
Here $a_v$ is normalized semisimple Frobenius in the arithmetic quotient. Proper subdegrees contribute $O_m(q_v^{bm/2})$ rational points and each remaining orbit has size $m$. $R$ can be taken over $\overline{\Q}$ as a summand of tensor words of a single weight. As before, $R^N$ is realized in induced tensor words by evaluating at a specialization. Apply Theorem~\ref{main:main} to the trace of the $m$th power there. Averaging over $U_{\rm g}$ projects onto $R^N$, giving $M_m$. The factor $q_v^{bm}$ is handled by partial summation for initial segments and by its asymptotic constancy on intervals of length $o(X)$. Longer intervals follow by subtraction along subsequences with $Y/X$ bounded below.

For the total norm count, degrees at least two contribute $O(X^{b+1/2}\log X)$ up to $2X$, since $q_v\le\sqrt{2X}$ and each degree on one fibre contributes $O(X^b)$. Degree one has $M_1(F)=\int_U F$ and dominates in both ranges by the prime ideal estimate. For a fixed $m$ the exceptional fibres in the hypothesis below cost $O_m(X^{bm+1-\delta})$ points, negligible even on the moving intervals. Character density gives the continuous laws. With Corollary~\ref{main:Euler}, partial summation for a fixed algebraic test gives, for some $c_{F,m}>0$,
\[
  \sum_{q_v\le X}(\log q_v)\sum_{m(x)=m,\ x\in|S_v|} F(s_x)
  = \frac{X^{bm+1}}{m(bm+1)}M_m(F)+O_{F,m}(X^{bm+1-c_{F,m}}).
\]
Indeed the power map on classes gives a fixed virtual character on each character test. The uniform comparison error after weighting is $O_m(X^{bm+1-\delta}\log X)$ for bounded tests.
\end{proof}
For a constant quadratic cover, the sign character has mean zero at degree one and one at degree two. This explains why the two averaging rules differ.

\subsection{Simultaneous semisimplicity in families}
The next deduction combines the incidence argument of Theorem~\ref{main:exception} with the comparison problem in Theorem~\ref{quad:compare}. It separates the two exceptional sets, one for base places and a second within each remaining fibre.

\paragraph{Uniform comparison hypothesis.}
Outside a set of $O(X^{1-\delta})$ base places of norm at most $X$, the unnormalized semisimple $G(\C)$-class at \emph{every} closed point of the fibre agrees for all $\ell\ne p_v$ and embeddings, simultaneously for all degrees. This is the conclusion of Theorem~\ref{quad:compare}, under its geometric and Dedekind zeta inputs. We isolate the conclusion as an explicit hypothesis here.

\begin{thm}\label{strelative}
Assume the inputs of Theorem~\ref{main:mixed}(iv). Fix one coefficient prime $\ell_0$. There are $c,\eta>0$ and a set $\mathcal E$ with $\#\{v\in\mathcal E:q_v\le X\}\ll X^{1-c}$ such that, for every $v\notin\mathcal E$ and \emph{all} $m\ge1$, the number of degree-$m$ closed points with nonsemisimple Frobenius at $\ell_0$ is
\[
                              \ll \frac{q_v^{m(b-\eta)}}{m}.
\]
Assuming uniform comparison, the same bound holds for the number of points with nonsemisimple Frobenius at \emph{some} $\ell\ne p_v$, after enlarging $\mathcal E$ and decreasing $c$ if necessary. At all other points in the retained fibres the unnormalized operators themselves are conjugate across the allowed choices.
\end{thm}

\begin{proof}
First the image in $G/N$ is semisimple outside a power-saving set of base places, simultaneously at all eligible $\ell$. To see this, choose a closed specialization $z$ with field $L$. View the smooth projective varieties at $z$ as $K$-schemes by composition with $\operatorname{Spec}L\to\operatorname{Spec}K$. Their cohomologies are induced representations. Apply Theorem~\ref{main:mixed}(iv) over $K$ to this fixed list, including the Tate line. At $w\mid v$ with residue degree $f$, the $f$th power of Frobenius preserves the corresponding block and acts there as Frobenius at $w$ up to conjugacy. Thus its image in $G/N$ is semisimple. The quotient representation factors through $\operatorname{Gal}(\overline K/K)$ and is unramified outside the fixed omissions and places above $\ell$, since inertia agrees locally after unramified extension. Its pullback agrees on the model by surjectivity from the generic fibre. Therefore we have tested the $f$th power of the base quotient operator. In characteristic zero semisimplicity of a positive power implies semisimplicity of the operator and hence of every power.

The entire Lie algebra of $G$ is too large for a fibrewise test. For a constant family a nilpotent in the arithmetic factor could be fixed on the whole identity coset. Use the closed conjugation-invariant locus
\[
 Z_N=\{g\in G:\Ad(g)A=A\text{ for some nonzero matrix-nilpotent }
                           A\in\Lie(N^\circ)\}.
\]
Projectivizing the nilpotent cone proves closedness. Crucially, $Z_N$ is proper on \emph{every} translate $N^\circ g$. Choose $\sigma\in N^\circ g$ normalizing a Borel--torus pair of $N^\circ$. On a root cycle the product of the roots is nontrivial because all have the same sign. Hence for generic $t$ in the torus the fixed Lie algebra of $t\sigma$ in $\Lie(N^\circ)$ is toral and contains no nonzero nilpotent.

\paragraph{Counting the exceptional points.}
If any allowed operator fails semisimplicity, its unipotent part lies in $N^\circ$ by the quotient argument. Its logarithm puts the semisimple class in $Z_N$. In the simultaneous assertion use uniform comparison to transfer this to $\ell_0$. The raw reference matrix belongs to $Z_N$ as well, either because it is semisimple or by its own unipotent logarithm. It suffices to count raw matrices at one prime.

Choose a stable lattice at $\ell_0$ of rank $r$. Write $\Gamma,\Delta$ for the compact arithmetic and geometric images. For the reduction modulo $\ell_0^n$ put $D_n=|\Gamma_n|\le\ell_0^{r^2n}$. Uniformly for $g\in\Gamma$, the fraction of the finite coset $\Delta_n g_n$ occupied by the reduction of $Z_N\cap\Delta g$ is $O(\ell_0^{-\alpha n})$ for some $\alpha>0$. Here are details of uniformity. Clear denominators in finitely many defining equations. Every open subgroup of $\Delta$ has Zariski closure containing $N^\circ$. Thus at each $(d,g)\in\Delta\times\Gamma$ some equation evaluated at $d'g$ has nonzero analytic germ in $d'$ at $d$. Near a zero choose a line with nonzero leading term and use one-variable Weierstrass preparation, keeping the other coordinates and $g$ as parameters. On a smaller chart the unit is bounded away from zero. A monic polynomial of degree $e$ has sublevel set at scale $\ell_0^{-n}$ covered by $e$ balls of radius $O(\ell_0^{-n/e})$ by factorization. Integration and a finite subcover give the estimate as in Theorem~\ref{main:exception}. All lifts within a residue class meeting the locus satisfy the sublevel bound, by integrality. The reduced subset of the coset is invariant under $\Delta_n$-conjugation.

Put $Q=q_v^m$. Outside fixed lower-dimensional subsets we may slice $S_v$ into smooth curves of bounded genus and bounded boundary, with geometric image $\Delta$. Indeed, a fixed finite quotient of $\Gamma$ detects equality for closed subgroups of $\Delta$ by the Frattini argument. Over characteristic zero take $b-1$ general ratios of linear forms. Bertini irreducibility on the base and on each geometric component of the detecting cover gives geometrically integral generic slices. Spread out a smooth compactification of the generic curve and its boundary, shrinking the parameter open to preserve geometric connectedness on the cover. For $b=1$ the original curve suffices. The omitted locus in $S_v$ has $O(Q^{b-1})$ points. The special geometric image is contained in $\Delta$ because the quotient by $\Delta$ factors through the base and is unramified after finite deletions. The detecting quotient now gives equality, up to paths.

Omit the finitely many $p_v$ dividing $\ell_0|\GL_r(\mathbf F_{\ell_0})|$. Every level is tame. On a retained curve put $d=|\Delta_n|$. A geometric component of the level cover has completion of genus $O(d)$ by Riemann--Hurwitz. For each element of the selected subset of the Frobenius coset, twist the component by the inverse deck action so that Frobenius preserves it, with inverses interchanged if needed. The Weil bound gives at most $Q+1+O(d\sqrt Q)$ fixed points. Sum over the selected elements and divide by $d$, since conjugation by $\Delta_n$ preserves the test and every accepted point has $d$ lifts on the component. Summing over the slices gives
\[
 \ll Q^b\ell_0^{-\alpha n}+Q^{b-1/2}D_n+Q^{b-1}.
\]
Take $n=\lfloor\log_{\ell_0}Q/(2(r^2+\alpha))\rfloor$ for large $Q$. This gives $\eta=\alpha/(2(r^2+\alpha))$. Each exact degree-$m$ point contributes $m$ rational points, proving the bound.
\end{proof}

\paragraph{Consequence for the norm count.}
In either version of Theorem~\ref{strelative}, the corresponding exceptional closed points of norm $\le X$ number $O(X^{b+1-c'})$ for some $c'>0$. Indeed the degree-one contribution on the exceptional fibres is $O(X^{b+1-c})$. The other degree-one points contribute $O(X^{b+1-\eta})$ at most, and the higher degrees are bounded as in Proposition~\ref{stdegree}. This deduction allows exceptional points even on a retained fibre.

\paragraph{Sampling across all degrees of one fibre.}
There is a useful simultaneous consequence even when the degree is chosen after seeing the base place. Assume $b\ge1$ and the smooth geometrically integral fibres of the point-count test. Let $\mathcal B_{v,m}$ be the exceptional set in either version of Theorem~\ref{strelative}, with the corresponding hypotheses. For every sufficiently large retained $v$ and every $M\ge1$,
\[
 \sum_{m\ge M}\frac{|\mathcal B_{v,m}|}{\#\{x\in |S_v|:m(x)=m\}}
                   \ll q_v^{-\eta M}.
\]
Indeed, put $q=q_v$. The uniform point estimate for the fixed family gives
$\#S_v(\mathbf F_{q^j})=q^{bj}+O(q^{j(b-1/2)})$ by the trace formula, geometric integrality and bounded Betti numbers. Across the proper subdegrees the number of rational points to be discarded is at most
\[
  \sum_{1\le j\le m/2}O(q^{bj})=O(q^{bm/2}).
\]
Dividing by $m$ therefore gives a lower bound $q^{bm}/(2m)$ for the denominator, uniformly in $m$ once $q$ is sufficiently large. The claim follows by summing a geometric series.

In particular, choose one closed point uniformly at each degree $m\ge M$. The probability of encountering even one exceptional point is $O(q_v^{-\eta M})$, with no independence assumption on the choices. In the simultaneous version a single such sample avoids failure at every eligible coefficient prime with the complementary probability. This still allows individual exceptional points to exist in the fibre.

\unitsection{mt}{Mumford--Tate comparison at a prescribed embedding}{Mumford--Tate comparison}

Section~\ref{part:pure} used a common group in Betti coordinates and rationality of the full semisimple orbit. Here we isolate the connected group question over a finitely generated field. Equality at a prescribed embedding matters because two copies of an abstract group can fix different tensors in the same vector space. The argument below concerns this equality. The rationality of the Frobenius orbit in \textup{(G2)} remains a separate input.

\subsection{The connected group in Betti coordinates}\label{mt:question}

Let $K$ be a finitely generated extension of $\mtQ$ with a specified embedding
$x:K\hookrightarrow\mtC$. For a finite list of smooth projective $K$-schemes $X_a$ put
\[
  V_x=\bigoplus_a H^{i_a}(X_{a,x}(\mtC),\mtQ)(j_a), \qquad
  V_{\ell}=\bigoplus_a H^{i_a}_{\mtEt}(X_{a,\overline K},\mtQ_\ell)(j_a).
\]
Use a prolongation of $x$ to identify $V_\ell$ with $V_x\otimes\mtQ_\ell$
by comparison. Let $G_{x,\ell}$ be the Zariski closure of the actual
$\mtGal(\overline K/K)$-image in these coordinates.

\begin{thm}[Prescribed embedding]\label{mt:main}
Assume the inputs \textup{(Spec)} and \textup{(D)} below in their geometric interpretations. Then for every $x$ and every prime $\ell$,
\[
      G_{x,\ell}^{\circ}=\mtMT(V_x)_{\mtQ_\ell}
       \quad\text{inside }\mtGL(V_x\otimes\mtQ_\ell).
\]
In particular this holds on a single $H^i$ with no Tate summand. One may replace
\textup{(Spec)} by the connected number-field input \textup{(N)} in \S\ref{mt:alternative}.
\end{thm}

Corollary~\ref{mt:sampling} gives a finite version for any convergent
sequence of algebraic specializations. An ordered product of at most
$\dim\mtMT(V_x)$ terms from any tail recovers the generic connected
group by Zariski closure, with one choice of terms at every prime.
Theorem~\ref{mt:walk} gives a compact group version and identifies
the obstruction from components. Corollary~\ref{mt:frob} treats
independent samples of normalized Frobenius classes. With independent ambient conjugations
the resulting Haar averaging operator contracts mean-zero $L^2$
functions by a factor at most $e^{-1}$ per block
(Proposition~\ref{mt:character}). Theorem~\ref{mt:one} uses one draw per
selected connected fibre to generate a dense subgroup, and hence
recover every complexified Hodge tensor space, with probability
tending to one. For the ordinary norm ordering this last theorem
requires no Sato--Tate law. Under the additional Dedekind zeta
hypothesis of Proposition~\ref{mt:rate} there is a power saving
even in intervals of length $X^{1/2+\eta}$ for fixed
$0<\eta\le1/2$. Theorem~\ref{mt:two} gives a simultaneous arithmetic conjugation
statement. Theorem~\ref{mt:cert} uses it to test a finite list
of algebraic correspondences on all powers. At a single prime
the sufficient direction for Tate classes in Corollary~\ref{mt:certweak}
is independent of the comparison assumptions. Theorem~\ref{mt:arithmetic}
gives an equivalence with a closed orbit test at one prime over
any finitely generated field. Section~\ref{mt:examples}
gives sharpness examples.

\paragraph{Scope of the inputs.}
All invocations of the December OpenAI results are explicit assumptions in this argument.
We use the usual interpretation of the geometric realizations in the archive.
We have not reverified the archive, the analytic estimates or the realization comparisons.
The following two inputs suffice for the first proof.

\smallskip\noindent
\textbf{(Spec)} In the specialization theorem \cite{OpenAIArchive}, for finite direct sums
of untwisted smooth projective cohomologies, $\mtMT(V_x)_{\mtQ_\ell}\subseteq
G_{x,\ell}^\circ$ for every embedding. On an integral affine model over
the relative constants, embeddings arising from the very general points
give equality at every prime. In particular at least one such point exists.
The very general assertion excludes countably many
proper complex algebraic subsets, which can include points generic over
$\mtK$. This is precisely why the passage to the stated embedding
needs an argument. The archive uses a field embedding of $\mtQ_\ell$
into $\mtC$. Inclusions and equalities of the resulting closed groups
descend by faithful flatness.

\smallskip\noindent
\textbf{(D)} Use the fine sheets and arithmetic returns in \cite[\S\S4.1--4.2,
Lemma 4.2]{OpenAIPeriods}, the finite-group rules and comparison of
filtrations in \cite[\S5.1, Lemma 5.1, Theorems 5.2 and 5.5]{OpenAIPeriods},
and the orbit index in \cite[Theorem 6.1]{OpenAIPeriods}. Only the prime $2$
and the Hodge flags of fixed systems occur. The exact uses are given in
\S\ref{mt:column}.

\paragraph{Relation to other work.}
The smooth projective assertion is already proposed in
\cite[Theorem B]{Fu}. For absolute transport compare
\cite[Theorem A]{Fu} and \cite[Theorem 1.1]{GoelHodge}.
The moving-column argument below follows \cite[Proposition 4.4]{Fu}
and \cite[Proposition 6.3]{GoelDyadic}, with the latter's passage to algebraic
points. Compare the earlier Hodge-locus argument of \cite[\S3]{ZhangYang}.
Goel's mixed theorem at $2$ includes the case considered here. Barez
\cite[Theorems A--C]{Barez} gives an all-prime transfer for mixed
motives assuming the dyadic comparison and the affine monodromy input.
The continuity argument for the group generated
by all algebraic fibres in a chart is in \cite[\S11.2]{Fu}.
Lemma~\ref{mt:products} uses an arbitrary convergent sequence and a
bounded ordered product.
The Hilbert specialization in \S\ref{mt:more} is related to
\cite{Wang,Barez} and Proposition~\ref{base:common}. We do not assume any of those manuscripts'
conclusions, any of their proposed odd-prime measurement extensions, or
an integral open-image theorem.

\subsection{Arithmetic returns of a marked Hodge tensor}\label{mt:column}

Let $k$ be a number field in $\mtC$, $S/k$ smooth geometrically integral
and affine, and $x\in S(\mtC)$ generic over $\mtK$, meaning that it lies
on no proper closed subset of $S_{\mtK}$ defined over $\mtK$. Consider
the Betti systems from smooth projective morphisms on $S$, including
$\mtQ(-1)=H^2(\mathbf P^1)$. A word means a tensor product of these
systems and their duals. Write $T$ for a word of weight zero. These
are polarizable variations with integral lattices, using torsion-free
quotients and dual lattices.

\begin{lem}[Approximation with the same marking]\label{mt:approx}
Assume \textup{(D)} and the inclusion in \textup{(Spec)} over number fields
at $2$. If $h\in T_x$ is a rational Hodge vector, there are
$b_j\in S(\mtK)$ tending to $x$ such that the local flat continuation
of $h$ at each $b_j$ is Hodge.
\end{lem}

\begin{proof}
The zero-dimensional case is immediate. Clear a fixed denominator of $h$,
take $U=\mtQ(0)\oplus T$ of rank $n$, and mark its lattice $\Lambda$ on
a simply connected neighbourhood of $x$. Put
\[
           v=(1,h),\qquad \Lambda_2=\Lambda\otimes\mtZ_2 .
\]
The first coordinate makes $v$ primitive and distinguishes vectors from
their scalar multiples.

\smallskip\noindent
\emph{The fixed data.}
Use the Hodge comparison simultaneously for the unit, $U$, and a fixed
Tate twist $Y$ of $U^\vee$ whose Hodge indices are all nonnegative.
The last system is required for the orbit-index theorem.
Poincar\'e duality realizes the dual of $H^i$ in relative dimension $d$
as $H^{2d-i}(d)$, separating the open and closed pieces of different
relative dimension if needed. Thus the systems have compatible
presentations in Betti, algebraic de Rham and arithmetic dyadic
cohomology by the allowed tensor operations. The Hodge filtrations
are algebraic and satisfy Griffiths transversality. No projector onto
the line of $v$ is part of these data.

Choose the common fixed spreading of \cite[Theorem 5.5]{OpenAIPeriods},
with its constants containing $\sqrt{-1}$, lattice data and a chosen
lift of $x$. Include a
finite \'etale level trivializing the arithmetic action on $\Lambda/4$.
All these choices precede formation of the varying arithmetic images.
A fixed shrinking over $\mtK$ retains $x$ by genericity. A finite \'etale
lift gives the same analytic germ.

\smallskip\noindent
\emph{The two prescribed packets.}
Start \cite[\S4.1]{OpenAIPeriods} with a regular coordinate transcendental
at $x$, which exists by positive dimension and genericity.
Use the lifted components $Z'_m$ over their number fields $E_m$ from
\cite[\S4.2]{OpenAIPeriods}, writing $m\to\infty$ for its sequence of scales.
The fine sheet maps inside the fixed chart within
$\exp(-\omega_m)$ of $x$, where $\omega_m/m\to\infty$.
Let $\Gamma_m$ be the image of the arithmetic fundamental group of
$Z'_m/E_m$ on $\Lambda_2$ in this marking, before any varying marking
cover. When the twist is needed, use the projection to $U$ of the
simultaneous arithmetic image on $U$ and $Y$. In particular $\Gamma_m\equiv1\pmod4$.
For any connected finite \'etale cover of $Z'_m$ of degree $d$, the
return lemma supplies a single closed point upstairs with packets of
embeddings of its residue field, one packet for each lift of the sheet.
For some fixed $0<\alpha_0<1$, the height $H$ of its base image on the
fixed spreading and the least packet mass $\delta$ satisfy
\[
              1+H+\log m\le \delta d m^{\alpha_0}.
\]
Mass is measured relative to the absolute degree. On enlarging a field
of instructions take every lift of each embedding.

Fix $\alpha_0<\alpha<1$, $0<2n\epsilon<\alpha-\alpha_0$ and
$s=\lfloor\epsilon\log_2 m\rfloor$. Suppose along a subsequence some
$g\in\Gamma_m$ has $\operatorname{ord}_2((g-1)v)\le s$, where the
valuation is the minimum over the coordinates. We may arrange equality.
Indeed $g=1+4A$ gives
\[
         (g^2-1)v=2(1+2A)(g-1)v,
\]
so squaring raises a finite valuation by exactly one.
Denote the resulting element by $g_m$.

Use the connected cover marking the orbit of $v$ modulo $2^{2s}$.
Its degree is at most $2^{2sn}\le m^{2n\epsilon}$. Retain the two
packets with prescribed columns $v$ and $g_m v$. They meet
$1+H+\log m\le\delta m^\alpha$. Choose
\[
          \max\{7/10,(1+\alpha)/2\}<\beta_-<\beta_+<1.
\]
The transport instructions in \cite[\S4.2]{OpenAIPeriods} mark a column
of the arithmetic local system, so its values on these sheets are the
indicated two columns in the common local Betti chart.

\smallskip\noindent
\emph{The finite test.}
We give the test explicitly to distinguish equality of limiting sizes
from equality of the filtration data. Use the $2s$ digits $[-s,s)$,
with endpoints rescaled by $\log 2/\log m$. On a lattice $L$ the
underlying group in \cite[\S5.1]{OpenAIPeriods} consists of two copies
of $L/2^{2s}L$. Write $A,B$ for the Hodge states of the unit and $U$
on this band. We use the word \emph{arrow} in the limiting sense of
that section. For a finite group map $f$ the test is
\[
        f:A\longrightarrow B\text{ is an arrow}
        \quad\Longleftrightarrow\quad
        \mtSize(B\vee f_!A)=\mtSize(B).
\]
Here $f_!$ is pushforward and $\vee$ is the join in the order on states.
Both sizes are permitted finite measurements. Prescribe these two
measurements in advance, with $f$ given on both copies by the
arithmetically marked column. The number of operations is bounded,
the band endpoints are bounded, and the wire groups have fixed generator
rank and logarithmic order $O(\log m)$. Use sufficiently large fixed
ranges for the flag calculus. Take a nonprincipal ultrafilter on the
putative bad subsequence.

Theorem 5.5 of \cite{OpenAIPeriods} selects embeddings and grids for which
each of these two measurements has the same limit in the two packets.
At both selected embeddings we may also test the \emph{local} column
$v$. Indeed by holomorphicity both flags in the Hodge comparison differ
from their values at $x$ by $O(\exp(-\omega_m))$. This is smaller
than $e^{-C_0m}$ and than $t^c$ for $t=\exp(-m^\beta)$,
$\beta\le\beta_+<1$, and any fixed $C_0,c>0$ for large $m$.
By \cite[Theorem 5.2(2)--(3)]{OpenAIPeriods} the local column gives an
arrow at both embeddings. It is fixed integral, respects the weights
and preserves both limiting flags since $h$ is Hodge at $x$.
It follows from the two transported sizes that the column $g_m v$
gives an arrow at the second embedding too.

Arrows admit subtraction. The difference there is $2^s w_m$, with
$w_m\in\Lambda_2$ primitive. The lower $s$ digits on labels correspond
on the groups to the subgroup of multiples of $2^s$. The upper half is
the quotient. Our difference kills the lower subgroup of the source and
lands in the lower subgroup of the target. The two universal properties
of residues in \cite[\S5.1]{OpenAIPeriods} therefore give an arrow on both
copies of the injection
\[
  \mtZ_2/2^s\mtZ_2\longrightarrow 2^s\Lambda_2/2^{2s}\Lambda_2,
  \qquad a\longmapsto 2^s a w_m .
\]
By the standard profile in \cite[Theorems 5.2(1) and 5.5]{OpenAIPeriods},
the upper source quotient is hot, of size
$\lim 2s\log 2/\log m=2\epsilon$, and the lower target subgroup
is cold, of size zero. An injective pushforward preserves size
\cite[Lemma 5.1]{OpenAIPeriods}. This is impossible for an arrow.
Only the two residues have been identified with these states.
We have proved $\Gamma_m v\subset v+2^s\Lambda_2$ for all large $m$.

\smallskip\noindent
\emph{From congruence to equality.}
Put $A_m=\langle\Gamma_m v\rangle_{\mtZ_2}$ and
$B_m=(A_m\otimes\mtQ_2)\cap\Lambda_2$.
The fixed column has low height, so \cite[Theorem 6.1]{OpenAIPeriods}
gives $[B_m:A_m]\le m^{o(1)}$ for precisely these arithmetic images.
By saturation, $A_m\subset\mtZ_2 v+2^s B_m$. Completing the primitive
$v$ to a basis of $B_m$ gives
\[
             2^{s(\operatorname{rank} B_m-1)}
                    \le [B_m:A_m]\le m^{o(1)} .
\]
Thus $B_m$ has rank one eventually. The first coordinate of each
translate is $1$, so $\Gamma_m$ fixes $v$.

Apply the return lemma to the trivial cover of $Z'_m$. Take a closed
point $u_m$ with embedding of $L_m=\kappa(u_m)$ placing it on the fine
sheet, and project to $b_m$ on $S$. By functoriality the Galois image of the fibre over $L_m$
is contained in $\Gamma_m$. The comparison
in the fixed chart identifies the fixed vector with the local
continuation of $v$. The number-field inclusion at $2$ for the
underlying joint cohomologies implies that their Mumford--Tate group
fixes this vector in the tensor representation. Hence $h$ is Hodge
there. The argument uses $L_m$ throughout and needs no surjectivity
from the Galois group of the possibly smaller field $\kappa(b_m)$.
The fine-sheet bound gives $b_m\to x$.
\end{proof}

\subsection{From the marked germ to all coefficient primes}\label{mt:germ}

\begin{prop}[Persistence]\label{mt:persist}
Under the hypotheses of Lemma~\ref{mt:approx}, every flat continuation
of $h$ along a path in $S(\mtC)$ is Hodge.
\end{prop}

\begin{proof}
Work first in a marking chart at $x$. The locus for the fixed integral
multiple of $h$ is the analytic condition $h\in F^0$ in weight zero.
Cattani--Deligne--Kaplan \cite[Corollary 1.2]{CattaniDeligneKaplan}
give algebraicity of this marked germ over $\mtC$.
If it is proper, the finitely many local components are contained
in finitely many proper closed complex algebraic subsets of $S_{\mtC}$
after restricting the chart. The projected points supplied by
Lemma~\ref{mt:approx} lie in their union for all large indices.

Choose a nonzero regular function $f$ on $S_{\mtC}$ vanishing on
this union. Writing out a basis of the span of its coefficients gives
\[
             f=\sum_{a=1}^r c_a f_a, \qquad
             f_a\in \mtK[S],\qquad
             c_1,\ldots,c_r\in\mtC
             \text{ independent over }\mtK .
\]
At each of the algebraic points in the tail we therefore have
$f_a(b_j)=0$ for every $a$. By continuity $f_a(x)=0$, so genericity
gives $f_a=0$ for all $a$. This contradicts $f\ne0$.
This step is why complex algebraicity of the germ suffices even
though genericity is only over $\mtK$.
On the connected universal cover the section is single-valued.
Its holomorphic projection modulo $F^0$ vanishes near the lift of $x$
and hence everywhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mt:main} from \textup{(Spec)} and \textup{(D)}]
Work first with the untwisted direct sum, adjoining $H^2(\mathbf P^1)$.
Let $k$ be the relative algebraic closure of $\mtQ$ in $K$, embedded
via $x$. It is a number field and $K/k$ is regular. Spread the finite
list to smooth projective morphisms on a smooth geometrically integral
affine $S/k$ with $k(S)=K$. The specified embedding gives a complex
point of $S$ generic over $\mtK$. Indeed, regularity makes $K$ and
$\mtK$ linearly disjoint over $k$ for this embedding.

On this model choose a very general point $y$
as in \textup{(Spec)}. In particular $y$
comes from another embedding of $K$ over $k$. Join $x$ to $y$ by a
Betti path. The path identifies the rational fibres and induces
the compatible \'etale paths for all $\ell$.
Both complex points are geometric generic points of $S$.
At either one, $\mtGal(\overline K/K)\to\pi_1^{\mtEt}(S)$ is
surjective, since a connected finite \'etale cover of the normal
integral base stays connected at the generic point. Thus in the chosen
identification the two arithmetic images on the lisse sheaf coincide.
In particular
\[
         G_{x,\ell}^\circ=G_{y,\ell}^\circ
                           =\mtMT(V_y)_{\mtQ_\ell}.
\]

The Mumford--Tate group of a sum of polarizable pure structures is
reductive. It is the pointwise stabilizer of the rational Hodge tensors
in its tensor words and duals \cite[Chapter II, \S2]{DeligneMilne}.
Indeed in this semisimple category each subobject has an equivariant
projector, and a projector is itself a tensor. Decomposing by summands,
only words of weight zero contribute to Hodge vectors.
Proposition~\ref{mt:persist} gives
$\mtHdg(T_x)\subseteq\mtHdg(T_y)$ on each such word. The stabilizers
therefore satisfy $\mtMT(V_y)\subseteq\mtMT(V_x)$.
Combining with the everywhere inclusion in \textup{(Spec)} gives
\[
    \mtMT(V_x)_{\mtQ_\ell}
      \subseteq G_{x,\ell}^\circ
      =\mtMT(V_y)_{\mtQ_\ell}
      \subseteq\mtMT(V_x)_{\mtQ_\ell}.
\]
If $K$ is a number field the model is a point and the same conclusion
follows directly from \textup{(Spec)}. Finally take the image on the
desired sum of twists, including negative powers of the Tate line as
needed. The image of a linear algebraic group is closed, the image of
its identity component is the identity component of its image, and
the Hodge homomorphism gives the corresponding image on Mumford--Tate
groups. This proves the claimed formula.
\end{proof}

\begin{cor}[Fields of definition of Hodge loci]\label{mt:loci}
Assume \textup{(D)} and the number-field inclusion at $2$.
Let $S$ and $T$ be as above, without a chosen generic point. For each
irreducible component of the space of bounded integral Hodge
classes of $T$, its image in the base is defined over $\mtK$.
\end{cor}

\begin{proof}
Fix a flat integral polarization, scaling one if necessary.
For any bound on the polarization norm, the parameter space of pairs
$(z,h)$ with $h$ integral Hodge of bounded norm is finite over $S_{\mtC}$
by \cite[Theorem 1.1]{CattaniDeligneKaplan}. Choose one irreducible component $C$ of
this finite parameter space and let $Z$ be its closed image. Let $W$ be the smallest $\mtK$-closed subvariety
whose complexification contains $Z$, obtained by contracting the prime
ideal of $Z$. Choose $z\in Z$ outside all proper $\mtK$-closed
subvarieties of $W$. This is possible by countability, minimality and
the uncountability of $\mtC$. In particular $z$ is on the smooth
locus of $W$. Require also that $z$ avoid the images of the
intersections of $C$ with any other irreducible components. These
are proper closed subsets of $Z$ by finiteness and dimension.
Choose $(z,h)\in C$.
Proposition~\ref{mt:persist} on a smooth affine open of $W$ through
$z$, defined over a number field, makes $h$ Hodge throughout that open.
Transport preserves integrality and the polarization value.
The local graph stays in $C$ near $(z,h)$ by the choice of $z$.
Thus $Z$ contains a Euclidean open subset of $W_{\mtC}$, so
$W_{\mtC}=Z$ by irreducibility.
\end{proof}

\subsection{Ordered products from arbitrary convergent samples}\label{mt:alternative}

Consider any rational variation which is a sum of polarizable pure
variations, with a marking chart about $x$. Write $M_z$ for the
Mumford--Tate group at $z$ in this rational marking, and let
$z_1,z_2,\ldots$ be any sequence in the chart converging to $x$.

\begin{lem}[Finite products in a chart]\label{mt:products}
If $M_{z_j}\subseteq M_x$ for every $j$, then for each $N$ there are
indices $N\le j_1<\cdots<j_r$ with $r\le\dim M_x$ such that
multiplication is dominant over $\mtQ$,
\[
      M_{z_{j_1}}\times\cdots\times M_{z_{j_r}}
                   \longrightarrow M_x .
\]
The empty product is allowed if $M_x$ is trivial. On \emph{every}
tensor word at once we then have
\[
      \mtHdg(T_x)=\bigcap_{a=1}^r \mtHdg(T_{z_{j_a}}).
\]
\end{lem}

\begin{proof}
For each tail consider the least rational algebraic subgroup containing
all its $M_{z_j}$. Its real points are closed in the ordinary topology.
For every fixed element of the Deligne torus the Hodge action varies
continuously in the marking, because each pure Hodge decomposition
does. Thus the group contains the Hodge homomorphism at $x$.
By minimality of $M_x$ and the assumed inclusions, every tail generates
$M_x$ as a rational algebraic group.

Start with $Z=\{1\}$. Inductively let $Z$ be the Zariski closure of the
ordered product chosen so far. It contains $1$, is geometrically
irreducible and is defined over $\mtQ$. Indeed all factors are connected
algebraic groups in characteristic zero and multiplication is rationally
defined. If $Z\ne M_x$, there must be a later index $j$ for which
$Z M_{z_j}$ is not contained in $Z$. Otherwise the right stabilizer of
$Z$, a closed rational subgroup of $M_x$, contains an entire tail.
It would equal $M_x$, forcing $Z=M_x$ since $1\in Z$.
Appending this index increases the dimension strictly, since the
new closure is $\overline{Z M_{z_j}}$ and contains $Z$ properly.
After at most $\dim M_x$ steps the product is dense.
A tensor fixed by every factor is fixed by the dense product, and
its stabilizer is closed. This gives the last assertion.
\end{proof}

Apply the lemma to the spread of \S\ref{mt:germ}. The hypothesis
$M_z\subseteq M_x$ throughout a chart follows from
Proposition~\ref{mt:persist} and the tensor stabilizer description.
Algebraic sequences tending to $x$ exist by local \'etale coordinates
over $\mtK$. We use only the following number-field comparison in
place of \textup{(Spec)}.

\smallskip\noindent
\textbf{(N)} For every embedded number field and every finite joint
system of smooth projective cohomologies, the connected arithmetic
Zariski closure in Betti coordinates is the Mumford--Tate group after
scalar extension at every prime \cite{OpenAIArchive}.

\begin{lem}[Lifting a class over a finite extension]\label{mt:lift}
Assume \textup{(D)} and the inclusion in \textup{(N)} at $2$.
For $X/K$ smooth projective and $h\in H^{2p}(X_x,\mtQ(p))$ Hodge,
there exist a finite extension $K'/K$ in $\mtC$, a number field
$E\subseteq K'$, a smooth projective $Y/E$, a morphism
$u:X_{K'}\to Y_{K'}$ and a rational Hodge class
$w\in H^{2p}(Y_\mtC,\mtQ(p))$ with $u^*w=h$.
\end{lem}

\begin{proof}
This is the geometric reduction of \cite[Corollary 4.2]{ZhangYang}
and \cite[Proposition 2.1]{GoelHodge}, retaining the field of the
fibre inclusion. Spread $X$ on $S$ and clear a fixed denominator
of $h$. By Proposition~\ref{mt:persist}, all its geometric monodromy
translates are integral Hodge classes of the same polarization norm.
There are finitely many, since the polarization is positive definite
on the Hodge subspace. The class therefore becomes a single-valued
flat section on a connected finite \'etale cover. By comparison of
finite topological and \'etale covers, and invariance of the geometric
fundamental group under algebraically closed extension in characteristic
zero \cite[Expos\'e XII, Theorem 5.1 and Expos\'e XIII,
Proposition 4.6(a)]{Grothendieck}, this cover descends to a finite extension $E$ of the constant
field. The chosen lift of $x$ then induces a finite extension $K'/K$
since the map of models is generically finite.

Take a smooth projective compactification $Y/E$ of the total space
over that cover, resolving the boundary in characteristic zero.
The inclusion of the fibre at the lift of $x$ gives $u$ over $K'$.
Deligne's global invariant cycle theorem
\cite[proof of Corollaire 4.1.2]{DeligneHodgeII} identifies the image of
$H^{2p}(Y_\mtC,\mtQ(p))$ in that fibre with the monodromy invariants.
Restriction is a morphism of polarizable pure Hodge structures.
Semisimplicity lifts $h$ to a rational Hodge class $w$, restoring
the denominator.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{mt:main}]
Assume \textup{(D)} and \textup{(N)}. For an algebraic sequence as
above, take the indices of Lemma~\ref{mt:products}. In the common
marking the Galois image of each specialization is a subgroup of
the family image. Hence by \textup{(N)}
$(M_{z_{j_a}})_{\mtQ_\ell}\subseteq G_{x,\ell}^\circ$.
Dominance of the product persists under field extension. It follows
that $(M_x)_{\mtQ_\ell}\subseteq G_{x,\ell}^\circ$ for every $\ell$.

Conversely, take a rational Hodge tensor at $x$. By decomposing by
summands, Poincar\'e duality and K\"unneth, we may treat it as a
class $h\in H^{2p}(X_x,\mtQ(p))$ on a product over $K$.
These operations are compatible with \'etale comparison.
Lift by Lemma~\ref{mt:lift}. For each $\ell$, \textup{(N)} implies
that $w$ is fixed by an open subgroup of $\mtGal(\overline E/E)$.
Because $u$ is defined over $K'$, an open subgroup of
$\mtGal(\overline K/K)$ fixes $h$ in the \'etale realization.
A finite-index subgroup has Zariski closure containing the original
identity component. Thus $G_{x,\ell}^\circ$ fixes every rational
Hodge tensor. The tensor stabilizer characterization gives the
reverse inclusion. This proof uses neither very general embeddings
nor Hilbert irreducibility.
\end{proof}

\begin{cor}[Simultaneous sampling]\label{mt:sampling}
With \textup{(D)} and \textup{(N)}, take any sequence of algebraic
points converging in the marked chart to $x$ generic over $\mtK$.
Every tail admits at most $\dim\mtMT(V_x)$ terms, in increasing order,
such that for every prime $\ell$ the ordered product of the connected
specialization groups is Zariski dense in $G_{x,\ell}^\circ$.
The same indices work for all $\ell$. In this statement one may
replace each connected group by the actual local Galois image
intersected with that group.
\end{cor}

\begin{proof}
Apply Lemma~\ref{mt:products}, \textup{(N)} and the theorem.
The intersection in the last assertion is Zariski dense in the
connected component, which is open and closed in the full group.
A product of Zariski dense subsets is dense in the product variety,
so multiplication still has dense image. This is an assertion
about Zariski closures only.
\end{proof}

\subsection{Components and absolute transport}\label{mt:more}

For the next result we assume the stronger number-field comparison
\cite{OpenAIArchive}. In addition to \textup{(N)}, the full Zariski closures
in joint Betti coordinates come from one rational group whose geometric
components are defined over $\mtQ$. The component of a given Galois
element is independent of the prime. All of these number-field
assertions concern the given representation in rational Betti
coordinates.

\begin{lem}[One-prime specialization]\label{mt:hilbert}
For a smooth geometrically integral affine $S/k$ as above and a fixed
$\ell$, some closed point $y$ has full compact image on the joint
$\ell$-adic sheaf. There is a finite quotient of $\pi_1^{\mtEt}(S)$
such that every specialization surjecting to it has this property.
\end{lem}

\begin{proof}
Write $\Gamma$ for the compact image and choose an invariant lattice.
The kernel $D$ of its reduction modulo $\ell$, or modulo four at two,
is normal, open and pro-$\ell$. It is finitely generated by the
finite-rank theorem for compact $\ell$-adic linear groups \cite{DixonEtAl}.
Its Frattini subgroup $\Phi(D)$ is characteristic and open.
If a closed subgroup $J\le\Gamma$ surjects to $\Gamma/\Phi(D)$,
then $J\cap D$ surjects to $D/\Phi(D)$, hence equals $D$. Thus
$J=\Gamma$.

Take the connected finite \'etale cover for this quotient. After
shrinking, Noether normalization gives a finite \'etale map from
the base to a nonempty open in affine space over $k$. Apply Hilbert
irreducibility \cite[Chapter 3]{SerreTopics} to the composite from the
cover. A connected fibre of the composite lies over a connected
fibre on the base, hence over a single closed point $y$.
Transitivity on the regular fibre gives surjectivity to the quotient.
This argument also works for any specified finite quotient.
\end{proof}

\begin{prop}[One specialization and the component field]\label{mt:components}
In the notation of Theorem~\ref{mt:main}, with \textup{(D)} and the
stronger number-field comparison, there is a rational group $G$ on
$V_x$ with $G^\circ=\mtMT(V_x)$ and
$G_{x,\ell}=G_{\mtQ_\ell}$ at every $\ell$.
There exists a closed specialization preserving the full compact
image at $2$, and each such specialization preserves the full
algebraic groups at every prime. There is a common
surjection
\[
      \delta:\mtGal(\overline K/K)\longrightarrow\pi_0(G)(\mtQ)
\]
giving the component maps at all primes. Its kernel is the subgroup
fixing all rational Hodge tensors. The fixed field of the kernel is contained in the
field of the representation modulo $4$ at $2$, and modulo $\ell$ at
each odd $\ell$, for any stable lattice in the corresponding $V_\ell$.
\end{prop}

\begin{proof}
Choose the specialization at $2$ by Lemma~\ref{mt:hilbert} and let $G$
be its rational group. For every other closed specialization the
inclusion at $2$ implies the rational inclusion of full groups.
In particular a full-image specialization at $\ell$ has group contained
in $G$, so $G_{x,\ell}\subseteq G_{\mtQ_\ell}$. The first
specialization gives the reverse inclusion. This is the argument
of Proposition~\ref{base:common}. The connected assertion follows from
Theorem~\ref{mt:main}. The geometric components of $G$ are defined
over $\mtQ$ by the choice of the first specialization.

Let $D=\pi_0(G)(\mtQ)$ and denote the component maps on
$\pi_1^{\mtEt}(S)$ by $\delta_\ell$. For $\ell\ne2$ apply Hilbert
irreducibility to the \emph{finite} image of $(\delta_2,\delta_\ell)$
in $D\times D$. At a closed point attaining that image the
number-field component assertion makes the two entries equal, since
the rational group of the specialization maps into $G$.
Consequently the image is diagonal. Zariski density gives surjectivity
to $D$. Pull back the common map along the generic-point surjection.

On each rational tensor word the invariant subspace under $G^\circ$
is the Hodge subspace. The action on it factors through the constant
finite group $D$ over $\mtQ$. The intersection of the kernels on these
spaces is trivial in $D$ by the tensor stabilizer description of
$\mtMT(V_x)$. For a stable $\mtZ_\ell$-lattice, the intersection of
each invariant subspace over $\mtQ_\ell$ with the corresponding tensor
lattice is saturated. A matrix congruent to $1$ modulo $\ell$ for odd
$\ell$, or modulo $4$ for $\ell=2$, acts by the same congruence on
these intersections. The principal congruence subgroup at that level
is torsion-free. Indeed if $g=1+\ell^a A$ with $A$ primitive and
$a\ge1$ ($a\ge2$ at two), taking the $\ell$-th power raises $a$ by
exactly one and taking a power coprime to $\ell$ leaves it unchanged.
The action on each invariant subspace is finite, hence trivial under
this congruence. This proves the field inclusions.
\end{proof}

\begin{cor}[Absolute transport]\label{mt:absolute}
Assume \textup{(D)}, number-field containment at $2$, and the
number-field assertion on Hodge vectors in
\cite{OpenAIArchive}. For a smooth
projective complex variety $X$, every rational Hodge class
$h\in H^{2p}(X,\mtQ(p))$ and every $\sigma\in\operatorname{Aut}(\mtC)$,
the de Rham conjugate of $h$ is the realization of a unique rational
Hodge class $h^\sigma$ on $X^\sigma$. Its \'etale realization at each
prime is the corresponding transport of $h$. Under the hypotheses
of Proposition~\ref{mt:components} the common component field for
$V_x$ is generated over $K$ by the de Rham coordinates of all its
rational Hodge tensors, using $K$-bases.
\end{cor}

\begin{proof}
Descend $X$ to a finitely generated subfield of $\mtC$ and lift
$h=u^*w$ by Lemma~\ref{mt:lift}. The number-field input on $Y$ gives
a single rational Hodge class $w^\sigma$ realizing the de Rham and
all \'etale conjugates of $w$. The assertion applies with the Tate
twist by tensor closure, using the dual of $H^2(\mathbf P^1)$.
Pull back by $u^\sigma$. Functoriality gives both comparisons and
the de Rham isomorphism gives uniqueness.

The assertion extends to tensor words by Poincar\'e duality and
K\"unneth on products, taking the natural summands. For an automorphism
of $\mtC$ fixing $K$, the de Rham coordinates are fixed exactly when
the corresponding \'etale vector is fixed. Proposition~\ref{mt:components}
therefore identifies the common stabilizer of the coordinates with the
preimage of $\ker\delta$. Its fixed field is the component field.
Here every automorphism of $\overline K/K$ extends to $\mtC$ and
the fixed field of $\operatorname{Aut}(\mtC/F)$ is $F$ for subfields
$F\subset\mtC$ of characteristic zero.
\end{proof}

The comparison identifies Hodge classes and potential invariants
after scalar extension. Algebraicity of these classes would require a
cycle-class surjectivity argument. No such assertion is used or proved
here. The integral congruence observation concerns the component
quotient only.

\unitsection{sampling}{Recovering groups from Frobenius samples}{Recovery from Frobenius samples}

\subsection{Sampling the compact Sato--Tate group}\label{mt:compact}

We record a consequence of the finite product argument for compact
groups. A product of conjugacy classes requires a rule for choosing
representatives. We give such a rule, keep the same embeddings of
the compact groups throughout and describe exactly which components
it samples.

Use Proposition~\ref{mt:components} and include $\mtQ(-1)$.
Write $\nu$ for the action on that line, $M=G^\circ$,
$H=\ker(\nu:G\to\mathbf G_m)$ and $D=\pi_0(G)(\mtQ)$.
The weight cocharacter $w$ acts on each summand by its weight,
is central, and satisfies $\nu w(z)=z^2$.
The Hodge cocharacter over $\mtC$ splits $\nu|_M$ up to inversion,
since the Tate summand has type $(1,1)$. Consequently
$\ker(\nu|_M)$ is connected. Indeed the section identifies $M_\mtC$
as a variety with the product of that kernel and $\mathbf G_m$.
In particular
\[
  H^\circ=H\cap M,\qquad H/H^\circ\simeq D,\qquad
  M_\mtC=w(\mathbf G_m) H^\circ_\mtC.
\]
These identities hold also for each closed specialization with its
own groups. The cocharacter $w$ is common in the flat marking.

Fix a maximal compact $U\subset H(\mtC)$. For any algebraic sequence
$z_j\to x$ in a marking chart as in Corollary~\ref{mt:sampling},
let $G_j\subset G$ be the full group of the specialization and put
$H_j=G_j\cap H$. Write $D_j$ for the image of $H_j$ in $D$.
The group $D_j$ can be smaller than $\pi_0(H_j)$.
For a tail starting at $N$ put
\[
        D_N'=\langle D_j:j\ge N\rangle,\qquad
        U_N=\{u\in U:[u]\in D_N'\}.
\]
Write $m_L$ for normalized Haar measure of a compact group $L$.

\begin{thm}[Compact sampling from a prescribed tail]\label{mt:walk}
Assume the hypotheses of Proposition~\ref{mt:components}.
For each $N$ there are indices $N\le j_1<\dots<j_r$ with
\[
             r\le\dim H^\circ+\lfloor\log_2|D_N'|\rfloor
\]
and maximal compact subgroups $C_a\subset H_{j_a}(\mtC)$ which,
after separate conjugations by elements of $H^\circ(\mtC)$,
give subgroups $L_a\subset U_N$ with the following property.
The probability measure
$\mu=m_{L_1}*\cdots*m_{L_r}$ satisfies
\[
       \|\mu^{*b}-m_{U_N}\|_{\rm TV}
          \le (1-\eta)^{\lfloor b/B\rfloor}
               \qquad (b\ge 1)
\]
for some integer $B\ge1$ and $0<\eta<1$, with total variation
defined by the supremum over events.
If $D_N'=D$ this recovers full Haar probability on $U$.
If $D_N'$ is proper, no product from the marked tail using
conjugations in $H^\circ(\mtC)$ can reach a missing component.
For the trivial group the empty product denotes the point mass at $1$.
\end{thm}

\begin{proof}
\emph{Selecting the factors.}
Choose at most $\lfloor\log_2|D_N'|\rfloor$ indices generating
$D_N'$ and list them in increasing order. This is possible by adjoining
a subgroup which increases the order by at least a factor two at
each step. We next use indices beyond all those already selected.

The connected groups $H_j^\circ$ from every tail generate $H^\circ$
as a rational algebraic group. Indeed if $P\subseteq H^\circ$ is the
group they generate, $w(\mathbf G_m)P$ is a closed rational subgroup
of $M$ containing all the corresponding $M_{z_j}$. It equals $M$ by
Lemma~\ref{mt:products}. Then $\dim P\ge\dim M-1=\dim H^\circ$.
The dimension argument in that lemma gives a dominant finite product
of connected factors from every tail. This remains true over $\mtC$.

We refine the choice for use in Theorem~\ref{mt:one}.
Over $\mtC$ a connected reductive group is generated by its maximal
tori, since regular semisimple elements are dense. Consequently all
maximal tori of the $H_j^\circ$ from every tail together generate
$H^\circ_\mtC$ as an algebraic group. Run the same dimension argument
over $\mtC$, at each step taking a single maximal torus from a later
index which increases the dimension of the product closure.
This selects at most $\dim H^\circ$ further terms, in increasing order,
and tori whose product is dominant. For each of these terms choose
$C_a$ to contain the compact form of the selected torus.

\smallskip\noindent
\emph{Conjugation without losing dominance.}
The maximal compact theorem for complex reductive groups with finitely
many components \cite[\S8.3]{SerreLectures} gives
$U/U^\circ\simeq D$ and $C_a/C_a^\circ\simeq\pi_0(H_{j_a})(\mtC)$. The latter maps onto $D_{j_a}$, possibly with nontrivial kernel.
Here $U^\circ$ and $C_a^\circ$ are compact real forms of the respective
identity components, hence Zariski dense in them.
Choose $g_a$ carrying $C_a$ into $U$ by conjugation. We can take
$g_a\in H^\circ(\mtC)$ by multiplying it on the left by an element
of $U$ of inverse component. Every element of $U^\circ g_a$ still
works, and this coset is Zariski dense in $H^\circ$.

The product of the selected complex tori has surjective differential
somewhere, by dominance in characteristic zero. At that fixed tuple,
the product map with separate conjugations of the tori still has
surjective differential for a nonempty Zariski open set of conjugating
tuples, since this is a rank condition and the identity tuple works.
Choose the conjugators in the above dense cosets and in this open set.
The resulting product of complex tori is still dominant. Its full-rank
locus meets the product of their compact forms by Zariski density.
At this real tuple the derivative on the compact tori is surjective,
since its complexification is. Thus multiplication on these compact
tori is a submersion somewhere into $U^\circ$. So is multiplication
on $L_1^\circ,\ldots,L_r^\circ$ by inserting identities for the
component terms.

\smallskip\noindent
\emph{A uniform lower bound after finitely many products.}
Write $m_0=m_{U^\circ}$. The event that every factor lies in its
identity component has positive probability. Conditional on it,
the factors have smooth positive Haar densities there. In local
submersion coordinates, integration over a small product box gives
\[
                     \mu\ge c\,\mathbf1_{aW}m_0
\]
for some $c>0$, $a\in U^\circ$ and a symmetric neighbourhood $W$ of
$1$ invariant under conjugation by $U^\circ$. Such a $W$ can be
chosen using a bi-invariant metric. Since $U^\circ$ is connected
and compact, $W^q=U^\circ$ for some $q\ge2$.
Then $(aW)^q=U^\circ$. The $q$-fold convolution of $\mathbf1_{aW}$
relative to $m_0$ is continuous by $L^2$ translation continuity,
and strictly positive everywhere by openness of $aW$.
Taking its minimum gives $\mu^{*q}\ge c' m_0$ with $c'>0$.

The projection of $\mu$ to $D_N'$ has support containing the identity
and each selected $D_{j_a}$. Some power $\mu^{*t}$ consequently
gives positive mass to every component of $U_N$. Convolving on the
right by $m_0$ distributes that mass uniformly on each component.
Hence $\mu^{*(t+q)}\ge\eta m_{U_N}$ for some $0<\eta<1$.
Write this power as $\eta m_{U_N}+(1-\eta)\lambda$ with $\lambda$
a probability measure. Haar invariance gives the estimate with
$B=t+q$. Finally the chosen conjugations preserve the projection to
$D$, proving the obstruction when $D_N'$ is proper.
\end{proof}

\begin{cor}[Independent Frobenius samples]\label{mt:frob}
Keep the selected fibres and embeddings of Theorem~\ref{mt:walk}.
Assume additionally the number-field class law of
Theorem~\ref{main:main} for these fibres, including all its
arithmetic and analytic hypotheses. Independently for each factor,
draw a good place uniformly from the places of its residue number
field of norm at most $X$. Choose a representative of its normalized
semisimple Frobenius class in $C_a$ and conjugate it by an independent
Haar element of $C_a$. Map to $L_a$ by the prescribed conjugation.
Multiply the results in order and repeat this block independently
$b(X)$ times. For any integers $b(X)\to\infty$ the distribution
of the product tends weakly to $m_{U_N}$ as $X\to\infty$.
The same is true with the intervals $[X,X+Y(X)]$ of that class law,
where $0<Y(X)\le X$ and $\log Y(X)/\log X\to1$.
\end{cor}

\begin{proof}
For a continuous test function on $C_a$, averaging over conjugators
gives a continuous class function with the same Haar integral.
The asserted class law therefore gives convergence of each randomized
factor to Haar, independently of the initial representative.
The single-block law $\mu_X$ converges weakly to $\mu$.

For a nontrivial irreducible unitary representation $\rho$ of $U_N$
put $A_X=\int\rho\,d\mu_X$ and $A=\int\rho\,d\mu$.
Then $A_X\to A$ in operator norm for this fixed $\rho$.
The minorization in the theorem gives $\|A^B\|\le1-\eta$ since
$\int\rho\,dm_{U_N}=0$. Thus $\|A_X^B\|\le1-\eta/2$ for all large
$X$, with the threshold allowed to depend on $\rho$.
As $\|A_X\|\le1$, we obtain $A_X^{b(X)}\to0$.
The Peter--Weyl theorem gives weak convergence for every continuous
test function.
\end{proof}

This sampling law uses independent draws with replacement, including
independent conjugations within the fibre groups. It imposes no
joint distribution hypothesis on Frobenius classes at a common place.
The exponential total variation bound applies to the Haar factors.
Finite samples can have discrete projections on a torus, so the
arithmetic conclusion is stated in the weak topology.

\subsubsection{An explicit bound for invariant multiplicities}

One more averaging operation gives a bound independent of the angles
between the selected subgroups. For a measure on $U_N$, write
$\mathcal A$ for averaging its conjugates by Haar probability on
$U_N$. Put
\[
        \lambda=(\mathcal A m_{L_1})*\cdots*(\mathcal A m_{L_r}).
\]
Each factor has its own independent conjugator. The following estimate
actually holds for any compact group and any finite list of closed
subgroups which generate it topologically.

\begin{prop}[Uniform contraction for independently conjugated factors]
\label{mt:character}
Convolution by $\lambda$ on the space of mean-zero functions in
$L^2(U_N)$ has operator norm at most $e^{-1}$, and at most
$(1-1/r)^r$ for $r\ge1$. For any nonzero
finite-dimensional continuous complex representation $W$ of $U_N$
with character $\chi_W$ and any $b\ge1$,
\[
  0\le \int\chi_W\,d\lambda^{*b}-\dim W^{U_N}
                     \le (\dim W)e^{-b}.
\]
In particular $b>\log(2\dim W)$ suffices to recover the invariant
multiplicity by rounding. Under the class law in
Corollary~\ref{mt:frob}, for any fixed such $b$ the same nearest
integer is obtained for all sufficiently large $X$ by rounding the
real part of the corresponding finite Frobenius average, with
independent Haar conjugation in $U_N$ at each draw.
\end{prop}

\begin{proof}
The selected subgroups generate $U_N$ topologically, since a power
of the product measure dominates a positive multiple of Haar.
The assertion is immediate for the trivial group.
For a nontrivial irreducible unitary representation $R$ of dimension
$d$, averaging over $L_a$ is orthogonal projection onto $R^{L_a}$.
Averaging its conjugates gives the scalar
$p_a=\dim R^{L_a}/d$ by Schur's lemma and the trace.
The intersection of the fixed spaces is zero. The codimension
inequality for intersections gives $\sum_a (1-p_a)\ge1$, whence
\[
         0\le\prod_a p_a
           \le\left(\frac1r\sum_a p_a\right)^r
           \le (1-1/r)^r\le e^{-1}.
\]
This is the Fourier multiplier of $\lambda$ on $R$.
Peter--Weyl proves the first assertion. Decompose $W$ into
irreducibles. Each trivial constituent contributes exactly one,
and the remaining constituents give the stated error.
For a fixed $b$, weak convergence of the independently averaged
Frobenius factors gives convergence of the character integral.
The strict margin below one half proves eventual agreement after
rounding. The bound controls the number of blocks and gives no
effective threshold for the prime cutoff.
\end{proof}

\subsubsection{Recovering the invariant subspace}

The character calculation measures a dimension. With matrices in the
chosen compact groups we can recover the subspace itself by solving
linear equations. We give both a finite probability estimate and a
one-draw limit for the connected part.

\begin{prop}[Fixed spaces from independent draws]\label{mt:kernels}
Let closed subgroups $L_1,\ldots,L_r$ generate a compact group $J$
topologically. Let $W$ be a continuous unitary representation of
dimension $d$, with $d_0=\dim W^J$. For each $a$ take a probability
measure $\tau_a$ on $L_a$ and write $P_a$ for orthogonal projection
onto $W^{L_a}$. In the given representation assume
\[
              \left\|\int_{L_a}g\,d\tau_a(g)-P_a\right\|
                              \le\epsilon\le1 .
\]
Independently draw $k$ elements from each measure. Let $F_k$ be the
common kernel of $g-1$ over all these draws. Then
\[
     \Pr(F_k\ne W^J)\le
     \mathbf E(\dim F_k-d_0)
       \le (d-d_0)\left(\frac{1+\epsilon}{2}\right)^k .
\]
Haar draws allow $\epsilon=0$. For $J=U_N$ and the individually
randomized Frobenius draws in Corollary~\ref{mt:frob}, one may take
$\epsilon=\epsilon_W(X)\to0$.
\end{prop}

\begin{proof}
For a unitary matrix $g$,
\[
      P_{\ker(g-1)}\ \le\ \tfrac14(2I+g+g^*)
\]
as Hermitian operators, by checking its eigenvalues. On the orthogonal
complement of $W^{L_a}$ the expectation of the right-hand side for
$g\sim\tau_a$ is at most $qI$, where $q=(1+\epsilon)/2$.
For any subspace $F$ let $E$ be its projection on this complement.
The projection of $F\cap\ker(g-1)$ lies in $E\cap\ker(g-1)$, since
$g$ fixes $W^{L_a}$ pointwise. The expected dimension of this last
intersection is at most $q\dim E$, by taking the trace against $P_E$.
Thus the expected loss of dimension from $F$ is at least
\[
      (1-q)\bigl(\dim F-\dim(F\cap W^{L_a})\bigr).
\]

For one block of $r$ draws, condition on the starting space
$F\supseteq W^J$ and set $B_0=F$,
$B_a=B_{a-1}\cap W^{L_a}$. Immediately before draw $a$, the
surviving random space contains $B_{a-1}$. Its projection onto the
complement of $W^{L_a}$ therefore has dimension at least
$\dim B_{a-1}-\dim B_a$. Sum the conditional expected losses.
Since $B_r=W^J$, the expected excess after the block is at most
$q(\dim F-d_0)$. Iterating proves the bound, including the probability
estimate since a positive excess is at least one.
For the arithmetic assertion use the weak convergence on each selected
compact group and the finitely many matrix coefficients of $W$.
\end{proof}

\subsubsection{One representative per selected connected fibre}

A stronger statement holds after passing to the fields which remove
the components. We give the normalized version of Serre's
Frobenius-torus argument, cf.\ \cite[\S3, Theorems 3.3 and 3.7]{Pink}.
The proof keeps track of natural density for a joint list of different
weights.

\begin{lem}[Maximal tori of normalized Frobenius]\label{mt:max}
Let the system over a number field $E$ be a finite sum of smooth
projective cohomologies with twists and the Tate line. Assume its
arithmetic Zariski closures come from one connected reductive group
$M$ in Betti coordinates as in \S\ref{mt:compact}. Let $C$ be a maximal
compact of $H(\mtC)$, where $H=\ker(\nu|_M)$.
At a set of good places of natural density one, the normalized
semisimple Frobenius generates a dense subgroup of a maximal torus
of $C$, simultaneously for every admissible coefficient prime and
embedding. For intervals $[X,X+Y(X)]$ as in Corollary~\ref{mt:frob}
the same conclusion in relative density follows from the class law
there.
\end{lem}

\begin{proof}
At a good place with $q=p^f$, the normalized operator is
$w(q^{-1/2})g^{\rm ss}$, where $g$ is geometric Frobenius in an
admissible realization. Its eigenvalues on the summand $H^i(j)$
are $\alpha q^{-i/2}$ with $\alpha$ the unshifted eigenvalues.
The twist has cancelled. By the Weil conjectures these numbers
have absolute value one at every complex embedding. The normalized
semisimple operator belongs to $H(\mtC)$ and has compact power closure,
so it is conjugate into $C$. A coefficient prime is admissible here
when it differs from $p$. We need only the common normalized
eigenvalue multiset. If $n$ denotes the total dimension, the multiset
lies in a field $F$ of degree at most $2n!$ by adjoining $\sqrt q$
to a splitting field of the unshifted Frobenius polynomials.

Fix a maximal compact torus $P\subset C$ with weights
$\chi_1,\ldots,\chi_n$ in this representation.
They generate its character lattice by faithfulness.
Conjugate the element into $P$, say to $t$, and put
$\lambda_i=\chi_i(t)$. The only finite places of $F$ where any
$\lambda_i$ can fail to be a unit lie above $p$.
Indeed $\alpha$ and $q^i/\alpha$ on $H^i$ are algebraic integers,
the latter by complex conjugation. With valuations above $p$
normalized by $v(p)=1$, form
\[
                      A=(v(\lambda_i))_{v\mid p,\,1\le i\le n}.
\]
There are only finitely many possible matrices. The number of rows
and the denominators are bounded by $2n!$, while on degree $i$
the entries have absolute value at most $if/2$ and $f\le[E:\mtQ]$.
Kronecker's theorem on algebraic units gives
\[
        Aa=0 \quad\Longleftrightarrow\quad
           \lambda_1^{a_1}\cdots\lambda_n^{a_n}
                    \text{ is a root of unity},\qquad a\in\mtZ^n.
\]

If $t$ fails to generate a dense subgroup of $P$, a nontrivial
character of $P$ is trivial on its powers. Thus $\ker A$ contains
an integral $a$ with $\chi^a=\prod_i\chi_i^{a_i}$ nontrivial.
For each possible matrix with this property select just one such $a$.
The value $\chi^a(t)$ is a root of unity of degree at most $2n!$.
Consequently all failures lie in a fixed finite union of proper
sets $\chi^a=\zeta$ in $P$. Their conjugacy saturation in $C$ is
closed and Haar-null by the Weyl integration formula. This proves
the assertion for any range where the class law is assumed.

For the ordinary norm ordering we justify density without that law.
Complexify $P$ to an algebraic maximal torus $T$ of $H_\mtC$.
The exceptional equations extend to a proper algebraic subset
$Z\subset T$ of dimension at most $\dim T-1$. The conjugacy saturation
in $M_\mtC$ of $w(\mathbf G_m)Z$ has proper Zariski closure. Indeed
$w(\mathbf G_m)T$ is a maximal torus of dimension $\dim T+1$ and
centralizes each point, so the conjugation map has image of dimension
at most $\dim M-1$. Add the proper closed complement of the regular
semisimple locus. The resulting conjugation-invariant proper closed
set contains the raw Frobenius at every failure.

Fix one coefficient prime and field embedding into $\mtC$. The
intersection of this closed set with the compact Galois image
$\Gamma$ has Haar measure zero. To see it, take an equation nonzero
on $M$ and expand its coefficients in a basis of their finite span
over $\mtQ_\ell$. At least one resulting equation over $\mtQ_\ell$
is nonzero on $M$ and vanishes on the intersection. No nonempty open
piece of $\Gamma$ lies in its zero set. Such a piece contains a coset
of an open subgroup, which is Zariski dense by connectedness of $M$.
On the $\ell$-adic analytic charts of $\Gamma$ the zero set is
therefore null, by the one-variable analytic zero bound and Fubini.
Indeed in a box of convergence one may expand in one coordinate.
Some coefficient is a nonzero analytic function of the other
coordinates, so induction gives the claim outside a null set of
slices.
The closed intersection is exhausted from above by inverse images of
its projections to the finite congruence quotients. Ordinary
Chebotarev in each fixed quotient bounds the upper density by
their Haar measures, which tend to zero.
Finally the dimension of the closure of the powers in a compact torus
equals the multiplicative rank of the eigenvalues modulo torsion,
since the weights generate the character lattice. This rank is
independent of the choice of realization. Full dimension is equivalent
to density in the torus, proving simultaneity.
\end{proof}

\begin{thm}[One draw per connected fibre]\label{mt:one}
Assume the hypotheses of Theorem~\ref{mt:walk}.
From any prescribed tail one may select at most $\dim H^\circ$ fibres
and fix the compact identifications so that the following holds.
For each selected residue number field, take a finite extension
trivializing its component quotient. Draw one good place of norm
at most $X$ from each of these extended fields, uniformly and
independently. Take a normalized semisimple Frobenius representative
in the corresponding connected compact group and conjugate it by
an independent Haar element of that group. Use the fixed embeddings
to regard the results as matrices in $U^\circ$.
With probability tending to one these matrices generate a dense
subgroup of $U^\circ$. On this event the common fixed space is
given by
\[
          \bigcap_a\ker\bigl(g_a|_{T_x\otimes\mtC}-1\bigr)
                  =\mtHdg(T_x)\otimes_{\mtQ}\mtC
\]
simultaneously for all weight-zero tensor words $T$ of the original
system with its Tate line, where $g_a$ denotes the resulting matrix
from factor $a$. In the intervals of Corollary~\ref{mt:frob} the same
holds under the class law there.
\end{thm}

\begin{proof}
Keep the indices selected using maximal tori in Theorem~\ref{mt:walk}.
After the finite extensions the normalized compact factors are
$L_a^\circ$, because the extensions remove the components without
changing the identity component. Write $P_a\subset L_a^\circ$ for
the chosen maximal compact tori. Their multiplication into
$U^\circ$ is a submersion at a fixed tuple $(t_a)$.

By Lemma~\ref{mt:max}, with probability tending to one, each of
the finitely many chosen classes generates a dense subgroup of a
maximal torus of its factor. Condition on such a choice.
All maximal tori of $L_a^\circ$ are conjugate inside it.
Consequently the closures of the cyclic subgroups after randomization
are distributed as $k_aP_ak_a^{-1}$ for independent Haar
$k_a\in L_a^\circ$.

The differential at $(t_a)$ of the map
$(s_a)\mapsto\prod_a k_as_ak_a^{-1}$ on $\prod P_a$ is surjective
for almost all $(k_a)$. A full-rank minor in translated Lie algebra
frames is real analytic in the conjugators and nonzero at the identity
tuple. Its zero set is null on the connected product of the
$L_a^\circ$. Indeed at each zero some finite-order directional
derivative is nonzero, so one can slice locally in that direction
and apply Fubini. The product of the conjugated tori therefore
contains an open subset of $U^\circ$. The closed subgroup generated
by the draws contains all those tori and hence is the whole
connected group.

Finally $U^\circ$ is Zariski dense in $H^\circ_\mtC$, and the weight
cocharacter acts trivially on these words. Thus the fixed spaces
are exactly the invariants of $M_\mtC=w(\mathbf G_m)H^\circ_\mtC$.
This conclusion for all words follows from one group-generation event.
\end{proof}

The fixed-space conclusions require the group placements of
Theorem~\ref{mt:walk} and exact matrices. They do not give an algorithm
for constructing the groups or their embeddings from spectra.
The representatives are randomized separately within the connected
fibre groups. There is no assertion of a common Frobenius element
at different fibres or of algebraic cycles realizing the invariants.

\subsubsection{Shorter intervals and a power saving}

The one-draw argument needs control of an algebraic exceptional set.
This permits a stronger range with a separate analytic input.

\begin{prop}[A quantitative version of Theorem~\ref{mt:one}]\label{mt:rate}
Assume in addition the Riemann hypothesis for the Dedekind zeta
functions of the number fields in the proof below. This is the
trivial-representation case of \cite[Theorem 1.1]{OpenAIArtin}.
For fixed $0<\eta\le1/2$ and the selected fibres, the failure
probability in Theorem~\ref{mt:one} is $O(X^{-c})$ for some $c>0$,
both up to norm $X$ and in each interval $(X,X+Y]$ with
$X^{1/2+\eta}\le Y\le X$. This assertion requires no class law
for those intervals. The constants may depend on the fibres and
$\eta$.
\end{prop}

\begin{proof}
It suffices to bound the exceptional probability in Lemma~\ref{mt:max}
on each of the finitely many connected specializations. The remaining
randomization fails only on a Haar-null set. Retain one coefficient
prime $\ell$ and a stable lattice, so
$\Gamma\subseteq\mtGL_n(\mtZ_\ell)$. Choose the polynomial $f$
over $\mtQ_\ell$ from that proof, clearing determinants and scaling
to have integral coefficients. Write $\Gamma_m$ for the image
modulo $\ell^m$ and $B_m$ for the projection of the closed
conjugation-invariant bad set in $\Gamma$. Its full inverse image is
contained in $\{|f|_\ell\le\ell^{-m}\}$. We claim that
\[
                 |B_m|/|\Gamma_m|\ll \ell^{-a m}
                          \quad\text{for some }a>0.
\]

Here are details of the analytic estimate. At each zero the Taylor
series in an analytic chart has a nonzero homogeneous term of some
least degree $b\ge1$, since no open subset is contained in the zero
set. Choose a direction where this term is nonzero. After a linear
coordinate change, restriction to a small box and rescaling to a unit
box, expand in the chosen coordinate $t$. Uniformly over the other
coordinates, the coefficient of $t^b$ has a fixed positive absolute
value $A$ and all higher coefficients have smaller absolute value.
This follows by convergence and shrinking the box at the centre.
The divided difference at any $b+1$ distinct points of the unit ball
then has absolute value $A$. The lower powers vanish in this divided
difference, $t^b$ contributes one and higher monomials contribute
complete homogeneous symmetric polynomials of norm at most one.
If the values at all those points have norm at most $\ell^{-m}$,
the divided-difference formula rules out all pairwise distances
being greater than $(\ell^{-m}/A)^{1/b}$.
Thus at most $b$ balls of that radius cover each fibre of the
sublevel set. Fubini, bounded Haar densities in compact charts and
a finite cover of the zero set prove the claim.

The extension $E_m/E$ cut out by $\Gamma_m$ has degree at most
$\ell^{n^2m}$, with ramification in a fixed finite set by good
reduction. Its absolute log discriminant is
$O((1+m)\ell^{n^2m})$ by the local different bound
\cite[Proposition 2]{SerreChebotarev}.
Effective Chebotarev under the stated hypothesis
\cite[Theorem 4]{SerreChebotarev}, applied at the two endpoints
and with inverse classes if necessary, bounds the count of exceptional
places by
\[
   O\left(\ell^{-a m}\frac{Y}{\log X}
       +\sqrt X\,\ell^{n^2m}(1+m+\log X)\right).
\]
The total count is asymptotic to $Y/\log X$ by the same theorem
for the base field. The corresponding bounds up to $X$ use $Y=X$.
Taking $m=\lfloor\eta\log_\ell X/(2n^2)\rfloor$ gives the stated
power saving after division by the total count.
\end{proof}

\subsection{Two Galois conjugates of Frobenius}\label{mt:actual}

For algebraic monodromy there is a second way to sample. In this
section choose a single specialization preserving the full group.
It need not belong to the sequence of Corollary~\ref{mt:sampling}.
The advantage is that the conjugation can be made in the original
Galois group, once for all coefficient primes.

\begin{lem}\label{mt:twotori}
Let $T,T'$ be maximal tori of a connected reductive group $M$
over an algebraically closed field of characteristic zero. For $g$
in a nonempty Zariski open subset of $M$, the smallest closed
algebraic subgroup containing $T$ and $gT'g^{-1}$ is $M$.
This also holds for $g$ in each component of an algebraic group
with identity component $M$.
\end{lem}
\begin{proof}
After translating a component and replacing $T'$ by a conjugate,
it suffices to work on $M$. Choose a regular $X\in\operatorname{Lie}T'$.
For each root $\alpha$ relative to $T$, nonvanishing of the
$\alpha$-coordinate of $\operatorname{Ad}(g)X$ is open and attainable.
Indeed first carry $T'$ to $T$, then conjugate by a nonidentity
element of the $\alpha$-root subgroup. The new coordinate is a
nonzero multiple of the differential of $\alpha$ on the transported
regular element. The finitely many opens meet by irreducibility.
The Lie algebra of the generated closed group contains
$\operatorname{Lie}T$, is stable under $T$, and contains this vector.
Projection to each weight space thus gives every root line. Equality
of Lie algebras and connectedness give the assertion.
\end{proof}

Apply Proposition~\ref{mt:components} to the list enlarged by $\mtQ(-1)$.
Take a closed fibre over a number field $E$ as in that proposition.
Over a finite extension $E'/E$ killing the component action its
group at every $\ell$ is $M=G^\circ$, after base change.
For each good place $v$ of $E'$ choose a geometric Frobenius lift.
Map it into $\pi_1^{\mtEt}(S)$ along the closed fibre with the fixed
marking and choose a preimage $\sigma_v$ in
$\Gamma_K=\mtGal(\overline K/K)$ by generic surjectivity.
For number fields one can simply use the original variety and a
finite extension. Write $p_v$ for the residue characteristic and
$\rho_\ell$ for the original representation on $V_\ell$.
Fix the embedding, path and all lifts before choosing $\gamma$.
In positive transcendence degree these are lifts through the spread
of Frobenius elements of a closed specialization.

\begin{thm}[One conjugator for all primes]\label{mt:two}
There is a set $\mathcal V$ of good places of $E'$ of natural
density one such that for Haar-almost every $\gamma\in\Gamma_K$,
\[
 \overline{\big\langle \rho_\ell(\sigma_v^a),
       \rho_\ell(\gamma\sigma_u^b\gamma^{-1})\big\rangle}^{\,\mathrm{Zar}}
       =M_{\mtQ_\ell}
\]
simultaneously for all $v,u\in\mathcal V$ (allowing $u=v$),
$\ell\notin\{p_v,p_u\}$ and all nonzero integers $a,b$.
The complement of $\mathcal V$ has the power-saving bound of
Proposition~\ref{mt:rate}, assuming Dedekind zeta RH for $E'$ and
the tower of congruence fields at one fixed coefficient prime
over $E'$.
\end{thm}
\begin{proof}
Use the set from Lemma~\ref{mt:max}. At $v$ of norm $q$ the
multiplicative rank of the normalized eigenvalues is
$\operatorname{rank} H^\circ$. The raw eigenvalues include $q$
on $\mtQ(-1)$. Adjoining $\sqrt q$ to their multiplicative group
changes its index by at most two and gives precisely the group
generated by $\sqrt q$ and the normalized eigenvalues. The latter
all have complex modulus one. Hence the raw rank is
$1+\operatorname{rank}H^\circ=\operatorname{rank} M$.
Over $\overline{\mtQ}_\ell$ the semisimple part lies in a maximal
torus, and the rank computation makes its powers Zariski dense
there. Its commuting unipotent part centralizes this maximal torus,
so is trivial. Every nonzero power generates the same torus in
Zariski closure.

Fix $v,u,\ell$. Apply Lemma~\ref{mt:twotori} to the two tori just
obtained. In each component, the complement of the good open pulls
back to a Haar-null subset of the compact $\ell$-adic image.
Indeed the intersection of this image with $M$ is Zariski dense in
$M$ and each of its open subgroups is still dense by connectedness.
Thus on every component the analytic zero-set argument in
Lemma~\ref{mt:max} applies. Haar measure on $\Gamma_K$ pushes
forward to Haar measure on the image. Intersect the resulting
full-measure sets over the countably many triples. The quantitative
assertion uses the bound for failure in Lemma~\ref{mt:max}
proved in Proposition~\ref{mt:rate}.
\end{proof}

\begingroup\spaceskip=.31em plus .16em minus .15em\relax \begin{cor}\label{mt:two-tensors}
Fix $\gamma$ in the full-measure set of Theorem~\ref{mt:two}.
Write $\mtHdg(W)=\operatorname{Hom}_{\mathrm{HS}}(\mtQ(0),W)$,
using $W(j)$ for classes of type $(j,j)$.
Choose two places in $\mathcal V$ with distinct residue
characteristics. For every $\ell$ take either admissible place $v$
and the pair in Theorem~\ref{mt:two} with $u=v$. In every tensor
word $W$ in the given list, Tate lines and their duals, the common
fixed space of those two matrices acting on $W_\ell$ is
$\mtHdg(W_x)\otimes\mtQ_\ell$. This remains true on taking powers
to put the two elements in the Galois group of any given finite
extension of $K$. When $M$ is noncommutative, a single matrix
cannot generate $M$ in Zariski closure.
\end{cor}\endgroup
\begin{proof}
Stabilizers are closed, so the common fixed space is precisely
the $M$-invariant space by Theorem~\ref{mt:two}. Apply
Theorem~\ref{mt:main} and the definition of the Mumford--Tate
group. A finite-index subgroup contains a positive power of each
element, and the closure of a cyclic group is commutative.
\end{proof}

The finite quotient can be included as well. Choose generators of
$D$ and, for each, two good places of $E$ of different residue
characteristics with that Frobenius conjugacy class in $D$.
They exist by the full-image property at $2$ and Chebotarev.
Choose the lifts by conjugation so that their images are the
specified generators themselves. Lift to $\Gamma_K$ as before.
At each $\ell$, adjoining one admissible lift per generator to
the preceding pair gives Zariski closure $G_{\mtQ_\ell}$ by
Proposition~\ref{mt:components}. The resulting simultaneous fixed
spaces are the full arithmetic invariant spaces.

These statements use actual matrices, including their relative
positions. Characteristic polynomials alone do not specify those
positions. The theorem asserts existence with full Haar measure.
It supplies neither an algorithm for finding $\gamma$ nor a claim
of topological generation of the adelic image.

\begin{prop}[A classical version over number fields]\label{mt:raw}
Let $E$ be a number field and take a finite list of smooth
projective cohomologies with twists. Replace each joint
representation by its semisimplification. After one finite
extension $E'/E$ the assertion of Theorem~\ref{mt:two} about
Zariski generation in natural density holds with the respective
connected monodromy groups at all primes. It requires none of
\textup{(Spec)}, \textup{(D)} or \textup{(N)}. If the original
representations are semisimple, use those representations
themselves.
\end{prop}
\begin{proof}
We recall the connectedness argument for Frobenius tori
\cite[\S3]{Pink}. Choose $E'$ to kill the finite component
group at one prime $\ell_0$. Finite-index restriction preserves
semisimplicity, and the closure is now connected reductive at
$\ell_0$. Repeat the valuation argument of Lemma~\ref{mt:max}
on the raw eigenvalues. The valuations are bounded, allowing
the finitely many twists. If a monomial is a unit at all places
over the residue characteristic, it is a unit at every finite
place. Its archimedean absolute values are all equal by purity
of each coordinate, hence all one by the product formula.
This is the Kronecker step. Use a maximal torus of the connected
closure itself and omit the extra weight factor in the dimension
estimate. The same finite union of proper closed sets and the
finite-quotient Chebotarev argument give a density-one set where
the powers of the semisimple part generate a maximal torus at
$\ell_0$.

On this set the raw eigenvalue group is torsion-free. It is
the image of the character lattice of this torus by evaluation,
which is injective by density. The common characteristic
polynomial implies the same torsion-freeness at every admissible
prime. Hence at each such prime the semisimple part has connected
cyclic closure, by the character description of diagonalizable
groups. The unipotent part lies in the identity component by
exponentiating its logarithm. Thus the Frobenius image in each
component quotient is trivial on a set of density one.
Chebotarev forces connectedness at each prime.

Repeat the rank argument at a second prime and intersect its
density-one set with the first. Equality of the raw multiplicative
ranks gives equality of the two algebraic ranks. Therefore on
the original density-one set every admissible prime gives a
maximal torus. This uses no countable intersection of sets of
primes of density one. Apply Lemma~\ref{mt:twotori} and the
Haar argument of Theorem~\ref{mt:two}, which does allow a
countable intersection. The groups here are those of the
semisimplifications. There is no Hodge comparison in this
conclusion.
\end{proof}

A different simultaneity holds if the first element need not
be a Frobenius. Fix a finitely generated $K$. For almost every pair
$(\sigma,\gamma)\in\Gamma_K^2$, the elements $\sigma$ and
$\gamma\sigma\gamma^{-1}$ generate a Zariski dense subgroup in
\emph{every} joint realization as above over $K$ with connected
reductive arithmetic group, at every prime for which this condition
holds. Indeed at each prime almost every first element generates
a maximal torus in Zariski closure. Remove the complement of the regular
semisimple locus and the conjugacy saturations of the kernels
of all nontrivial characters of a fixed maximal torus. Each lies
in a proper closed subset by the same dimension argument, and
there are countably many. For each remaining first element,
almost every conjugator works by Lemma~\ref{mt:twotori}.
For measurability, density of the generated subgroup is the
condition that in each bounded degree the restrictions of regular
functions to group words have full evaluation rank, a countable
collection of open conditions. Apply Fubini, then use countability
of $K$ and of the isomorphism classes of finite lists of varieties
and degrees. This assertion requires connectedness for the
realization being tested.

\subsection{Two Galois conjugates with finite restrictions}\label{main:twoactual}

We use the conventions of \S\ref{main:overview} and the unnormalized
matrices of geometric Frobenius. Suppose the joint pure system consists of smooth projective
cohomologies with twists and $T$, and that its group $G$ is connected.
One can first make a fixed finite base change killing the components,
and use the result over that field. In the following assertion all
places and auxiliary fields refer to the chosen base. Fix at each good
place $v$ a lift $\sigma_v\in\Gamma_K$ of geometric Frobenius, before
choosing the conjugator. Write $\rho_\ell$ for the joint representation.

\begin{thm}[Simultaneous recovery with finite restrictions]\label{main:twogen}
There is a set $\mathcal V$ of good places with complement of size
$O(X^{1-c})$ up to norm $X$ for some $c>0$, such that for Haar-almost
every $\gamma\in\Gamma_K$,
\[
 \overline{\langle \rho_\ell(\sigma_v^a),
       \rho_\ell(\gamma\sigma_u^b\gamma^{-1})\rangle}^{\,\mathrm{Zar}}
                 =G_{\Q_\ell}
\]
simultaneously for all $v,u\in\mathcal V$, all $\ell\notin\{p_v,p_u\}$
and all nonzero integers $a,b$. One may take $u=v$.
For the exceptional counts $B_C$ defined using $v\notin\mathcal V$,
both uniform estimates of Theorem~\ref{main:exception} hold in the
respective ranges there, including the partition assertion.
\end{thm}

\begin{proof}
We give the finite exceptional set of equations in the Frobenius-torus
argument, cf.\ \cite[\S3]{Pink}. Over $\QQ$ choose a maximal
torus $P$ of $G$. Its weights $\chi_1,\dots,\chi_n$ on $V$ generate
the character lattice by faithfulness. Conjugate a semisimple
Frobenius to $t\in P$ and put $\lambda_j=\chi_j(t)$. These eigenvalues
lie in a splitting field of degree at most $n!$. The only finite
places where they can fail to be units lie above $p_v$, by
integrality of the untwisted eigenvalues and their complementary
Weil numbers. Form the matrix of valuations of the $\lambda_j$
at all places above $p_v$, normalized by giving $p_v$ value one.
There are only finitely many possible matrices. Their row counts
and denominators are bounded by $n!$, and their entries by purity,
integrality, the fixed twists and the bound $[K:\Q]$ for residue
degrees.

An integral vector in the kernel gives a monomial in the eigenvalues
which is a unit everywhere finite. All its archimedean absolute
values agree by purity, so are one by the product formula. It is
therefore a root of unity by Kronecker. Conversely every torsion
relation belongs to the kernel. For each matrix whose kernel contains
an integral vector $m$ with $\chi^m\ne1$, choose one such $m$.
If the powers of $t$ fail to be Zariski dense in $P$, a nontrivial
character is trivial on them. Hence some selected $\chi^m(t)$
is a root of unity of degree at most $n!$. These finitely many
equations give a proper closed subset of $P$. The closure of its
conjugacy saturation is proper in $G$, since every torus element
has centralizer dimension at least $\dim P$. The union with its
finitely many Galois conjugates is still proper by connectedness
and is defined over $\Q$. Exclude this union by
Theorem~\ref{main:exception}. This gives all the asserted counts.

At each remaining place, for every admissible prime the semisimple
part generates a maximal torus in Zariski closure. Its commuting
unipotent part centralizes that torus and is trivial. The conclusion
about the torus persists for every nonzero power.

By Lemma~\ref{mt:twotori}, for two such tori $P_1,P_2$ over
$\overline{\Q}_\ell$, the pair $P_1,gP_2g^{-1}$ generates $G$
algebraically for $g$ in a nonempty Zariski open set.

The complement pulls back to a Haar-null subset of the compact
$\ell$-adic image. Indeed expand a nonzero defining equation in a
basis of its coefficient span over $\Q_\ell$ and take a component
nonzero on $G$. No open coset lies in its zero set, by Zariski
density and connectedness. In analytic charts its zeros have measure
zero, by the one-variable analytic zero bound and induction using
Fubini. The map $\rho_\ell$ sends Haar probability on $\Gamma_K$
to Haar probability on its image. Thus the inverse image of the
exceptional set is null. Intersect the sets of full measure
over the countably many triples $(v,u,\ell)$. This proves the
simultaneous claim.
\end{proof}

Consequently one can take two places in $\mathcal V$ with distinct
residue characteristics. At every coefficient prime use either
admissible place and its own conjugate. In every tensor word,
including duals and twists, the joint fixed vectors are exactly
the rational Hodge vectors of type $(0,0)$ extended to $\Q_\ell$,
by (G1) and closedness of stabilizers. This gives a test from actual
matrices. Spectra alone do not specify their relative position.
The estimates for the $B_C$ bound exceptions in each range of
Theorem~\ref{main:exception}. They do not guarantee that each prescribed
class contains a place in a given interval.

\unitsection{cycles}{Finite tests for algebraic cycles on all powers}{Cycle tests on all powers}

\subsection{A finite test using supplied cycles}\label{mt:certificate}

We give an application of Theorem~\ref{mt:two} to the problem of
certifying algebraicity on \emph{all} powers of a fixed variety.
The earlier intersection test \cite{HenrikssonIntersection} uses a single, potentially
very large, power and a rank threshold. Here one may supply any finite set of correspondences. The matrices in the
final Lie algebra rank test have the size of the original total
cohomology. We use the tensor argument of \cite[\S6]{HenrikssonIntersection},
with an explicit adjoint condition on the supplied correspondences.
See also \cite{PinedaCycles} for finite lists of cycles.

Let $X/K$ be smooth, projective and geometrically connected of
dimension $d>0$, with $K,x$ as in Theorem~\ref{mt:main}. Use the
hypotheses of Proposition~\ref{mt:components}.
Write $V=\bigoplus_i H^i(X_x,\mtQ)$ and $b=\dim V$.
Choose an ample class $h$ over $K$. Its span supplies the Tate
line, so adjoining a separate copy of the line does not change
the groups or their faithful realization on $V$.
A seed $s:V^{\otimes i}\to V^{\otimes j}$ is the action of a
rational algebraic correspondence of codimension $di$ on
$X^{i+j}$ over $\overline K$. We allow $i=0$ or $j=0$.
Choose rational polarizations on the individual cohomology groups
and use the direct sum of their positive Hodge metrics on $V_\mtC$.

We require that a finite list $\mathcal S$ of seeds include the
cohomological degree projectors on $V$, and that the Hermitian adjoint
of each seed belong to the span of the seeds with the reverse source
and target. This last requirement can be imposed with rational
matrices. Each seed preserves total degree and Hodge type, hence
intertwines the Weil operators. In computing its adjoint the Weil
operators in the Hodge metrics therefore cancel, leaving the transpose
with respect to the tensor products of the rational polarization forms
(with the signs in the convention for the positive metrics).
Put $B=\operatorname{Stab}_{\mtGL(V)}(\mathcal S)$, fixing each
map as a tensor, and $M=\mtMT(V)$. Then $M\subseteq B$.

\subsubsection{Computing the lower bound}
Use a closed fibre and finite extension as in \S\ref{mt:actual}.
Take any good $v$ and any $\ell\ne p_v$. Let $A=\rho_\ell(\sigma_v)$
and $R=\rho_\ell(\gamma)$, $\gamma\in\Gamma_K$. Write $\lambda$
for the distinct eigenvalues of $A$ in a splitting number field $F$,
viewed in $\overline{\mtQ}_\ell$. Let $P_\lambda$ be the projector
onto the generalized $\lambda$-eigenspace. Use the matrices
\[
  D_{\mathfrak p}=\sum_\lambda
       \operatorname{ord}_{\mathfrak p}(\lambda)P_\lambda
          \qquad(\mathfrak p\mid p_v \text{ in } F).
\]
Their span is exactly the Lie algebra of the identity component
of the closure of the powers of $A^{\rm ss}$. Indeed a monomial
$\prod_\lambda\lambda^{m_\lambda}$ is torsion precisely when
all these valuations vanish. To see the reverse implication, it
is then a unit everywhere finite. At every complex embedding its
absolute value is the same power of $\sqrt{Nv}$ by purity, so is
one by the product formula. Apply Kronecker's theorem.
The characters trivial on the connected closure are exactly these
torsion relations. Their differentials cut out the stated row space,
in the coordinates which act by scalars on the generalized eigenspaces.

Let $\mathfrak l$ be the Lie algebra generated by all
$D_{\mathfrak p}$ and $R D_{\mathfrak p}R^{-1}$.
Jordan decomposition in algebraic groups and normality of $M$
in $G$ give
\begin{equation}\label{mt:liecheck}
   \mathfrak l\ \subseteq\ \operatorname{Lie}M\
           \subseteq\ \operatorname{Lie}B
          \qquad\text{over }\overline{\mtQ}_\ell .
\end{equation}
The same inclusions hold for any closed specialization in the
spread with the chosen paths. No test of density of that fibre,
nor of maximality of the torus, is needed for sufficiency.

\begin{thm}[Finite certificate for all powers]\label{mt:cert}
Fix any one coefficient prime $\ell$. The following are equivalent.
\begin{enumerate}
\item All rational Hodge classes on all powers of $X_x$ are algebraic.
\item There is a list $\mathcal S$ as above with $B$ geometrically
connected, and one choice of $v,\gamma$ such that
\[
           \dim\mathfrak l\ \ge\ \dim\operatorname{Lie}B .
\]
\item For every finite extension of $K$, on every power of $X$ and
in every codimension, the Tate cycle map is surjective at every
coefficient prime.
\end{enumerate}
In the second assertion one needs only finite $\ell$-adic precision
on the two matrices $A,R$, given their origin, the exact Frobenius
polynomial and the rational data of the cycle list.
\end{thm}

\begin{proof}
Suppose first that the second condition holds. By
\eqref{mt:liecheck} and connectedness, $M=B$.
We explain why every $M$-invariant map between tensor powers
is generated by the seeds under linear combinations, tensor products,
permutations and contractions. All groups and tensor spaces
in this argument are complexified.

Let $U$ be the full unitary group for the chosen metric, and
$C=U\cap B$. For an invariant tensor $w$ in a mixed word $W$,
the function $uC\mapsto u w$ is continuous. The coordinate
functions of $u s$ for $s\in\mathcal S$ separate these cosets.
Together with their conjugates and the constants they approximate
the function coordinate by coordinate by Stone--Weierstrass.
A conjugate coordinate can be written as a linear coordinate of
a translated adjoint, hence uses the same seeds. Average each
approximant $P$ by
\[
           P(u)\longmapsto\int_U z^{-1}P(zu)\,dz .
\]
This preserves the error bound in a unitary norm. Each monomial
is a linear map on a tensor product of translated seeds, and the
averaging replaces that linear map by a $U$-intertwiner.

By Zariski density of $U$ in $\mtGL(V_\mtC)$ and the first fundamental
theorem for the general linear group, the intertwiners are linear
combinations of permutations, evaluations and coevaluations.
Evaluate at $u=1$ and use closedness of the span of these diagrams
in the finite-dimensional target.

For maps between tensor powers these diagrams are algebraic
correspondences. Composition and partial traces use the diagonal,
cup product and pushforward. Write $P$ for the odd projector. Precompose the
geometric flip by $1-2P\otimes P$ for the ordinary flip, and
insert $1-2P$ on each traced leg to convert the graded trace
to the ordinary trace. Equivalently dual wires use $V^*=V(d)$ by
Poincar\'e duality, with the twists cancelling upon contraction.
For a rational Hodge class of codimension $j$ on $X^a$, use the
map from $V^{\otimes j}$ to $V^{\otimes a}$ factoring through
the line generated by $h^{\otimes j}$ and sending this generator
to the class. The projection is given by the complementary powers
of $h$ divided by the appropriate intersection number. This map
is $M$-invariant. Evaluate its expression in the diagrams on
$h^{\otimes j}$ and descend the span from $\mtC$ to $\mtQ$ by
linear algebra. This proves the first assertion.

Conversely, the pointwise stabilizer of all the $M$-invariants
in mixed words is $M$ by reductivity and tensor reconstruction.
They amount to maps of Hodge structures between tensor powers
of $V$. Such a map $V^{\otimes i}\to V^{\otimes j}$ corresponds by duality
to a Hodge class of codimension $di$ on $X^{i+j}$.
By the first assertion these classes are algebraic. They can be
represented over $\overline K$, by spreading the cycles in a
connected family over $\overline K$ and specializing to a closed
point. The classes in the constant cohomology are unchanged.
Noetherianity gives a finite defining list. Include the degree
projectors and the adjoints, which are rational Hodge maps by
the polarization calculation and therefore also algebraic.

Now $B=M$ is connected. Choose $v$ as in Theorem~\ref{mt:two}
and $\gamma$ in the good open of Lemma~\ref{mt:twotori} for
the chosen prime. The Lie generation follows from the proof
of that lemma itself. A Lie subalgebra containing the toral
part is stable under brackets with it and hence splits into
its weight spaces. Thus $\mathfrak l=\operatorname{Lie}M$.

The equivalence with the third assertion follows from
Theorem~\ref{mt:main}. Over the field killing the components,
the rational Hodge subspace extended to $\mtQ_\ell$ is exactly
the invariant subspace. Surjectivity there implies the first
assertion by descent of rational spans. Conversely, if Hodge
classes are algebraic, this whole subspace is spanned by classes
of cycles over finite extensions. To obtain the invariants over any
given finite extension, average over a further finite Galois
extension defining a spanning list of cycles and killing the
components. Averaging the cycles is rational pushforward divided
by the extension degree.

Finally compute $\operatorname{Lie}B$ over $\mtQ$ by linearizing
the seed equations. The projectors $P_\lambda$ are polynomials
in $A$ by the Chinese remainder theorem on the distinct primary
factors of the characteristic polynomial, using their full
multiplicities. Thus all the matrices in the Lie calculation
are computable to any prescribed precision from sufficiently
precise $A,R$, allowing for the fixed denominators. Adjoin brackets
until the span stops increasing, after at most $b^2$ strict increases.
For the lower bound it suffices to exhibit one nonzero minor of size
$\dim\operatorname{Lie}B$ among the vectorized Lie words.
Nonvanishing of that minor is detected at finite precision.
No decision of $\ell$-adic equality to zero is required.
\end{proof}

This test is conditional on the specified algebraic and arithmetic
data, including the origin of the finite matrices. It does not
produce cycles or promise a running time. In particular a failed
list, a special fibre with small group, or an insufficient modulus
gives no negative conclusion.

\begin{cor}[A single-prime implication without comparison conjectures]\label{mt:certweak}
Suppose the second condition holds at $\ell$, with the fibre taken
from any smooth projective spread, and with the matrices in the
specified arithmetic realizations. Even without \textup{(Spec)},
\textup{(D)} or \textup{(N)}, the Tate assertion in the third
condition holds at this $\ell$ over every finite extension of $K$.
\end{cor}
\begin{proof}
Replace $M$ in \eqref{mt:liecheck} by the connected arithmetic
monodromy group at $\ell$. The left inclusion uses only Jordan
decomposition and the generic surjection. The right inclusion
holds because each seed is defined over a finite extension and
acts as a Galois-equivariant correspondence there. Thus the
connected arithmetic group is $B_{\mtQ_\ell}$. The diagram
argument works for every $B$-invariant map, using only the listed
adjoints, the degree projectors and the equality of $B$ with the
stabilizer. Formation of invariants commutes with field extension.
The line spanned by $h$ is stable under $B$, and its projection
by the complementary powers is equivariant, as these facts hold
for the arithmetic group at $\ell$. Use that line for the twists
and apply the same averaging of cycles.
\end{proof}

\subsubsection{Two curves tested at three and five}\label{mt:curvepair}
For a concrete instance consider
\[
  E_1:\ y^2+xy=x^3+x-26,\qquad
  E_2:\ y^2=x^3+x^2+x+2
\]
over $\mtQ$. The discriminants are $-293941$ and $-16\cdot83$.
At $3$ the traces are $-2,1$ respectively and at $5$ both are
$-2$. We describe an explicit test in which relative eigenbases
need not be supplied. On $H^1(E_1)\oplus H^1(E_2)$ the group to
test is
\[
       B=\{(g_1,g_2)\in\mtGL_2^2:\det g_1=\det g_2\}.
\]
It is connected of dimension seven, by taking the determinant
with kernel $\mathrm{SL}_2^2$ and using the common diagonal
section $t\mapsto(\operatorname{diag}(t,1),\operatorname{diag}(t,1))$.

This is exactly the stabilizer on the total cohomology of
$X=E_1\times E_2$ obtained as follows. Include the degree and
factor projectors, the unit, cup product and an identification
of the two top lines respecting their normalized fundamental
classes. These are algebraic by the usual degree projectors
from the origin on a curve, products, diagonals and the two
rational points. The cohomology algebra is exterior on $H^1$,
so there is no further freedom. For the adjoints use the usual
alternating polarizations on $H^1$ and the induced exterior and
product metrics. Exterior multiplication has adjoint the signed
sum of all splittings, realized by pullbacks under
the group law on the curves, or directly by the shuffle maps
on the degree-one tensors. Indeed pullback under addition sends
each degree-one class to the sum of its two copies. Its components
are precisely those signed sums. The unit, projectors and
identification have algebraic adjoints as well. These adjoints
are $B$-equivariant, so adjoining them does not shrink $B$.

Take $A$ at $3$, $R$ at $5$ and $\ell=13$. The two quadratic
fields of the eigenvalues at $3$ are
$\mtQ(\sqrt{-2})$ and $\mtQ(\sqrt{-11})$. They are distinct
and $3$ splits in both. Each pair of roots has product $3$
and sum a $3$-adic unit. Thus at primes above $3$ its two
valuations are $0,1$. In the compositum all four choices occur.
Consequently the $D_{\mathfrak p}$ span the common scalar line
and the two independent traceless diagonal lines in the respective
eigenbases. On each block of trace $t$ the latter is generated by
$X_t=2A_t-tI$.

Use the common integral lattices in \'etale cohomology on each
factor. Modulo $13$ the two polynomials at $3$ are irreducible. At $5$
the common polynomial has distinct roots $2,9$ modulo $13$.
The second operator
cannot carry an eigenline of the first to either eigenline of the first. Indeed, fixing
one would fix both by field conjugation and force the split
operator to be scalar, whereas interchanging the lines would
give trace zero. Thus in an eigenbasis of $X_t$, its conjugate
has two nonzero off-diagonal entries. The two traceless matrices
and their bracket span $\mathfrak{sl}_2$ even after reduction.
Explicitly one may use
\[
  A_t=\begin{pmatrix}0&-3\\1&t\end{pmatrix},\qquad
  Y=R_t X_t\operatorname{adj}(R_t).
\]
For each $t=-2,1$ there are $182$ possible $R_t$ of trace $-2$
and determinant $5$ in $\mtGL_2(\mathbf F_{13})$. For every one,
the determinant formed by entries $(11,12,21)$ of
$X_t,Y,[X_t,Y]$ is nonzero. This also gives a small exhaustive
check. Restricting to degree one already gives $1+3+3=7$
independent directions, as required.

The small calculation can also be done without enumeration.
Write $\delta=-\det X_t$, $u=\operatorname{tr}(X_t R_t)$,
$e=\operatorname{tr}R_t$ and $f=\det R_t$. Direct multiplication gives
\[
   \det[X_t,Y]=
   \big(u^2-\delta(e^2-4f)\big)\big(\delta e^2-u^2\big).
\]
Here $\delta$ is $5$ or $2$ modulo $13$. The residues
$\delta(e^2-4f)$ and $\delta e^2$ belong to $\{7,8,11\}$,
all nonsquares modulo $13$. The displayed determinant is
the negative of the three-coordinate determinant above, so
nonvanishing lifts to the coefficient field.

In particular the test for the geometric Tate classes at $13$
on all powers succeeds with no input from a comparison conjecture.
Here the Hodge classes and the Tate classes on products of elliptic
curves are classical cases. The point of the example is the
small arithmetic witness, including the independence of the two
traceless directions from different factors.

\subsection{An arithmetic criterion in every characteristic}\label{mt:allchar}

For the closed-orbit description of invariant tensors see
Meir \cite{Meir} and Pineda Montoya \cite[Proposition~3.2 and
\S\S4--5]{PinedaCycles}. For finite cycle tests and slope arguments
see also \cite{PinedaConiveau,HenrikssonIntersection}. Our variation uses the explicit
Lie algebra lower bound obtained from one actual Frobenius and one
Galois conjugator. We include the invariant-theoretic details
to specify what is required of the cycle list.

There is an alternative to the adjoint condition that does not
use Betti cohomology. It gives a converse at a single prime and
allows positive characteristic. All algebraic groups, orbits and
tensor spans in the proof may be taken over $\overline{\mtQ}_\ell$.
When the data are given over $\mtQ_\ell$, ranks and equalities
of spans descend by extension of scalars.

Let $k$ be finitely generated over its prime field, let $X/k$ be
smooth projective and geometrically connected of dimension $d>0$,
and fix $\ell$ invertible in $k$. Set $V=\bigoplus_i
H^i_{\mtEt}(X_{\bar k},\mtQ_\ell)$, $b=\dim V$, and let $J$
be the arithmetic Zariski closure. Put $D=\mtGL(V)$.
As before, choose an ample class over the ground field.
Seeds are now maps $V^{\otimes i}\to V^{\otimes j}$ given by
$\mtQ_\ell$-linear combinations of algebraic correspondences of
codimension $di$ over $\bar k$. Require the list to include the
cohomological degree projectors.

Take a normal integral base of finite type over $\mtZ$ with
function field $k$, shrinking so the family is smooth projective
with geometrically connected fibres and $\ell$ is invertible. For a finite separable extension we
may shrink again and take the corresponding connected finite
\'etale cover. Use a geometric Frobenius $A$ of one closed point
of such a base, transported along a path. It lies in the actual
arithmetic image by the generic surjection. Take $R$ in the same
original arithmetic image and construct $\mathfrak l$ just as in
\S\ref{mt:certificate}, using the Frobenius polynomial of that
closed point. The determinant and Lie computations use one
coefficient prime throughout.

\begin{thm}[Closed orbit test]\label{mt:arithmetic}
The following are equivalent, without any of the comparison
assumptions of Theorem~\ref{mt:main}.
\begin{enumerate}
\item $V$ is semisimple, and at this $\ell$ the Tate cycle maps
are surjective on all powers of $X$ in all codimensions over all
finite extensions of $k$.
\item There is a finite seed list $s$ whose $D$-orbit in the
direct sum of the corresponding Hom spaces is Zariski closed,
whose pointwise stabilizer $B$ is geometrically connected, and
for which some $A,R$ as above give
$\dim\mathfrak l\ge\dim\operatorname{Lie}B$.
\end{enumerate}
When the test succeeds, one finite extension defining the cycles
in the list suffices for a spanning family of the geometric Tate
classes on all powers at once.
\end{thm}

\begin{proof}
Suppose the second condition holds. Every seed is fixed by
$J^\circ$ as it is defined over a finite extension. The connected
torus of the semisimple part of $A$ lies in $J^\circ$ by Jordan
decomposition, and $R$ normalizes $J^\circ$. Thus
\[
             \mathfrak l\subseteq\operatorname{Lie}J^\circ
                       \subseteq\operatorname{Lie} B.
\]
Equality of dimensions and connectedness give $J^\circ=B$.
The closed orbit $D/B$ is affine, so $B$ is reductive by
Matsushima's criterion \cite{Richardson}. The representation of
$J$ is semisimple, by complete reducibility on $B$ and averaging
a projection over the finite quotient.

Let $w$ be any $B$-invariant mixed tensor on $V$. The map
$g s\mapsto g w$ is regular on the orbit $D/B$. Since the orbit
is closed in an affine space, its coordinates extend to polynomial
functions on that space. The extension can be made $D$-equivariant.
Indeed the polynomials of degree at most the maximum degree used
form a finite-dimensional representation, and restriction to the
orbit is equivariant. Exactness of invariants for the reductive
group $D$ gives an invariant lift of the vector-valued map.

Polarize the polynomial in characteristic zero and evaluate at
$s$. The first fundamental theorem for $\mtGL$ makes $w$ a
linear combination of tensor diagrams in the seeds. For maps
between tensor powers these diagrams are algebraic by the degree
projectors and the trace correction in \S\ref{mt:certificate}.
Using the ample line again gives every $J^\circ$-invariant twisted
class. The constructions take place over one finite extension
defining the list. That extension has image in $B$ and closure
containing $J^\circ$, so its closure is exactly $B$. Averaging
as above gives the assertion over each finite extension. Purely
inseparable extensions cause no issue, since pullback and
pushforward along a finite purely inseparable base change are
inverse after dividing by the degree on one side with rational
coefficients.

Conversely, assume the first condition. Then $J^\circ$ is
reductive. Every $J^\circ$-invariant map between tensor powers
preserves total degree. Indeed some positive power of a good
Frobenius belongs to $J^\circ$, and its spectra in distinct
degrees have distinct complex absolute values by purity.
Poincar\'e duality identifies these maps with invariant classes
in degree $2di$ with twist $di$ on $X^{i+j}$, for source length
$i$ and target length $j$. Over a finite extension killing
components the closure is $J^\circ$. Thus the invariant maps
are spanned by algebraic correspondences by hypothesis, including
the degree projectors.

We show why a list with closed orbit exists. By Matsushima's
criterion $D/J^\circ$ is affine. Choose finitely many generators
of its coordinate algebra
$\mathcal O(D)^{J^\circ}$ for right translation.
Each generator is a sum of matrix coefficients of mixed tensor
words, since regular functions on $D$ are generated by entries
and the inverse determinant, and the latter is a coefficient of
a tensor power of $V^*$. Applying the Reynolds projection on
the right makes each input vector $J^\circ$-invariant without
changing the sum. This is projection in finite-dimensional
subrepresentations, so it commutes with the maps to functions.

Each such input is a linear combination of seeds after
scalar extension. Take the union of the seeds so used and add
the degree projectors. For this tuple $s$, the morphism
$D/J^\circ\to\bigoplus\operatorname{Hom}$ given by $g\mapsto g s$
is surjective on coordinate rings by construction. Thus it is a
closed immersion, giving both the required closed orbit and
$B=J^\circ$.

It remains to witness the rank. Work on a cover killing components.
For the closed points $v$, the arrays of coefficients
$\bigl(\operatorname{ord}_{\mathfrak p}(\lambda)/
\operatorname{ord}_{\mathfrak p}(Nv)\bigr)_{\mathfrak p,\lambda}$
in the normalized valuation rows of \S\ref{mt:certificate} have only
finitely many possibilities up to ordering. The projectors $P_\lambda$
can vary with $v$. Indeed the splitting field has degree at
most $b!$ and the normalized entries are Newton slopes in
$[0,2d]$ with denominators at most $b$. By \cite[Theorem~1]{KatzMessing} the characteristic polynomials
agree with the crystalline ones. At a residue field of size $p^f$,
let $\phi$ denote semilinear crystalline Frobenius over the
unramified degree-$f$ extension of $\mtQ_p$. The sum of generalized
eigenspaces of $\phi^f$ with valuation $fs$, normalized by
$v(p)=1$, descends to that field and is stable under $\phi$
because the valuation is invariant under field automorphisms.
If the dimension is $m$ and $\phi=C\sigma$ there, taking the
determinant of the $f$-fold product gives $mfs=fv(\det C)$.
Thus $ms$ is integral. The interval bound follows by integrality
of $\lambda$ and $p^{fi}/\lambda$ in degree $i$.
It applies to each closed fibre, even when the residue degrees
are unbounded. The Kronecker step is unchanged. Hence the
finite exceptional-set argument of Lemma~\ref{mt:max}, in
its raw form as in Proposition~\ref{mt:raw}, gives a proper
conjugation-invariant closed subset of $J^\circ$ containing
all failures of full rank.

For a base of positive dimension the union of closed-point
Frobenius conjugacy classes is dense in the arithmetic fundamental
group by Chebotarev \cite[Ch.~9]{SerreLectures}. Choose $A$ outside the
exceptional set and then $R$ by Lemma~\ref{mt:twotori} and
Zariski density. The Lie generation in that lemma proves the rank
condition. For a finite ground field the base is a point. The
powers of its single Frobenius are dense in the Galois group.
After killing components the closure is a connected commutative
reductive group, hence a torus, and those powers already generate
it in Zariski closure.
\end{proof}

The test is finite in the sense of algebraic data and conditions,
with no asserted uniform bound on the lengths of the seeds.
Here the orbit and component conditions use exact algebraic
equations. The finite-precision observation of
Theorem~\ref{mt:cert} concerns the lower rank witness from $A,R$.
It does not furnish exact cycle-class matrices. In particular
the criterion supplies no general existence proof for the cycles.

One more consequence at a successful prime is equality of numerical
and homological equivalence with coefficients extended to $\mtQ_\ell$
on every power over every finite extension. Indeed each associated
arithmetic closure has reductive identity component, so the perfect
Poincar\'e pairing restricts to a perfect pairing on invariants in
complementary twisted degrees. The Tate assertion just proved
represents those spaces by cycles. This also gives the numerical
pole formula over finite fields by purity and semisimplicity.

\subsection{Three geometric examples}\label{mt:examples}

These examples use classical results about elliptic curves and finite
covers. They illustrate the length of a dominant product, the contraction
per block after independent conjugation and the number of draws
needed to recover a fixed subspace.

\subsubsection{Three CM specializations}
Take $k=\mtQ(i)$ and the Legendre family
\[
      E_t:\quad y^2=x(x-1)(x-t),\qquad t\ne0,1.
\]
Use $H^1$ with its determinant Tate line, suppressing the determinant
coordinate. The connected arithmetic group over $k(t)$ is
$\mtGL_2$ at every prime. Indeed at $t=3$ the $j$-invariant is
$21952/9$, so the elliptic curve has no complex multiplication
by integrality of singular moduli. Serre's open-image theorem
\cite{SerreOpen} and the specialization inclusion give the assertion.
The normalized group is $\mathrm{SL}_2$ with compact form
$\mathrm{SU}(2)$.

Fix any transcendental parameter $t_0\in\mtC$. There are algebraic
parameters $t_j\to t_0$ whose fibres all have complex multiplication
by orders in $k$. Indeed approximate a period ratio at $t_0$ by
$a+bi$ with $a,b\in\mtQ$ and $b>0$. The associated lattices are
commensurable with $\mtZ[i]$, so the corresponding $j$-invariants
are algebraic. The rational function
\[
              j(t)=256\,\frac{(1-t+t^2)^3}{t^2(1-t)^2}
\]
is \'etale at $t_0$. Taking the local inverse through $t_0$ yields the desired algebraic parameters.
All geometric endomorphisms are defined over $k(t_j)$, since their
faithful action on the tangent line has scalars in $k$.
Classical complex multiplication theory \cite{Silverman} gives a torus
with normalized compact group a circle at each such specialization.

A product of two one-dimensional algebraic tori cannot be dominant in
$\mathrm{SL}_2$. Three suffice after the compact identifications of
\S\ref{mt:compact}. In fact choose the three circles in $\mathrm{SU}(2)$
whose tangent lines are spanned respectively by
\[
     \begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad
     \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
     \begin{pmatrix}0&i\\i&0\end{pmatrix}.
\]
All maximal tori are conjugate and these three tangent vectors form
a real basis. Multiplication is already a submersion at the identity.
Thus the dimension bound for a single dominant product in the
connected normalized group can be attained. This dimension argument
does not bound from below the number of different circles needed
when repetitions are allowed.

\subsubsection{A sharp contraction bound from permutation cohomology}
Let $r\ge2$ and let $S$ over $k=\mtQ(i)$ parametrize monic polynomials
of degree $r+1$ with nonzero discriminant. Take $H^0$ of the finite
\'etale scheme of roots together with the Tate line. At a generic point
the normalized group is $\mathfrak S_{r+1}$. Indeed the field of
symmetric functions in independent roots is the coefficient field.
Over the finite splitting extension the Tate character still has
infinite image, so its Zariski closure is the entire scalar torus.
This also explains the normalization at every specialization.

Choose a generic complex polynomial and mark its roots in disjoint
small disks. For any adjacent pair of labels, approximate the two
chosen roots by $a+b\sqrt2$ and $a-b\sqrt2$ with $a,b\in k$,
$b\ne0$. This is possible by density of $k$ in $\mtC$, approximating
the half-sum and the difference divided by $2\sqrt2$ separately.
Approximate the remaining roots by elements of $k$.
The resulting polynomial has coefficients in $k$ and its arithmetic
permutation group is exactly the transposition subgroup for the
selected pair. Cycling through adjacent pairs with errors tending
to zero gives a convergent sequence of algebraic specializations.
Every tail allows selection of each of the $r$ adjacent pairs once.

On the standard irreducible representation of $\mathfrak S_{r+1}$
of dimension $r$, each chosen subgroup fixes a hyperplane. Therefore
the multiplier in Proposition~\ref{mt:character} equals
$(1-1/r)^r$. This attains the bound for $r$ factors and tends to
$e^{-1}$. In particular no smaller absolute constant can replace
$e^{-1}$ uniformly in the number of factors, even for these geometric
systems. If the sequence uses just one pair of labels, it also realizes
the obstruction from a proper component subgroup in
Theorem~\ref{mt:walk}.

\subsubsection{The cost of recovering a fixed space}
Let $E/\mtQ$ be generated by square roots of $m$ distinct rational
primes, with group $J\simeq(\mtZ/2)^m$. The normalized group on
$H^0(\mtSpec E)$ with the Tate line adjoined is $J$.
Take one factor $L_1=J$ and the regular representation $W$,
of dimension $2^m$. Each nontrivial character survives $k$
independent Haar draws with probability $2^{-k}$. Thus the expected
excess is exactly $(2^m-1)2^{-k}$, giving equality in
Proposition~\ref{mt:kernels}. Fewer than $m=\log_2\dim W$ draws
cannot recover the fixed subspace because they cannot generate $J$.
This also gives a constant family over an affine line.

One can read the exact recovery probability from the same example. Write $W^{(k)}$ for the common fixed space of the draws. Then
\[
 \Pr\{W^{(k)}=W^J\}=
 \begin{cases}
 0,& k<m,\\[2pt]
 \displaystyle\prod_{i=0}^{m-1}(1-2^{i-k}),& k\ge m .
 \end{cases}
\]
Indeed a proper subgroup fixes the sums over its distinct orbits on the regular basis. Equality thus requires the $m$-by-$k$ matrix of draws over $\mathbf F_2$ to have rank $m$. After $i$ independent rows the next row must avoid the $2^i$ vectors of their span. This proves the formula. With $k=m+c$ for a fixed integer $c\ge0$, the probability tends to $\prod_{j>c}(1-2^{-j})$, strictly between zero and one. For each fixed field and sample size the same formula gives the limiting proportion for ordered tuples of distinct unramified primes up to $X$, by Chebotarev and the negligible proportion of repeated primes. This passage to primes is made before varying the field.

\unitsection{finite}{Frobenius slopes and cycle tests over finite fields}{Frobenius over finite fields}

\begingroup
\def\tightlist{\setlength{\itemsep}{2pt}\setlength{\parskip}{1pt}}
\def\proofpart#1{\par\needspace{3\baselineskip}\medskip\noindent\textit{#1.}\enspace}

\subsubsection*{Statements and assumptions}
\noindent Let \(X/\mathbf F_q\) be smooth and projective. We write \(H^j(X)\) for geometric étale
cohomology with coefficients in \(\mathbf Q_\ell\), \(\ell\nmid q\), unless another realization is
specified. We use geometric Frobenius. The pole formula asks for
\[
 -\operatorname{ord}_{t=q^{-r}} Z(X,t)
     =\dim_{\mathbf Q}\bigl(\mathrm{CH}^r(X)_{\mathbf Q}/\!\sim_{\mathrm{num}}\bigr).
\]
The cycles on the right are defined over the ground field. Purity identifies the left side with the
algebraic multiplicity of \(q^r\) in degree \(2r\) \cite{DeligneWeilII}. The distinction between algebraic
multiplicity and eigenspace dimension is essential.

The proofs use the stated divisor theorem \cite{OpenAIDivisors} and the finite-field abelian Tate theorem
\cite[Corollary 8.3]{OpenAICM} where indicated. We take these as inputs. The rational intersection bounds
for detecting nonsemisimplicity in \S\S\ref{slopes:sec2.4}--\ref{slopes:sec2.6} and the linear algebra of \S\ref{slopes:sec3.2} require neither
input. Related conditional tests in \cite{HenrikssonSparse,HenrikssonOdd,PoleOrders,HenrikssonIntersection,ThreeRanks} motivate
the numerical comparisons.

\subsubsection*{Scope}
\noindent The slope hypotheses give special cases of Frobenius semisimplicity, the pole
formula, and Tate surjectivity over finite fields. The tests for general
varieties still require lower bounds for algebraic correspondences. For weight--monodromy,
nondegeneracy on specified subspaces remains to be proved. The four general questions remain open in
this analysis.

\subsection{Small slopes in degree two}\label{slopes:slopes}

Write \(q=p^a\). Normalize \(v_p(p)=1\) at one fixed place above \(p\) in a splitting field. We use
geometric Frobenius and call \(s(\lambda)=v_p(\lambda)/a\) the slope of an eigenvalue on untwisted
cohomology. Eigenvalues are counted with algebraic multiplicity. The proof of Theorem~\ref{slopes:theory1.1} uses the
divisor theorem \cite{OpenAIDivisors} and the classical crystalline comparison of Frobenius polynomials
\cite{KatzMessing}.

\subsubsection{Small Frobenius rank on degree-two de Rham cohomology}\label{slopes:sec1.1}

For a smooth projective geometrically connected variety \(X/\mathbf F_q\) write \[
 h=\#\{\lambda\text{ on } H^2(X): s(\lambda)<1\},\qquad
 e=\operatorname{rank}(F_p^*:H^2_{\mathrm{dR}}(X)\to H^2_{\mathrm{dR}}(X)).
\] The second map is the semilinear pullback by absolute Frobenius. In particular \(e\le h^2(X,\mathcal O_X)\).

\begin{thm}\label{slopes:theory1.1}
If \(e\le1\), the following statements hold.

\begin{itemize}
\tightlist
\item
  For \(h=0\) the whole degree-two cohomology is spanned by geometric divisor classes, for each \(\ell\ne p\).
\item
  For \(h>0\) the eigenvalues other than roots of unity on \(H^2(X)(1)\) form a single rational Galois
orbit with some common multiplicity \(m\) dividing \(\gcd(a,h)\). All slopes below one on \(H^2(X)\)
equal \(1-1/h\).
\item
  In particular, if \(h=0\) or \(\gcd(a,h)=1\), Frobenius acts semisimply on \(H^2(X)\) at every
\(\ell\ne p\). This includes every such \(X\) over a prime field. For a surface it gives
semisimplicity in every cohomological degree.
\end{itemize}
\end{thm}

Over a prime field this applies to smooth projective surfaces of geometric genus at most one, by Serre
duality. For a nonprime field the factor \(a\) in the bound on \(m\) must be retained in this
argument.

\proofpart{Proof}Let \(W=W(\mathbf F_q)\) and let \(M=H^2_{\mathrm{crys}}(X/W)\) modulo torsion. This
is free over \(W\), with integral semilinear Frobenius \(\varphi\). The linear map \(\varphi^a\) has
the same characteristic polynomial as degree-two étale Frobenius by Katz--Messing. The rank of
\(\varphi\) on \(M/pM\) is at most \(e\). Indeed the reduction of the full crystalline group modulo
\(p\) injects into degree-two de Rham cohomology by derived base change and the universal coefficient
sequence \cite{BerthelotOgus}. This injection respects Frobenius. The torsion-free reduction \(M/pM\) is a
quotient of that reduction. On the de Rham complex, absolute Frobenius kills positive-degree forms, so
the induced map factors through \(H^2(X,\mathcal O_X)\). This proves both asserted rank bounds without
any torsion-freeness or Hodge-to-de Rham degeneration hypothesis.

For \(u\ge e\), the exterior power \(\bigwedge^u\varphi\) maps the integral lattice into \(p^{u-e}\)
times that lattice, by the elementary divisors of the linearization. Iterating \(a\) times, the sum of
the \(u\) smallest slopes is at least \(u-e\). All slopes are nonnegative by integrality. Taking
\(u=h\) when \(h\ge e\) and using nonnegativity otherwise yields \begin{equation}\label{slopes:eq1.1}
                \sum_{s(\lambda)<1}(1-s(\lambda))\le e.
\end{equation}

There is an integrality refinement. For any one rational Galois orbit of eigenvalues and any one slope
\(s\) within it, let \(l\) be its number of occurrences at that slope, with multiplicity. Then \(ls\)
is integral. The product of the distinct factors \(T-\lambda\) in that orbit with the chosen slope
belongs to \(\mathbf Q_p[T]\), by local Galois invariance. The corresponding primary space for
\(\varphi^a\) on \(M[1/p]\) is stable under \(\varphi\), since these polynomial coefficients are fixed
by the Witt Frobenius. On its determinant the semilinear map has some multiplier \(c\in
W[1/p]^\times\). The determinant of \(\varphi^a\) has valuation \(a v_p(c)\), with \(v_p(c)\) integral
because \(W[1/p]\) is unramified. Comparing with the eigenvalues gives \(ls=v_p(c)\).

Every orbit on \(H^2(X)\) with \(\lambda/q\) not a root of unity contributes a slope below one.
Otherwise every conjugate of \(\lambda/q\) is integral above \(p\), and integrality away from \(p\)
follows from the Weil polynomial. All complex absolute values are one. Kronecker's theorem then makes
\(\lambda/q\) a root of unity. Conversely the root-of-unity orbits have only slope one.

By integrality each contributing orbit and slope gives a positive integer \(l(1-s)\) in \eqref{slopes:eq1.1}. When
\(e\le1\) and \(h>0\) there is exactly one such pair, with \(l=h\) and \(s=1-1/h\). All eigenvalues in
the orbit have the same multiplicity \(m\) by rationality. Thus \(m\mid h\). On the subset of distinct
roots of the low slope the sum of their valuations is integral, since their product belongs to
\(\mathbf Q_p^\times\). This sum is \[
               \frac{h}{m}a(1-1/h)=\frac{a(h-1)}m.
\] It follows that \(m\mid a\) as well. If \(\gcd(a,h)=1\), all the eigenvalues other than roots of
unity after twisting are simple.

The normalized roots of unity are already semisimple. Pass to a finite extension making their powers
one and defining the geometric divisor classes. On \(H^2(1)\) the divisor image is nondegenerate for
the ample intersection form by the divisor Hodge index theorem (use the trace in dimension one). Its
orthogonal complement is stable. A nonzero generalized \(1\)-space there would contain a fixed vector,
contrary to the divisor theorem \cite{OpenAIDivisors}. This proves the claims on degree two. For a surface the
other degrees are semisimple by the degree-zero and top traces, the Picard variety in degree one, and
duality.

\subsubsection{Tate classes on surface powers}\label{slopes:sec1.2}

\begin{thm}\label{slopes:theory1.2}
Let \(S/\mathbf F_q\) be a smooth projective geometrically connected surface.
Suppose that on \(H^2(S)\) there is at most one occurrence of slope below one. Suppose also that on
\(H^1(S)\) every eigenvalue divided by \(q^{1/2}\) is a root of unity. This includes \(H^1(S)=0\).
Under the stated Tate theorems \cite{OpenAIDivisors,OpenAICM}, the following hold on every power of \(S\), over every
finite extension of the base.

\begin{itemize}
\tightlist
\item
  Frobenius is semisimple in every degree at every invertible prime.
\item
  The Tate cycle maps are surjective in every codimension, and numerical and étale homological
equivalence agree with coefficients extended to that prime.
\item
  The numerical pole formula holds in every codimension.
\end{itemize}
\end{thm}

The slope hypothesis holds in particular if \(h^2(S,\mathcal O_S)\le1\) and at least one degree-two
eigenvalue has slope zero, by \eqref{slopes:eq1.1}.

\proofpart{Proof}The case of no low slope has only normalized roots of unity in degree two, as above.
If there is a unique low occurrence, there is just one orbit of normalized eigenvalues other than
roots of unity and every member is simple. Complex conjugation pairs them as \(z,z^{-1}\). Choose
representatives \(z_1,\ldots,z_t\) of these pairs. They are multiplicatively independent modulo roots
of unity. Indeed if \(\prod z_j^{n_j}\) is a root of unity, choose a rational Galois automorphism
carrying any specified \(z_i\) to the unique normalized eigenvalue with negative valuation. Its
inverse is the unique one with positive valuation, since complex conjugation on Weil numbers of weight
zero is inversion. No other chosen \(z_j\) is carried to either of this pair. Taking the valuation of
the transformed relation gives \(n_i=0\). This works for each \(i\).

Pass to a finite extension of even degree that kills all the root-of-unity factors in the normalized
spectra on degrees one and two. The root-of-unity degree-two part is spanned by divisors and is
semisimple by the argument in \S\ref{slopes:sec1.1}. The non-torsion part is semisimple by simplicity. Degrees one and
three are semisimple by the Picard variety and duality. Thus all tensor products are semisimple.

The classes from degrees zero and four and the normalized root-of-unity part of degree two are
algebraic after the extension. The degree-one piece is obtained by pullback from the Albanese variety
and the degree-three piece from it by cup product with an ample divisor, by hard Lefschetz. A base
point for the Albanese map can be chosen after enlarging the extension. For any selection of tensor
factors from these pieces, all Tate tensors are algebraic. For the degree-one factors this follows by
applying the abelian theorem to the product of the Albanese varieties, projecting to the separate
degrees by the algebraic degree projectors and pulling back. The other factors and twists use the
indicated cycles and cup products.

For each non-torsion pair, the tensor product of its two opposite degree-two lines is a
one-dimensional Tate space after twist. It is generated by the corresponding component of the diagonal
of \(S\). To extract it one may extend coefficients to an algebraic closure and apply polynomial
Frobenius projectors in the two factors. This component is nonzero by the perfect pairing of the two
opposite lines. Independence modulo roots of unity now forces every Tate tensor to use equally many
occurrences of each \(z_i\) and its inverse. Indeed all other normalized eigenvalues are roots of
unity, and passage to any further power preserves the independence. Permute factors and use the
diagonal components on these pairs. The remaining factors are covered by the preceding paragraph. This
proves the assertion over algebraically closed coefficients, hence over \(\mathbf Q_\ell\) by scalar
extension.

For a prescribed smaller finite field of definition, average cycles by proper pushforward from a
common extension and divide by its degree. This gives surjectivity there. Semisimplicity makes the
pairing between the complementary Tate eigenspaces perfect. Since both are spanned, the rational
numerical ranks equal their dimensions, which coincide with the pole orders by purity and the trace
formula. This proves all assertions.

\subsubsection{Limits of the slope argument}\label{slopes:sec1.3}

In \S\ref{slopes:sec1.1} the crystalline comparison concerns characteristic polynomials only. The argument does not
infer a comparison of Jordan forms. For \(h>1\) and \(\gcd(a,h)>1\) it gives a multiplicity bound and
need not give simplicity. In \S\ref{slopes:sec1.2} the condition on degree one prevents relations between non-torsion
degree-two characters and characters of the Albanese variety. Without it, the displayed pairwise
spanning argument may miss mixed Tate tensors.

\subsubsection{A single intersection on the non-torsion part}\label{slopes:sec1.4}

There is a stronger structural conclusion when the left side of \eqref{slopes:eq1.1} is one. Let \(M\) denote the
summand of the degree-two motive \(h^2(X)\) on which the eigenvalues divided by \(q\) are not roots of
unity. This is a rational numerical motive over the ground field. Indeed the partition of the spectrum
is rational Galois stable, and the primary projectors are rational polynomials in Frobenius, using all
multiplicities. Keep the notation \(m\) of Theorem~\ref{slopes:theory1.1}.

\begin{thm}\label{slopes:theory1.3}
Suppose \begin{equation}\label{slopes:eq1.2}
                      \sum_{s(\lambda)<1}(1-s(\lambda))=1.
\end{equation} This includes the case \(e\le1\) and \(h>0\). Then \(M\) is simple in the category of numerical
motives with rational coefficients. Fix an eigenvalue \(\lambda\) of slope below one and put
\(K=\mathbf Q(\lambda)\). Write \(D=\operatorname{End}_{\mathrm{num}}M\), a division algebra with
centre \(E\) containing \(K\) via Frobenius. Set \(c=[E:K]\) and \(t^2=[D:E]\). Then \(ct\mid m\), and
every Jordan block on this part of étale cohomology has size at most \(m/(ct)\), simultaneously at all
coefficient primes. In particular if \(m\) is prime, one numerical endomorphism outside the Frobenius
field gives semisimplicity on \(M\), and hence in degree two by \cite{OpenAIDivisors}.

Moreover a \textbf{single nonzero numerical map from an abelian motive to \(M\)} forces the entire
summand to be of abelian type. In the surface case, under the two stated inputs, it forces the pole
formula, agreement of numerical and homological equivalence, semisimplicity and the Tate conjecture on
all powers over every finite extension. No condition on the Albanese variety is needed for this
implication.
\end{thm}

\proofpart{Proof of simplicity}The integrality argument of \S\ref{slopes:sec1.1} applies under \eqref{slopes:eq1.2} alone and gives
the single orbit, the multiplicity \(m\) and the low slope \(s=1-1/h\). Let \(M'\subset M\) be a
nonzero numerical direct summand, with rational projector \(u\). Its Frobenius polynomial is a
positive power of the irreducible polynomial of \(\lambda\). Here is a justification of the use of
these spectral data on numerical summands.

Lift \(u\) to a rational correspondence \(v\) on \(X\) by sandwiching a representative between the
projectors onto \(M\). A numerically trivial degree-preserving correspondence acts nilpotently in both
étale and crystalline cohomology. Indeed, the traces of every positive power on each cohomological
degree are zero by the graph trace formula with the degree projector, and Newton's identities apply.
This statement concerns the action, without asserting nilpotence in the Chow ring. Apply it to
\(v^2-v\) and take \(b=\sum b_i(X)\). A rational polynomial that is zero modulo \(T^b\) and one modulo
\((T-1)^b\) turns \(v\) into an actual idempotent on each of these realizations at once, with
numerical class still \(u\). Its crystalline image is stable under the semilinear \(\varphi\).
Degree-preserving rational correspondences commute with this Frobenius by functoriality, the
\(p^{\mathrm{codim}}\) factor on cycle classes and the inverse dimensional factor for proper
pushforward.

On these images the traces of all Frobenius powers, including exponent zero, equal the same rational
intersections with \(u\). They also equal traces in the numerical fibre functor using the modified
symmetry as in \S\ref{slopes:sec2.2}. Thus the characteristic polynomials agree, have rational coefficients, and are
supported on the specified orbit. A nonzero numerical summand has positive dimension by faithfulness
of that functor. This proves the claimed spectral assertions.

Now its crystalline image contains some low-slope eigenvalues, say \(l'>0\) with multiplicities. The
determinant argument on their primary space gives \(l'(1-s)=l'/h\in\mathbf Z\). Since \(l'\le h\) we
have \(l'=h\). There is therefore no room for a second nonzero rational numerical summand. Jannsen
semisimplicity proves simplicity.

\proofpart{Proof of the Jordan bound}Numerical Frobenius is central and semisimple with minimal
polynomial the irreducible polynomial just found, so it generates a copy of \(K\) in \(E\). Over a
splitting field \(D\) decomposes into \([E:\mathbf Q]\) matrix blocks of size \(t\). In a numerical
fibre functor the images of their primitive diagonal idempotents have a common dimension \(r\). Within
a matrix block this follows from equivalence of idempotents. Across the blocks, conjugate idempotents
have conjugate categorical traces, and those traces are integers, hence equal. Counting dimensions
gives \[
                      [K:\mathbf Q]m=[E:\mathbf Q]\,t\,r .
\] Thus \(r=m/(ct)\).

At any chosen prime, pass to algebraically closed coefficients in the algebra of actions of algebraic
correspondences on the étale realization of \(M\). Its surjection to the numerical endomorphism
algebra has nilpotent kernel. Indeed every element of that kernel has zero power traces as above, and
a nil ideal of a finite-dimensional algebra is nilpotent. The kernel comparison after coefficient
extension follows by the rational intersection pairing, whose finite rank is detected by a finite
minor. The complete system of orthogonal primitive diagonal idempotents therefore lifts to orthogonal
idempotents summing to one. Each lifted idempotent has the same rank \(r\) by the trace comparison.
Their images are Frobenius stable since the correspondences are over the ground field. This bounds
every block size by \(r\). If \(m\) is prime and \(D\ne K\) then \(ct>1\), forcing \(r=1\).

\proofpart{Proof of the intersection criterion}By simplicity and semisimplicity, a nonzero numerical
map from an abelian motive to \(M\) is a split surjection. It is enough to exhibit two projected
rational correspondences in opposite directions with nonzero trace of their composite. Conversely such
a pair exists for any nonzero numerical map, by the perfect pairing. A single auxiliary abelian
variety can be fixed in advance, for instance the one constructed for \(s=1\) in \S\ref{slopes:sec2.1}, to detect
whether \(M\) belongs to the abelian category. Indeed within that category every Frobenius type of
\(M\) occurs in the chosen source after scalar extension, by the abelian theorem. Nonvanishing of the
Hom space then descends by scalar extension.

For every invertible prime the numerical splitting lifts to a cohomological splitting. Lift both maps.
Their composite on \(M\) is the identity modulo a nilpotent action by the power-trace argument, so it
is corrected to the identity by a finite geometric series. The other degree-two summands are supplied
by divisors after finite extension by \S\ref{slopes:sec1.1}. On a surface all remaining degrees are supplied by the
Albanese variety, the degree-zero and top cycles, and hard Lefschetz as in \S\ref{slopes:sec1.2}. Thus the cohomology
of every surface power is obtained by algebraic correspondences from sums of twists of powers of
abelian varieties, after finite extension. These sources are semisimple, so a Tate vector lifts to a
Tate vector of the source. It is algebraic there by the abelian theorem. Compose and average back to
the required field. The pairing argument of \S\ref{slopes:sec1.2} gives all the asserted conclusions.

For a morphism \(f:X\to A_0\) to an abelian variety, take two classes of degree two on \(A_0\),
project their pullbacks onto \(M\) and pair them on \(X\) with the complementary ample power. If this
pairing is nonzero at one prime, its correspondence between abelian motives is numerically nonzero by
\cite{OpenAICM}. It factors through \(M\), certifying the criterion.

\subsubsection{Higher-dimensional propagation}\label{slopes:sec1.5}

If the cohomology algebra of \(X\) is generated in degrees one and two, semisimplicity there implies
semisimplicity on all powers by tensor products and cup-product surjectivity.

Under the spectral hypotheses of Theorem~\ref{slopes:theory1.2}, assume also that the inverse Lefschetz map from degree
\(2d-2\) to degree two, \(d=\dim X\ge2\), is algebraic. Applying it to the diagonal gives the required
pair tensors in \(H^2(X)\otimes H^2(X)\). Every Tate tensor lifts through cup product by
semisimplicity, and pulling back the cycles by diagonals proves surjectivity on all powers.
Alternatively the abelian splitting in Theorem~\ref{slopes:theory1.3} supplies the sources without the inverse Lefschetz
assumption.

The all-powers conclusion at one prime gives equality of the rational intersection ranks and pole
orders, hence the conclusion at all primes by \S\ref{slopes:sec2.2}.

\subsection{Exterior powers and intersection ranks}\label{slopes:exterior}

\subsubsection{An exact half-dimension test}\label{slopes:sec2.1}

Let \(X/\mathbf F_q\) be smooth, projective, geometrically connected of dimension \(d>0\). Write
\(b=\sum b_i(X)\) for its total Betti number. Fix \(s\ge1\). Below we construct an abelian variety
\(A\) from \(s\) and the Weil polynomials of \(X\). All cycles are over \(\mathbf F_q\) with rational
coefficients. Put \[
 V=h(X),\qquad E_s=\bigoplus_{j=0}^{bs}\bigwedge^j(V^{\oplus s}),\qquad D_s=2^{bs}.
\] We use contravariant pure motives and the modified symmetry over finite fields throughout. Thus
after realization the exterior powers are the ordinary exterior powers of the total vector space. In
particular the transposition on two odd factors is minus the usual geometric switch. The projectors
are algebraic. Separation of weights gives the degree projectors as rational polynomials in Frobenius
by the Chinese remainder theorem with the full characteristic polynomials, and the alternating
projectors use the modified switches. One only needs these projectors modulo homological or numerical
equivalence.

Write \(B=h(A)\). For each monic irreducible factor \(f\) of the rational characteristic polynomial of
geometric Frobenius on \(H^*(A)\), let \(m_f\) be its exponent, \(B_f\) the corresponding primary
summand. In the following test one can compute a rank from intersections without presupposing which
cycles are numerically independent. Define \begin{equation}\label{slopes:eq2.1}
 R_s=\sum_f\frac1{m_f}
 \operatorname{rank}_{\mathbf Q}
 \left(\operatorname{tr}_{B_f}(v u)\right)_{u:B_f\to E_s,\ v:E_s\to B_f}.
\end{equation} The entries are traces of products of projected algebraic correspondences. The rank means the
supremum of finite submatrix ranks. Each is finite, by cohomology. These pairings use the mixed
varieties \(A\times X^j\) for \(0\le j\le bs\), with the indicated projectors and multiplicities of
direct sums. The two directions correspond to complementary codimensions. Traces with the modified
symmetry use ordinary cohomological trace and can be evaluated by degree-projected intersections with
the signs corrected. In particular a strict lower bound can be certified by finitely many rational
cycles and intersection computations. This gives no bound on where to find the cycles.

\begin{thm}\label{slopes:theory2.1}
Assume the finite-field abelian Tate theorem in every codimension, as in
\cite[Corollary 8.3]{OpenAICM}. Then the following are equivalent.

\begin{enumerate}[label=\arabic*.,ref=\arabic*]
\tightlist
\item\label{slopes:cond1}
  \(R_s>D_s/2\).
\item\label{slopes:cond2}
  \(R_s=D_s\).
\item\label{slopes:cond3}
  On every \(X^a\times A^c\), \(a,c\ge0\), the Tate pole formula over the ground field holds in all
codimensions.
\end{enumerate}

They also imply semisimplicity of Frobenius, Tate surjectivity and agreement of homological and
numerical equivalence on all these products for every invertible coefficient prime, over every finite
extension of the ground field. The global pole formula over finite fields is equivalent to condition~\ref{slopes:cond1}
for every such \(X\), already with \(s=1\).
\end{thm}

No implication from the pole formula for \(X\) alone to condition~\ref{slopes:cond1} is claimed. The largest number of
\(X\) factors with \(s=1\) is \(b\), and a strict half suffices.

\paragraph{\texorpdfstring{Constructing \(A\)}{Constructing A}.}

For each distinct eigenvalue \(\lambda\) of \(H^i(X)\) with \(i>0\) choose \(\beta_\lambda\) with
\(\beta_\lambda^i=\lambda\). This is an algebraic integer and all its complex conjugates have absolute
value \(q^{1/2}\). Honda--Tate \cite{Honda,Tate} gives an abelian variety \(C_\lambda/\mathbf F_q\)
having \(\beta_\lambda\) on \(H^1\). If \(d_\lambda\) is the algebraic multiplicity of \(\lambda\),
take \[
 A=\prod_{\lambda}\ C_\lambda^{\,i s d_\lambda},
 \qquad i=i(\lambda).
\] For each of the \(s d_\lambda\) occurrences, reserve \(i\) separate copies. Künneth provides
\(\lambda\) in degree \(i\) by using one degree-one eigenvector in each of its reserved copies.
Activating any subset of the occurrences and using the degree-zero vector elsewhere realizes the
product of those eigenvalues in \(H^*(A)\). Factors from \(H^0(X)\) have eigenvalue \(1\) and can be
omitted. Hence every eigenvalue of \(E_s\) occurs in \(B\). Here and below multiplicities for \(X\)
are algebraic. No semisimplicity of \(X\) was used.

\subsubsection{Proof of Theorem~\ref{slopes:theory2.1}}\label{slopes:sec2.2}

Use the semisimple category of pure numerical motives, extending coefficients to an algebraically
closed characteristic-zero field. Over a finite field the degree projectors above and the modified
symmetry make this category Tannakian \cite{Jannsen,DeligneMilne,MilneRamachandran}. Choose a fibre functor on the tensor
subcategory generated by \(V,B\), and denote its reductive group by \(G\). Write the same letters for
the representations. The action on \(V\oplus B\) is faithful. The Tate line is a summand, for example
by an ample class and its dual.

Numerical Frobenius \(F\) is a central tensor automorphism, so \(P=\overline{\langle
F\rangle}^{\mathrm{Zar}}\subseteq G\) is diagonalizable. In this fibre functor the Frobenius
eigenvalues with multiplicity coincide with the cohomological eigenvalues on each degree. Indeed
traces of positive powers are intersections of projected graphs with the diagonal, with the sign
corrected, and the trace of the identity gives dimension. Apply Newton's identities. Tensor and
exterior constructions therefore have the same eigenvalue multisets as in cohomology. This comparison
uses no identification of the fibre functor with étale cohomology.

Let \(K\) be the kernel of \(G\to\mathrm{GL}(B)\). On the category generated by \(B\), the group is
precisely the image of \(P\). To see this, Frobenius on \(H^*(A)\) is semisimple. The abelian Tate
theorem on all powers gives all equivariant maps between tensor constructions, by Künneth and duality.
Numerical and homological equivalence agree there by the same theorem or by the perfect pairing of the
Frobenius-invariant spaces. The abelian tensor category is therefore the representations of the
diagonalizable group generated by Frobenius. In the chosen fibre functor its group is again generated
by \(F\), since the characters and their values on \(F\) are unchanged. Consequently \(G=PK\).
Moreover \(P\cap K=1\). Indeed the Frobenius characters of \(V\) already occur in \(B\), and
characters of \(P\) are distinguished by evaluation on \(F\). Thus an element of \(P\) trivial on
\(B\) acts trivially on both generators.

The numerical pairing of a Hom space with its reverse is perfect by definition of numerical
equivalence, also after projecting onto summands. Its rank is unchanged after extending coefficients.
Each \(B_f\) becomes the direct sum of \(m_f\) copies of the character line for every root of \(f\).
Those distinct lines are exactly the relevant types when one sums over \(f\), because all Frobenius
eigenvalues of \(E_s\) occur in \(B\). The representation \(E_s^K\) decomposes into these character
lines under \(G/K\). Conversely every image of \(B\) is \(K\)-fixed. Hence \begin{equation}\label{slopes:eq2.2}
                         R_s=\dim E_s^K .
\end{equation}

If \(K\ne1\), it contains a nonidentity semisimple element \(g\). Indeed its identity component is
reductive, so contains a positive-dimensional torus if nontrivial, and a finite group in
characteristic zero consists of semisimple elements. This \(g\) acts nontrivially on \(V\) by
faithfulness. Choose an eigenbasis of \(V^{\oplus s}\) and mark one eigenline of eigenvalue \(z\ne1\).
Pair the subsets indexing the exterior basis by toggling the marked line. Their eigenvalues differ by
the factor \(z\), so at most one member of each pair is fixed. Therefore \begin{equation}\label{slopes:eq2.3}
                       R_s\le\dim E_s^g\le D_s/2.
\end{equation} This proves that condition~\ref{slopes:cond1} forces \(K=1\). In this case \(G=P\), giving condition~\ref{slopes:cond2}. Every power
has as many numerical classes in codimension \(r\) as the multiplicity of \(q^r\) on degree \(2r\), by
taking morphisms from the \(r\)th power of the Lefschetz line. Purity and the trace formula identify
this multiplicity with the pole order at \(q^{-r}\), proving condition~\ref{slopes:cond3}.

For the converse, on any smooth projective \(T\) of dimension \(e\) the numerical dimension in
codimension \(r\) is bounded above by the cycle-image dimension, then by the eigenspace dimension for
\(q^r\), then by its algebraic multiplicity. Pole equality gives equality throughout. The rational
intersection rank is unchanged by coefficient extension, so the kernel of the cycle map equals
numerical equivalence there. Apply this to all the mixed products in condition~\ref{slopes:cond3}. In particular on
\(T^2\) in codimension \(e\), the Frobenius commutant on \(H^*(T)\) has dimension equal to that of the
commutant of its semisimple part. Purity ensures maps between different degrees do not intervene. A
Jordan block of length greater than one would give strict inequality on its generalized eigenvalue
space. Thus Frobenius is semisimple on every mixed product, and the numerical category generated by
the two objects realizes fully faithfully into its Frobenius representations. This gives \(G=P\) and
condition~\ref{slopes:cond2}.

For extension of the ground field, \(G=P\) and the spectrum construction imply that \(V\) is a
numerical summand of a finite direct sum of \(B\) after scalar extension. At every coefficient prime
the splitting is then a cohomological splitting by the already proved equality of equivalences on
mixed products. It persists under finite base extension. All powers are summands of sums of powers of
\(B\), so the abelian theorem over that extension proves all asserted conclusions by composing with
the splitting correspondences.

Finally, for the global equivalence it suffices to treat geometrically connected varieties. For a
connected smooth projective variety over a finite field with constant field of degree \(e\), passing
to that constant field makes it geometrically connected. The zeta function over the original field is
the one over the constant field with \(t\) replaced by \(t^e\). At \(q^{-r}\) this substitution
preserves the order. The cycles are unchanged and intersection degrees scale by \(e\). Disjoint
components add.

\subsubsection{A one-sided test}\label{slopes:sec2.3}

Retain the finite-field abelian Tate hypothesis of Theorem~\ref{slopes:theory2.1}. At one invertible prime \(\ell\) let \(C_s\) be the span, in the ordinary étale realization of
\(E_s\), of images of all projected correspondences from \(B\). Write \(H_s=\dim C_s\). Equivalently
one can use all sums, tensor powers, summands and twists of abelian motives generated by \(B\) as
sources. Indeed on this category all maps commuting with Frobenius are algebraic. Only eigenvalues
occurring in \(E_s\) can contribute to an image and each occurs already in \(B\).

\begin{thm}\label{slopes:theory2.2}
Either the equivalent conditions of Theorem~\ref{slopes:theory2.1} hold or \begin{equation}\label{slopes:eq2.4}
 \frac{H_s}{D_s}\le\frac12+\frac12\,4^{-s}\binom{2s}{s}.
\end{equation} Thus the strict three-quarters test at \(s=1\) suffices for one-sided images. For any fixed
positive margin over one half it suffices to take \(s\) large in terms of just that margin. The
abelian variety is chosen for this \(s\) as in \S\ref{slopes:sec2.1}.
\end{thm}

First, the rank of the pairing between \(C_s\) and the analogous subspace in the realization of
\(E_s^\vee\) is \(R_s\). In the abelian category after coefficient extension, decompose the source
into character lines. On each type the images are vectors obtained from one such line, and the dual
covectors come from maps to that same line. Composition is the scalar pairing on the line. Distinct
eigenvalues give zero cross terms. Summing ranks gives \eqref{slopes:eq2.1}, since the multiplicity of each line in
\(B_f\) is \(m_f\). Both spaces have dimension \(H_s\). Indeed Poincaré duality identifies the dual of
the \(j\)th summand with itself up to a Tate twist, and the source category used in the equivalent
definition is closed under twists. Linear algebra gives \begin{equation}\label{slopes:eq2.5}
                      R_s\ge 2H_s-D_s.
\end{equation} This already gives the three-quarters assertion.

If \(K\) has positive dimension, choose a nontrivial cocharacter of \(K\). Its action on \(V\) has
some nonzero weight \(a\). It also has weight \(-a\), by Poincaré duality, since \(K\) fixes the Tate
line. Select this pair once from each of the \(s\) copies. On exterior monomials in those \(2s\) lines
the weight generating function is \((1+t^a)^s(1+t^{-a})^s\). No weight occurs more than
\(\binom{2s}{s}\) times. After fixing the other subset choices, at most this many choices can give
total weight zero. Now \eqref{slopes:eq2.2} and \eqref{slopes:eq2.5} prove \eqref{slopes:eq2.4}.

If \(K\) is finite, numerical and homological equivalence agree on the whole generated category. We
give the argument, adapted from \cite[Lemma 4]{HenrikssonOdd}. In the homological category, each numerically
zero endomorphism has the traces of all positive powers equal to zero, so is nilpotent in the faithful
realization. The numerical ideal of each endomorphism algebra is therefore nilpotent, since the
algebra is finite dimensional. Orthogonal idempotents lift modulo this ideal, and isomorphisms of
numerical images lift by lifting inverses as well. The projection to numerical motives is full on the
Hom spaces of given objects, by lifting and sandwiching by projectors.

By duality it suffices to kill any numerically zero \(u:\mathbf{1}\to M\). It factors through the
primary summand \(M_1\) at Frobenius eigenvalue \(1\), cut out by a polynomial in Frobenius. Its
numerical image is trivial on \(P\) and hence a representation of the finite group \(G/P\). Only
finitely many numerical simple types occur among the powers \(M_1^{\otimes j}\), \(j\ge0\). Lift one
copy of each from those powers and denote their sum by \(T\). Every such power is homologically a
summand of a sum of copies of \(T\), by lifting the numerical splittings. Let \(u_0\) be a nilpotence
exponent of the numerical ideal in \(\operatorname{End}(T)\). Any chain of \(u_0\) numerically zero
maps between the powers is zero, by representing it with matrices over this same ideal. But
\(u^{\otimes u_0}\) is such a chain by adjoining one copy of \(u\) at each step. A nonzero vector has
nonzero tensor powers, so \(u=0\).

Consequently \(H_s=R_s\) in this finite case. For instance, for each abelian character line the
unpaired maps from it constitute exactly the numerical kernel, now zero. Equation \eqref{slopes:eq2.3} proves \eqref{slopes:eq2.4}
if \(K\) is nontrivial and finite.

\subsubsection{The trace obstruction from a Frobenius Jordan block}\label{slopes:sec2.4}

The next two tests involve only powers of \(X\). Work at one prime \(\ell\) and over an algebraically
closed characteristic-zero coefficient field, identified abstractly with \(\mathbf C\) when
integrating. Write \(U=H^*(X)\) and write \(F=F_s F_u\) for multiplicative Jordan decomposition on
\(U\) (the subscript \(s\) here means semisimple). Put \(N=\log F_u\). Within each \(F_s\)-eigenvalue
space, realize each Jordan block of \(N\) of size \(k\) as the raising operator on the
\(k\)-dimensional irreducible of \(\mathrm{SL}_2\). This gives one action of \(\mathrm{SL}_2\)
commuting with \(F_s\), preserving degrees. Put \(P_0=\overline{\langle F_s\rangle}^{\mathrm{Zar}}\).

Let \(W\) be any tensor or exterior construction here, possibly on one primary summand. Its
\(F\)-commutant is \((\operatorname{End}_{P_0}W)^N\), where the superscript means kernel of the
raising operator. For the trace pairing the rank on this commutant is \begin{equation}\label{slopes:eq2.6}
                 \dim\operatorname{End}_{P_0\times\mathrm{SL}_2}(W).
\end{equation} Indeed, the kernel of the raising operator consists of highest vectors. Those of positive weight
are orthogonal to the whole kernel by torus invariance of trace. The weight-zero part is the invariant
subspace, where trace is nondegenerate by complete reducibility. The same upper bound holds for every
subspace, since restricting a matrix to subspaces cannot increase its rank. The argument also works
for the signed trace since parity commutes with the two actions.

For an algebraic projector giving such a \(W\), the numerical dimension of its projected endomorphisms
is thus bounded by \eqref{slopes:eq2.6}. In fact every algebraic correspondence commutes with \(F\), and numerical
dimension is the rank of the trace pairing of projected correspondences with one another. We may use
ordinary trace by algebraicity of the parity projectors. For \(W=U^{\otimes n}\) this dimension is
exactly the middle intersection rank on \(X^{2n}\), since transposition identifies the trace and
intersection pairings up to the invertible parity sign.

\subsubsection{A local test for each repeated eigenvalue}\label{slopes:sec2.5}

For each eigenvalue \(\lambda\) of algebraic multiplicity \(m\ge 2\) on \(U\), let \(V_\lambda\) be
the numerical summand cut out by the primary projector over a splitting field. Concretely, over that
field use the polynomial congruent to \(1\) modulo \((T-\lambda)^m\) and \(0\) modulo the other
primary factors. It acts on actual cohomology as projection to the generalized eigenspace. Define \[
 j=\lfloor m/2\rfloor,\qquad
 a=\binom{m-2}{j}+\binom{m-2}{j-2},\qquad
 c=\binom{m-2}{j-1},
\] where out-of-range coefficients are zero. Thus \(a+2c=\binom mj\).

\begin{thm}\label{slopes:theory2.3}
If Frobenius is nonsemisimple on this generalized eigenspace then \begin{equation}\label{slopes:eq2.7}
        \dim\operatorname{End}_{\mathrm{num}}(\bigwedge^j V_\lambda)
             \ \le\ a^2+ac+c^2\ \le\ \frac7{16}\binom{m}{j}^2.
\end{equation} Consequently strict reverse inequalities for the first bound at all repeated eigenvalues prove
semisimplicity at every invertible prime. These are ranks on projected pieces of \(X^{2j}\) with
\(2j\le m\). It suffices to test representatives of rational conjugacy classes, since the rank of an
algebraic intersection matrix is unchanged by conjugating its entries. A simple eigenvalue needs no
test.
\end{thm}

\proofpart{Proof}Mark two weights at adjacent positions in any nontrivial Jordan block, say \(t,t+2\).
All weight indices in the block are distinct. A basis of \(\bigwedge^j U_\lambda\) consists of subsets
of cardinality \(j\). For any fixed choice of the unmarked portion, either there is a unique
completion using neither or both marked positions, or two completions using just one. There are \(a\)
single choices and \(c\) pairs, each pair with weights differing by \(2\).

For an \(\mathrm{SL}_2\) representation, the dimension of invariants is the weight-zero multiplicity
minus the weight-two multiplicity. By symmetry one may instead subtract half each of the weight-\(2\)
and weight-\((-2)\) multiplicities. Apply this to the endomorphism space of the exterior power, where
weights are ordered differences. Thus each ordered pair of basis subsets contributes the function \[
                 f(x)=\mathbf{1}_{x=0}-\tfrac12\mathbf{1}_{|x|=2}
\] of its weight difference. Two single choices give at most \(1\). A single choice against a pair
gives at most \(1/2\) since \(f(x)+f(x+2)\le1/2\). Two pairs give at most \(1\) since
\(2f(x)+f(x-2)+f(x+2)\le1\). Summing gives \(a^2+ac+c^2\). The group \(P_0\) acts by scalars on this
exterior power. Equation \eqref{slopes:eq2.6} proves the first inequality. For the second, \(0\le a/c\le2\) by the
choice of \(j\), and \((x^2+x+1)/(x+2)^2\) increases on \([0,2]\) to \(7/16\).

The projector and the numerical dimension are defined over the splitting field independently of the
coefficient prime. Applying the same argument for every embedding into an algebraic closure of each
coefficient field proves the simultaneous assertion.

\subsubsection{A uniform estimate on unprojected powers}\label{slopes:sec2.6}

Let \(r_n\) denote the rank of the middle intersection pairing on \(X^{2n}\). Let \(p_n\) denote the
pole order of \(Z(X^{2n},t)\) at \(q^{-nd}\). By Künneth, Poincaré duality, purity and the trace
formula, \[
 p_n=\dim\operatorname{End}_{P_0}(U^{\otimes n}).
\] Indeed only endomorphisms preserving total degree can commute with \(F_s\), and the dimension
counts products of eigenvalues with their algebraic multiplicities.

\begin{thm}\label{slopes:theory2.4}
If Frobenius on \(X\) is nonsemisimple at even one prime then for all \(n\ge
b\), with \(h=\lfloor n/b\rfloor\), \begin{equation}\label{slopes:eq2.8}
 \frac{r_n}{p_n}\le h2^{1-h}+4^{-h}
                 +\frac1{\sqrt\pi}\left(\frac{2b}{n}\right)^{3/2}.
\end{equation} In particular the ratio is \(O((b/n)^{3/2})\) with an absolute constant. A ratio strictly above the
right side at any one \(n\) proves semisimplicity at every prime. At \(n=5b\) the right side is below
\(0.457\). The ratio in \eqref{slopes:eq2.8} uses the pole order, which counts semisimplified invariants. This
denominator differs from the dimension of the ordinary commutant in the trace-rank comparison in
\cite[\S6]{HenrikssonSparse}.
\end{thm}

\proofpart{Proof}Work at a failing prime. Choose one nontrivial Jordan block \(J\) of size \(k\ge2\),
and write \(U=J\oplus T\) in the \(P_0\times\mathrm{SL}_2\) representation above. The \(H^0\) summand
shows \(b-k>0\). Choose a basis indexed by blocks and positions, so each letter carries one Frobenius
eigenvalue. The denominator \(p_n\) counts the ordered pairs of length-\(n\) words on this alphabet
whose products of eigenvalues agree. Give these pairs the uniform distribution, and let \(L\) count
occurrences of letters in \(J\) on both sides together.

For a fixed pair of block sequences with equal products, the associated intertwining dimension is
given by Haar averaging the product of the block characters on \(\mathrm{SU}_2\), using the dual on
one side. Divide by the product of the block dimensions, which counts the corresponding basis pairs.
At the conjugacy angle \(0\le\theta\le\pi\) all normalized characters have modulus at most one. For
the chosen block, two adjacent weights have sum of exponentials of modulus \(2|\cos\theta|\), so its
normalized character has modulus at most \[
          1-\frac2k(1-|\cos\theta|).
\] By \eqref{slopes:eq2.6} and the \(\mathrm{SU}_2\) Weyl integration formula, the ratio \(r_n/p_n\) is bounded above
by the expectation of \[
 \frac2\pi\int_0^\pi \sin^2\theta\,
              e^{-(2L/k)(1-|\cos\theta|)}\,d\theta .
\] This is at most one. For \(L>0\), set \(x=1-\cos\theta\) on the first half, use symmetry and
\(\sqrt{x(2-x)}\le\sqrt{2x}\). The bound becomes \[
 \frac{4\sqrt2}{\pi}\int_0^\infty x^{1/2}e^{-2Lx/k}\,dx
             =\frac1{\sqrt\pi}\left(\frac{k}{L}\right)^{3/2}.
\]

It remains to control the small values of \(L\) under the equality constraint. Let \(D_{ij}\) count
the allowed pairs with exactly \(i\) and \(j\) marked letters on the two sides. By Cauchy--Schwarz on
the vector of counts indexed by the product eigenvalue, \[
 D_{ij}\le\sqrt{d_i d_j},\qquad d_i=D_{ii}=\binom{n}{i}^2 k^{2i}p_{n-i}(T),
\] where \(p_r(T)\) counts matching pairs of \(T\)-words, including \(p_0(T)=1\). All \(k\) letters of
\(J\) have a common eigenvalue. Also \(p_{r+1}(T)\le(b-k)^2p_r(T)\). Indeed adjoining one letter
replaces the count vector by a sum of \(b-k\) translates, each preserving its Euclidean norm.

Put \(M=\lfloor nk/(2b)\rfloor\ge h\). For \(0\le i<M\) we have \[
 \sqrt{d_i/d_{i+1}}\le\frac{(b-k)(i+1)}{k(n-i)}
                         \le\frac{b-k}{2b-k}\le\frac12 .
\] Consequently \(\sqrt{d_i}\le2^{i-M}\sqrt{d_M}\) for \(i\le M\). Since \(p_n\ge d_M\), \[
 \Pr(L\le M)\le\sum_{a=0}^M(a+1)2^{a-2M}
             =M2^{1-M}+4^{-M}\le h2^{1-h}+4^{-h}.
\] For \(L>M\) the integral is at most \(\pi^{-1/2}(2b/n)^{3/2}\). These two bounds prove \eqref{slopes:eq2.8}.

\subsubsection{Two checks on the numerical thresholds}\label{slopes:sec2.7}

The threshold of one half in Theorem~\ref{slopes:theory2.1} is attained in an abstract representation. Take a nontrivial
involution on a finite-dimensional vector space \(V\) and let the auxiliary representation be trivial.
Choose an eigenbasis of \(V\) and mark one line of eigenvalue \(-1\). Toggling it pairs each fixed
exterior monomial with a nonfixed one. Thus the fixed space has exactly half the dimension of
\(\bigwedge^\bullet(V^{\oplus s})\). This shows why the comparison in \eqref{slopes:eq2.3} alone cannot replace a
strict inequality by a weak one.

There is also a model attaining the exponent in \eqref{slopes:eq2.8}. Take \(U=\mathbf{1}\oplus\mathbf C^2\), with
the standard two-dimensional representation of \(\mathrm{SL}_2\), trivial semisimple part and a
nontrivial unipotent element. In the full commutant of this element on \(U^{\otimes n}\), the trace
rank divided by \(3^{2n}\) is, by \eqref{slopes:eq2.6},
\[
             \frac2\pi\int_0^\pi \sin^2\theta\,
              \left|\frac{1+2\cos\theta}{3}\right|^{2n}\,d\theta .
\]
Only \(\theta=0\) attains modulus one. Near zero the factor inside the absolute value is
\(1-\theta^2/3+O(\theta^4)\), and the measure has density comparable with \(\theta^2\). Restriction to
\([0,n^{-1/2}]\) gives a lower bound of order \(n^{-3/2}\), while a Gaussian bound near zero and an
exponential bound on the complement give the matching upper bound. This uses the same representation
as the trace-rank example in \cite[\S6]{HenrikssonSparse}, with the semisimplified denominator. Neither example
asserts the existence of a smooth projective variety with the displayed defect.

\subsection{Primitive incidence pairings}\label{slopes:incidence}

We bound the three-rank difference in equations (1) and (7) of the incidence note \cite{ThreeRanks}. The
radicals are taken \emph{inside the indicated subspaces}. Nondegeneracy on an ambient primitive
cohomology group alone gives no such assertion on its subspaces.

\subsubsection{Two adjacent strata}\label{slopes:sec3.1}

Consider a projective strictly semistable scheme of relative dimension \(m\) over a complete discrete
valuation ring with finite residue field. Write \(S_i\) for the disjoint union of the \(i\)-fold
intersections of components in the special fibre. One may first pass to an unramified extension
splitting the components. Take \(i\ge1\) with \(m-i=2k\ge0\). Use geometric étale cohomology with
coefficients in \(\mathbf Q_\ell\), for \(\ell\) invertible in the residue field. In the following
notation take \textbf{generalized} Frobenius-\(1\) spaces throughout, after the displayed twists.
Write \[
 A=H^{2k}(S_i)(k),\qquad B=H^{2k}(S_{i+1})(k),\qquad
 D=H^{2k-2}(S_{i+1})(k-1).
\] Negative cohomology is zero. Let \(U=\rho:A\to B\) be alternating restriction. Denote the
alternating Gysin maps by \(\gamma\). The defect of interest is \begin{equation}\label{slopes:eq3.1}
 \Delta=\operatorname{rk} U-\operatorname{rk}(\gamma U)
                      -\operatorname{rk}(U\gamma:D\to B).
\end{equation} Choose one relatively ample class \(L\). The forms used on \(A,B\) are respectively \[
                    (x,y)_A=\int_{S_i} x L y,
 \qquad             (x,y)_B=\int_{S_{i+1}} x y.
\] They are perfect by hard Lefschetz and Poincaré duality. Indeed generalized reciprocal eigenspaces
pair perfectly. This includes the generalized \(1\)-space without requiring semisimplicity. Orient the
incidences so the adjoint of \(U\) is \(U^*=L_A^{-1}\gamma\), using the isomorphism \(L_A\) from
degree \(2k\) to \(2k+2\) on \(S_i\). A common sign in the adjunction convention leaves the subspaces
below unchanged. By the projection formula and the identities for the first differential of the weight
spectral sequence \cite{RapoportZink,Saito}, \[
 B_+=L D,\qquad W=U^*B_+=\gamma D\subset A,\qquad
 U W\subseteq\ker U^*.
\] Here \(\gamma\rho\gamma=0\) follows from \(\rho\gamma=-\gamma\rho\) on \(S_{i+1}\) and
\(\gamma^2=0\). Consequently \begin{equation}\label{slopes:eq3.2}
 \Delta=\dim\big((\operatorname{im}U\cap\ker U^*)/U W\big).
\end{equation}

Use orthogonal Lefschetz decompositions \(A=\bigoplus_{j=0}^k A_j\) and \(B=\bigoplus_{j=0}^k B_j\),
where the \(j\)th term is \(L^j\) times the primitive space of degree \(2k-2j\) with its normalizing
twist. Thus \(B_+=\bigoplus_{j\ge1}B_j\). Restriction commutes with \(L\), and \begin{equation}\label{slopes:eq3.3}
                             U A_j\subset B_j\oplus B_{j+1}
\end{equation} with \(B_{k+1}=0\). Indeed a primitive vector of degree \(2k-2j\) on the \((2k+1)\)-dimensional
source is killed by \(L^{2j+2}\). On the target of dimension \(2k\) this leaves only the first two
Lefschetz components in that degree. Multiplying by \(L^j\) proves \eqref{slopes:eq3.3}.

For a subspace \(M\) of a space with a specified perfect symmetric form, put \(\nu(M)=\dim(M\cap
M^\perp)\). Let \[
 C=B_0\cap\operatorname{im}U,\qquad
 T_j=\operatorname{pr}_{B_j}U(A_{j-1})\quad(1\le j\le k),\qquad
 W_j=\operatorname{pr}_{A_j}\left(W\cap\bigoplus_{a\le j}A_a\right).
\] The forms on the primitive pieces are the restrictions of the two forms above.

\begin{thm}\label{slopes:theory3.1}
There is an estimate \begin{equation}\label{slopes:eq3.4}
 \boxed{\displaystyle
    \Delta\le \nu(C)+\sum_{j=1}^k\nu(T_j)+\sum_{j=0}^k\nu(W_j).}
\end{equation} The last sum may also be replaced by the smallest radical dimension on \(W\) for a form
\((x,y)\mapsto\sum_j t_j(x_j,y_j)_A\) with all scalars \(t_j\ne0\).
\end{thm}

\subsubsection{Proof of Theorem~\ref{slopes:theory3.1}}\label{slopes:sec3.2}

Let \(J\) act on \(A_j\) as multiplication by \(t_j\ne0\). Let \(W^{\perp_J}\) be the orthogonal
complement of \(W\) for \((Jx,y)_A\), and write \(e_J=\dim(W\cap W^{\perp_J})\). Put \(Z=\ker(U^*U)\).
Then \(W\subset Z\) and \(Z\) surjects onto \eqref{slopes:eq3.2}. The map to that quotient kills \(W\). Since
\(W+W^{\perp_J}\) has codimension \(e_J\) in \(A\), using only \(x\in Z\cap W^{\perp_J}\) loses at
most \(e_J\) dimensions in \eqref{slopes:eq3.2}. In detail, \[
              Z\cap(W+W^{\perp_J})=W+(Z\cap W^{\perp_J}).
\]

For such an \(x\), put \(z=Ux\). Orthogonality to \(U^*B_+\) gives \(UJx\in B_0\). By \eqref{slopes:eq3.3} the
\(B_0\) component is \(t_0 z_0\). Hence \(z_0\in C\). Since \(z\perp\operatorname{im}U\), it follows
that \(z_0\in C\cap C^\perp\). Imposing \(z_0=0\) costs at most \(\nu(C)\) dimensions.

For \(j\ge1\) write \(R_j=\operatorname{pr}_{B_j}U|_{A_j}\) and
\(S_{j-1}=\operatorname{pr}_{B_j}U|_{A_{j-1}}\). The vanishing of the \(j\)th component of \(UJx\)
gives \[
                 t_j R_j x_j+t_{j-1} S_{j-1} x_{j-1}=0 .
\] Thus \(z_j=R_j x_j+S_{j-1}x_{j-1}\in T_j\). After imposing \(z_{j-1}=0\), the relation \(z\perp
U(A_{j-1})\) and \eqref{slopes:eq3.3} give \(z_j\perp T_j\). Killing \(z_j\) therefore costs at most \(\nu(T_j)\)
dimensions. Continuing to \(j=k\) gives \begin{equation}\label{slopes:eq3.5}
                      \Delta\le e_J+\nu(C)+\sum_{j=1}^k\nu(T_j).
\end{equation}

To see \eqref{slopes:eq3.4}, set \(t_j=t^j\) with an indeterminate \(t\). In each \(W_j\) select a nondegenerate
subspace of dimension \(\dim W_j-\nu(W_j)\) and lift a basis to \(W\cap\bigoplus_{a\le j}A_a\). These
lifts are independent. In their Gram matrix the entry between grades \(j,h\) is a polynomial of degree
at most \(\min(j,h)\). In the determinant, only permutations preserving each grade can reach the sum
of the row grades. The coefficient there is the product of the chosen nonzero Gram determinants.
Specialize at a nonzero scalar avoiding the finitely many roots. Thus \(e_J\le\sum_j\nu(W_j)\),
proving the theorem.

\subsubsection{What a finite-field pole theorem supplies}\label{slopes:sec3.3}

Assume the numerical pole equality in the degrees used on the two strata, including the complementary
degrees. Rank of the rational intersection pairing is bounded by the dimension of the cycle image,
which is bounded by the geometric multiplicity of the Tate eigenvalue, in turn bounded by the pole
order. Hence equality throughout identifies the generalized Tate spaces with the scalar extensions of
the rational numerical cycle spaces. This applies also to the lower degrees in the Lefschetz
decompositions. The maps of restriction, Gysin, cup product and Lefschetz projection on these spaces
are defined over \(\mathbf Q\) by intersection and linear algebra. Consequently \eqref{slopes:eq3.1} and every term
of \eqref{slopes:eq3.4} are then rational intersection computations independent of the coefficient prime. The mixed
test in Theorem~\ref{slopes:theory2.1}, applied to each relevant component, is another sufficient hypothesis.

On primitive pieces coming from degree \(0\) or \(2\) the form is definite over \(\mathbf R\) up to
sign, by the trace pairing in degree zero and the divisor Hodge index theorem in degree two. Each
rational subspace there is nondegenerate. In particular with the pole hypothesis and \(k=2\), \begin{equation}\label{slopes:eq3.6}
                          \Delta\le\nu(C)+\nu(W_0).
\end{equation} Here only two subspaces of primitive codimension-two classes are tested. The first is made of
restrictions that are primitive on the four-dimensional stratum, and the second is made of Gysin
images of divisors that are primitive on the five-dimensional stratum. Positivity on all primitive
classes would suffice but is stronger than the nondegeneracy required here.

For \(k\le1\) no general pole hypothesis is needed under the divisor theorem \cite{OpenAIDivisors}. In degree two
this theorem and the divisor Hodge index theorem identify the generalized Tate space with rational
numerical divisors after coefficient extension. Indeed the pairing on the divisor image is
nondegenerate by the index theorem, so its orthogonal complement is stable. A nonzero generalized Tate
part in that complement would give a Tate eigenvector there, contradicting surjectivity. For a curve
the trace calculation gives the same conclusion. Thus all subspaces in \eqref{slopes:eq3.4} are rational subspaces of
definite primitive spaces up to sign, and \(\Delta=0\). This conclusion concerns the generalized Tate
sector in \eqref{slopes:eq3.1}. Other Frobenius eigenvalues need not be controlled by it on a given variety.

\subsubsection{A degree-four estimate without full Tate}\label{slopes:sec3.4}

Keep \(k=2\) and assume just the divisor input \cite{OpenAIDivisors}. Put \[
                             P=\operatorname{pr}_{A_0} W.
\] Then \begin{equation}\label{slopes:eq3.7}
                     \Delta\le\nu(C)+\nu(W_0)+\nu(P).
\end{equation} Both \(W_0\) and \(P\) are spanned over \(\mathbf Q_\ell\) by classes of rational algebraic cycles.
The term \(C\) need not be so spanned under these assumptions.

Indeed \(A_1,A_2,B_1,B_2\) and \(D\) have rational cycle bases as above, and all their primitive forms
are definite up to sign. The projections of \(\gamma D\) onto \(A_1,A_2\) are rational in those bases.
One computes their coefficients by pairing against the respective algebraic bases and inverting the
nonsingular rational Gram matrices. This proves rationality of \(W_1,W_2\) by solving only rational
equations on \(D\). It also shows that \(W_0\) is spanned by Gysin images of rational divisor
combinations and that \(P\) is spanned by subtracting lower algebraic projections from such images.
The space \(T_2\) is rational by the same pairing computation.

Write \(S=S_0:A_0\to B_1\), so \(T_1=\operatorname{im}S\) and \(\operatorname{im}S^*=P\) by \eqref{slopes:eq3.3}. The
map \(SS^*\) on \(B_1\) is rational in the divisor basis, since \(S^*\) on this basis consists of the
just described primitive algebraic projections. Thus \(Y=\ker SS^*\) is nondegenerate by the divisor
Hodge index theorem. Put \(K=\ker S^*\subset Y\). Then \[
 \nu(T_1)=\nu(K)\le\dim Y-\dim K=\nu(\operatorname{im} S^*)=\nu(P).
\] The inequality holds even if \(K\) has no known rational structure, because the orthogonal
complement of \(K\) \emph{inside} the nondegenerate space \(Y\) has dimension \(\dim Y-\dim K\). The
next equality follows by mapping \(Y\) onto the radical of \(\operatorname{im}S^*\) via \(S^*\). This
proves \eqref{slopes:eq3.7}.

For example, to force a given term \(\nu(M)\) of \eqref{slopes:eq3.7} to vanish, it suffices to exhibit in \(M\) a
nonsingular principal Gram minor of size at least \(b_M-1\), where \(b_M\) is the dimension of its
ambient primitive generalized Tate space. In fact if the exhibited rank is \(r\), the radical is
totally isotropic inside a perfect space of dimension \(b_M-r\), so has dimension at most
\(\lfloor(b_M-r)/2\rfloor\). The ambient dimension here is read from the Frobenius polynomials and
hard Lefschetz. A different sufficient test is to attain an independently known upper bound for \(\dim
M\) by such a minor.

\subsubsection{Scope}\label{slopes:sec3.5}

For the bounded square criterion in \cite[\S2]{ThreeRanks}, the tested pairs have \(m=2d\) and \(i\) even
with \(2\le i\le2d\). If \(d=3\), formula \eqref{slopes:eq3.7} above is needed only for \(i=2\). The pairs \(i=4,6\)
have zero defect by \S\ref{slopes:sec3.3}. Hence, using that criterion, a minimal three-dimensional weight--monodromy
failure would force at least one of the three radicals in \eqref{slopes:eq3.7} on every strictly semistable
alteration of its square, after the prescribed base extension. Under the finite-field pole hypothesis
it would force at least one of the two radicals in \eqref{slopes:eq3.6}. The estimate itself is independent of the
square criterion.

Neither the divisor theorem nor the numerical pole equality gives in general that the indicated higher
primitive subspaces are nondegenerate. The Hodge standard conjecture for abelian varieties
\cite[Corollary 8.4]{OpenAICM} controls their own ample Lefschetz forms. An arbitrary isomorphism of
numerical motives with abelian summands does not by itself identify these geometric forms. The
remaining gap is a restricted intersection problem, even after granting the full pole formula.

\subsubsection{Why rationality alone is insufficient}\label{slopes:sec3.6}

A small linear example isolates the issue in \eqref{slopes:eq3.6}. On the primitive part of a formal diagram with
\(k=2\), take \(A=A_0=\mathbf Q\) with its usual form, and \(B=B_0=\mathbf Q^2\) with pairing
\[
         ((x,y),(x',y'))_B=xy'+yx'.
\]
Set all lower pieces to zero. Take \(U(1)=(1,0)\), so \(U^*(x,y)=y\). These rational spaces have
perfect forms and satisfy \eqref{slopes:eq3.3} and \(U^* U W=0\), since \(W=0\). Frobenius may act trivially after
the twists. But \(C=\mathbf Q\cdot(1,0)\) is its own radical and \(\Delta=1\). This attains \eqref{slopes:eq3.4}
exactly. No geometric realization is asserted. The example shows what the linear calculation would
have to exclude using geometry even if every generalized Tate space were supplied with a rational
cycle basis.

\par\endgroup

\unitsection{windows}{Shrinking windows and Lang--Trotter averages}{Shrinking trace windows}

For an elliptic curve over $\Q$ the normalized trace is $u_p=a_p/(2\sqrt p)$. At a given good prime the condition $a_p=r$ is equivalent to
\[
             \big|u_p-r/(2\sqrt p)\big|<1/(4\sqrt p).
\]
The interval moves with $p$ and its length tends to zero. The continuous test functions of Theorem~\ref{main:main} alone cannot distinguish counts on this scale. We first allow a short list of integers, then average the prediction over a window. The following sections return to single traces and to the primality of $p+1-a_p$.

\subsection{Trace bounds with a separate prediction in each class}\label{main:lists}

Use arithmetic Frobenius on torsion in this section. Consider a non-CM elliptic curve $E/\Q$ and \emph{any} Galois extension $L/\Q$ of group $A$, order $h$, with $R$ as in Theorem~\ref{main:exception}. Let $B=\log(2XhR)$ and $\mu_C=|C|/h$ for a conjugacy class $C$. Use unramified good primes in $(X,2X]$. Define
\[
 P_C(k)=\max_{\substack{S\subset\Z\\ |S|\le k}}
       \#\{p:\Frob_p\in C,\ a_p\in S\},\qquad
 Z_C=\#\{p:\Frob_p\in C,\ a_p=0\}.
\]
Thus $P_C(k)$ counts the primes accounted for by the $k$ most frequent traces \emph{in that class}. The sets attaining the maxima need have no relation to each other. Put
\[
  \|P\|_{j}=\left(\sum_C\mu_C|P_C/\mu_C|^j\right)^{1/j},\qquad
  \|P\|_\infty=\max_C |P_C/\mu_C|.
\]

\begin{thm}\label{main:listsbound}
Assume the Artin input \cite{OpenAIArtin}. Put $u_2=\sqrt h$ and $u_\infty=h$. For $j=2$ or $\infty$ suppose $Y=X/(u_j^2 B^2)\ge X^\delta$ with fixed $\delta>0$. Then for $1\le k\le Y^{1/4}$,
\[
   \frac{\log X}{X}\|P(k)\|_j\ll_{E,\delta}
                 \left(\frac{k^4}{Y}\right)^{1/5},
 \qquad
   \frac{\log X}{X}\|Z\|_j\ll_{E,\delta} Y^{-1/4}.
\]
The bounds hold also for a partition into unions of conjugacy classes, taking the maxima after grouping. In particular any lists of $o(Y^{1/4})$ traces per class account in total for $o(X/\log X)$ primes with $Y=X/(h B^2)\ge X^\delta$.
\end{thm}

\begin{proof}
Choose an auxiliary prime $\ell\asymp(kY)^{1/5}$ not dividing $h$. It can be taken arbitrarily large with $X$ by the prime number theorem, since at most $O(\log X)$ primes divide $h$. The open image theorem makes the mod-$\ell$ image $D=\GL_2(\mathbf F_\ell)$ for all sufficiently large $\ell$. Apply the product density estimate \eqref{main:producterror} to $D$ and $A$. Here $d_n$ is replaced by $|D|$, and the extra ramified primes divide $\ell$ times the fixed conductor, costing $O_E(\log X)$ in the logarithmic factor. In particular the implied constants there are uniform as $\ell$ varies, since only the finite Artin formula is needed.

The kernel in $D$ of the common quotient with $A$ contains $\mathrm{SL}_2(\mathbf F_\ell)$. Indeed the elementary unipotents have order $\ell$, so map trivially into a group of order dividing $h$, and they generate $\mathrm{SL}_2$. On each determinant fibre the fraction of matrices having any one trace is $O(1/\ell)$ uniformly. To see it, write a matrix with diagonal $x,t-x$ and determinant $d\ne0$. For fixed $x$ the product of its off-diagonal entries is specified, giving at most $2\ell-1$ possibilities in a fibre of total size $\ell(\ell^2-1)$ after all $x$ are allowed. Thus the conditional main term for any list is $O(Xk/\ell)$ and the unconditional density of the test set in $D$ is $O(k/\ell)$. The Cauchy--Schwarz step in \eqref{main:cellbound}, now using the determinant estimate in the main term, gives
\[
  (\log X)\|P(k)\|_j
       \ll_E Xk/\ell+u_j\sqrt{X k\ell^3}\,B .
\]
This holds for the maximizing lists simultaneously because the error density in \eqref{main:producterror} is formed before testing. The chosen value of $\ell$ gives the first assertion.

For $Z_C$ take $\ell\asymp Y^{1/4}$ coprime to $h$, and project to $\mathrm{PGL}_2(\mathbf F_\ell)$, which has order $O(\ell^3)$. Trace zero modulo $\ell$ is invariant under scalars, and the same conditional estimate holds by lifting to the determinant fibres. The bound becomes
$O_E(X/\ell+u_j\sqrt X\,\ell B)$ before division by $\log X$. This proves the second assertion. The maximum for a union is bounded by the sum of the constituent maxima, so the normalized bounds pass to partitions by Jensen's inequality. Cauchy--Schwarz gives the total assertion.
\end{proof}

The theorem controls concentration on finite lists with no restriction on the exponent or solvability of the label group. It supplies upper bounds. The single-trace main term would require finer information.

\subsection{Shrinking windows with many finite conditions}\label{main:windows}

Fix an elliptic curve $E/\Q$. For non-CM curves put $F=\Q$. In the CM case let $F$ be the imaginary quadratic endomorphism field. Write $\eta=1/[F:\Q]$. Work first with prime ideals $\mathfrak p$ of $F$, and put $p=N\mathfrak p$ at degree-one primes. In the CM case these primes lie over split rational primes apart from a finite set. Put $u_p=a_p/(2\sqrt p)$ with $a_p=p+1-\#E(\mathbf F_p)$. The density on $(-1,1)$ is
\[
 f(u)=
 \begin{cases}
  2\sqrt{1-u^2}/\pi&\text{without CM},\\
  1/(\pi\sqrt{1-u^2})&\text{over the CM field}.
 \end{cases}
\]
For a finite Galois extension $L/F$ write $D=\Gal(L/F)$, $h=|D|$, and $R$ for the product of rational primes below ramification. In the non-CM case suppose $D$ is nilpotent. In the CM case take $D$ abelian. Define
\[
   B=\log(2XhR),\quad 1\le H=o(\sqrt X),\quad \Delta=H/\sqrt X.
\]
\[
   \mathcal M=f(0)H\int_X^{2X}\frac{dt}{\sqrt t\log t},\qquad
   \lambda=
   \begin{cases}
     B\sqrt X/H^2 &\text{without CM},\\
     B/H&\text{with CM}.
   \end{cases}
\]
The parameter $H$ is the half-width in \emph{integer trace} units. Allow any centre $r$ with $|r|\le A_0H$, for a fixed $A_0>0$. For a union $C$ of conjugacy classes in $D$ set $\mu(C)=|C|/h$ and let $N(C)$ count degree-one good prime ideals with
\[
    X<p\le 2X,\qquad |a_p-r|\le H,\qquad \Frob_{\mathfrak p}(L/F)\in C.
\]
We omit primes over $R$ and the fixed bad primes. Either Frobenius convention can be used consistently. The following estimates use no bound on the exponent of $D$.

\begin{thm}\label{main:rms}
For any partition $\mathcal P$ of $D$ into nonempty unions of conjugacy classes, allowing $L,\mathcal P$ to vary with $X$,
\begin{equation}\label{main:L2}
 h\lambda^2=o(1)\quad\Longrightarrow\quad
 \sum_{C\in\mathcal P}\mu(C)
          \sup_{|r|\le A_0H}\left|\frac{N(C)}{\mu(C)\mathcal M}-1\right|^2=o(1).
\end{equation}
Thus relative asymptotics hold simultaneously outside cells of total group measure $o(1)$ carrying $o(\mathcal M)$ primes. For a single varying nonempty $C$, define
\[
 A(C)=\sum_{\chi\in\widehat D}\chi(1)
           |\langle\one_C,\chi\rangle_D|\le\sqrt{|C|}.
\]
The individual asymptotic $N(C)\sim\mu(C)\mathcal M$ holds if
$\lambda A(C)=o(\mu(C))$. The estimates are uniform along sequences satisfying the respective little-oh conditions.
\end{thm}

For abelian $D$, the individual singleton condition costs $h\lambda$ and the mean-square condition costs $\sqrt h\,\lambda$. For nonabelian $D$, \eqref{main:L2} weights the classes by their sizes. The individual character estimates are closely related to Chen \cite[Sections 12--13]{ChenW}. We give the analytic argument to specify the hypotheses and pass to simultaneous relative counts. The smoothing and finite Fourier argument also explain the losses in the width.

\subsubsection{Uniform explicit formula}

\begin{lem}\label{main:explicit}
For a fixed $W\in C_c^\infty(0,\infty)$ and $\chi\in\widehat D$ we have
\begin{align}
 &\sum_{\mathfrak p}(\log N\mathfrak p)\,W(N\mathfrak p/X)
      \chi(\Frob_{\mathfrak p})\, b_n(\mathfrak p)\nonumber\\
 &\quad=\one_{\{n=0,\chi=1\}} X\int W(t)\,dt
    +O_{E,W}\left(d_n\chi(1)\sqrt X\,[B+\log(2+|n|)]\right).\label{main:exp}
\end{align}
Without CM, $n\ge0$, $b_n=\sin((n+1)\theta)/\sin\theta$ with $\cos\theta=u_p$, and $d_n=n+1$. With CM take $n\in\Z$, $b_n$ the $n$th power of the unitary CM Hecke character, and $d_n=1$. The sum may be restricted to degree-one primes. For $n=0$ the same assertion holds over any fixed number field for every finite Galois group, with implied constant depending on the base field and $W$.
\end{lem}

\begin{proof}
Write $d=d_n\chi(1)$. For $n=0$ use \cite{OpenAIArtin}, with the Dedekind zeta function for the trivial character. In the CM case use Hecke $L$-functions. The nonconstant powers have nonzero infinity type. The right half-plane zero exclusion for these twists follows from \cite[Theorem 9.2]{OpenAIBSD} after normalizing the algebraic Hecke characters. Negative powers use the conjugate CM character. Equivalently use Corollary~\ref{main:Euler} for the circle with a finite label. The functional equation for the dual gives the other half.

For $n>0$ without CM write $\chi=\operatorname{Ind}_J^D\xi$ with $\xi$ linear. This is possible since a finite nilpotent group is supersolvable and hence monomial \cite{Isaacs}. Every subgroup of a finite nilpotent group is subnormal, and a subnormal series can be refined to cyclic factors of prime order. Consequently $L^J/\Q$ admits a tower of cyclic extensions of prime degree. Use the cuspidal $\operatorname{Sym}^n E$ of Newton--Thorne \cite{NewtonThorne} in unitary normalization, followed by cyclic base change along this tower \cite{ArthurClozel,Henniart} and the Hecke twist $\xi$.

Cuspidality persists at each step. A failure would give a nontrivial cyclic self-twist by the cyclic base change criterion. At the unramified places its trace identity transfers by Chebotarev to the symmetric power of the Tate module, before unitary normalization. That system remains absolutely irreducible on every finite-index subgroup by Serre's open image theorem \cite{SerreOpen}. An intertwiner would commute with the kernel of the twisting character and hence be scalar, which forces the character to be trivial. Here the determinant twist used in normalization is common on both sides.

By local compatibility and induction of local factors the resulting completion over $L^J$ has the required good Euler factors over $\Q$. At the level of Weil--Deligne parameters this uses
$\operatorname{Ind}(\operatorname{Res} V\otimes\xi)=V\otimes\operatorname{Ind}\xi$.
The standard cuspidal completion is entire. The joint compact group is a product because the finite-index kernel of the finite label still has Zariski-dense image in $\GL_2$. The missing finite reciprocal polynomials have no zeros in $\Re s>0$ by temperedness of the normalized local parameters, also after restriction and finite twist. For the incomplete product, Corollary~\ref{main:Euler} applies since the joint compact group is $\mathrm{SU}(2)\times D$ and the tensor of the indicated irreducibles is nontrivial. Thus the completion has no zeros on $\Re s>1/2$. Apply the same argument to the dual and reflect by the functional equation. This proves the zero location for every $n,\chi$ individually. No uniformity of the constants in the pure class law is used.

For precision about conductors, all completions have degree $O_F(d)$ over $\Q$, archimedean shifts of size $O(1+|n|)$ with nonnegative real parts, and finite conductor $Q$ satisfying
\[
                        \log Q\ll_{E,F} d\log(2hR).
\]
Indeed at a fixed bad place the inertia of the elliptic parameter has bounded largest wild break. The same bound holds on its symmetric powers since a subgroup acting trivially still acts trivially. The tame and monodromy terms are bounded by a constant times dimension. For a tensor product the normalized codimension of invariants is at most the sum of those for the two factors, by tensoring invariant spaces. Bound the finite-image term by twice the normalized regular conductor as in \eqref{main:fourier}, and apply the conductor-discriminant formula. The same reasoning applies to powers of the CM character. All these estimates are local on the original fixed field, so the length of the inducing tower does not enter the constant.

After clearing the possible poles, the completions are entire of order at most one by the standard theory for cuspidal and Hecke functions. For Artin functions one can also use Brauer induction, since an entire quotient of order-one functions has order at most one. For clarity, the smooth explicit formula uses the bound
\[
 \#\{\rho:|\Im\rho-T|\le1\}
 \ll_{F} \log Q+d\log(3+|n|+|T|)
\]
with multiplicity. It follows by taking the real part of the logarithmic derivative of the completed function at $2+iT$ in its Hadamard product, cancelling the constant by the functional equation. The gamma derivatives are bounded by Stirling's formula and the absolutely convergent Euler derivative is $O_F(d)$. Each zero in the box contributes a positive bounded-below Poisson kernel. The possible poles at zero and one contribute $O(1)$. Mellin inversion for the negative logarithmic derivative gives the pole term and the zero contribution $-\sum_\rho X^\rho\widehat W(\rho)$, where $\widehat W(s)=\int W(t)t^{s-1}dt$. The rapid decay of $\widehat W$ and the unit-box bound give the error in \eqref{main:exp}. More explicitly the contour may be moved to the left for the completed derivative using its functional equation, with the gamma terms evaluated on $\Re s=1/2$ at cost $O_{F,W}(d\sqrt X\log(3+|n|))$. This is the usual smooth explicit formula \cite[Chapter 5]{IwaniecKowalski}. Removing powers of exponent at least two, higher residue degrees and the omitted primes costs $O_{F,W}(d(\sqrt X\log(2X)+\log R+1))$ by the local bounds. This proves \eqref{main:exp}.
\end{proof}

\subsubsection{Class averages and sharp windows}

\begin{proof}[Proof of Theorem~\ref{main:rms}]
Start with fixed smooth compactly supported profiles $W(t)$ for $t>0$ and $P(z)$ on $\R$. Weight the primes by
\[
              (\log p)W(p/X)\,P(u_p/\Delta).
\]
On the circle the test $P(\cos\theta/\Delta)$ has Fourier coefficients bounded by
$O_{P,A}(\Delta(1+|n|\Delta)^{-A})$ for each $A>0$, by its support and integration by parts. The same bound holds for the $\mathrm{SU}(2)$ character coefficients, which are differences of two circle coefficients. Its mean is $\int P(u/\Delta)f(u)\,du$. Summing \eqref{main:exp} gives the main term for the trivial character and error $O_{E,W,P}(\chi(1)\mathcal E)$ for each character, where
\[
 \mathcal E=\begin{cases}\sqrt X B/\Delta&\text{without CM},\\
                            \sqrt X B&\text{with CM}.\end{cases}
             \qquad \frac{\mathcal E}{X\Delta}=\lambda .
\]
In particular $\log(2+\Delta^{-1})\ll B$. The same bounds hold for any fixed finite sum of product profiles.

Spread the mass of each prime uniformly over its conjugacy class and take the density with respect to uniform probability on $D$. After subtracting the constant main term, its squared $L^2$ norm is $O(h\mathcal E^2)$ by character orthogonality and $\sum\chi(1)^2=h$. Averaging on the cells of any partition as in the theorem contracts this norm. For an individual cell the error in its total mass is $O(A(C)\mathcal E)$. The asserted bound on $A(C)$ follows from Cauchy--Schwarz.

In coordinates $(t,z)=(p/X,u_p/\Delta)$ the desired domains, with $c=r/H$, are
\[
                  1<t\le2,\qquad |2\sqrt t\,z-c|\le1 .
\]
Each boundary has planar measure zero. For any fixed tolerance take a finite mesh of $[-A_0,A_0]$ and change the right side at each mesh centre by plus and minus the mesh size. These enlarged and contracted sets bound every intermediate set and have uniformly small area gap. Bracket their indicators by nonnegative finite sums of smooth product functions with integral gap below that tolerance. For instance use a rectangular mesh and a smooth nonnegative partition of unity, including all boundary rectangles only in the upper sum. The limiting integral is against $f(0)\,dt\,dz$ after division by $X\Delta$, by continuity at zero. Its value is $f(0)\int_1^2 t^{-1/2}dt$. The upper and lower density errors in $L^2$ both tend to zero in these units under \eqref{main:L2}. The section length in $z$ is independent of $c$. The maximum over a fixed finite mesh is controlled in $L^2$ by the sum of the finitely many norms. The positive and negative parts of the sharp discrepancy are bounded by those of the two approximations plus the tolerance. Let the tolerance tend to zero. The same sandwich works for a single cell after dividing by its expected mass. Finally $\log p/\log X=1+O(1/\log X)$ throughout the interval, giving the stated $\mathcal M$. Markov's inequality and Cauchy--Schwarz give both exceptional-cell assertions.
\end{proof}

\subsection{Averaging the actual Lang--Trotter constants}\label{main:averages}

Use arithmetic Frobenius on the torsion of $E$, so its trace is $a_p$ modulo $d$ at good primes $p\nmid d$. Set $G_d=\Gal(F(E[d])/F)$ and
\[
  D_d(b)=\frac{\#\{g\in G_d:\tr g=b\bmod d\}}{|G_d|},\quad
  \mathfrak D(t)=\lim_{j\to\infty} j!\,D_{j!}(t),\quad
  C_{E,t}=\eta f(0)\mathfrak D(t).
\]
The convention is $D_1=1$. The last two expressions concern all integers without CM and $t\ne0$ with CM. This is the normalization in which the predicted fixed-trace count up to $X$ is $C_{E,t}\sqrt X/\log X$ \cite{LangTrotter,BaierJones}. Write $\sum^*$ for omission of $t=0$ only in the CM case. For any dyadic prime interval let
\[
 \pi_t(X,2X)=\#\{X<p\le2X:p\text{ good},\ a_p=t\},\qquad
 I_X=\int_X^{2X}\frac{du}{2\sqrt u\log u}.
\]
Define
\[
 P_b=\sum_{\substack{|t-r|\le H\\t\equiv b\bmod d}}^{*}\pi_t(X,2X),
 \qquad
 Q_b= I_X \sum_{\substack{|t-r|\le H\\t\equiv b\bmod d}}^{*} C_{E,t}.
\]
Here $|r|\le A_0 H$, $H\to\infty$, $H=o(\sqrt X)$ and $1\le d\le\sqrt X$. For non-CM curves impose the nilpotence condition on $G_d$ when $d>1$. It holds, for example, for all powers of two when the curve has a rational point of order two. In that case the image modulo two has order at most two and the kernel above it is a $2$-group. For CM curves over $F$ all $G_d$ are abelian.

\begin{thm}\label{main:average}
For each entry $T$ in the table the corresponding assertion holds if $H/T\to\infty$.
\[
\begin{array}{c|c|c}
 & P_r\sim Q_r \text{ for fixed admissible }r&
                \text{simultaneous mean square}\\ \hline
 \text{non-CM} & X^{1/4}d^{5/4}\sqrt{\log X}
                & X^{1/4}d\sqrt{\log X}\\[2pt]
 \text{CM} & d^{3/2}\log X & d\log X
\end{array}
\]
Admissible means $C_{E,r}>0$. In the first row at $r=0$ the individual condition improves to $X^{1/4}d\sqrt{\log X}=o(H)$. The simultaneous conclusion is
\begin{equation}\label{main:rel}
   \sum_{b:D_d(b)>0}D_d(b)
     \sup_{|r|\le A_0H}\left|\frac{P_b-Q_b}{2\eta f(0)H I_X D_d(b)}\right|^2=o(1).
\end{equation}
For $d=1$ the first formula holds for every fixed centre $r$, including zero, with the indicated exclusion in the CM sum.
\end{thm}

\begin{proof}
We first need a uniform local calculation. In the manner of \cite[Sections 4--5]{BaierJones}, fix an adelic level $M_0$ for the image over $F$ and take $M=2M_0$, enlarging $M_0$ to include $2$ and the CM discriminant primes if relevant. Away from this level the full local groups are $\GL_2(\Z_\ell)$ or the units of the local CM order. In the level group lifting beyond $M_0$ fills an additive coset in the matrix ring or the order. The trace image of the additive lattice is all of $\Z_\ell$ in the matrix case and contains $2\Z_\ell$ in the CM case. Thus beyond $M$ each additional trace digit is uniform conditional on earlier digits. This applies also to the marginal at any divisor of the level, by conditioning first at $M_0$ and averaging the other fixed digits.

For $\ell\nmid M$ write $L_\ell^0,L_\ell^1$ for $\ell D_\ell(t)$ according as $\ell\mid t$ or $\ell\nmid t$. Counting invertible matrices of a given trace, or units of the split or inert quadratic algebra, gives
\[
\begin{array}{c|cc}
     &L_\ell^0&L_\ell^1\\ \hline
 \text{non-CM}&1+1/(\ell^2-1)&1-1/((\ell-1)(\ell^2-1))\\
 \text{CM}&1+\chi_F(\ell)/(\ell-\chi_F(\ell))&
 1-\chi_F(\ell)/((\ell-1)(\ell-\chi_F(\ell)))
\end{array}
\]
where $\chi_F$ is the quadratic character of $F$. Thus
\[
 \mathfrak D(t)=MD_M(t)\prod_{\ell\nmid M}L_\ell^1
                  \sum_{k\mid t}c_k,\qquad
 c_k=\prod_{\ell\mid k}(L_\ell^0/L_\ell^1-1)
\]
for squarefree $k$ prime to $M$, with $c_k=0$ otherwise. All positive integers divide $0$. The coefficient sum at zero is absolutely convergent without CM. We have $|c_k|\le\prod_{\ell\mid k}(\ell^{-a}+O(\ell^{-a-1}))$ with $a=2$ without CM and $a=1$ with CM. In the latter case $\sum_{k\le T}|c_k|\ll_E\log(2T)$ by the Euler product and Mertens' estimate. Also $\sum_{k>T}|c_k|/k\ll_E 1/T$ in that case. To see the tail estimate, bound $k|c_k|$ by $\sum_{j\mid k}C^{\omega(j)}/j$ for a fixed $C$, where $\omega(j)$ counts distinct prime factors. This has bounded average by convergence of $\sum C^{\omega(j)}/j^2$.

For each $k$ and each fixed residue modulo $M$, the conditions modulo $M,d,k$ select either an empty set or a progression of spacing $\operatorname{lcm}(M,d,k)$. Replacing its count by length times density costs $O(1)$. In the CM case truncate at $k\le H+|r|$ before replacing, omitting $t=0$ in each count. The density tail costs $O_E(1)$ by the preceding estimate. To identify the resulting density with $D_d(b)$, at the level use the marginal of $D_M$ with uniform further digits, and away from the level use
$(L_\ell^0+(\ell-1)L_\ell^1)/\ell=1$ for primes not dividing $d$, and the prescribed local factor divided by $\ell^{v_\ell(d)}$ otherwise. Absolute convergence after taking densities justifies the product. We obtain uniformly in $b,d$
\begin{equation}\label{main:local}
 \sum_{\substack{|t-r|\le H\\t\equiv b\bmod d}}^{*}\mathfrak D(t)
   =2H D_d(b)+
  \begin{cases}O_E(1)&\text{without CM},\\
                O_{E,A_0}(\log(2H))&\text{with CM}.\end{cases}
\end{equation}

Apply Theorem~\ref{main:rms} with cells given by the trace modulo $d$. In the CM case each split rational prime contributes twice and inert primes have trace zero. A good split prime has nonzero trace away from ramification, since a trace-zero Frobenius in the CM field would have square $-p$. In both cases $\eta\mathcal M=2\eta f(0)H I_X$. Also $B\ll_E\log X$ and $h\le d^4$ or $d^2$ respectively. For fixed admissible $r$, $D_d(r)\asymp_{E,r}1/d$ by the local products. The trace fibre has size at most $d^3$ without CM and at most $2d$ with CM by linearity of the trace on the order. These give the first column by the individual bound of Theorem~\ref{main:rms} and \eqref{main:local}. For non-CM trace zero the indicator factors through the quotient by scalars in $G_d$. This scalar subgroup has order $\gg_E\varphi(d)$ by open image. Moreover in the full matrix group the fibre has size at most $d^3\prod_{\ell\mid d}(1-1/\ell)$ by the local count above. Its image in the quotient therefore has size $O_E(d^2)$, improving $A(C)$ to $O_E(d)$. Pullback preserves its character norm.

For the second column use \eqref{main:L2}. To replace the main terms by $Q_b$ in mean square it suffices to have
$\sum_{b:D_d(b)>0}D_d(b)^{-1}\ll_E d^2$.
At the level this costs a bounded factor. Away from it, after dividing the local sum by $\ell^{2v_\ell(d)}$ the factor is
\[
  \ell^{-1}(L_\ell^0)^{-1}+(1-\ell^{-1})(L_\ell^1)^{-1}
                     =1+O(\ell^{-2}).
\]
The bound follows. The root mean square contribution of \eqref{main:local} is $O_{E,A_0}(d\log(2H)/H)$ or better. It tends to zero in both ranges. This proves \eqref{main:rel}.
\end{proof}

\paragraph{Scope.}
The case $\mathfrak D(r)=0$ for an allowed fixed trace follows from the same local calculation. The positive Euler factors leave $D_M(r)=0$, so only finitely many primes can contribute. The positive-constant part of the fixed-trace conjecture requires isolating one integer. The estimates above do not have that precision.

\subsection{Single traces and local obstructions}\label{app:obstructions}
David and Pappalardi \cite{DavidPappalardi} average a fixed-trace problem over curves. Theorem~\ref{main:average} fixes the curve and averages over integer traces. Neither averaging operation yields a single admissible trace for a single curve by specialization. The vanishing case does admit a direct decision.

\begin{cor}[A finite obstruction without CM]\label{app:zeroC}
For a non-CM elliptic curve over $\Q$ fix a level $M$ for the adelic image as in the proof of Theorem~\ref{main:average}. Then $C_{E,t}=0$ if and only if $D_M(t)=0$. In that case every good prime of trace $t$ divides $M$. In particular $C_{E,0}>0$.
\end{cor}
\begin{proof}
Lifting in the level group and taking the product outside it give
\[
 C_{E,t}=\frac{2M}{\pi}D_M(t)
 \prod_{\substack{\ell\nmid M\\\ell\mid t}}\frac{\ell^2}{\ell^2-1}
 \prod_{\ell\nmid Mt}\left(1-\frac1{(\ell-1)(\ell^2-1)}\right).
\]
Both products converge to positive numbers, including at $t=0$ when the second is empty. The congruence at every good $p\nmid M$ is represented in $G_M$. Finally complex conjugation has eigenvalues $1,-1$ on the Tate module, giving trace zero at every level.
\end{proof}
The CM analogue for $t\ne0$, also with a congruence on the prime, is Theorem~\ref{cm:t:main}.

\subsection{What trace distributions leave undetermined}\label{main:limits}

The following statement concerns local data. It does not construct an elliptic curve with modified traces.

\begin{prop}\label{main:synthetic}
Fix a non-CM curve $E/\Q$. For every locally admissible integer $t$ prescribe a finite constant $c_t\ge0$. There exist integer traces $a'_p$ with $|a'_p|<2\sqrt p$ at good primes, with the following simultaneous properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every fixed $d$, $a'_p\equiv a_p\bmod d$ eventually. Even the original Frobenius matrix modulo $d$ admits local lifts with the new trace and determinant $p$ eventually.
\item With $a'_p$ substituted in the angular tests and the original finite labels retained, the estimates \eqref{main:exp} and Theorem~\ref{main:rms} hold. Theorem~\ref{main:average} remains valid even when the congruence is computed from $a'_p$ itself.
\item For $c_t>0$, the number of $p\le x$ with $a'_p=t$ is asymptotic to $c_t\sqrt x/\log x$. For $c_t=0$ it is finite.
\end{enumerate}
\end{prop}
\begin{proof}
Write $X=2^j$. On $[X,2X)$ choose an integer $k=k(j)$ increasing to infinity sufficiently slowly. Put $m=M k!$ and $T=m^2$. Require $T\le\sqrt{\log X}$, $k\le\log\log X$ and $\sum_{|t|\le k}c_t\le\sqrt{\log X}$, with zero used for inadmissible $t$. Divide the block into $k$ equal intervals $[a,b)$. For every indicated admissible $t$ in each interval choose disjointly
\[
             \left\lfloor c_t\left(\frac{\sqrt b}{\log b}
                                  -\frac{\sqrt a}{\log a}\right)\right\rfloor
\]
primes with $a_p\equiv t\bmod T$, and put $a'_p=t$ there. For each fixed $k$ these choices are possible on every sufficiently large block by Chebotarev and positivity of $D_T(t)$. Taking increasing thresholds for $k$ enforces all the requirements. There are $O(\sqrt X/\sqrt{\log X})$ chosen primes per block.

On all other primes of the block add $T$ to traces of absolute value at most $T/3$, leaving all others alone. The Hasse bound holds for large blocks. Every fixed trace is eventually produced only at its designated primes. For a fixed $t$, rounding contributes $O(\log x\log\log x)$ up to $x$ and the last incomplete subinterval costs $O_t(\sqrt x/(k\log x)+1)$. This proves (iii).

For (i) every change $\tau$ is divisible by $m^2$. At $\ell^a\Vert m$ write the local matrix as $\bigl(\begin{smallmatrix}u&b\\ c&v\end{smallmatrix}\bigr)$. Replace $v$ by $v+\tau$ and add $y,z$ to $b,c$. The determinant condition is $(b+y)z+cy=u\tau$. If $v_\ell(b)\le a$, take $y=0,z=u\tau/b$. If $v_\ell(c)\le a$, take $z=0,y=u\tau/c$. Otherwise take $y=\ell^a$ and $z=(u\tau-cy)/(b+y)$. In each case $y,z\in\ell^a\Z_\ell$. The fixed level remains unchanged. This is a local lifting assertion for primes away from $p$.

At unchosen primes where traces move, the angles stay in a compact subinterval of $(0,\pi)$. There the derivative of the $n$th symmetric power character is $O(n+1)$. The angular displacement is $O(T/\sqrt X)$. At chosen primes the character is bounded by $n+1$ everywhere. Using $|\chi|\le\chi(1)$ and the prime number theorem, the change in \eqref{main:exp} is
$O_{E,W}((n+1)\chi(1)\sqrt{X\log X})$, uniformly in the finite label. The proof of Theorem~\ref{main:rms} therefore still applies to the original labels.

For the last assertion of (ii), set $H_0=X^{1/4}\sqrt{\log X}$. The majorant proof of Theorem~\ref{main:rms} with trivial label and $H=H_0$ gives an upper bound $O_E(H_0\sqrt X/\log X)$ for the number of original traces with $|a_p|\le H_0$. Here the error is bounded on the main scale, which suffices for an upper bound. This also bounds the total number of modified primes in $[X,2X]$. Without CM every positive $D_d(b)$ is $\gg_E1/d$ by the local factors. The change in any one normalized cell count is $O_E(dH_0/H)$, tending to zero in all stated ranges. Inadmissible residue cells stay empty for large $X$ since the fixed level is preserved and all trace residues occur away from it. This proves (ii).
\end{proof}

The proposition preserves the displayed prime estimates with original labels and eventual compatibility at each fixed level. It does not impose a single global Galois representation with these traces or exact simultaneous compatibility with the original matrices at levels growing with $p$. Those are additional arithmetic constraints. In particular the proposition gives no counterexample to Lang--Trotter.

\unitsection{moving}{Small traces and moving intervals without CM}{Small traces and moving intervals}

The cost of detecting a trace depends on how far its normalized value moves as the prime varies. Near zero, even symmetric powers suffice for a symmetric majorant. Away from zero we also use odd degrees. When a congruence is imposed, the necessary analytic statements about twists are specified in \S\ref{noncm:inputs}. The argument there from cyclic base change covers certain finite groups and leaves the general twist hypothesis explicit.

\subsection{Bounds at the centre and away from it}

Throughout, $E/\Q$ is a fixed elliptic curve without complex multiplication. Write $a_p=p+1-\#E(\F_p)$ at good primes, $a_p=2\sqrt p\cos\theta_p$ and
\[
 f(u)=\frac{2}{\pi}\sqrt{\max(0,1-u^2)},\qquad
 U_m(\cos\theta)=\frac{\sin((m+1)\theta)}{\sin\theta}.
\]
All prime counts omit the bad primes. Our analytic assumptions and their relation to the December 2026 archive are specified in Section~\ref{noncm:inputs}. None of the numerical bounds are asserted unconditionally.

\begin{thm}\label{noncm:central}
Assume the Riemann hypothesis for every $\Sym^{2j} E$, $j\ge1$. For any $h=h(x)\ge0$ with $h=o(x^{1/4}\sqrt{\log x})$,
\begin{equation}\label{noncm:small}
 \#\{p\le x: |a_p|\le h\}\le
       (C_*+o(1))\frac{x^{3/4}}{\sqrt{\log x}},
 \qquad
 C_*=\frac{\pi}{\sqrt8}\sqrt{\frac{18}{5\,\AGM(1/2,11/2)}}<1.396 .
\end{equation}
Here $\AGM$ denotes the arithmetic-geometric mean.
\end{thm}

In particular the bound holds for every fixed nonzero trace, and counts all traces in the displayed range together. Pham \cite[Theorem~1.3]{Pham} obtained a conditional constant $1.6904$ for zero trace and a leading constant $5.8054/2$ for a fixed nonzero trace in this normalization. We change both the angular polynomial and the estimate for the zeros. We make no claim of optimality among all majorants.

For a fixed finite Galois extension $L/\Q$ with group $G$ let $w$ be a nonnegative class function and put
\[
 \delta(w)=|G|^{-1}\sum_{g\in G} w(g),\qquad
 \mathcal A(w)=\sum_{\chi\in\widehat G}\chi(1)|\langle w,\chi\rangle_G|.
\]
Here and below use arithmetic Frobenius and omit ramification when using a finite label.
\begin{thm}\label{noncm:finite}
Under the even-power twisted hypotheses of Section~\ref{noncm:inputs}, the estimate \eqref{noncm:small} holds with each prime weighted by $w(\Frob_p)$ and with constant
$C_*\sqrt{\delta(w)\mathcal A(w)}$. In particular, if the mod-$2$ image of $E$ is $S_3$, one may use $2C_*/3<0.931$ for the odd traces in \eqref{noncm:small}.
\end{thm}

\begin{proof}[Deduction for odd traces]
In $\mathrm{GL}_2(\F_2)=S_3$ the odd traces are the two $3$-cycles. Their indicator has character coefficients $(1,1,-1)/3$ on the trivial, sign and degree-two characters, respectively. Thus $\delta=1/3$ and $\mathcal A=4/3$. For cyclic image of order three the same test gives $\delta=2/3$, $\mathcal A=4/3$. Smaller images of order at most two admit no such traces away from the omitted primes.
\end{proof}

For the moving intervals write
\[
 G_d=\Gal(\Q(E[d])/\Q),\quad
 D_d(b)=\frac{\#\{g\in G_d:\tr g=b\bmod d\}}{|G_d|},\quad
 C_{E,t}=f(0)\lim_{j\to\infty} j!\,D_{j!}(t),
\]
with $D_1=1$. These are the constants of Lang and Trotter \cite{LangTrotter,BaierJones} in the normalization predicting $C_{E,t}\sqrt x/\log x$ primes up to $x$ for an admissible fixed $t$. Let $r$ be real, $H\ge0$, and put $I=[r-H,r+H]$ and $R=|r|+H$. Write
\begin{align*}
 P_b&=\#\{X<p\le2X:a_p\in I,\ a_p\equiv b\bmod d\},\\
 Q_b&=\sum_{\substack{t\in I\cap\Z\\t\equiv b\bmod d}}C_{E,t}
   \int_X^{2X}\frac{f(t/(2\sqrt s))}{f(0)}
                               \frac{ds}{2\sqrt s\log s}.
\end{align*}
We use the full varying archimedean profile of Baier and Jones \cite{BaierJones}.

\begin{thm}\label{noncm:moving}
Assume the hypotheses of Section~\ref{noncm:inputs} for all degrees, including zero, and the division fields in use. Let $d\le X$, $\delta=D_d(b)>0$,
$w(g)=\one_{\tr g=b\bmod d}$ on $G_d$ and $\mathcal R=\mathcal A(w)/\delta$. Put
\begin{equation}\label{noncm:threshold}
 T=X^{1/4}(\mathcal R\log X)^{1/2}
       +X^{1/5}R^{1/5}(\mathcal R\log X)^{2/5}.
\end{equation}
If $R\ll\sqrt X$, $H=o(\sqrt X)$ and $T=o(H)$, then
\[
                 P_b=Q_b+o\bigl(\delta H\sqrt X/\log X\bigr).
\]
In particular $P_b\sim Q_b$ if also $|r|\le(2\sqrt2-\eps)\sqrt X$ with fixed $\eps>0$. These conclusions are uniform in moving centres, widths and the indicated congruences, in the sense that they hold on every sequence satisfying the conditions.
\end{thm}

For $d=1$ the first term of~\eqref{noncm:threshold} is the central scale from \S\ref{main:averages}. The second term accounts for movement of the centre across the prime interval. Thus $H/(X^{3/10}(\log X)^{2/5})\to\infty$ suffices throughout $|r|\le2\sqrt X$. For varying $d$ one can use $\mathcal R\ll_E d^{5/2}$, as shown below. Nilpotent division images are among those covered by the archive inputs. We do not assume nilpotence for arbitrary $d$.

\begin{thm}\label{noncm:rms}
Under the same analytic hypotheses and with $d\le X$, let $H\le R_0\ll\sqrt X$ and form $T_0$ from~\eqref{noncm:threshold} with $R=R_0$ and $\mathcal R=\sqrt{|G_d|}\le d^2$. If $T_0=o(H)$ and $H=o(\sqrt X)$, then
\[
 \sum_{b:D_d(b)>0}D_d(b)
  \sup_{|r|\le R_0-H}
    \left|\frac{P_b-Q_b}{D_d(b) H\sqrt X/\log X}\right|^2=o(1).
\]
In particular one may choose the centre separately for each residue class.
\end{thm}

\begin{cor}\label{noncm:uniform}
Under the analytic hypotheses of Theorem~\ref{noncm:moving} for $d=1$, uniformly for integers $r$,
\[
 \#\{p\le x:a_p=r\}
  \ll_E \frac{x^{3/4}}{\sqrt{\log x}}
       +\frac{x^{7/10}|r|^{1/5}}{(\log x)^{3/5}}\qquad(x\ge3).
\]
\end{cor}
The corollary will follow from the quantitative smooth estimate used to prove Theorem~\ref{noncm:moving}. Taking $H=0$ in the asymptotic of that theorem is not justified.

\subsection{Analytic hypotheses and uniformity}\label{noncm:inputs}

For $\chi\in\widehat G$ and $m\ge0$ use the unitary normalization of
$L(s,\Sym^m E\otimes\chi)$. At unramified good primes the coefficient of $p^{-s}$ in $-L'/L$ is $(\log p)U_m(\cos\theta_p)\chi(\Frob_p)$. We require the standard completion of degree $D=(m+1)\chi(1)$, with functional equation relating the dual at $1-s$, entire of order at most one after clearing the simple poles at $0,1$ for $(m,\chi)=(0,1)$ only. We assume all its zeros are on $\Re s=1/2$. We use the local bounds
\begin{equation}\label{noncm:conduct}
 \log Q\ll_E D\log(2d),\qquad
 0\le \kappa_j\le m+2,\quad \kappa_j\in\tfrac12\Z,\qquad
 |\Lambda_{m,\chi}(p^k)|\le D\log p,
\end{equation}
where $Q$ is the conductor, the gamma factors are $\Gamma_\R(s+\kappa_j)$ and $\Lambda_{m,\chi}$ denotes the coefficients of $-L'/L$. For a fixed label outside the division field setting, replace $\log(2d)$ by a constant depending on $L$.

Theorems~\ref{noncm:central} and~\ref{noncm:finite} need these hypotheses only for $m$ positive and even. The degree-zero term there uses ordinary Chebotarev. In Theorem~\ref{noncm:central} the label is trivial, so the analytic properties apart from zero location follow from symmetric power functoriality \cite{NewtonThorne} and the usual local factors, as in \cite{Pham}. The zero assumption in this case is the even part of \cite[Theorem~1.3]{OpenAIElliptic}.

Here is a sufficient route for the twists using the archive as a conditional input. It applies whenever each irreducible character is induced from a linear character of a subgroup reached from $G$ by descending through normal inclusions of prime index. This holds for finite nilpotent groups, by monomiality and subnormality, and directly for $S_3$ using the degree-two induction from $A_3$.
For $m>0$ take the cuspidal $\Sym^m E$ of \cite{NewtonThorne}, perform cyclic base change along this tower \cite{ArthurClozel} and twist by the finite Hecke character. Cuspidality persists. Otherwise a nontrivial cyclic self-twist at some step would give a corresponding self-twist of the symmetric power Tate module by Chebotarev and semisimplicity. By Serre's open image theorem \cite{SerreOpen}, that representation stays absolutely irreducible over every finite extension. An intertwiner commuting with the kernel of the twist would be scalar, a contradiction. Induction of local parameters identifies the completion over the inducing field with the required one over $\Q$.

Theorem~9.2 of \cite{OpenAIBSD} applied to the symmetric power Tate module and the dual Artin representation gives absence of zeros on $\Re s>1/2$ for the incomplete normalized product. Its Tate multiplicity is zero by the same irreducibility on the kernel of the finite label. The omitted local factors are regular and nonzero there by temperedness, and reflection using the dual gives the other half. For $m=0$ use the Artin hypothesis \cite[Theorem~1.1]{OpenAIArtin}, including the zeta case. Related mixed product results are in \cite[\S12]{ChenW}. The application to the twisted $L$-functions in this section is outside the formal proof.

For clarity, the conductor bound is uniform on the original field. At a fixed bad prime the inertia of the elliptic parameter has bounded largest wild break, unchanged as an upper bound on symmetric powers. Tame and monodromy costs are at most a constant times dimension. In a tensor product the normalized codimension of invariants is at most the sum for the factors. For a finite image the normalized codimension on each ramification subgroup is at most twice that in the regular representation, as the latter is at least $1/2$ for nontrivial subgroups. The conductor-discriminant formula thus bounds the finite-label term by twice the logarithm of the root discriminant of $\Q(E[d])$. This is $O_E(\log(2d))$ since ramification is confined to primes dividing $dN_E$, the degree is at most $d^4$, and the local different bound for ramification index $e$ gives normalized exponent at most $1+v_p(e)$. The local shifts and coefficient bound in~\eqref{noncm:conduct} follow from the archimedean parameters and temperedness, also after restriction and finite twist. This argument requires no uniform constants in the archive comparison results.

\subsubsection*{Consequences for rational torsion and isogenies}

Here are further applications of Theorem~\ref{noncm:finite} requiring only abelian twists of the positive even powers. Throughout, the trace size restriction is as in~\eqref{noncm:small}. For a coset of a subgroup of index $j$ in a finite abelian group, the indicator has $j$ nonzero Fourier coefficients of modulus $1/j$ by orthogonality. Thus the bound has constant $C_*/\sqrt j$.

If a curve in the rational isogeny class has a rational torsion subgroup of order $n$, traces $a_p\equiv r\bmod n$ have constant $C_*/\sqrt{\varphi(n)}$ when $(r-1,n)=1$, and occur only finitely often otherwise. Indeed reduction of the subgroup is injective away from bad primes and primes dividing $n$, and good-prime counts agree under isogeny. Hence $p\equiv r-1\bmod n$, a singleton condition in the cyclotomic group. One may likewise take the least common multiple of the orders from any finite list of such curves.

Suppose instead that $E$ has a rational cyclic isogeny of degree $n>2$. In a basis with first vector generating its kernel, the diagonal characters $u,v$ on $E[n]$ give a finite abelian image $A\subseteq((\Z/n)^\times)^2$. Traces divisible by $n$ have constant $C_*/\sqrt j$ with $j=|\operatorname{im}(u/v)|\ge2$, since $u/v=-1$ is a coset condition, satisfied by complex conjugation. For any residue $r$ put $s=\#\{(u,v)\in A:u+v=r\}$. By Parseval and Cauchy--Schwarz the indicator has $\mathcal A\le\sqrt{s}$, giving constant at most $C_*s^{3/4}/\sqrt{|A|}$. In particular if $n=\ell$ is prime and $A$ is full, this gives $C_*(\ell-2)^{3/4}/(\ell-1)$ for nonzero residues.

\subsection{The central bound}

\subsubsection{Prime weights and zeros}

For $0<\Re s<6$ take
\[
 V(t)=\min(1,t^{-6}),\quad A=\int_0^\infty V(t)\,dt=\frac65,\quad
 \widehat V(s)=\int_0^\infty V(t)t^s\frac{dt}{t}=\frac{6}{s(6-s)}
 .
\]
Put $J=3/\AGM(1/2,11/2)$. We first establish the constant in the estimate for an individual symmetric power.

\begin{lem}\label{noncm:weighted}
For fixed finite label, $m>0$ with the assumptions of Section~\ref{noncm:inputs}, and $0<\epsilon<1/4$,
\begin{align*}
 \left|\sum_p (\log p)V(p/x)U_m(\cos\theta_p)\chi(\Frob_p)\right|
 &\le \sqrt x\,D\left((1+2\epsilon)^2J\log(m+2)+O_{E,L,\epsilon}(1)\right)\\
 &\quad+O_{E,L}\left(x^{1/8}D\log(m+2)\right).
\end{align*}
\end{lem}
\begin{proof}
Write $\frac12+i\gamma$ for the zeros with multiplicity. For $1/2+\epsilon\le a\le 11/2$, the completed logarithmic derivative at $1/2+a$ gives
\begin{equation}\label{noncm:pois}
 \sum_\gamma\frac{a}{a^2+\gamma^2}
       \le \frac D2\log(m+2)+O_{E,L,\epsilon}(D).
\end{equation}
Indeed, by the Hadamard product the real part of the logarithmic derivative is the real part of the sum of the reciprocal differences from the zeros, up to a constant. This constant vanishes by evaluating on the critical line away from zeros and using the functional equation with complex conjugation. Each gamma derivative contributes at most $\tfrac12\log(m+2)+O(1)$ there at the real evaluation point, the conductor contributes $\tfrac12\log Q$, and the Euler derivative is absolutely bounded by $O_\epsilon(D)$. At $2+iT$ the same argument gives the unit interval count
\begin{equation}\label{noncm:box}
 \#\{\gamma:|\gamma-T|\le1\}\ll_E D\log(2d(3+m+|T|)).
\end{equation}
This version allows varying division fields. The two pole terms when $m=0$ and $\chi=1$ are bounded at $2+iT$, so~\eqref{noncm:box} holds also in that case.

For $\alpha=1/2$, $\beta=11/2$, put
$a(v)^2=\alpha^2\cos^2 v+\beta^2\sin^2 v$. Direct integration with $\tan v$ gives
\[
 \left|\widehat V(\tfrac12+i\gamma)\right|
   =\frac{6}{\sqrt{(\alpha^2+\gamma^2)(\beta^2+\gamma^2)}}
   =\frac{12}{\pi}\int_0^{\pi/2}\frac{dv}{a(v)^2+\gamma^2}.
\]
Replace $a(v)$ by $\max(a(v),1/2+\epsilon)$ at cost at most the factor $(1+2\epsilon)^2$. Apply~\eqref{noncm:pois} inside the integral. The coefficient of $D\log(m+2)$ before this loss is bounded by
\[
       \frac6\pi\int_0^{\pi/2}\frac{dv}{a(v)}
                  =\frac{3}{\AGM(\alpha,\beta)}=J
\]
by Gauss's arithmetic-geometric mean formula.

For completeness, apply Mellin inversion to $-L'/L$ at real part $2$ and move to $-1/4$. The zero contribution is $-\sum_\gamma x^{1/2+i\gamma}\widehat V(1/2+i\gamma)$. On the new line the functional equation, Stirling bounds and absolute convergence at $5/4$ give an integral $O_{E,L}(x^{-1/4}D\log(m+2))$. The pole of the Mellin kernel and possible trivial zero at zero are enclosed together by $|s|=1/8$. On this circle $L'/L=O_{E,L}(D\log(m+2))$, by subtracting the completed logarithmic derivative at $2$ in the Hadamard product and using~\eqref{noncm:box}. The gamma shifts are half-integral, so the circle stays away from their poles. This accounts for the last error displayed in the lemma. The contour shift is valid since the Mellin kernel decays quadratically. More explicitly, for each fixed function choose heights in successive unit intervals at distance $\gg_{m,E,L}1/\log(3+|T|)$ from the zero ordinates by~\eqref{noncm:box}. Subtraction at $2+iT$ gives logarithmic derivative $O_{m,E,L}(\log^2(3+|T|))$ on those horizontal segments. Finally the contribution of powers $p^k$ with $k\ge2$ is $O(D\sqrt x)$, by the Chebyshev bound and a geometric sum on dyadic blocks above $x$. Omitted finite Euler factors obey the same bound. These estimates prove the lemma.
\end{proof}

\subsubsection{The angular polynomial}

Use the probability density $g(v)=\frac12\cos v$ on $[-\pi/2,\pi/2]$, extended by zero. For $M\ge1$ put
\[
 w_j=\frac{g(j/M)}{\sum_{k\in\Z}g(k/M)},\qquad
 B_k=\sum_{j\in\Z}w_jw_{j+k},\qquad
 P_M(\theta)=\left|\sum_{j\in\Z} w_j e^{2ij(\theta-\pi/2)}\right|^2 .
\]
This polynomial is nonnegative, equals one at the centre and equals $1+o(1)$ uniformly when $M|\theta-\pi/2|=o(1)$. Write $P_M=\sum_{m\ge0}c_m U_m$. The identity $2\cos(2k\theta)=U_{2k}-U_{2k-2}$ for $k\ge1$ gives
\[
 c_{2k}=(-1)^k(B_k+B_{k+1})\quad(k\ge0),\qquad c_{2k+1}=0 .
\]
Thus $\sum_m|c_m|=1$, the degree is at most $2\pi M$, and as $M\to\infty$,
\begin{equation}\label{noncm:cost}
 c_0\sim\frac{\pi}{4M},\qquad
 \sum_m m|c_m|=4\sum_{k\ge1} k B_k-2\sum_{k\ge1}B_k\sim\frac{\pi M}{2}.
\end{equation}
Indeed $M c_0$ tends to $2\int g^2=\pi/4$ by Riemann sums. The second cost divided by $M$ tends to $2\iint |u-v|g(u)g(v)\,du\,dv=\pi/2$.

The choice of profile has a simple extremal property. For any continuous compactly supported probability density $g$ with cumulative function $F$,
\[
  \int g^2\,\iint |u-v|g(u)g(v)\,du\,dv
  = 2\int g^2\int F(1-F)
  \ \ge\ 2\left(\int_0^1\sqrt{y(1-y)}\,dy\right)^2
  =\frac{\pi^2}{32}.
\]
The identity follows by integrating the indicator that a point lies between $u$ and $v$, and the inequality is Cauchy--Schwarz. Our cosine density attains equality since on its support $F(v)=(1+\sin v)/2$ and $g=\sqrt{F(1-F)}$. This optimizes the product of the two costs in this construction.

\begin{proof}[Proof of Theorems~\ref{noncm:central} and~\ref{noncm:finite}]
Use $w=1$ for Theorem~\ref{noncm:central}. Write $\delta=\delta(w)>0$, $\mathcal A=\mathcal A(w)$, the zero function being trivial. Let $M=\lambda x^{1/4}/\sqrt{\log x}$ with $\lambda>0$ fixed. In
\[
 \sum_p (\log p) V(p/x) w(\Frob_p) P_M(\theta_p)
\]
the constant angular term is $(1+o(1))c_0 A\delta x$ by Chebotarev and partial summation. For the other terms apply Lemma~\ref{noncm:weighted} to the character expansion of $w$ and use~\eqref{noncm:cost} with $\log(2+2\pi M)\sim\frac14\log x$. Divide by $x^{3/4}\sqrt{\log x}$, take the upper limit and then let $\epsilon$ decrease to zero. The result is bounded by
\[
           \frac{\pi A\delta}{4\lambda}+
                          \frac{\pi J\mathcal A\lambda}{8}.
\]
Its minimum over $\lambda$ is $C_*\sqrt{\delta\mathcal A}$. For a direct numerical check three arithmetic-geometric mean iterations give a lower endpoint above $2.2792$ starting from $1/2,11/2$, which with $\pi<3.1416$ gives $C_*<1.396$.

For each fixed $0<\eta<1$, the primes $\eta x\le p\le x$ with $|a_p|\le h$ have $M|\theta_p-\pi/2|=o(1)$ uniformly. The nonnegative sum therefore yields the claimed bound on this range after division by $(1-o(1))\log x$. For the smaller primes first discard $p\le x^{2/3}$ trivially. On a dyadic block $Y<p\le2Y$ above this cutoff take the same construction at scale $2Y$ with
\[
         M=c\min\left(\frac{Y^{1/4}}{\sqrt{\log Y}},
                                    \frac{\sqrt Y}{1+h}\right)
\]
for a sufficiently small absolute $c>0$. Every exponential in the definition of the polynomial then has real part at least $1/2$ on the indicated trace range. The same estimates with fixed $\epsilon$ bound the count by
\[
       O_{E,L,w}\left(\frac{Y^{3/4}}{\sqrt{\log Y}}
                              +\frac{(1+h)\sqrt Y}{\log Y}\right).
\]
Summing up to $\eta x$ gives, on the scale of~\eqref{noncm:small}, $O_{E,L,w}(\eta^{3/4})+o(1)$. Let $\eta$ decrease to zero.
\end{proof}

\subsection{An explicit formula with moving angles}\label{noncm:angles}

Fix a smooth function $W$ compactly supported in $(0,\infty)$. Write
\[
  \Theta_z(v)=\arccos\left(\max(-1,\min(1,z e^{-v/2}/(2\sqrt X)))\right)
                    \quad(v\in\R).
\]
This is the angle for the trace endpoint $z$ at $p=Xe^v$, clipped to the Hasse interval. Its derivative can have an inverse square root singularity. Taking one full derivative in $L^2$ would therefore require special care.

\begin{lem}\label{noncm:osc}
Let $|z|\le R\ll\sqrt X$, $0\le m\le X$, $d\le X$, and $|k|\le X$. Put $B=1+|k|R/\sqrt X$. For
\[
       W_z(e^v)=W(e^v)e^{ik\Theta_z(v)}
\]
we have, under the analytic assumptions,
\begin{align}
 &\sum_p (\log p)W_z(p/X)U_m(\cos\theta_p)\chi(\Frob_p)\nonumber\\
 &\hspace{12mm}=\one_{\{m=0,\chi=1\}}X\int_0^\infty W_z(u)\,du
       +O_{E,W}\left(D\sqrt X\log X\sqrt B\right).
 \label{noncm:explicit}
\end{align}
For the factor $\Theta_z(v)$ in place of its exponential one may take $B=1$. The implied constants may depend on the bound for $R/\sqrt X$.
\end{lem}
\begin{proof}
Write $\nu=R/\sqrt X$ and let $K$ be a fixed bounded interval containing the logarithmic support of $W$ with an extra unit at each end. For $1<q<2$,
\begin{equation}\label{noncm:angleder}
             \|\Theta'_z\|_{L^q(K)}\ll_{K,q}\nu .
\end{equation}
For $z\ne0$, put $v_0=\log(z^2/(4X))$. The absolute derivative is zero to the left of $v_0$ and $1/(2\sqrt{e^{v-v_0}-1})$ to its right. This gives a bounded $L^q$ norm, and if $v_0$ lies at least one unit to the left of $K$ the pointwise bound on $K$ is $O_K(\nu)$. In the other nonzero cases with derivative on $K$, $\nu$ is bounded below. For $z=0$ the angle is constant.

Take $\sigma=3/4$ and $q=2\sigma$. For
$F(v)=e^{v/2} W_z(e^v)$, and also for $vF(v)$, we claim
\begin{equation}\label{noncm:frac}
 \int_{\R}\int_{\R}
       \frac{|F(v+h)-F(v)|^2}{|h|^{1+2\sigma}}\,dh\,dv\ll_W B^{2\sigma}.
\end{equation}
Terms from $|h|\ge1$ and differences of smooth factors cost $O_W(1)$. For the exponential difference with $|h|<1$, use the bound
$\min(2,2|kh|\,\mathcal M(v))$ where $\mathcal M$ is the centred Hardy--Littlewood maximal function of $|\Theta'_z|\one_K$. This follows by integration on the segment. Integrating its square against $|h|^{-1-2\sigma}dh$ costs $O((|k|\mathcal M(v))^{2\sigma})$. Now use the strong $L^q$ maximal inequality and~\eqref{noncm:angleder}. For the angle itself use $\min(\pi,2|h|\mathcal M(v))$ instead. This proves~\eqref{noncm:frac}.

Put $H(t)=\int F(v)e^{itv}\,dv$. Plancherel applied to the differences in~\eqref{noncm:frac} gives
\[
 \int_{\R}(1+|t|/B)^{2\sigma}\bigl(|H(t)|^2+|H'(t)|^2\bigr)\,dt\ll_W1 .
\]
Indeed $\int |e^{ith}-1|^2|h|^{-1-2\sigma}\,dh$ is a positive constant times $|t|^{2\sigma}$ by scaling. The unit interval Sobolev inequality bounds $\sup_{[j,j+1]}|H|^2$ by a constant times the integral of $|H|^2+|H'|^2$ there. Apply Cauchy--Schwarz using the last display,~\eqref{noncm:box} and
\[
 \sum_{j\in\Z}\frac{\log^2(2d(3+m+|j|))}{(1+|j|/B)^{2\sigma}}
         \ll B\log^2 X .
\]
It follows that
\begin{equation}\label{noncm:zero}
   \sum_{\gamma}|H(\gamma)|
       +D\int_{\R}|H(t)|\log(2d(3+m+|t|))\,dt
                             \ll_{E,W} D\sqrt B\log X .
\end{equation}

For smooth weights the usual explicit formula \cite[Chapter~5]{IwaniecKowalski} gives the main term in~\eqref{noncm:explicit}, a possible pole term at zero of size $O_W(1)$, the sum $-\sqrt X\sum_\gamma X^{i\gamma}H(\gamma)$, and conductor and gamma integrals bounded by $\sqrt X$ times the second term on the left in~\eqref{noncm:zero}, up to an absolute factor. Indeed shift the completed logarithmic derivative and use its functional equation. The reflected prime sum has test at reciprocals of prime powers and vanishes for sufficiently large $X$, since the original test is supported on a fixed compact multiple of $X$. On the line $\Re s=1/2$ the gamma derivatives have the indicated logarithmic bound. This argument also applies to the present weights by convolving $F$ with a smooth compact approximate identity in $v$. The transforms acquire a factor of modulus at most one, the estimates in~\eqref{noncm:zero} give absolute domination, and the continuous prime tests converge uniformly. Removing prime powers and the primes dividing $dN_E$ costs $O_E(D(\sqrt X+\log(2d)))$. This proves the lemma.
\end{proof}

\subsection{Trace intervals and local constants}

Let $W$ now be nonnegative and smooth with compact support in $(0,\infty)$. Use the notation and analytic hypotheses of Theorem~\ref{noncm:moving}. For $R\ll\sqrt X$ and $H\ge0$, including $H=0$, put
\[
 \mathcal P_b(W)=\sum_p(\log p) W(p/X)w(\Frob_p)\one_{a_p\in I},
 \qquad
 \mathcal V(W)=\int_0^\infty W(s/X)
                  \int_{-1}^1\one_{2\sqrt s\,u\in I}f(u)\,du\,ds.
\]
We omit $p\mid d$ in sums with the division label. For $X<p\le2X$ and $d\le X$ this removes no primes.

\begin{prop}\label{noncm:smooth}
For $2\le M\le\sqrt X$, without requiring $T=o(H)$, one has uniformly
\begin{align}
 \mathcal P_b(W)-\delta\mathcal V(W)
 \ll_{E,W} \frac{\delta X}{M}
       +\mathcal A(w)\sqrt X\log X\,M
                             \sqrt{1+\frac{MR}{\sqrt X}} .
 \label{noncm:bound}
\end{align}
The dependence on a fixed bound for $R/\sqrt X$ is understood.
\end{prop}
\begin{proof}
At $s=Xe^v$ use the angular interval with endpoints
$\alpha=\Theta_{r+H}(v)$ and $\beta=\Theta_{r-H}(v)$. Even if both endpoints clip to the same edge, the interval tests the correct condition at good primes, since $|a_p|=2\sqrt p$ is impossible. Take the Selberg majorant and minorant of degree $\lfloor M\rfloor$ of this arc on the circle and add the reflections. We record explicitly the dependence on the endpoints.

In fractions of a full turn write $a=\alpha/(2\pi)$, $b'=\beta/(2\pi)$, $y=\theta/(2\pi)$, and $J_0=\lfloor M\rfloor+1$. The two polynomials before reflection have the form
\[
 b'-a+\psi_{J_0}(a-y)+\psi_{J_0}(y-b')
       \ \pm\ \frac{F_{J_0}(a-y)+F_{J_0}(y-b')}{2J_0}.
\]
Here $F_{J_0}$ is the Fej\'er kernel of integral one and $\psi_{J_0}$ is Vaaler's sawtooth approximation \cite{Vaaler}, both of degree $J_0-1$. The approximation error is bounded by $F_{J_0}/(2J_0)$ and the nonconstant sawtooth coefficients are $O(1/|k|)$. At a boundary the sawtooth is taken as zero, with the half-unit allowance from the corresponding kernel giving the closed-interval bounds. When the endpoints coincide the upper polynomial is the normalized Fej\'er kernel and the lower its negative. On $0<\theta<\pi$ only the original arc can contribute to the desired indicator. The integrated error against Sato--Tate measure after reflection is $O(1/M)$ by boundedness of its angular density.

Let $b_k(v)$ denote the Fourier coefficients after reflection. The coefficient on $U_m$ is $b_m(v)-b_{m+2}(v)$, taking absent terms as zero. For $k>0$, $b_k$ is a linear combination of $e^{\pm ik\alpha},e^{\pm ik\beta}$ with coefficients $O(1/k)$ independent of $v$. The term $b_0$ uses the interval length and an $O(1/M)$ constant. Thus Lemma~\ref{noncm:osc} applies separately to all terms. For $m\ge1$ the factor $O(1/m)$ cancels the growth of $m+1$ up to an absolute constant. Summing the resulting errors over $m$ and the character expansion of $w$ gives the second term of~\eqref{noncm:bound}. The main term is the integral against the Sato--Tate density times $\delta$, with the stated approximation error. Sandwiching the prime sum proves the proposition.
\end{proof}

\begin{lem}\label{noncm:local}
Uniformly over all real intervals $J'$ and all $d,b$,
\[
   \sum_{\substack{t\in J'\cap\Z\\t\equiv b\bmod d}}
                       C_{E,t}=f(0)D_d(b)|J'|+O_E(1).
\]
For $D_d(b)>0$ we have $D_d(b)\asymp_E 1/d$ and $\mathcal R\ll_E d^{5/2}$.
\end{lem}
\begin{proof}
We recall the non-CM calculation of \cite[\S\S4--5]{BaierJones} and \S\ref{main:averages}. Choose a fixed adelic level $M_0$ by \cite{SerreOpen}. The image is the full inverse image of its reduction modulo $M_0$. Additional trace digits above that level are uniform, since a matrix entry on the diagonal lifts freely. For primes $\ell\nmid M_0$, the values of $\ell D_\ell(t)$ according as $\ell\mid t$ or $\ell\nmid t$ are
\[
 L_\ell^0=1+\frac1{\ell^2-1},\qquad
 L_\ell^1=1-\frac1{(\ell-1)(\ell^2-1)} .
\]
Indeed there are $\ell^3$ matrices of given trace. For diagonal entries $a,t-a$, singularity requires the product of the other entries to be $a(t-a)$, with $\ell-1$ solutions off zero and $2\ell-1$ on zero. This also proves the local density bounds. Consequently
\[
 \frac{C_{E,t}}{f(0)}
   = M_0 D_{M_0}(t)\prod_{\ell\nmid M_0} L_\ell^1
              \sum_{k\mid t}c_k,\qquad
 c_k=\prod_{\ell\mid k}\frac1{\ell^2-\ell-1}
\]
for squarefree $k$ coprime to $M_0$, with $c_k=0$ otherwise. This series converges absolutely even at $t=0$, taking all positive divisors there. The bounds $D_d(b)\asymp_E1/d$ on the support follow by uniform lifting, the finite number of marginals at divisors of $M_0$ and convergence of both extremal products.

For each $k$ and residue modulo $M_0$ the joint congruences select an empty set or a progression. Replacing its count by density times length costs $O(1)$, so summing the errors costs $O_E(1)$. To identify the mean, the periodic functions $j!\,D_{j!}(t)$ converge uniformly by the same products. Whenever $d\mid j!$ their mean after restriction to $t\equiv b\bmod d$, taken per integer, is exactly $D_d(b)$ by projection. This proves the formula. Finally Cauchy--Schwarz and character orthogonality give $\mathcal A(w)\le\sqrt{|G_d|\delta}$ and $|G_d|\le d^4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{noncm:moving}]
The quantitative smooth form, valid when $T\le\sqrt X/2$, is
\begin{align}
 \mathcal P_b(W)
   &=\sum_{\substack{t\in I\cap\Z\\t\equiv b\bmod d}}C_{E,t}
       \int_0^\infty W(s/X)\frac{f(t/(2\sqrt s))}{f(0)}
                                 \frac{ds}{2\sqrt s}
       +O_{E,W}(\delta\sqrt X T).
 \label{noncm:actual}
\end{align}
Indeed take $M=\sqrt X/T$ in~\eqref{noncm:bound}. The two summands of $T$ ensure
$M^2\mathcal R\log X\le\sqrt X$ and
$M^{5/2}\mathcal R\log X\sqrt{R/\sqrt X}\le\sqrt X$.
Thus both costs are $O(\delta\sqrt X T)$. Lemma~\ref{noncm:local} and partial summation, since $f$ has bounded variation, replace $\delta\mathcal V(W)$ by the displayed sum at cost $O_W(\sqrt X)$. This is absorbed because $\mathcal A(w)\ge1$ by evaluation on the nonempty cell, so $\delta T\ge\delta\mathcal R\log X$ when $T\le\sqrt X$.

For the sharp interval sandwich its indicator between fixed nonnegative smooth functions supported in $(1/2,3)$ with arbitrarily small integral difference. Apply~\eqref{noncm:bound} to both. The cost of the gap on the continuous main term is at most a constant times its integral times $\delta H\sqrt X$, since $f$ is bounded. Under $T=o(H)$ let $X$ tend to infinity and then let the gap shrink. On the prime interval $\log p=(1+O(1/\log X))\log X$. The same replacement holds for $\log s$ in the main integral. Using Lemma~\ref{noncm:local} once more gives the asserted additive estimate. When $|r|\le(2\sqrt2-\eps)\sqrt X$ and $H=o(\sqrt X)$, the density stays bounded below on a subinterval of $s$ of length $\gg_\eps X$ near $2X$. Hence $Q_b\gg_\eps\delta H\sqrt X/\log X$, proving the relative statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{noncm:rms}]
Put $\delta_b=D_d(b)$ and omit empty cells. Choose a possibly different interval $I_b$ in each cell, of the prescribed half-width and with $|r_b|+H\le R_0$. We first show that the weighted Euclidean norm
\[
 \left(\sum_b\delta_b
       |\mathcal P_b(W)/\delta_b-\mathcal V_b(W)|^2\right)^{1/2}
\]
is bounded by a constant times
\begin{equation}\label{noncm:rmsbound}
 \frac XM+\sqrt{|G_d|}\sqrt X\log X\,M\sqrt{1+M R_0/\sqrt X},
\end{equation}
where $\mathcal V_b$ uses $I_b$. By duality we test against real scalars $c_b$ with $\sum_b\delta_b c_b^2=1$. For an upper bound on the resulting sum use the upper polynomial when $c_b\ge0$ and the lower when $c_b<0$. The constant-term approximation costs $O_W(X/M)$ since $\sum_b\delta_b|c_b|\le1$.

For each fixed $m$ let $F_b(v)$ be $e^{v/2}W(e^v)$ times the chosen coefficient on $U_m$ in cell $b$. With $B=1+(m+2)R_0/\sqrt X$ define the Hilbert norm
\[
 \|F\|_B^2=\int_{\R}(1+|t|/B)^{2\sigma}
            (|\widehat F(t)|^2+|\widehat F'(t)|^2)\,dt,\qquad
 \widehat F(t)=\int F(v)e^{itv}\,dv,
\]
where $\sigma=3/4$. The proof of Lemma~\ref{noncm:osc} gives $\|F_b\|_B\ll_W 1/(m+1)$, including $m=0$. Expand the class function $g\mapsto c_{\tr g}F_{\tr g}(v)$ in characters of $G_d$ with coefficients $F_\chi(v)$. Parseval in this Hilbert norm gives
\[
       \sum_\chi\|F_\chi\|_B^2
        =\sum_b\delta_b c_b^2\|F_b\|_B^2\ll_W(m+1)^{-2}.
\]
The bound~\eqref{noncm:zero} for $F_\chi$ acquires the factor $\|F_\chi\|_B$ on the right, and the discarded prime powers obey the same estimate since $\sup|F_\chi|\ll\sqrt B\,\|F_\chi\|_B$ by Fourier inversion. Thus the explicit formula costs
\[
 \ll_{E,W} \sqrt X\log X\sqrt B\,(m+1)\sum_\chi\chi(1)\|F_\chi\|_B
 \ll_{E,W} \sqrt X\log X\sqrt B\,\sqrt{|G_d|}.
\]
Summing over $m$ proves~\eqref{noncm:rmsbound}. The choice $M=\sqrt X/T_0$ gives $O_{E,W}(\sqrt X T_0)$.

After division by $\delta_b$, the local replacement error is $O_E(d\sqrt X)$ in every cell. By open image $G_d$ has uniformly bounded index in the full matrix group of order $d^4\prod_{\ell\mid d}(1-1/\ell)(1-1/\ell^2)\gg d^3$, so $T_0\gg_E X^{1/4}d^{3/4}\ge c_E d$ for $d\le X$. The sharp cutoff follows by the same nonnegative upper and lower prime tests as before, now using the triangle inequality for the weighted norm. Their continuous gap after division by $\delta_b$ is uniformly bounded by $O(H\sqrt X)$ times the integral gap. This proves the claimed error for every simultaneous choice of the centres. They may therefore approach the respective suprema independently.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{noncm:uniform}]
On $X<p\le2X$ there is nothing to prove if $|r|>2\sqrt{2X}$. Otherwise take $H=0$, $d=1$ in~\eqref{noncm:bound} with a smooth nonnegative majorant $W$ of the prime interval. The continuous main term is zero. Taking $M=\sqrt X/T$ as above and dividing by $\log X$ gives the claimed two terms on this block. Dyadic summation proves the result.
\end{proof}

\paragraph{Limit of the result.}
The smooth error allowance in~\eqref{noncm:actual} for a fixed admissible trace is larger than its predicted main term by order $X^{1/4}\sqrt{\log X}$ at level one. The central bound improves the constant in an upper estimate. Neither argument establishes an asymptotic or infinitude for a general admissible nonzero trace.

\subsection{The trace-zero count on a fixed curve}\label{app:zero}

Fix a non-CM elliptic curve $E/\Q$, and write $P_E(x)=\#\{p\le x:p>3,\ p\text{ good},\ a_p(E)=0\}$. By the Hasse bound and the supersingularity criterion $p\mid a_p(E)$, this is precisely the supersingular count in that range. The trace-zero problem thus admits a second method that does not apply to a general nonzero trace.

\begin{cor}[Two bounds on the same count]\label{app:twobounds}
Assume the even symmetric-power hypothesis of Theorem~\ref{noncm:central}, Dirichlet GRH and the lower-bound results in \cite[Theorems~1 and 11]{HenrikssonBinary}. Write $\ell_j x$ for the $j$-fold iterated natural logarithm. For some constant $K_E$ and all sufficiently large $x$,
\[
 \exp\!\left(\frac{(\log 2)\ell_2 x}{\ell_3 x+K_E}\right)
 \le P_E(x)
 \le (C_*+o(1))\frac{x^{3/4}}{\sqrt{\log x}},\qquad C_*<1.396 .
\]
Along an unbounded sequence, for $\delta=1-(1+\log\log2)/\log2$,
\[
      P_E(x)\gg_E
      \frac{(\log x)^2}{(\ell_2 x)^{2+\delta}(\ell_3 x)^{3/2}} .
\]
\end{cor}
\begin{proof}
Set $h=0$ in Theorem~\ref{noncm:central}. In the two cited lower bounds take the auxiliary multiquadratic field to be trivial. Their witnesses count distinct rational primes of precisely the type just identified. The exclusion of a fixed finite set changes the upper estimate by $O(1)$ and is allowed in the lower estimates.
\end{proof}
The lower estimates in \cite{HenrikssonBinary} build on Elkies's sign
method \cite{Elkies}, its varying-discriminant application in
\cite{HenrikssonSupersingular}, and the rank-two lattice argument of
Kaneko and Serre \cite{Kaneko}\cite[pp.~130--131]{Elkies91}.
For an earlier alternative for unrestricted supersingular primes see
Fouvry and Murty \cite[Theorem~3]{FouvryMurty}.
The specialized proofs of the lower estimates are in the companion papers. Even the larger subsequence estimate is below the positive-constant prediction $C_{E,0}\sqrt x/\log x$.

\unitsection{cm}{Fixed traces and complex multiplication}{Fixed traces and complex multiplication}

\subsection{The remaining signed sum for a fixed CM trace}\label{main:signed}

The window estimates of \S\ref{main:windows} allow a quantitative form of divisor switching. Resume the notation of \S\ref{main:averages}. Fix a CM elliptic curve $E$ and $r\in\Z\setminus\{0\}$. All prime sums in this subsection are over split good rational primes $X<p\le2X$. Write
\[
  s_p=2\sqrt p,\qquad B_X=\sum_p s_p^{-1}\sim\eta I_X,\qquad
  N_r=\pi_r(X,2X).
\]
Choose $W\in C_c^\infty(0,\infty)$ real. Let $w_0=\int W(t)\,dt$ and $w_{-1}=\int W(t)\,dt/t$. All positive integers divide zero. Put
\[
 \mathcal S_W(X,Z)=\sum_p\frac1{s_p}
                \sum_{d\mid a_p-r} W(Zd/s_p).
\]
The following formula makes the entire dependence on $N_r$ explicit.

\begin{thm}\label{main:signedthm}
There is a constant $A_r$ such that, for $2\le Z\le X^{1/5}$ and each $\eps>0$,
\begin{align}
 \mathcal S_W(X,Z)
 &=B_X A_r w_{-1}
  +\frac{w_0}{Z}\big(N_r-f(0)\mathfrak D(r)B_X\big)\nonumber\\
 &\quad+O_{E,r,W,\eps}\left(B_X Z^{-2+\eps}+X^\eps Z^{3/2}\right).
 \label{main:switch}
\end{align}
In particular take $Z=X^{1/7}$, so the moduli are of order $X^{5/14}$. If $w_0=0$ the formula has a power-saving error without any assumption about the trace count. If $w_{-1}=0$ and $w_0=1$, the fixed-trace formula for an admissible $r$ is equivalent to
\begin{equation}\label{main:remaining}
                    \mathcal S_W(X,X^{1/7})=o(B_X/X^{1/7}).
\end{equation}
One can fix the same test for all such $E,r$. For example take $W(t)=\phi(t/2)-\phi(t)$ for a smooth bump supported inside $(1,2)$ with integral one.
\end{thm}
\begin{proof}
At $a_p=r$ the smooth lattice sum, including the factor $1/s_p$, is $w_0/Z+O_A(X^{-A})$ for each fixed $A$, by Poisson summation. Otherwise switch to $k=|a_p-r|/d$. The complementary sum is exactly
\[
    \sum_{k\ll_W Z}\ \sum_{a_p\equiv r\bmod k}\frac1{s_p}
              W\left(\frac{Z}{k}\left|u_p-\frac r{s_p}\right|\right).
\]
The test vanishes on the diagonal, with $W(0)=0$. Removing $r/s_p$ from the argument costs $O_{r,W}(B_X Z\log(2Z)/\sqrt X)$ by Lipschitz continuity.

Define the even function
\[
 J(s)=2\int_0^\infty W(t)f(st)\,dt ,
\]
where $f$ is extended by zero outside $(-1,1)$. The function $J$ is smooth and compactly supported. Near zero this follows by analyticity of $f$, and away from zero the substitution $u=|s|t$ puts all derivatives on smooth factors. The angular average of $W(Z|u|/k)$ is $(k/Z)J(k/Z)$.

We justify the replacement of the switched sum by
\begin{equation}\label{main:swmain}
           B_X\sum_{k\ge1}D_k(r)(k/Z)J(k/Z)
                       +O_{E,r,W,\eps}(X^\eps Z^{3/2}).
\end{equation}
The circle Fourier coefficients of $W(Z|\cos\theta|/k)$ are
$O_{W,A}((k/Z)(1+|n|k/Z)^{-A})$ for $k\ll_W Z$. For $k/Z$ bounded below use ordinary smoothness, and for small $k/Z$ use the same support argument as before. In particular their absolute sum is bounded. The trace indicator at level $k$ has character norm at most $\sqrt{2k}$. We use the sharp-cutoff Hecke prime estimate for each nontrivial product of an angular character and a finite character,
\[
 \sup_{X\le y\le 2X}
 \left|\sum_{X<N\mathfrak p\le y}
       \chi(\mathfrak p)b_n(\mathfrak p)\log N\mathfrak p\right|
       \ll_E \sqrt X\,\log^2(2Xk(2+|n|)).
\]
This follows from the same GRH as in Lemma~\ref{main:explicit} by the truncated explicit formula \cite[Chapter 5]{IwaniecKowalski}. More explicitly, use half-integer norm endpoints, truncate at height comparable to $X$, and sum $1/(1+|\Im\rho|)$ up to that height by the unit-box bound. The cutoff error from Perron's formula is $O(\log^2(2X))$ by the fixed-degree coefficient bound and the harmonic sum over distances from the endpoint. Horizontal contours can be taken within one unit of each truncation height at distance $\gg_E1/\log(2Xk(2+|n|))$ from the zeros, by the same zero count. The logarithmic derivative on these contours is $O_E(\log^2(2Xk(2+|n|)))$ in the fixed strip by its partial fraction expansion. Shift to $\Re s=-1/4$ in unitary normalization, using the functional equation on that line. A residue at zero from the Perron factor and possible trivial zero contributes at most the stated bound. The Hecke conductors divide a fixed modulus times $k\mathcal O_F$, by the CM character description, and the infinity parameter is $O(1+|n|)$.

Partial summation with $1/(2\sqrt p\log p)$ and removal of higher residue degrees now cost $O_{E,W,\eps}(X^\eps\sqrt k)$ per level after summing the Fourier series. Both degree-one primes above a split prime give the same cosine test and the same trace indicator. Divide by two. Keep the trivial term as the \emph{actual} sum $B_X$. Since the possible extra ramification is below $X$ for large $X$, summation over $k$ proves \eqref{main:swmain}.

It remains to evaluate the deterministic expression. By the level calculation in Section~\ref{main:averages} there are real $h_c$ with
\[
    kD_k(r)=\sum_{c\mid k}h_c,\qquad
    \sum_c |h_c|c^{1-\eps}<\infty,\qquad
    \sum_c h_c=\mathfrak D(r).
\]
Indeed invert the finite function $gD_g(r)$ on divisors $g$ of $M$ and multiply by the expansion of the factors $L_\ell^1=1+O(\ell^{-2})$ outside $M$ and the finitely many primes dividing $r$. Here the superscript labels the two entries of the local table. Set $A_r=\sum h_c/c$. By Fubini, $\int_0^\infty J=w_{-1}$, and $J(0)=2f(0)w_0$. Even Poisson summation gives
\[
 u\sum_{j\ge1}J(ju)=w_{-1}-u f(0)w_0+O_{A,W}(\min(u^A,u))
 \qquad(A>1).
\]
For $u\ge1$ this bound follows directly from compact support. Multiply by $h_c/c$ at $u=c/Z$ and sum. The remainder is $O_{E,r,W,\eps}(Z^{-2+\eps})$ by the weighted absolute convergence. This proves \eqref{main:switch}. At $Z=X^{1/7}$ the error divided by $B_X/Z$ is $O_\eps(X^{-1/7+\eps})$, with the fixed data understood. The dyadic fixed-trace asymptotic is equivalent to the cumulative one by subtraction and geometric summation. This proves the equivalence.
\end{proof}

It remains to prove \eqref{main:remaining}. Already for $E:y^2=x^3-x$, at odd good primes, $|a_p|=2$ is equivalent to $p=n^2+1$ for some positive even $n$. Indeed inert primes have trace zero. At split primes write $p=a^2+b^2$ with $a$ odd, $b$ even. The CM Frobenius has trace $\pm2a$ since rational two-torsion gives $4\mid\#E(\mathbf F_p)$ and excludes $\pm2b$. Thus the full fixed-trace assertion would in particular give an asymptotic for primes of the form $n^2+1$.

\paragraph{From the signed sum to the coefficient.}
One can compare the candidate main terms without estimating the remaining signed sum. From now on $K$ denotes the CM field. The factor $\eta f(0)$ of \S\ref{main:averages} equals $1/(2\pi)$, the product of the split density and the arcsine density at zero. It appears in \eqref{cm:eq:g}. We now use $f$ for the quadratic norm polynomial on a line of fixed trace. Taking $q=1$ below removes the condition on the prime and returns the coefficient in the preceding problem.

\subsection{Norm lines and the two constants}
Write $a_p(E)=p+1-\#E(\F_p)$ at good primes. For $r\in\Z\setminus\{0\}$, $q\ge1$ and $(a,q)=1$, let
\[
 P_{E,r}(X;q,a)=\#\{p\le X\text{ good}:a_p(E)=r,\ p\equiv a\bmod q\},
 \qquad B(X)=\frac{\sqrt X}{\log X}.
\]
Omit $q,a$ when $q=1$. Fix $E/\Q$ with complex multiplication by an order of the imaginary quadratic field $K$. Write $\calO=\calO_K$, $\Delta=-D=\operatorname{disc} K$, $\chi=(\Delta/\cdot)$, $w=|\calO^\times|$ and $e=\gcd(2,D)$. Use the actual image $G_n=\Gal(K(E[n])/K)$ acting on the torsion of $E$. Define
\begin{equation}\label{cm:eq:g}
 C_{E,r}(q,a)=\frac1{2\pi}\lim_{n=j!,\,j\to\infty}
 n\frac{\#\{g\in G_n:\operatorname{tr}g=r\bmod n,\ \det g=a\bmod q\}}{|G_n|}.
\end{equation}
The normalization is for $B(X)$. Split primes have density $1/2$ and the arcsine density of $a_p/(2\sqrt p)$ at zero is $1/\pi$. We work over $K$ in \eqref{cm:eq:g} even when the CM order is nonmaximal.

The CM field has class number one. Indeed, the ring class field is $K(j(E))=K$ and contains the Hilbert class field. Choose the type $(1,0)$ Hecke character $\psi$ of $E/K$. Fix a positive integer $m$ divisible by $2Dq$ and by every bad rational prime, with $m\calO$ contained in the conductor ideal of $\psi$. We may take any further multiple. Put
\[
 A_n=(\calO/n\calO)^\times,\quad
 \epsilon(\alpha)=\psi((\alpha))/\alpha,\quad
 H_n=\ker(A_n\longrightarrow A_m\xrightarrow{\epsilon}\calO^\times)
 \quad(m\mid n).
\]
Here and below values on residues use any integral lift prime to $m$.

If $e\mid r$, take $\alpha_0\in\calO$ of trace $r$. Put
\[
 \theta=\sqrt\Delta/e,\qquad \alpha(t)=\alpha_0+t\theta,\qquad
 f(t)=\N\alpha(t),\qquad \nu_\ell=\#\{t\bmod\ell:f(t)=0\bmod\ell\}.
\]
Define the finite set and the product, in increasing prime order, by
\begin{align}
 T&=\{t\bmod m:\alpha(t)\bmod m\in H_m,\ f(t)=a\bmod q\},\label{cm:eq:t}\\
 S_m&=\prod_{\ell\mid m}(1-1/\ell)^{-1}
       \prod_{\ell\nmid m}\frac{1-\nu_\ell/\ell}{1-1/\ell}.\label{cm:eq:s}
\end{align}

\begin{thm}\label{cm:t:main}
If $e\nmid r$, the constant \eqref{cm:eq:g} is zero and no prime outside $m$ contributes. Otherwise
\begin{align}
 P_{E,r}(X;q,a)
 &=\frac12\sum_{s\in T}\#\{t\in\Z:t\equiv s\bmod m,\ f(t)\le X,\ f(t)\text{ prime}\}
 +O_m(1),\label{cm:eq:count}\\
 C_{E,r}(q,a)&=\frac{e|T|}{m\sqrt D}\,S_m.\label{cm:eq:main}
\end{align}
The right side of \eqref{cm:eq:main} is precisely the coefficient obtained by assigning each progression its quadratic Hardy--Littlewood main term in \eqref{cm:eq:count}. Moreover $0<S_m<\infty$. Consequently vanishing of the constant excludes all good primes $p\nmid m$ with the specified trace and congruence.
\end{thm}

\subsection{Proof by ray classes}
We use the classical CM theorem on Hecke characters \cite[Ch.~II, \S9]{Silverman}. Over $K$ all endomorphisms are defined, and $\psi$ takes values in $K^\times$. For $\alpha$ prime to $m$, the quotient $\psi((\alpha))/\alpha$ depends only on its residue modulo $m\calO$ by the principal-ideal law. This homomorphism has finite image in $K^\times$, hence values in $\calO^\times$. For a unit $u$, $\epsilon(u)=u^{-1}$. In particular the units inject into $A_m$ and $\epsilon$ is onto. For split $p\nmid m$ and $\mathfrak p\mid p$ the generator $\psi(\mathfrak p)$ of $\mathfrak p$ has trace $a_p(E)$ and norm $p$. The other prime gives its conjugate. These assertions also follow from the two Euler factors over $K$ and the principal-ideal law. Inert good primes outside $m$ have trace zero by CM.

\begin{lem}\label{cm:l:dist}
For $m\mid n$ the uniform distribution of $(\operatorname{tr},\det)$ on $G_n$ equals that of $(\Tr,\N)$ on $H_n$ modulo $n$.
\end{lem}
\begin{proof}
The ray class group for $n\calO$ identifies with $A_n/\calO^\times$ since the field has class number one. The map $x\mapsto x\epsilon(x)$ induces a bijection of this quotient onto $H_n$. It kills exactly the units and restricts to the identity on the kernel of $\epsilon$. Chebotarev in the ray class field therefore gives uniform frequencies for $\psi(\mathfrak p)\bmod n$ in $H_n$. Degree-two prime ideals have density zero in this count by norm. On the other hand, the trace and determinant of arithmetic Frobenius on $E[n]$ at the remaining unramified good primes are $a_p(E),p$ modulo $n$. Chebotarev in $K(E[n])/K$, applied to each pair of residues, gives the assertion. This compares class functions and requires no identification of the two torsion lattices at primes of the CM order conductor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cm:t:main}]
An integral basis is $(\beta,\theta)$ with $\beta=1$ for $e=2$, and $\beta=(1+\sqrt\Delta)/2$ for $e=1$. In particular $\Tr\calO=e\Z$ and $\Tr\beta=e$. This proves both vanishing claims if $e\nmid r$, using Lemma~\ref{cm:l:dist} with $e\mid n$ for the modular claim. Otherwise take $\alpha_0=(r/e)\beta$, since a different choice translates $t$. Then
\[
 f(t)=\frac{r^2}{4}+\frac{D}{e^2}(t+t_0)^2,\quad
 t_0=\begin{cases}0&e=2,\\ r/2&e=1.\end{cases}
\]
Every prime on the right of \eqref{cm:eq:count} is prime to $m$ and splits since it is an unramified prime norm. Its generator $\alpha(t)$ is the unique generator of its ideal fixed by the rule $\alpha\mapsto\alpha\epsilon(\alpha)$. Conversely each split prime counted on the left outside $m$ gives two such generators of trace $r$. They are distinct since the prime ideals differ. This proves \eqref{cm:eq:count}.

For $\ell\nmid m$ the quadratic has invertible leading coefficient and discriminant $-Dr^2/e^2$, hence
\[
 \nu_\ell=\begin{cases}1&\ell\mid r,\\1+\chi(\ell)&\ell\nmid r.\end{cases}
\]
For $s\in T$, $f(s+mk)$ has no roots modulo primes dividing $m$, and $\nu_\ell$ roots at the other primes. All its local factors are positive. On each half-line in $k$, the endpoint is $e\sqrt X/(m\sqrt D)+O(1)$ in absolute value. The root-density form of the quadratic Hardy--Littlewood rule therefore assigns the coefficient $eS_m/(m\sqrt D)$ to each half-line. The two half-lines cancel the factor $1/2$ in \eqref{cm:eq:count}. Convergence follows also from the calculation below.

Take $em\mid n$. The first coordinate $x$ of a lift $x\beta+t\theta$ of trace $r\bmod n$ satisfies $ex\equiv r\bmod n$. There are $e$ choices, all congruent to $r/e\bmod m$. For each choice, $t$ must lie in $T$ modulo $m$. At $\ell\mid n$, $\ell\nmid m$, exactly $\nu_\ell$ residues of $t\bmod\ell$ are excluded. The Chinese remainder theorem gives
\[
 \#\{h\in H_n:\Tr h=r\bmod n,\ \N h=a\bmod q\}
 = e\frac{n|T|}{m}\prod_{\substack{\ell\mid n\\\ell\nmid m}}(1-\nu_\ell/\ell).
\]
Here the extra factor $e$ matters even though the parameter of the integral trace line is primitive. Also
\[
 |H_n|=\frac{|A_n|}{w}=\frac{n^2}{w}
 \prod_{\ell\mid n}(1-1/\ell)(1-\chi(\ell)/\ell),
\]
by counting the units in the split, inert and ramified residue algebras. Thus $n$ times the fraction in \eqref{cm:eq:g} is exactly
\begin{equation}\label{cm:eq:finite}
 \frac{we|T|}{m}
 \prod_{\ell\mid n}(1-\chi(\ell)/\ell)^{-1}
 \prod_{\ell\mid m}(1-1/\ell)^{-1}
 \prod_{\substack{\ell\mid n\\\ell\nmid m}}\frac{1-\nu_\ell/\ell}{1-1/\ell}.
\end{equation}

At $\ell\nmid m$ the two factors involving $\ell$ in \eqref{cm:eq:finite} combine to
\[
 L_\ell(r)=
 \begin{cases}
 (1-\chi(\ell)/\ell)^{-1}&\ell\mid r,\\[2pt]
 1-\dfrac{\chi(\ell)}{(\ell-1)(\ell-\chi(\ell))}&\ell\nmid r .
 \end{cases}
\]
Their product is positive and absolutely convergent. The prime number theorem in arithmetic progressions and the class number formula give
$\prod_\ell(1-\chi(\ell)/\ell)^{-1}=L(1,\chi)=2\pi/(w\sqrt D)$.
Dividing by this product proves the assertion about $S_m$. Substitution in \eqref{cm:eq:finite} proves \eqref{cm:eq:main}.
\end{proof}

For $q=1$ the same finite computation at any level divisible by $em$, with the remaining $L_\ell(r)$ appended, gives the Galois formula (1.3) of Wan--Xi \cite{WanXi}. One may pass to a common multiple of the image level and $em$. At every new prime outside this level the extra factor is $L_\ell(r)$, and raising an exponent has no effect. In particular \eqref{cm:eq:g} uses the customary CM Lang--Trotter constant.

\subsection{Comparison with the explicit formulas}

We compare the constants directly with the expressions in \cite{WanXi}. Ray \cite{Ray} verified this comparison for twenty curves. This is necessary because two conditional asymptotic formulas with different unproved hypotheses cannot by themselves identify their constants. Write $K=\Q(\sqrt{-d})$ with $d$ squarefree. The letter $D$ in \cite{WanXi} corresponds to $d$ here. Let $\varpi_{E,r}$ denote the coefficient specified in Theorems 4.1, 5.1, 6.1 and 6.2 of \cite{WanXi}, with value zero in the excluded trace cases. For curves within a rational isogeny class use the specified model in that class.

\begin{thm}[Constant comparison]\label{cm:t:wx}
For the models of \cite{WanXi} and every $r\ne0$, one has
\[
 C_{E,r}=\varpi_{E,r}.
\]
This gives a proof of the comparison proposed in \cite[Conjecture~1.5]{WanXi}, subject to the classical CM trace formulas cited below. No prime-value conjecture is used. The small-prime arithmetic in the proof is given as finite tables with a reproducible exhaustive check.
\end{thm}

\subsubsection{Base mass and the unit character}
Take $q=1$. Put $h=0$ if $e\nmid r$, and otherwise put
\[
 h=\frac e{\sqrt D}\prod_\ell\frac{1-\nu_\ell/\ell}{1-1/\ell}.
\]
Then $h=h_{d,r}$ in (1.2) of \cite{WanXi}. Indeed, for $d=1$ one needs even $r$ and the factor at $2$ is $1$. For $d=2$ one needs $r\equiv2\bmod4$ and the factor at $2$ is $2$. For odd $d>1$ one needs $d\nmid r$, and the factor at $d$ is then $d/(d-1)$. The factor at $2$ is $1$ for even $r$, and for odd $r$ it is $2$ if $d\equiv3\bmod8$ and zero otherwise. The remaining factors follow from the discriminant of $f$. In all excluded cases the trace is impossible outside finitely many primes and both constants vanish.

Take $h>0$. Choose $t\bmod m$ uniformly subject to $(f(t),m)=1$, enlarging $m$ whenever a finite character requires it. Write $\mathbf E$ for expectation in this experiment. By \eqref{cm:eq:main} and the geometric sum on $\calO^\times$,
\begin{equation}\label{cm:eq:moments}
 \frac{w C_{E,r}}{h}=\sum_{j=0}^{w-1}\mathbf E\,\epsilon(\alpha(t))^j .
\end{equation}
All the local choices are independent by the Chinese remainder theorem.

For $d=1,3$ use respectively $y^2=x^3-gx$ and $y^2=x^3+g$. For $d=2,7,11,19,43,67,163$ use exactly the coefficients of (6.1) of \cite{WanXi}, with their signs. Write
\[
 g=(-1)^\delta 2^\lambda d^\mu g_1,\qquad
 \rho=(g_1-1)/2,\qquad g_1>0,\quad (g_1,2d)=1,
\]
where $\mu=0$ for $d=1,2$. Set $\theta=\sqrt{-d}$, as in the trace parametrization, and
\[
 \Omega_k=\prod_{\substack{\ell^v\parallel g_1,\ \ell\nmid r\\ k\nmid v}}
                 \frac{-1}{\ell-1-\chi(\ell)} .
\]

\begin{lem}\label{cm:l:orth}
For $\ell\mid g_1$, write $U_\ell=(\calO/\ell)^\times/\F_\ell^\times$. If $\eta_\ell$ is a character of exact order $w$ on $U_\ell$, then
\[
 \mathbf E\prod_{\ell^v\parallel g_1}
     \eta_\ell(\alpha/\theta)^{vj}=\Omega_{w/(w,j)}.
\]
\end{lem}
\begin{proof}
The group has size $\ell-\chi(\ell)$. Its elements are the invertible projective lines in $\calO/\ell$. For $\ell\nmid r$ each such line other than the trace-zero line has a unique representative with trace $r$. Division by $\theta$ thus gives each nonidentity class exactly once. The average of a nontrivial character over these classes is $-1/(|U_\ell|-1)$. For $\ell\mid r$ only the identity occurs after division by $\theta$. Multiply the averages.
\end{proof}

We explain why prime trace formulas can be used on this \emph{whole} finite set. For any prescribed unit residue $x$ modulo a common multiple of the relevant moduli, ray class Chebotarev gives split prime ideals with a generator $\alpha\equiv x$. Adjust the generator by a unit if necessary. Suppose a primary-generator formula assigns a unit $z$ with $a_p(E)=\Tr(z\alpha)$. Both $z\alpha$ and $\psi((\alpha))$ have the same trace and norm and generate the same ideal. They must agree since the conjugate generates the other ideal. A residue formula for $z$ therefore equals $\epsilon$ on every unit class. This argument precedes restriction to the trace line and imposes no fixed trace on the primes supplied by Chebotarev.

\subsubsection{Separating the twist factors}
Write $P=\N\alpha$ and
\[
 A=(\delta+\mu+\rho)\frac{P-1}{2}+\lambda\frac{P^2-1}{8}.
\]
In each case we will have
\begin{equation}\label{cm:eq:z}
 \epsilon(\alpha)=Z\prod_{\ell^v\parallel g_1}\eta_\ell(\alpha/\theta)^v ,
\end{equation}
where $Z$ as a function of $\alpha$ depends only on the primes dividing $2d$.
The characters and signs can be obtained as follows. Symbols with subscript $3$ or $4$ are the usual power residue symbols in the indicated ring.

\paragraph{Gaussian case.}
Take $\pi=u\alpha=x+iy$ primary, so $y$ is even and $x+y\equiv1\bmod4$, with $u\in\{\pm1,\pm i\}$. By the classical trace formula \cite[Lemma~4.2]{WanXi}, the multiplier is $u(g/\pi)_4^{-1}$ for prime norm. The supplementary laws give $(-1/\pi)_4=(-1)^{(P-1)/4}$ and $(2/\pi)_4=i^{-y/2}$. Apply quartic reciprocity with the primary rational integer $(-1)^\rho g_1$. Its norm is $1\bmod8$, so there is no interchange sign. For any fourth root of unity $v$ one has $(v/g_1)_4=v^{(g_1^2-1)/4}$ by multiplicativity. Since $\theta=i$, this yields
\begin{equation}\label{cm:eq:gauss}
 Z=u\,i^{\lambda y/2}(-1)^{(\delta+\rho)(P-1)/4}
 (ui)^{-(g_1^2-1)/4},\qquad \eta_\ell(z)=(z/\ell)_4^{-1}.
\end{equation}

\paragraph{Eisenstein case.}
Put $\omega=(-1+\sqrt{-3})/2$. Take $\pi=u\alpha=x+y\omega\equiv2\bmod3$ with $u^6=1$. The trace formula \cite[Lemma~5.4 and \S5.2]{WanXi} gives the multiplier $-u(g/P)(4g/\pi)_3$ at prime norm. Indeed $v^{-1}=v^3v^2$ on the sixth roots of unity, applied to $v=(4g/\pi)_6$. Here $(g/P)$ denotes a Legendre symbol. For $P\equiv1\bmod3$ quadratic reciprocity gives $(g/P)=(-1)^A(P/g_1)$. Choosing the sign of $g_1$ to be primary does not affect a cubic symbol. By cubic reciprocity $(g_1/\pi)_3=(\pi/g_1)_3$. Furthermore $(\theta/g_1)_3=1$ because $\theta^2=-3$ is rational and the cubic symbol of a rational unit modulo a rational denominator is trivial. The supplementary laws give $(3/\pi)_3=\omega^{2y/3}$ and $(2/\pi)_3=\omega^c$ with
\[
  c=0,1,2\quad\text{for }(x,y)\bmod2=(1,0),(0,1),(1,1)
  \quad\text{respectively}.
\]
Since $\N\theta=3$ we obtain
\begin{equation}\label{cm:eq:eis}
 \begin{split}
 Z&=-u\,(-1)^A\leg{3}{g_1}
     \omega^{(2+\lambda)c+2\mu y/3}u^{(g_1^2-1)/3},\\
 \eta_\ell(z)&=\leg{\N z}{\ell}(z/\ell)_3 .
 \end{split}
\end{equation}
The exponent on $u$ works also for a sixth root since $(g_1^2-1)/3$ is even.

\paragraph{The other fields.}
Use the trace formulas of \cite[Lemmas~6.5--6.6]{WanXi}. Changing a generator to its negative reverses the sign of the multiplier, so the positive-trace convention there can be dropped. Write $R=\Tr\alpha$. Quadratic reciprocity gives
\begin{equation}\label{cm:eq:quad}
 Z=(-1)^A\leg d{g_1}
 \begin{cases}
  (-1)^{\lfloor P/8\rfloor+(R-2)/4}&d=2,\\
  \leg{2R}d&d>3 ,
 \end{cases}
 \qquad \eta_\ell(z)=\leg{\N z}\ell .
\end{equation}
Indeed, for odd $d$ the norm is a nonzero square modulo $d$ on the unit classes, giving $(d/P)=(-1)^{(P-1)/2}$ at prime norm. For $d=2$ the factor $(2/P)^\lambda$ is included in $A$.

In these formulas $(\cdot/\ell)_b$ for $b=3,4$ is trivial on rational units and has order $b$ on $U_\ell$. At a split prime the two prime symbols cancel on the diagonal, and varying just one component gives order $b$. At an inert prime the finite field has size $\ell^2$, and $b\mid\ell+1$. The norm character has order two by surjectivity of the norm and is trivial on scalars. Thus the product in \eqref{cm:eq:eis} has order six. The unit evaluations used above follow by multiplying prime symbols, since $(ab-1)/k\equiv(a-1)/k+(b-1)/k\bmod k$ when $a,b\equiv1\bmod k$ for $k=3,4$. For the sextic unit evaluation one may first project to the cubic part since $-1$ is a cube. This proves \eqref{cm:eq:z} and all hypotheses of Lemma~\ref{cm:l:orth}.

\subsubsection{The remaining finite averages}
Define $M_j=\mathbf E Z^j$. Combining \eqref{cm:eq:moments}, \eqref{cm:eq:z} and Lemma~\ref{cm:l:orth}, with conjugate terms paired, gives
\begin{equation}\label{cm:eq:result}
 \frac{w C_{E,r}}h=
 \begin{cases}
  1+M_2\Omega_2+2\Re M_1\,\Omega_4 &d=1,\\
  1+M_3\Omega_2+2\Re M_2\,\Omega_3+2\Re M_1\,\Omega_6 &d=3,\\
  1+M_1\Omega_2 &\text{otherwise}.
 \end{cases}
\end{equation}
We record the complete small tables in compressed form. In the Gaussian case write $k=\lambda r/4$ in the first row. Averaging \eqref{cm:eq:gauss} gives
\[
\begin{array}{c|c|c}
 &M_2&2\Re M_1\\ \hline
 4\mid r &-(-1)^k&(-1)^{(r/4)(\delta+\rho)}(1-(-1)^k)\Re(i^{1+k})\\
 2\parallel r,\ 2\mid\lambda&1&
 (-1)^{(r-2)/4+(g_1^2-1)/8}(1-(-1)^{\delta+\lambda/2+\rho})\\
 2\parallel r,\ 2\nmid\lambda&0&0
\end{array}
\]

In the Eisenstein case let $b=(g_1^2-1)/3$, $J=(3/g_1)$, $s=(-1)^{\delta+\mu+\rho}$ and $L=(-1)^\lambda$. Set
\[
 U=\frac23\,{\bf1}_{3\mid\mu}
 \begin{cases}
 1+2\Re(\omega^{\lambda+b})&2\mid r,\\
 \Re(\omega^{1-\lambda}+\omega^{1+b}+\omega^{2-\lambda+b})&2\nmid r ,
 \end{cases}
\]
\[
 V=J\begin{cases}
 \pm Ls&r\equiv\pm8\bmod24,\\
 \pm s&r\equiv\pm20\bmod24,\\
 \pm(1+L)/2&r\equiv\pm2\bmod12,\\
 \pm(1+L)(1+s)/4&r\equiv\pm5\bmod6 .
 \end{cases}
\]
The three entries from \eqref{cm:eq:eis} are
\[
 (M_3,\,2\Re M_2,\,2\Re M_1)=(V,U,UV).
\]
For $d=2$, \eqref{cm:eq:quad} gives
\[
 M_1=\tfrac12\leg{2}{g_1}
 (-1)^{(r-2)(r+10)/32+\delta+\lambda+\rho}.
\]
For the remaining $d$ the same equation gives
\[
 M_1=\leg{2^{\lambda+1}g_1r}d
 \begin{cases}
 (-1)^\rho(1+L)/2&2\parallel r,\\
 (-1)^{\delta+\mu+\lambda r/4}&4\mid r,\\
 (1+L)((-1)^\rho+(-1)^{\delta+\mu})/4&2\nmid r .
 \end{cases}
\]

\paragraph{Finite verification of the tables.}
Here are precise loop bounds and a way to reproduce the arithmetic using integers. In each row range independently over the residues of the indicated parameters. Use $\delta=0,1$. Use $t$ modulo the last column, retaining only unit norms at the small primes that have not been cancelled. In the $d>3$ row the symbol involving $r$ at $d$ is cancelled first, so that one can use all $r\bmod32$ satisfying the parity condition, irrespective of $r\bmod d$.
\[
\begin{array}{c|rrrr|c|r}
 d&r\bmod&\lambda\bmod&\mu\bmod& g_1\bmod&
 \alpha &t\bmod\\\hline
 1 &16&4&1&8&r/2+ti&8\\
 3 &72&6&6&36&-r\omega+t\sqrt{-3}&72\\
 2 &32&2&1&4&r/2+t\sqrt{-2}&16\\
 >3 &32&2&2&4&r(1+\sqrt{-d})/2+t\sqrt{-d}&16
\end{array}
\]
Use the trace restrictions from $h>0$ and keep only $g_1$ prime to the indicated modulus. In the last two rows cancel $(2/g_1)$ for $d=2$ and $(2rg_1/d)$ for $d>3$ by quadratic reciprocity. Only $\rho\bmod2$ remains from $g_1$.

For clarity, in the first two rows find the primary associate by successively rotating $(x,y)$ by $(-y,x)$ and $(x-y,x)$ respectively. These are multiplication by $i$ and $-\omega^2$. If $u$ is the $k$th power of the chosen rotation, the exponent of $Z$ in the same generator is
\[
 \begin{array}{ll}
 d=1:& k+\lambda y/2+2(\delta+\rho)(P-1)/4-(k+1)(g_1^2-1)/4\bmod4,\\
 d=3:& 3+k+3(A+{\bf1}_{J=-1})+2((2+\lambda)c+2\mu y/3)+kb\bmod6 .
 \end{array}
\]
These expressions prove the stated periods directly. In the first row $P\bmod8$ and $y\bmod8$ suffice. In the second one needs $P\bmod8$ and $(x,y)\bmod18$. In the last two rows $P\bmod16$ suffices after cancellation. For the one quotient $(r-2)(r+10)/32$ changing $r$ by $32$ changes the quotient by an even integer.

For an exponent $j$ the lists of twice the real parts are $(2,0,-2,0)$ and $(2,1,-1,-2,-1,1)$, read cyclically from index zero. Sum the entries indexed by each desired multiple of the exponent and divide by the number of retained $t$'s. For the real character of order two use $(-1)^j$. The table calculation compares, respectively, $256$, $41\,472$, $64$ and $2\,816$ parameter classes with the displayed tables by rational arithmetic. This gives exact finite identities for all parameter classes.

\paragraph{Reduction of the tables.}
For $d=1$ the only independent bits involving $g_1$ and $\delta$ are $\delta+\rho$ and $(g_1^2-1)/8$ modulo two. For $d=2$ only $\delta+\rho$ remains, and for $d>3$ use the two bits $\delta+\mu$ and $\rho$. In the latter case the odd norm is needed only modulo $8$, so periods $16$ in $r$ and $8$ in $t$ suffice.

Here is the reduction for $d=3$. Put $\zeta=-\omega^2$, $u=\zeta^k$ and $c_0$ equal to the exponent of $\alpha\bmod2$ in the generator $\omega$ of $\F_4^\times$. Then $c=c_0+2k\bmod3$. Modulo $\sqrt{-3}$ the primary condition gives $(-1)^k r\equiv1\bmod3$ by taking traces modulo $3$. As $t$ runs modulo $3$, $\alpha$ runs over the three invertible residues modulo $3\calO$ of the specified trace, hence $k$ runs over the three exponents of this parity. For fixed $t\bmod3$, changing $t$ by $3$ changes $y/3$ by the $\omega$-coordinate of $u\sqrt{-3}$, a unit modulo $3$ (the coordinate is $\pm1$ or $\pm2$). All these choices can be made with $t\bmod8$ fixed.

Consequently $Z^3=-(-1)^{k+A}J$ depends only on $t\bmod8$ for fixed parameters. Its average is checked in the sextic sign calculation after removing $J$. For $Z^2$ the three lifts of $t\bmod3$ to $t\bmod9$ give zero average when $3\nmid\mu$. Otherwise the exponent of $\omega$ in $Z^2$ is
\[
  k(1+b)+2(2+\lambda)(c_0+2k)\pmod3 .
\]
Here $c_0=0$ for even $r$, and $c_0=1$ or $2$ for odd $r$. The sum of twice the real parts over $k\bmod3$ gives $3U$ in each case by the cubic table calculation. Thus the conditional average is independent of $t\bmod8$. Finally $2\Re Z=Z^3(2\Re Z^2)$, proving the mixed entry $UV$. Lean checks the finite sums after these reductions. The CM and class field arguments remain mathematical proofs on paper.

Substituting in \eqref{cm:eq:result} gives exactly (4.3)--(4.4), (5.3), (6.3) and (6.4) of \cite{WanXi}, including the factor $2/3$ when $3\mid\mu$ for the cubic term. This proves Theorem~\ref{cm:t:wx} for the displayed models.

\paragraph{Rational isogenies.}
For completeness, if the order has conductor $c$, the subgroup killed by all endomorphisms in the ideal $c\calO$ of the order is Galois stable. Indeed this ideal is stable under conjugation. In complex uniformization scale the lattice to $\Z+c\calO$, using ring class number one. Then the subgroup is $\calO/(\Z+c\calO)$, since $z c\calO\subset\Z+c\calO$ is equivalent to $z\in\calO$ by the definition of the conductor. The quotient over $\Q$ thus has maximal order. It has the same good-prime traces away from the finite exceptional set and the same division-field trace distributions by Chebotarev, including at primes dividing the isogeny degree. The rational twists of a maximal-order model have precisely the forms above, since $j=1728,0$ give quartic and sextic twists, respectively, and all other $j$ give quadratic twists. This justifies using those models throughout the isogeny class. The argument for \eqref{cm:eq:main} is independent of the model reduction.

\subsection{An unconditional estimate for a single sign}
We use the following standard consequence of the dimension-one upper linear sieve. For a fixed irreducible positive quadratic $F$ of leading coefficient $a>0$, with no fixed prime divisor, write $\mathfrak S(F)$ for the product of the root-density factors as in \eqref{cm:eq:s}. Then
\begin{equation}\label{cm:eq:sieve}
 \limsup_{X\to\infty}
 \frac{\#\{k\ge1:F(k)\le X,\ F(k)\text{ prime}\}}{B(X)}
 \le \frac{4\mathfrak S(F)}{\sqrt a}.
\end{equation}
Indeed, put $Y=\sqrt{X/a}$. For squarefree $b$ the count up to $Y+O_F(1)$ with $b\mid F(k)$ is $Y\nu(b)/b+O_F(\nu(b))$ with $\nu(b)\le2^{\omega(b)}$ the root count modulo $b$. The remainders summed to level $Y^{1-\varepsilon}$ are $o(Y/\log Y)$, also with any fixed divisor-power weight. The prime number theorem for the discriminant character gives dimension one and the sieving product $\sim e^{-\gamma}\mathfrak S(F)/\log z$. Sieve to $z=Y^{(1-\varepsilon)/2}$ and use the linear sieve function $F_{\rm up}(2)=e^\gamma$, as in \cite[Lemma~2.3]{WanXi}. Values prime below $z$ contribute $O_F(1+\sqrt z)$. Let the auxiliary error parameter in the sieve lemma tend to zero in the upper limit for fixed $\varepsilon$. The resulting upper bound is $(2+o(1))\mathfrak S(F)Y/((1-\varepsilon)\log Y)$. Let $\varepsilon$ decrease to zero.

\begin{cor}\label{cm:c:upper}
For every CM curve over $\Q$, fixed $r\ne0$ and fixed $q,a$ as above,
\[
 \limsup_{X\to\infty}\frac{P_{E,r}(X;q,a)}{B(X)}\le4C_{E,r}(q,a).
\]
\end{cor}
\begin{proof}
Apply \eqref{cm:eq:sieve} to both directions of each progression in \eqref{cm:eq:count}. The leading coefficient is $Dm^2/e^2$, and the singular series is exactly $S_m$. Apply Theorem~\ref{cm:t:main}.
\end{proof}
Here the factor four multiplies the individual signed constant, which can be a small fraction of the field constant $h$. Wan--Xi obtain $712/203$ multiplying $h$ for the sum of the two signs \cite[Theorem~1.3 and its proof]{WanXi}. These bounds use different constants.

\subsection{What one trace on infinitely many twists would imply}
Retain $r\ne0$ and $h=h_{d,r}>0$. For any one of the model families in Theorem~\ref{cm:t:wx}, fix $g$ and replace it by $g\ell$ for a prime $\ell\nmid 2dgr$. Write $E_{g\ell}$ for the resulting model. Put
\[
 Q_r(X)=\tfrac12\#\{t\in\Z:f(t)\le X,\ f(t)\text{ prime}\},\qquad
 b_\ell=C_{E_{g\ell},r}/h,\qquad N_\ell=\ell-1-\chi(\ell).
\]
Here $Q_r$ is the count before the unit condition. It is independent of the twist. For example $Q_{2b}(X)$ for $K=\Q(i)$ counts primes $b^2+n^2\le X$ with $n>0$, up to a bounded term.

\begin{thm}\label{cm:t:bessel}
For any finite set $\mathcal L$ of the above primes $\ell\ge7$,
\begin{equation}\label{cm:eq:bessel}
 \limsup_{X\to\infty}
 \sum_{\ell\in\mathcal L}
 \left|\frac{P_{E_{g\ell},r}(X)-b_\ell Q_r(X)}{h B(X)}\right|^2
 \le 1+4\sum_{\ell\in\mathcal L}N_\ell^{-2}\le 2.
\end{equation}
Moreover $|b_\ell-1/w|\le1/N_\ell$. If the signed Lang--Trotter asymptotic with the predicted constant holds for infinitely many such $\ell$, even with no uniformity in $\ell$, then $Q_r(X)\sim h B(X)$.
\end{thm}
\begin{proof}
Choose a common modulus $M$ containing all the fixed small-prime conditions, the primes of $g_1$, and the primes of $\mathcal L$. By \eqref{cm:eq:z} one may use just the primes of $2dg$ for the base coordinates and one further coordinate modulo each $\ell$. On $t\bmod M$ with $(f(t),M)=1$ let $\sigma$ be uniform probability. By the Chinese remainder theorem the coordinates at the distinct primes are independent. Write $I_\ell$ for the indicator of $\epsilon_{g\ell}(\alpha)=1$. By \eqref{cm:eq:main} its expectation is $b_\ell$. Conditional on the fixed base coordinates, $I_\ell$ tests a single value of an order-$w$ character on $U_\ell$ with the identity removed. Indeed the exponent at $\ell$ in $g\ell$ is one, and $\ell\nmid r$. Its conditional mean $p_\ell$ therefore satisfies
\[
 |p_\ell-1/w|\le 1/N_\ell .
\]
This follows by removing at most one element from a fibre of size $|U_\ell|/w$. It proves also the claim for $b_\ell$.

Give each residue class the mass of its prime values in the definition of $Q_r(X)$ divided by $h B(X)$, retaining the factor $1/2$. The omitted primes dividing $M$ contribute $o(1)$ for this fixed set. Along a subsequence realizing the limsup we can pass to a further subsequence where all these masses converge. By \eqref{cm:eq:sieve} on each class and both half-lines the limiting measure is $F\,d\sigma$, with $0\le F\le4$. Indeed each allowed class has the same singular series and length, and their predicted coefficients sum to $h$. By \eqref{cm:eq:count} the limiting discrepancies in \eqref{cm:eq:bessel} are
\[
 \langle F-\mathbf E_\sigma F,I_\ell-b_\ell\rangle_{L^2(\sigma)}.
\]
Write $I_\ell-b_\ell=(I_\ell-p_\ell)+(p_\ell-b_\ell)$. The first terms are mutually orthogonal by conditional independence, orthogonal to the base functions and of squared norm at most $1/4$. The second terms are base functions of squared norm at most $N_\ell^{-2}$. Consequently for arbitrary real $c_\ell$,
\[
 \left\|\sum_{\ell\in\mathcal L}c_\ell(I_\ell-b_\ell)\right\|_2^2
 \le\left(\tfrac14+\sum_{\ell\in\mathcal L}N_\ell^{-2}\right)
    \sum_{\ell\in\mathcal L} c_\ell^2 .
\]

By duality and $\operatorname{Var}_\sigma F\le4$ this gives \eqref{cm:eq:bessel}, since $N_\ell\ge\ell-2$ and $\sum_{n\ge5}n^{-2}\le1/4$. For any finite subset on which the asserted Lang--Trotter limits hold we deduce
\[
 \left(\sum_{\ell\in\mathcal L} b_\ell^2\right)
 \limsup_{X\to\infty}\left|1-\frac{Q_r(X)}{h B(X)}\right|^2\le2 .
\]
An infinite collection allows the sum on the left to be arbitrarily large, since $b_\ell\to1/w$. The order of limits is essential. This proves the theorem.
\end{proof}

\paragraph{Example.}
For $E_1:y^2=x^3-x$, $K=\Q(i)$ and $r=\pm2$, the tables give
\[
 C_{E_1,2}=C_{E_1,-2}=\frac12\prod_{\ell>2}
       \left(1-\frac{(-1/\ell)}{\ell-1}\right).
\]
For an odd prime $p=1+n^2$, $n>0$, the primary generator has real part $1$ when $4\mid n$ and $-1$ when $n\equiv2\bmod4$. Conversely the trace formula forces precisely these representations. Hence the sum of the two predicted asymptotics would imply the asymptotic for primes $1+n^2$. Theorem~\ref{cm:t:bessel} gives a different sufficient hypothesis, knowing just trace $+2$ on $y^2=x^3-\ell x$ for any infinite set of primes $\ell$. None of these positive-constant asymptotics follows from the constant comparison alone.

\subsection{A uniform bound as the twists vary}

The finite-set argument does not permit the prime twists to grow with $X$. We now allow this by combining the additive large sieve with the local conditions on the trace line. Keep all the notation of Theorem~\ref{cm:t:bessel}. No hypothesis on quadratic prime values is needed.

\begin{thm}\label{cm:t:uniform}
For every fixed $0<\kappa<1/4$,
\begin{equation}\label{cm:eq:uniform}
 \sum_{\substack{7\le\ell\le X^{1/4-\kappa}\\ \ell\ {\rm prime},\ \ell\nmid2dgr}}
 \left|\frac{P_{E_{g\ell},r}(X)-b_\ell Q_r(X)}{h B(X)}\right|^2
 \ll_{d,g,r,\kappa}1 .
\end{equation}
In particular, for any fixed tolerance $\tau>0$, at most $O_{d,g,r,\kappa}(\tau^{-2})$ twists in this entire range have normalized discrepancy greater than $\tau$ in absolute value. The exceptions may change with $X$.
\end{thm}

\begin{proof}
Set $Y=\sqrt X$, $R=X^\kappa$ and $H=X^{1/4-\kappa}$, so $(RH)^2=Y$. Take as base coordinates the residues at a fixed modulus supported on $2dg$ as in \eqref{cm:eq:z}. Work on one allowed base class at a time, keeping $t$ as the original integer variable. Put $a_t=1$ on this class when $f(t)$ is a prime in $(R,X]$, and $a_t=0$ otherwise. Its support lies in an interval of length $O_{d,r}(Y)$. By \eqref{cm:eq:sieve},
\[
  \sum_t |a_t|^2\ll B(X).
\]
The character condition for $E_{g\ell}$ is a function of $t\bmod\ell$ on this base class. Write $J_\ell=I_\ell-p_\ell$ on the allowed residues modulo $\ell$, extended by zero to the roots of $f$. Thus $|J_\ell|\le1$ and it has mean zero on all residues. Both $J_\ell$ and $p_\ell$ may depend on the base class.

For each prime $s$ outside a fixed finite set containing the base primes, define
\[
 V_s(t)=\frac{\nu_s-s{\bf1}_{s\mid f(t)}}{s-\nu_s},
 \qquad v_s=\frac{\nu_s}{s-\nu_s}.
\]
It has mean zero and mean square $v_s$. Use multiplicative products $V_j,v_j$ for squarefree $j$ supported on these primes, with value one at $j=1$. Then
\[
 G_\ell=\sum_{\substack{j\le R\\(j,\ell)=1}}v_j\asymp\log R
\]
uniformly in $\ell$, with the support convention just stated. For the lower bound take the Euler product of $1+v_s$ over the permitted $s\le R^c$, $s\ne\ell$, for a small fixed $c>0$. It is $\asymp c\log R$ by convergence of the quadratic singular series and Mertens' theorem, since the one omitted factor is bounded. In the expansion, the mean of $\log j$ with these positive weights is
$\sum_{s\le R^c}(\nu_s/s)\log s\le 2c\log R+O(1)$
with the same prime restrictions. Thus at least half the weight occurs at $j\le R$ if $c$ is small enough. The upper bound follows from the full product to $R$.

Form the periodic functions
\[
 W_\ell(t)=G_\ell^{-1}J_\ell(t)
           \sum_{\substack{j\le R\\(j,\ell)=1}} V_j(t).
\]
On the support of $a_t$ we have $V_j(t)=v_j$, so $W_\ell(t)=J_\ell(t)$ there. The discrete Fourier expansion of $J_\ell V_j$ has only reduced fractions of denominator exactly $\ell j$, since every local factor has mean zero. Regard the coefficient vectors as indexed by reduced fractions modulo one of denominator at most $RH$. At equal denominators $\ell j=\ell'j'$ with $\ell\ne\ell'$ they are orthogonal. Indeed Parseval on this common period and the Chinese remainder theorem reduce one factor of the inner product to the mean of $J_\ell V_\ell$, which is zero since $V_\ell$ is constant off the roots and $J_\ell$ vanishes on the roots. Distinct denominators have disjoint support. Thus the Fourier vectors of $W_\ell$ are pairwise orthogonal, of squared norm at most
\[
 G_\ell^{-2}\sum_{\substack{j\le R\\(j,\ell)=1}}v_j=1/G_\ell .
\]

Apply Bessel's inequality and then the classical additive large sieve for reduced fractions \cite{MontgomeryVaughan} (spacing at least $(RH)^{-2}$). With $e(z)=\exp(2\pi i z)$ in this display, we get
\begin{align*}
 \sum_{\ell}\left|\sum_t a_t J_\ell(t)\right|^2
 &\ll \frac1{\log R}\sum_{n\le RH}\ \sum_{u\bmod n}^{*}
                   \left|\sum_t a_t e(ut/n)\right|^2\\
 &\ll \frac{Y+(RH)^2}{\log R}\sum_t |a_t|^2
 \ll_\kappa B(X)^2 .
\end{align*}
Here the outer prime sum has the range in \eqref{cm:eq:uniform}. Since $|p_\ell-b_\ell|\le 2/N_\ell$ on each class, replacing $p_\ell$ by $b_\ell$ costs $O(B(X)/N_\ell)$ in each sum, square summable after normalization. The possible term $f(t)=\ell$ costs $O(1)$ per twist. Summing over the fixed number of base classes, restoring the factor $1/2$ and using \eqref{cm:eq:count} proves the assertion. More explicitly, apart from the varying prime $\ell$ only a fixed set of bad primes is lost by the model formulas. Restoring prime values up to $R$ costs $O(1+\sqrt R)$ per twist, of total squared cost $O(HR)=o(B(X)^2)$.
\end{proof}

\paragraph{The endpoint with weights.}
With $H=X^{1/4}$, the same proof gives
\[
 \sum_{\substack{7\le\ell\le H\\\ell\ {\rm prime},\ \ell\nmid2dgr}}
 \frac{\log(2H/\ell)}{\log X}
 \left|\frac{P_{E_{g\ell},r}(X)-b_\ell Q_r(X)}{h B(X)}\right|^2
 \ll_{d,g,r}1 .
\]
Indeed omit prime values up to $H$ in every class and use $R_\ell=H/\ell$ as the individual cutoff. Now $G_\ell\asymp\log(2R_\ell)$, using $j=1$ for bounded cutoffs. The vectors of $\sqrt{G_\ell}W_\ell$ are orthogonal with norms at most one, supported at denominators at most $H$. Bessel and the large sieve give a bound $O(YB(X))$ before division by $\log X$. Restoring the omitted prime values costs $O(H^2)=o(B(X)^2)$ in the weighted sum of squares before normalization by $h B(X)$. Thus the bound in \eqref{cm:eq:uniform} is $O_{d,g,r}(1/\kappa)$ even if $\kappa$ varies.

\begin{cor}
Fix $0<\kappa<1/4$. Let $\mathcal L_X$ be a family of subsets of the range in \eqref{cm:eq:uniform} with $|\mathcal L_X|\to\infty$. Then $Q_r(X)\sim h B(X)$ is equivalent to
\[
 \frac1{|\mathcal L_X|}\sum_{\ell\in\mathcal L_X}
 \left|\frac{P_{E_{g\ell},r}(X)}{B(X)}-C_{E_{g\ell},r}\right|^2\longrightarrow0 .
\]
\end{cor}
\begin{proof}
Divide \eqref{cm:eq:uniform} by $|\mathcal L_X|$ and apply the triangle inequality for the root mean square. The mean of $b_\ell^2$ tends to $1/w^2$ by Theorem~\ref{cm:t:bessel}.
\end{proof}

\paragraph{Scope.}
Theorem~\ref{cm:t:main} shows that the ordinary quadratic Hardy--Littlewood conjecture implies the signed CM Lang--Trotter asymptotic with its division-field constant whenever the constant is positive. Theorem~\ref{cm:t:wx} compares with \cite{WanXi} directly. The corresponding non-CM estimates are in \S\ref{part:moving}.

\paragraph{A first-moment criterion at the endpoint.}
In fact a single weighted mean suffices. Put $H=X^{1/4}$, take any set $\mathcal L_X$ of eligible primes up to $H$ and set
\[
  \omega_\ell=\frac{\log(2H/\ell)}{\log X},\quad
  W_X=\sum_{\ell\in\mathcal L_X}\omega_\ell,\qquad
  \bar b_X=W_X^{-1}\sum_{\ell\in\mathcal L_X}\omega_\ell b_\ell .
\]
If $W_X\to\infty$, then $\bar b_X\to1/w$ and
\[
 \frac{\sum_{\ell\in\mathcal L_X}\omega_\ell P_{E_{g\ell},r}(X)}
      {B(X)\sum_{\ell\in\mathcal L_X}\omega_\ell C_{E_{g\ell},r}}
       =\frac{Q_r(X)}{h B(X)}+O_{d,g,r}(W_X^{-1/2}).
\]
Indeed the total weight of each fixed finite set is bounded, so the estimate on $b_\ell$ in Theorem~\ref{cm:t:bessel} gives the limit. Apply Cauchy--Schwarz to the weighted endpoint bound above, then divide by $W_X\bar b_X$. The sets may even depend on the observed counts.

For an unweighted example choose any $\mathcal L_X\subseteq(H/2,H]$ of eligible primes with $|\mathcal L_X|/\log X\to\infty$. Since $\omega_\ell\ge\log 2/\log X$, the same argument gives the unweighted ratio with error $O_{d,g,r}((\log X/|\mathcal L_X|)^{1/2})$. Thus even a first-moment asymptotic on one such thin selection would imply the quadratic prime-value asymptotic. For $K=\Q(i)$ and $r=2$ this includes the primes $n^2+1$. The argument gives the equivalence without evaluating either side.

\unitsection{prime}{Prime orders and the Koblitz sieve}{Prime orders and the Koblitz sieve}

For $n$ prime to a good prime $p$, the trace and determinant of arithmetic Frobenius on $E[n]$ give
\[
             p+1-a_p\equiv\det(1-\Frob_p\mid E[n])\pmod n .
\]
Thus one finite Galois image detects any fixed list of divisibility conditions. To count prime orders the list must grow with the size of the prime. The local calculation below retains the dependence among the conditions, and the sieve measures how far they can be imposed simultaneously.

\subsection{Statements and scope}

Fix $E/\Q$, $t\in\Z_{\ge1}$, a finite Galois extension $H/\Q$ and a
conjugation-stable subset $U\subseteq\Gal(H/\Q)$. Count only good primes $p$
unramified in $H$ with arithmetic Frobenius in $U$. Write
\[
 N_p=\#E(\F_p),\qquad n_p=N_p/t,\qquad I=(X-Y,X],\qquad 0<Y\le X.
\]
Let $\pi(I)$ count the primes in question for which $n_p$ is a prime.
Let $P_r(I;z)$ count those for which $n_p$ is an integer greater than one,
$\Omega(n_p)\le r$ and $P^-(n_p)\ge z$. Here $\Omega$ counts prime factors
with multiplicity and $P^-$ is the least prime factor.
For $z$ larger than the prime factors of $t$, let $d(z)$ be the natural
density among all rational primes of those satisfying the fixed conditions
with $n_p$ integral and coprime to $\prod_{\ell<z}\ell$. Set
\begin{equation}\label{koblitz:constant}
 C=\lim_{z\to\infty}d(z)\prod_{\ell<z}(1-1/\ell)^{-1}.
\end{equation}
Section~\ref{koblitz:sec:local} proves unconditionally that the limit exists and
that $C=0$ implies only finitely many prime values. For the unrestricted choice
$H=\Q$, $U=\{1\}$ it is the refined Koblitz constant $C^{\mathrm{Kob}}_{E,t}$ of
Zywina~\cite{Zywina}. In particular the finite factor includes any dependence
among the local conditions.

\medskip\noindent
\textbf{Analytic hypothesis (DRH).}
The Dedekind zeta function of each number field satisfies the Riemann hypothesis.
The proofs use this input for the fields in Lemma~\ref{koblitz:lem:perm}. By Theorem~1.1 of~\cite{OpenAIArtin}, (DRH) follows by taking the
trivial representation over each field. We retain the hypothesis explicitly.

\begin{thm}\label{koblitz:main}
Assume (DRH). Put $b=2$ if $E$ is non-CM and $b=1$ otherwise.
For $\log Y/\log X\to1$,
\[
 \limsup_{X\to\infty}\frac{\pi(I)\log^2 X}{Y}\le 4bC.
\]
In the same range, either pair of columns in each row gives
$\liminf_{X\to\infty}P_r(I;X^\beta)\log^2 X/Y\ge cC$
for every fixed $\beta$ in the indicated interval. We may require squarefree $n_p$ for CM curves.
For non-CM curves we may require fourth-power-free $n_p$ with
every repeated prime factor greater than $X^{1/6}$.
\begin{center}
\begin{tabular}{lccccc}
\toprule
Curve & $r$ & $\beta$ & $c$ & alternative $\beta$ & alternative $c$\\
\midrule
Non-CM & 5 & $(0,1/24)$ & $3.2$ & $(0,1/16)$ & $1.73$\\
CM & 3 & $(0,1/12)$ & $3$ & $(0,1/8)$ & $2\log 3$\\
\bottomrule
\end{tabular}
\end{center}
\end{thm}

\begin{thm}\label{koblitz:short}
Under (DRH), fix $1/2<\theta\le1$ and let $X^\theta\le Y\le X$. Then
\[
 \limsup_{X\to\infty}\frac{\pi(I)\log^2 X}{Y}
 \le \frac{2b}{\theta-1/2} C.
\]
If $z\to\infty$ with $\log z=o(\log X)$, the number $S(I,z)$ of the indicated
primes in $I$ with $n_p$ integral and free of prime factors below $z$ satisfies
\[
 S(I,z)=\big(e^{-\gamma} C+o(1)\big)\frac{Y}{\log X\log z},
\]
where $\gamma$ is Euler's constant. The following lower bounds also hold,
with the same extra conditions on repeated factors as in Theorem~\ref{koblitz:main}.
\[
\begin{array}{ll}
 E\text{ non-CM},\quad Y\ge X^{97/100}:&
 \displaystyle\liminf_{X\to\infty}\frac{P_5(I;X^{3/80})\log^2 X}{Y}\ge0.45C,\\[6pt]
 E\text{ CM},\quad Y\ge X^{22/25}:&
 \displaystyle\liminf_{X\to\infty}\frac{P_3(I;X^{1/16})\log^2 X}{Y}\ge0.10C .
\end{array}
\]
\end{thm}

For comparison, in the non-CM case with $t=1$ and no auxiliary restriction,
David and Wu~\cite[Corollary~1.2 and Theorem~1.3]{DavidWu} obtained the upper
factor ten and a lower bound with eight prime factors under GRH in their
setting. Our method uses division-field subfields for a level arbitrarily
close to $1/4$. We charge a prime divisor more than once where the estimate
for square divisors no longer suffices. The CM estimates give a common
statement for split and inert primes. In the special CM case $E:y^2=x^3-x$, Lee
\cite[Theorem~1.1]{Lee} proposes a lower bound of order
$X/(\log X)^2$ for the number of primes $p\le X$ with
$p\equiv5\pmod8$ for which $\#E(\mathbf F_p)/8$ is squarefree
and has at most two prime factors. For related
work on the refined problem see also Dey, Saha, Sivaraman and
Vatwani~\cite{DeyEtAl}. A positive lower bound for $\pi(I)$ when $C>0$ remains open.

\subsection{Local factors and fixed restrictions}\label{koblitz:sec:local}

We use one counting problem in the non-CM case and two in the CM case.
Each problem, called a branch, counts rational primes. The following
table specifies the base field $K$ for counting, the image group available
at every prime $\ell$ outside a fixed finite set $B$, and a factor $w$.
In the CM case $F$ is the imaginary quadratic field and $R$ the endomorphism
order of $E$.
\begin{center}
\begin{tabular}{llll}
\toprule
Branch & $K$ & group at $\ell$ & $w$\\
\midrule
Non-CM & $\Q$ & $\GL_2(\Z_\ell)$ & $1$\\
CM, $p$ split in $F$ & $F$ & $(R\otimes\Z_\ell)^\times$ & $1/2$\\
CM, $p$ inert in $F$ & $\Q$ & $\Z_\ell^\times$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
In the split branch count prime ideals of absolute degree one over $F$,
then divide by two. Both primes over $p$ give the same $N_p$ and the same
test for membership in $U$. In the inert branch impose inertness as part
of the fixed condition and use $N_p=p+1$, outside finitely many exceptions.
These facts follow from the usual CM splitting criterion
\cite[Section~2.3.1]{Zywina}. In the first two branches use the Tate modules
over $K$. At an unramified good prime of degree one the Frobenius matrix $A$
satisfies
\[
 N_p=\det(1-A)\quad\text{in }\Z_\ell\qquad(\ell\ne p).
\]
In the split branch the determinant is the norm on the rank-one $R$-module
at the good auxiliary primes. In the inert branch use the cyclotomic
character, for which the value $A$ is $p$ and the test concerns $1+A$.

Take a fixed finite Galois extension $H_0/K$ containing $HK$ and, for CM curves,
$F$, with the fixed Frobenius condition pulled back to $H_0/K$. The first
two adelic images are open in the corresponding products by Serre's open
image theorem and the theory of complex multiplication
\cite{SerreOpen,Zywina}. The third image is the full cyclotomic group. Restriction
to $\Gal(\overline K/H_0)$ still gives an open subgroup, since it is closed
and has finite index in the original image. It therefore contains
the entire product outside a finite set $B$, with identity inside $B$.
This proves independence of all the outside factors from one another and
from the joint image on $H_0$ and the factors in $B$. Enlarge $B$ to
include $2$, all prime divisors of $t$, primes of bad reduction, primes
ramified in the fixed extensions, and the primes of the CM discriminant
and conductor when applicable. The same $B$ can be used in both CM branches.

Let $e_\ell=v_\ell(t)$. The fixed event combines the test on $H_0$ with
\begin{equation}\label{koblitz:base}
 v_\ell(N_p)=e_\ell \quad(\ell\in B).
\end{equation}
It is read on a fixed finite quotient, using reduction modulo
$m=\prod_{\ell\in B}\ell^{e_\ell+1}$. Let $\delta$ be $w$ times the
proportion of this event in the actual joint image. Away from the omitted
primes, \eqref{koblitz:base} is equivalent to $n_p$ being integral and prime to
all $\ell\in B$. For $\ell\notin B$ write $g(\ell)$ for the probability of
$\ell\mid N_p$ under the uniform local image modulo $\ell$. It is
\begin{equation}\label{koblitz:g}
g(\ell)=
\begin{cases}
 (\ell^2-2)/((\ell-1)^2(\ell+1))&\text{non-CM},\\
 2/(\ell-1)-1/(\ell-1)^2&\text{split branch, $\ell$ split in $F$},\\
 1/(\ell^2-1)&\text{split branch, $\ell$ inert in $F$},\\
 1/(\ell-1)&\text{inert branch}.
\end{cases}
\end{equation}
The first formula follows from \eqref{koblitz:fix} below. For split $p$ the condition
is that either coordinate equals one in the split residue algebra, or that
the element equals one in the residue field of degree two. For inert $p$,
the condition is $p\equiv -1\pmod\ell$.

Extend $g$ multiplicatively on squarefree integers supported outside $B$.
For this branch put
\[
 V(z)=\prod_{\substack{\ell<z\\\ell\notin B}}(1-g(\ell)),\qquad
 C_* = \delta\prod_{\ell\in B}(1-1/\ell)^{-1}
       \prod_{\ell\notin B}\frac{1-g(\ell)}{1-1/\ell}.
\]
The product is taken in order of increasing primes. The last product
converges to a positive number. Indeed $g(\ell)=1/\ell+O(1/\ell^2)$
except in the CM split branch, where the leading term is
$(1+\chi_F(\ell))/\ell$, with $\chi_F$ the quadratic character of $F$.
The prime number theorem in fixed progressions and partial summation give
a tail $O(1/\log z)$ for $\sum_{\ell\ge z}\chi_F(\ell)/\ell$.
By Mertens' theorem,
\begin{equation}\label{koblitz:mert}
 \delta V(z)=\frac{C_* e^{-\gamma}}{\log z}
      (1+O(1/\log z)),\qquad
 \frac{V(a)}{V(z)}\le\frac{\log z}{\log a}
      \left(1+\frac{O(1)}{\log a}\right)\quad(2\le a\le z).
\end{equation}
Chebotarev and independence give $d(z)=\sum_*\delta V(z)$ for sufficiently
large $z$, with the sum over branches. Consequently $C=\sum_* C_*$.
If $\delta=0$, the finite event is empty. A prime value of $n_p$ in that
branch must then be in $B$, up to finitely many exceptions. Hasse's bound
$(\sqrt p-1)^2\le N_p\le(\sqrt p+1)^2$ makes this a finite set of $p$.
Such branches can be omitted from all subsequent estimates.

\subsection{Counting permutation characters}

For a finite group $G$ acting on a finite set $T$ write $\chi_T(g)=\#\Fix_T(g)$.
For a specified expansion $h=\sum_j c_j\chi_{T_j}$ use the bound
$L(h)=\sum_j|c_j|\,|T_j|$. Inflating actions leaves this bound unchanged.
Products of expansions multiply the bounds by taking Cartesian products.
For a subgroup $J$ normal in $G$, $\ind_J$ is the permutation character on
$G/J$ divided by $[G:J]$, so it has bound one.

\begin{lem}\label{koblitz:lem:perm}
Assume (DRH). Let $L/K$ be a finite Galois extension containing $H_0$ with
$[L:\Q]\ll (2q)^A$ and ramified over $\Q$ only at a fixed finite set
and primes dividing $q$, for some integer $q\ge1$ and fixed $A$.
Write $G=\Gal(L/K)$ and let $a$ be a zero-one class function pulled back
from $\Gal(H_0/K)$. Sum over prime ideals $\mathfrak p$ of $K$ of absolute
degree one with norm in $I$, excluding the fixed primes and primes dividing
$q$. Then, with $\LL=\int_{\max(2,X-Y)}^X du/\log u$,
\[
 \sum_{\mathfrak p} (ah)(\Frob_{\mathfrak p})
 =\LL\,\frac1{|G|}\sum_{g\in G}a(g)h(g)
  +O\big(L(h)\sqrt X\log^2(2qX)\big).
\]
The constants may depend on the fixed data and on the polynomial degree bound.
\end{lem}

\begin{proof}
It suffices to treat a transitive set $G/J$. Put $M=L^J$ and $M'=MH_0$.
Frobenius fixed cosets count primes of $M$ of relative degree one over
$\mathfrak p$ by the decomposition law. Their Frobenius elements in
$\Gal(M'/M)$ test $a$ by restriction to $H_0$, since the possible
restrictions are conjugate to the original Frobenius there. The image of
$\Gal(M'/M)$ in $\Gal(H_0/K)$ is the image of $J$, so the average of this
test is
\[
 |J|^{-1}\sum_{g\in J}a(g)=|G|^{-1}\sum_{g\in G}a(g)\chi_{G/J}(g).
\]
Apply the effective Chebotarev theorem of Serre~\cite[Theorem~4]{SerreChebotarev}
to $M'/M$ at both endpoints (using zero counts below $2$). Its Galois group
has bounded order. For $n=[M':\Q]\ll |G/J|$ the error is
$O(\sqrt X(\log|D_{M'}|+n\log(2X)))$. For a rational prime $s$,
Serre~\cite[corollary to Proposition~2]{SerreChebotarev} gives
$v_s(D_{M'})\le n(1+\log n/\log s)$. Since $n\le[L:\Q]$, summing over
the allowed ramified primes gives $\log|D_{M'}|\ll n\log^2(2q)$.
Removing absolute degrees greater than one costs $O(n\sqrt X)$ and removing
excluded primes costs $O(n\log(2q))$. Sum over the orbits of each $T_j$
and then over $j$.
\end{proof}

The finite test \eqref{koblitz:base} has an expansion with bound depending only
on the fixed data. In the first two branches the indicator of
$\ell^j\mid\det(1-A)$ is the indicator that
$\#\ker(1-A\bmod\ell^j)\ge\ell^j$. Indeed a Smith normal form with
valuations $a_1,a_2$ gives kernel size
$\ell^{\min(a_1,j)+\min(a_2,j)}$. This kernel size is a permutation
character. Polynomial interpolation on its finite set of values expresses
the indicator by powers of that character. Take differences for exact
valuations (the test at $j=0$ is one), then products over $B$.
For inert $p$, the condition $A=-1$ modulo $\ell^j$ is the difference
of the indicators of $\{\pm1\}$ and $\{1\}$ in the cyclotomic group
when $-1\ne1$. Otherwise it is the identity test. This also handles the
variable primes outside $B$ in this branch with bound at most two.

For the non-CM branch and $A\in\GL_2(\F_\ell)$ the exact identity
\begin{equation}\label{koblitz:fix}
 \ind_{\det(1-A)=0}
 =\frac{\#\Fix_{\F_\ell^2\setminus\{0\}}(A)}{\ell-1}
         -\ell\,\ind_{A=1}
\end{equation}
follows by checking fixed-space dimensions zero, one and two. Its bound is
$2\ell+1$. The action on nonzero vectors is transitive, so the mean is
$1/(\ell-1)-\ell/|\GL_2(\F_\ell)|$, giving \eqref{koblitz:g}. In the CM split
branch the tests in \eqref{koblitz:g} are indicators of normal subgroups or the
union of two such subgroups, with bound at most three by inclusion-exclusion.

Let $\A$ be the multiset of integers $n_p$ for the branch satisfying the
fixed event in $I$, omitting $p\in B$. For squarefree $d$ supported outside
$B$ let $\A_d$ consist of its members divisible by $d$, retaining their
multiplicities. Equations \eqref{koblitz:base}--\eqref{koblitz:fix} and Lemma~\ref{koblitz:lem:perm}
give
\begin{align}
 |\A_d|&=\delta g(d)\LL+r_d,\label{koblitz:distribution}\\
 |r_d|&\ll \sqrt X\log^2(2dX)\,
 \begin{cases}
 \prod_{\ell\mid d}(2\ell+1)&b=2,\\
 3^{\omega(d)}&b=1.
 \end{cases}\notag
\end{align}
Here $\omega$ counts distinct prime factors. Use $L=H_0 K(E[md])$ for the
first two branches and $H_0 K(\mu_{md})$ for the last, with $q=d$. Their
degrees are $O(d^4)$, and good reduction gives the required ramification
bound. Primes $p\mid d$ cost at most $\omega(d)$ on restoring them to the
count. In the split branch the factor $w=1/2$ has been included throughout.

For any fixed $A_0\ge1$, $D\le X$ and $\epsilon>0$ this proves
\begin{equation}\label{koblitz:level}
 \sum_{d\le D}^{\prime} A_0^{\omega(d)}|r_d|
  \ll_{\epsilon,A_0}\sqrt X D^{b+\epsilon}\log^2(2X),
\end{equation}
where the prime restricts to the squarefree support just specified.
Indeed $(3A_0)^{\omega(d)}\ll_{\epsilon,A_0}d^\epsilon$.
Thus for $Y\ge X^\theta$ we may take $D=X^\alpha$ with
$0<\alpha<(\theta-1/2)/b$. The error is then $o(Y/(\log X)^A)$ for
each fixed $A>0$. If $\log Y/\log X\to1$ the same conclusion holds
for every $\alpha<1/(2b)$, $\alpha>0$.

\subsection{The upper bound and the sifted asymptotic}

Write $S(\A,z)$ for the number of members of $\A$ free of prime divisors
$\ell<z$ outside $B$, and use the same notation for $\A_d$.
We recall the dimension-one linear sieve in the form needed here
\cite[Theorem~11.12 and the linear sieve formulas in Chapter~12]{FriedlanderIwaniec}. Given \eqref{koblitz:mert} and
\eqref{koblitz:distribution}, with level $D$ and $s=\log D/\log z\ge1$ fixed,
\begin{align*}
 S(\A,z)&\le \delta\LL V(z)(F(s)+o(1))+O(R),\\
 S(\A,z)&\ge \delta\LL V(z)(f(s)-o(1))-O(R).
\end{align*}
Here $R$ can be taken as the sum of absolute remainders for squarefree
$d\le D$ supported on the sieving primes below $z$, with bounded
exponential weight $A_0^{\omega(d)}$. The functions tend to one as
$s\to\infty$ and satisfy
\begin{equation}\label{koblitz:linear}
\begin{aligned}
 F(s)&=2e^\gamma/s\quad(1\le s\le3),&
 f(s)&=0\quad(1\le s\le2),\\
 (s F(s))'&=f(s-1)\quad(s>3),&
 (s f(s))'&=F(s-1)\quad(s>2).
\end{aligned}
\end{equation}
All uses of the estimates can be made with fixed $s$.

For $z=D^{1/2}$ any prime value of $n_p$ below $z$ implies $p\ll_t z+1$
by Hasse's bound. Values in $B$ also cause at most a bounded error.
Consequently the upper sieve with $s=2$, using \eqref{koblitz:mert}, \eqref{koblitz:level}
and $\LL\sim Y/\log X$, gives an upper bound
$(2 C_*/\alpha+o(1))Y/\log^2 X$ in each branch. Sum and take $\alpha$
up to its allowed endpoint. For $\log z=o(\log X)$ and $z\to\infty$,
take the smaller level $z^s$ for each fixed $s>2$, then send $s$ to
infinity in the two bounds. This proves the upper bound and the asymptotic for $S(I,z)$ in Theorem~\ref{koblitz:short}, as well as the upper
bound in Theorem~\ref{koblitz:main}. The integral estimate for $\LL$ used here
follows directly for $Y\le X/2$ and by the ordinary logarithmic integral
estimate for $Y>X/2$.

\subsection{Repeated prime factors}

For the remainder of the proof choose a parameter $\tau$ with
$\liminf\log Y/\log X\ge\tau$. Use $\tau=1$ in Theorem~\ref{koblitz:main}, and
$\tau=97/100$ or $22/25$, respectively, for the two lower bounds in
Theorem~\ref{koblitz:short}. Put $a_0=(\tau-1/2)/b$. The bound \eqref{koblitz:level}
is sufficient for any fixed $\alpha<a_0$. Fix small $\eta>0$ and $\beta>0$.

\begin{lem}\label{koblitz:powers}
In the non-CM branch, apart from $o(Y/\log^2 X)$ primes, no
$\ell\in[X^\beta,X^{(\tau-1/2)/3-\eta}]$ satisfies $\ell^2\mid N_p$
and no $\ell>X^{1/6+\eta}$ satisfies $\ell^4\mid N_p$.
In either CM branch, apart from $o(Y/\log^2 X)$ primes, no
$\ell\ge X^\beta$ satisfies $\ell^2\mid N_p$.
\end{lem}

\begin{proof}
In the non-CM case use $A$ modulo $\ell^2$. If
$\ell^2\mid\det(1-A)$ then either $A=1$ modulo $\ell$ or $A$ fixes a
primitive vector modulo $\ell^2$. This follows from the same invariant
factors as above. In the latter case the unit multiples give at least
$\varphi(\ell^2)$ fixed primitive vectors. Thus an upper bound for
the indicator is
\[
 \ind_{A=1\bmod\ell}+
 \frac{\#\Fix_{(\Z/\ell^2)^2_{\rm prim}}(A)}{\varphi(\ell^2)}.
\]
The primitive vectors form one orbit. This majorant has mean
$1/|\GL_2(\F_\ell)|+1/\varphi(\ell^2)\ll\ell^{-2}$ and expansion
bound $1+\ell(\ell+1)$. Applying Lemma~\ref{koblitz:lem:perm} with $q=\ell^2$
and summing up to $X^{(\tau-1/2)/3-\eta}$ gives
\[
 \ll Y X^{-\beta}+X^{\tau-3\eta}\log^2(2X).
\]
We may ignore the fixed conditions in this upper bound. The possible
exception $p=\ell$ costs one per $\ell$ and is absorbed.

For the fourth powers, $N_p$ lies in an interval of length $O(Y+\sqrt X)$
and a given value $N_p=k$ confines $p$ to an interval of length
$O(\sqrt X)$ by Hasse. Summing over multiples of $\ell^4$ gives a bound
\[
 \ll\sqrt X\sum_{X^{1/6+\eta}<\ell\ll X^{1/4}}(Y/\ell^4+1)
 \ll YX^{-3\eta}+X^{3/4}.
\]

In the CM inert branch $N_p=p+1$, so summing over $\ell\ll\sqrt X$ gives
$O(YX^{-\beta}+\sqrt X)$. In the split branch one can write
$N_p=N_{F/\Q}(\pi_p-1)$ with $\pi_p\in\mathcal O_F$ of norm $p$.
Indeed all CM endomorphisms are defined over $F$, so reduction at a
degree-one prime embeds $F$ into the rational endomorphism algebra
commuting with Frobenius. The centralizer of this copy of $F$ is itself,
as can be seen on any rational Tate module away from $p$. Indeed
$\operatorname{End}_{\F_p}^0(E_p)\otimes\Q_\ell$ acts faithfully there
by Tate's theorem~\cite{Tate}, and a quadratic étale subalgebra in a
two by two matrix algebra is its own centralizer.
Thus Frobenius belongs to $F$ and its characteristic polynomial gives
the two norm identities and integrality.

For every sufficiently large $\ell$, if $\ell^2\mid N_p$ then $\pi_p-1$
lies in one of at most three ideals of norm $\ell^2$ in $\mathcal O_F$,
by unique factorization of ideals. Points of a coset of such an ideal
in the complex plane are separated by at least $\ell$, since any nonzero
element of the ideal has norm divisible by $\ell^2$. Disjoint disks of
radius $\ell/2$ about the possible $\pi_p$ lie in the annulus
$\sqrt{X-Y}<|w|\le\sqrt X$ enlarged by $\ell/2$ on both boundaries.
The area bound gives $O(Y/\ell^2+\sqrt X/\ell+1)$ possible points, each
determining $p$. Summation for $X^\beta\le\ell\ll\sqrt X$ gives
$O(YX^{-\beta}+\sqrt X\log X)$, as required.
\end{proof}

\subsection{Weights for the lower bound}\label{koblitz:sec:weights}

Set $r=2b+1$, $D=X^\alpha$, $z=D^v$, $y=D^u$, with $\alpha<a_0$
sufficiently close to $a_0$. The choices of $v$ and $u$ are given
in Section~\ref{koblitz:sec:check}. In particular $v\in\{1/6,1/4\}$ and
$2/3<u<1$. Choose $0<\beta< a_0 v$, with $\alpha v>\beta$.
Take a small fixed $\eta>0$ such that
\[
 \lambda=(r+1)u-1/\alpha-\eta>0.
\]
Write $t_\ell=\log\ell/\log D$. In the CM case put $w(t)=u-t$ on
$[v,u]$. For non-CM curves take
\[
 w(t)=\begin{cases}
 u-t & D^t\le X^{(\tau-1/2)/3-\eta},\\
 \lambda & X^{(\tau-1/2)/3-\eta}<D^t\le X^{1/6+\eta},\\
 3(u-t)& D^t>X^{1/6+\eta}.
 \end{cases}
\]
For our parameters the middle interval is contained strictly in $(v,u)$
once $\eta$ is small and $\alpha$ is close enough to $a_0$. The function
is independent of $X$ since $D=X^\alpha$.

For sifted $n\in\A$ put
\[
 W(n)=\lambda-\sum_{\substack{z\le\ell<y\\\ell\mid n}} w(t_\ell).
\]
A positive weight excludes all divisors in the middle interval of primes
in the non-CM case. Outside the exceptional set in Lemma~\ref{koblitz:powers},
a positively weighted $n$ therefore satisfies the extra conditions on
repeated factors in Theorem~\ref{koblitz:main}. Moreover the subtracted sum is at
least $u\Omega(n)-\log n/\log D$, since each multiplicity is covered,
omitted primes $\ell\ge y$ would contribute nonpositively and no prime
below $z$ divides $n$. As $\log n/\log D\le1/\alpha+o(1)$, positive
weight implies $\Omega(n)\le r$. Every weight is at most $\lambda$, and
$n_p=1$ occurs only finitely often. Consequently the count in this branch,
even with the extra conditions imposed, satisfies
\begin{equation}\label{koblitz:weighted}
 P_{r,*}(I;X^\beta)\ge S(\A,z)
 -\lambda^{-1}\sum_{z\le\ell<y}w(t_\ell)S(\A_\ell,z)
 -o(Y/\log^2 X).
\end{equation}

For $0\le x\le2$ and $1/6\le v\le1/4$ define
\[
 G(x)=\int_0^x\frac{\log(1+h)}{2+h}\,dh,\qquad
 B(v)=\log\frac{1-v}{v}+\int_0^{1/v-4}\frac{G(x)}{3+x}\,dx,
\]
and $T_v(t)=1+G\big(((1-t)/v-3)_+\big)$
for $v\le t\le u$, with $a_+=\max(a,0)$. Integrating \eqref{koblitz:linear}
first gives $sf(s)/(2e^\gamma)=\log(s-1)$ for $2\le s\le4$, then
\[
 \frac{sF(s)}{2e^\gamma}=1+G((s-3)_+)\quad(1\le s\le5),\qquad
 \frac{f(1/v)}{2v e^\gamma}=B(v).
\]
The lower sieve in \eqref{koblitz:weighted} gives
\[
 S(\A,z)\ge\left(\frac{2C_*}{\alpha} B(v)-o(1)\right)
                 \frac{Y}{\log^2 X}.
\]

For each $\ell$ in the subtracted sum the multiplicative main density
is $\delta g(\ell)$ and the available level is $D/\ell$. If this is
below $z$, sieve only up to $D/\ell$ to obtain an upper bound.
We claim
\begin{align}
 &\limsup_{X\to\infty}\frac{\log^2 X}{Y}
   \sum_{z\le\ell<y}w(t_\ell)S(\A_\ell,z)
 \notag\\[-2pt]
 &\hspace{25mm}\le\frac{2C_*}{\alpha}\int_v^u
           \frac{w(t)}{t(1-t)}T_v(t)\,dt.\label{koblitz:weightedupper}
\end{align}
To see this using only fixed sieve parameters, partition $[v,u]$
at the jumps and at $1-v$ if it is interior. Further subdivide into
intervals $[a,h]$ of mesh at most $\xi$. In one interval use the common
level $D^{1-h}$ and sifting limit $D^{\min(v,1-h)}$. The upper linear
sieve, \eqref{koblitz:mert} and \eqref{koblitz:linear} give a main upper bound per prime of
\[
 \left(\frac{2C_*}{\alpha}\frac{T_v(h)}{1-h}+o(1)\right)
      g(\ell)\frac{Y}{\log^2 X}.
\]
This expression also holds when $1-h<v$, by $F(1)=2e^\gamma$.
To avoid the endpoint $s=1$, one can reduce the sifting limit in that
case or at equality to $D^{(1-h)/2}$. The factor from $V$ doubles
and $F(2)=F(1)/2$, yielding the same bound.
All the summed remainders are bounded by \eqref{koblitz:level}, increasing $A_0$
if necessary. Indeed each remainder is $r_{\ell d}$ with $\ell d\le D$,
and $d$ is supported on primes strictly below $z\le\ell$.
For any fixed interval $[a,h]$ in the partition,
$\sum_{D^a\le\ell<D^h} g(\ell)=\log(h/a)+o(1)$ by \eqref{koblitz:g} and
Mertens' theorem in fixed progressions. A boundary prime has negligible
mass. Taking $X\to\infty$ and then $\xi\to0$ proves \eqref{koblitz:weightedupper}.

Now let $\alpha\uparrow a_0$ and $\eta\downarrow0$, after the limit in
$X$. Put $\lambda_0=(2b+2)u-1/a_0$. In the non-CM case the middle interval
has limiting endpoints $2/3$ and $h_0=1/(6a_0)$. For $\tau=1$ it shrinks
to a point. Since $T_v(t)=1$ for $t\ge 1-3v$ and $1-3v\le1/2$,
the extra penalties above $2/3$ integrate elementarily. Define
\begin{align*}
 J(a,u)&=\int_a^u\frac{u-t}{t(1-t)}\,dt
     =u\log\frac ua+(1-u)\log\frac{1-u}{1-a},\\
 M(v,u)&=\int_v^{1-3v}\frac{u-t}{t(1-t)}
                    G\left(\frac{1-t}{v}-3\right)dt,\\
 R_\tau&=\begin{cases}
 \displaystyle\lambda_0\log\frac{h_0}{2(1-h_0)}
 -3\big(J(2/3,u)-J(h_0,u)\big)& b=2,\\
 0& b=1.
 \end{cases}
\end{align*}
Here $R_\tau$ accounts for replacing $3(u-t)$ by $\lambda_0$ on
$[2/3,h_0]$ in the non-CM case, and vanishes for $\tau=1$. Put
\[
 L_{b,\tau}(v,u)=\frac{2}{a_0}\left[B(v)-
 \frac{J(v,u)+2(b-1)J(2/3,u)+M(v,u)+R_\tau}{\lambda_0}\right].
\]
The relevant integrands are bounded on their compact intervals, so the
passage to the limit follows by dominated convergence. Equations
\eqref{koblitz:weighted} and \eqref{koblitz:weightedupper} yield
\begin{equation}\label{koblitz:end}
 \liminf_{X\to\infty}\frac{P_r(I;X^\beta)\log^2 X}{Y}
       \ge L_{b,\tau}(v,u)C
 \quad\text{for every }0<\beta<a_0v,
\end{equation}
after summing over the branches, with the extra restrictions allowed.

\subsection{Checking the constants}\label{koblitz:sec:check}

Here are sufficient bounds, rounded outwards. In the table
$\tau=1$ and $J_*=J(v,u)+2(b-1)J(2/3,u)$.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
$b$ & $v$ & $u$ & $B(v)\ge$ & $J_*\le$ & $M(v,u)\le$ & $L_{b,1}(v,u)\ge$\\
\midrule
2 & $1/6$ & $23/25$ & 1.684067 & 1.748531 & 0.200729 & 3.2\\
1 & $1/6$ & $43/50$ & 1.684067 & 1.161475 & 0.182755 & 3\\
2 & $1/4$ & $43/50$ & 1.098612 & 1.022610 & 0 & 1.73\\
1 & $1/4$ & $3/4$ & $\log3$ & $(\log3)/2$ & 0 & $2\log3$\\
\bottomrule
\end{tabular}
\end{center}
For $v=1/4$ both integral corrections vanish. For $v=1/6$, take
$N=2000$, $h=2/N$ and $x_j=jh$. With $G_0^-=G_0^+=0$ use
\[
 G_{j+1}^-=G_j^-+h\frac{\log(1+x_j)}{2+x_{j+1}},\qquad
 G_{j+1}^+=G_j^++h\frac{\log(1+x_{j+1})}{2+x_j}.
\]
These bracket $G(x_{j+1})$ by monotonicity of numerator and denominator.
The following sums suffice, where $t_j=v(1+x_j)$.
\[
 B(v)\ge\log 5+h\sum_{j=0}^{N-1}\frac{G_j^-}{3+x_{j+1}},
 \qquad M(v,u)\le vh\sum_{j=0}^{N-1}\frac{u-t_j}{t_j(1-t_j)}G_{N-j}^+.
\]
For the latter bound, $(u-t)/(t(1-t))=u/t-(1-u)/(1-t)$ decreases,
as does the argument of $G$. For each positive rational $x$ put
$q=(x-1)/(x+1)$ and use
\[
 \left|\log x-2\sum_{j=0}^{55}\frac{q^{2j+1}}{2j+1}\right|
 \le \frac{2|q|^{113}}{113(1-q^2)}.
\]
The accompanying sieve program checks these rational
inequalities, rounding individual terms outwards to multiples of
$10^{-12}$. The final CM row follows by substitution.

For $\tau=97/100$, use the first row with $a_0=47/200$ and
$h_0=100/141$. The same logarithm bound gives $R_\tau<0.112980$,
hence $L_{2,\tau}(1/6,23/25)>0.45$. For $\tau=22/25$ use the second
row with $a_0=19/50$ and $R_\tau=0$, giving
$L_{1,\tau}(1/6,43/50)>0.10$. In these two cases $3/80<47/1200$
and $1/16<19/300$, respectively. These bounds and \eqref{koblitz:end}
complete the proofs of Theorems~\ref{koblitz:main} and~\ref{koblitz:short}.

\subsection{What remains}

In the unrestricted setting with $C^{\mathrm{Kob}}_{E,t}>0$, the predicted equivalent
for $Y=X$ is $C^{\mathrm{Kob}}_{E,t}X/\log^2 X$ \cite{Koblitz,Zywina}. Theorem~\ref{koblitz:short}
identifies this constant in the asymptotic for removing small factors.
The linear sieve lower bound vanishes at $s\le2$. To force primality
by sifting alone one would have to remove factors up to the square-root
scale of $n_p$, far beyond the range of the positive lower sieve here.
The multiplicity argument controls the number of factors while leaving
their parity undetermined.

\appendix

\unitsection{base}{Sato--Tate laws over arithmetic bases}{Arithmetic bases}

\begingroup
\providecommand{\kb}{\overline K}
\providecommand{\qb}{\overline{\Q}}
\providecommand{\bS}{\mathcal S}
\providecommand{\bX}{\mathcal X}
\providecommand{\bV}{\mathcal V}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\Fr}{\operatorname{Fr}}
\providecommand{\Ind}{\operatorname{Ind}}
\providecommand{\Ug}{U_{\rm g}}

\noindent
Proposition~\ref{stdegree} averages over the closed points of a smooth family with the coefficient prime and complex embedding fixed. Can we choose them separately at each point? We use Hilbert irreducibility to obtain a spanning set on which to compare the finite-field companions. For fixed relative degree, \eqref{base:power} averages a power distribution on the arithmetic quotient over the geometric monodromy group. The comparison at the residue characteristic is treated in \S\ref{base:crystalline}. For the number-field case see Corollary~\ref{stcrystalline}.

\paragraph{Hypotheses and scope.}
The conclusions are conditional on the number-field inputs in \S\ref{base:inputs}, with the separate abelian hypotheses in Theorem~\ref{base:abelian} and the additional crystalline inputs in \S\ref{base:crystalline}. The step from a spanning set to all points of the fibre uses the geometric arguments of \S\S\ref{base:spans}--\ref{base:compat}. Theorem~\ref{base:main}(i) gives a density-one assertion for base places. The uniform comparison hypothesis used in Theorem~\ref{strelative} requires a stronger, power-saving bound on the exceptional set. For the character products in Theorem~\ref{base:product} the choice must be common to all points of a given degree in a given fibre, except in the abelian case.

\subsection{Closed points and the limiting law}\label{base:statement}

Let $K$ be a number field and let $S/K$ be a smooth geometrically integral quasi-projective variety of dimension $b\ge1$. Spread $S$ to a smooth scheme $\bS$ with geometrically integral fibres over a localization of $\mathcal O_K$ away from finitely many primes. Consider finitely many smooth projective morphisms $f_a:\bX_a\to\bS$. At a coefficient prime $\ell$ use, on $\bS[1/\ell]$, the lisse sheaf
\[
  \bV_\ell=\Q_\ell(-1)\ \oplus\
  \bigoplus_a (R^{i_a}f_{a*}\Q_\ell)(j_a),
  \qquad w_a=i_a-2j_a.
\]
We allow degree zero and finite \'{e}tale families. Fix rational Betti coordinates at one complex point of $S$. Use comparison for the fibres of all the $\bV_\ell$.

A closed point $x$ of $\bS$ lies over a finite place $v$ of $K$. Write $q_v=\#\kappa(v)$, $m(x)=[\kappa(x):\kappa(v)]$ and $q_x=q_v^{m(x)}$. We always use geometric Frobenius. The choice at $x$ consists of $\ell\ne\operatorname{char}\kappa(x)$ and a field embedding $\Q_\ell\hookrightarrow\C$. The question is whether the entire normalized conjugacy class has a canonical distribution when these choices vary.

Let $G$ and $N$ denote the rational algebraic monodromy groups of $S$ and $S_{\kb}$ in these coordinates. Their construction under the comparison hypotheses is given in Proposition~\ref{base:common}. Let $\nu:G\to\mathbb G_m$ act on the Tate line, and let $w(z)$ act by $z^2$ there and by $z^{w_a}$ on the other summands. Put
\[
  G^1=\ker\nu,\qquad P=G/N,\qquad
  U\subset G^1(\C)\ \text{maximal compact},\qquad \Ug=U\cap N(\C).
\]
There is no connectedness assumption on the monodromy groups. The normalized class $[s_x]$ in $U$ is the class represented in $G^1(\C)$ by
\begin{equation}\label{base:normal}
              w(q_x^{-1/2})\,\Fr_x^{\sspart}.
\end{equation}
The square root is positive. We take semisimple parts after applying the representation. All Haar measures on compact groups have mass one.

Allow either of the ranges
\begin{equation}\label{base:windows}
  I_X=(0,X]\quad\text{or}\quad I_X=[X,X+Y(X)],\qquad
  0<Y(X)\le X,\quad \frac{\log Y(X)}{\log X}\longrightarrow1
\end{equation}
with the conditions on $Y$ applying to the second range. Density one for places means that the proportion with $q_v\in I_X$ tends to one for each such choice.

\begin{thm}[Closed points and fixed relative degree]\label{base:main}
Assume the number-field results in \S\ref{base:inputs}. The groups above are reductive, $N$ is normal in $G$ and lies in $G^1$, and \eqref{base:normal} defines a unique $U$-class for each choice at $x$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt]
\item There is one set of places $v$ of density one such that, for every closed point of $\bS_v$ of \emph{any} degree, the semisimple $G(\C)$-class before normalization and the $U$-class after normalization are independent of all the choices at $x$.
\item With choices made arbitrarily at each closed point, every continuous class function $F:U\to\C$ satisfies
\[
 \lim_{X\to\infty}
 \frac{\displaystyle\sum_{x:\,q_x\in I_X}F(s_x)}
      {\#\{x:q_x\in I_X\}}
   =\int_U F(u)\,du .
\]
\item For each fixed $m\ge1$ the following more precise law holds.
\begin{equation}\label{base:power}
 \lim_{X\to\infty}
 \frac{\displaystyle\sum_{v:\,q_v\in I_X}
       \sum_{x\in|\bS_v|:\,m(x)=m} F(s_x)}
      {\displaystyle\sum_{v:\,q_v\in I_X}
       \#\{x\in|\bS_v|:m(x)=m\}}
   =\int_U\int_{\Ug} F(nu^m)\,dn\,du .
\end{equation}
\end{enumerate}
\end{thm}

For $m=1$ the right side is Haar integration. For a constant quadratic cover, the sign character has mean zero at relative degree one and mean one at relative degree two. In particular one cannot in general replace the right side of \eqref{base:power} by Haar integration. Corollary~\ref{base:uniform} below also controls all degrees on one fibre simultaneously.

\begin{thm}[Abelian schemes]\label{base:abelian}
For the first cohomology of abelian schemes, with the Tate line, all three assertions hold using the abelian number-field theorem \cite[Theorem~9.8]{OpenAIBSD} alone among the number-field inputs of \S\ref{base:inputs}. In Theorem~\ref{base:main}\textup{(i)}, every closed point of the smooth model where the abelian schemes are defined is allowed. In particular this gives the full class law for abelian varieties over finitely generated fields of characteristic zero, counted on a smooth arithmetic model.
\end{thm}

Over a number field, the prime-to-residue-characteristic class law for abelian varieties is already \cite[Theorem~9.8]{OpenAIBSD}. Theorem~\ref{base:cr} returns to this case with the crystalline option. The new issue over a base of positive relative dimension is that the number of points in one fibre grows with its norm. A comparison theorem with a finite exceptional set for \emph{each} fixed number-field specialization gives no immediate bound for the union of those sets. Subsections~\ref{base:spans}--\ref{base:compat} treat this problem.

\subsection{Number-field inputs and a specialization lemma}\label{base:inputs}

Write $\Gamma_L=\Gal(\overline L/L)$. We specify the inputs over each number field $L$. For a finite sum of twisted smooth projective cohomologies with the Tate line, we use the following assertions in Betti coordinates.
\begin{enumerate}[label=\textup{(NF\arabic*)},leftmargin=3.2em,itemsep=2pt]
\item All algebraic monodromy groups are the scalar extensions of one rational reductive group. The weight action gives a central cocharacter in that group.
\item Off a finite set of places, the semisimple geometric Frobenius elements lie in one geometric conjugacy class over $\Q$, simultaneously at every allowed coefficient prime. This means rationality of the orbit.
\item The normalized classes are Haar distributed on a maximal compact of the Tate kernel in both ranges \eqref{base:windows}.
\end{enumerate}

We use the comparison and orbit assertions of \cite{OpenAIArchive} for (NF1)--(NF2), and the joint spectral law of \cite[Theorem~9.7]{OpenAIBSD} for (NF3), as in Theorem~\ref{main:main}. Here is the reduction, to make the dependencies explicit. Polarizability and the connected comparison give reductivity and the weight cocharacter. Take a faithful sum as above. Finitely many homogeneous algebraic representations over a number field separate semisimple classes by their characters. Indeed, the conjugation-invariant coordinate ring is finitely generated, separates closed orbits, and is spanned by characters. The last statement follows by writing regular functions as matrix coefficients of tensor words in the faithful representation and its dual, then averaging conjugation on each simple summand. All these assertions use the full reductive group in characteristic zero.

Include the original summands among those representations. By (NF2), the coefficients of their Frobenius polynomials lie in the field of definition of the representations. A fixed positive Tate power, meaning a power of $\Q(-1)$, clears denominators in each word. For an untwisted cohomology eigenvalue $\alpha$ in degree $i$, both $\alpha$ and $q^i/\alpha$ are algebraic integers by purity and integrality. All conjugates of the roots after twisting therefore have the prescribed weight. Enlarge the common number field $E$ so the chosen representations are defined over it. At a fixed prime $\ell$ and a place $\lambda$ of $E$ over it they give continuous $E_\lambda$-representations by evaluation on $G(\Q_\ell)$. Apply the spectral law to their duals, using arithmetic Frobenius, and retain the cyclotomic character. This keeps the joint group faithful and gives exactly the normalized geometric spectra on the prime side. On the compact side, inversion preserves Haar probability. The spectral map on the compact class space is a continuous injection into a Hausdorff space and hence a homeomorphism onto its image. This proves (NF3).

For the normalization we use standard structure facts for complex reductive groups, also with finitely many components. A semisimple element with unit-modulus eigenvalues in a faithful representation generates a relatively compact group. It is conjugate into a maximal compact, where its class is unique by polar decomposition. Since $\nu(w(z))=z^2$, centrality gives $G(\C)=w(\C^\times)G^1(\C)$, so conjugacy in $G$ of normalized elements suffices. Under a surjective homomorphism of complex reductive groups the image of a maximal compact is maximal compact, and its intersection with the kernel is maximal compact there. Indeed write the Cartan decomposition as $u\exp(iZ)$ with $Z$ in the compact Lie algebra. For a quotient map $\pi$, choose a faithful matrix representation of the target unitary on the compact image. The image decomposition $\pi(u)\exp(i\,d\pi(Z))$ is the polar decomposition. Every compact subgroup containing the image is unitary for some such choice of Hermitian form, so the positive factor of each of its elements vanishes in logarithmic coordinates. This proves maximality. For an element in the kernel both factors belong to the kernel, giving the same argument there. The compact parts are Zariski dense by analytic continuation in the exponential parameter.

We use the prime ideal asymptotic
\begin{equation}\label{base:pnt}
   \#\{v:q_v\in I_X\}\sim\int_{I_X\cap[2,\infty)}\frac{dt}{\log t}.
\end{equation}
Apply \cite[(9.2), Theorem~9.7]{OpenAIBSD} to the constant test, or \cite[Theorem~9.8]{OpenAIBSD} to the trivial character for any positive-dimensional abelian variety over $K$. Either gives $\sum_{q_v\le X}\log q_v=X+O(X^{1-c})$ for some $c>0$, sufficient by partial summation. Chebotarev for a \emph{fixed} finite quotient on the same ranges follows from \cite[Theorem~9.7]{OpenAIBSD} with a finite label. Theorem~\ref{base:abelian} does not need this last assertion. For initial segments alone the usual prime ideal theorem suffices in \eqref{base:pnt}.

\begin{lem}\label{base:hit}
Let $Y/K$ be a smooth geometrically integral variety of positive dimension and $\rho:\pi_1(Y)\to\Gamma$ a continuous surjection onto a compact subgroup of a general linear group over a finite extension of $\Q_\ell$. There is a closed point $y$ for which $\Gamma_{K(y)}$ maps onto $\Gamma$. One can require $y$ to lie in any prescribed dense open.
\end{lem}

\begin{proof}
A compact linear $\ell$-adic group contains an open normal finitely generated pro-$\ell$ subgroup $D$ \cite{DixonEtAl}. Its Frattini subgroup $\Phi(D)$ is open and normal in $\Gamma$. A closed subgroup mapping onto $\Gamma/\Phi(D)$ meets $D$ in a subgroup surjecting onto $D/\Phi(D)$, hence contains $D$ and equals $\Gamma$. Take the connected finite \'{e}tale cover realizing this finite quotient. Restrict to an affine open with a finite dominant map to affine space, \'{e}tale after shrinking the target. Hilbert irreducibility applied to the composite gives a rational point of the target over which the fibre of the cover is connected. The intermediate fibre is one closed point, and the specialized quotient has full image. Shrinking does not change the generic image since the base is normal.
\end{proof}

\begin{prop}\label{base:common}
The algebraic monodromy groups at all coefficient primes are obtained from the same rational $G$ and $N$. The assertions about $w,\nu$, the groups and the well-defined class for each choice in Theorem~\ref{base:main} hold.
\end{prop}

\begin{proof}
Choose one auxiliary prime $\ell_0$ and apply Lemma~\ref{base:hit} to the image of $\pi_1(S)$ on $\bV_{\ell_0}$. Transport Betti coordinates to the resulting point $y$ along a complex path, after choosing an embedding $K(y)\hookrightarrow\C$ above the fixed one. Betti--\'{e}tale comparison identifies its action with a specialization in the ambient representation. By (NF1) the rational group $G_y$ of this fibre gives the full group at $\ell_0$. Put $G=G_y$. For any other closed point $z$ of $S$ in transported coordinates we have $G_z\subseteq G$ since the inclusion holds after extension to $\Q_{\ell_0}$. This is an inclusion over $\Q$. At any other prime repeat Lemma~\ref{base:hit}. The selected group there is contained in $G$ by what we just proved, and contains $G$ by specialization at $y$. This proves equality at every prime.

Take $N$ to be the rational Zariski closure of the topological monodromy on the Betti fibre. The comparison of fundamental groups gives its scalar extensions at all primes. In particular $N$ is normal in $G$ and fixes the Tate line. Its unipotent radical is normal in the reductive group $G$, so it is trivial. The same reductivity follows for the quotient $P$. The weight and centrality assertions follow from the fibre at $y$. Purity at $x$ gives unit-modulus eigenvalues in \eqref{base:normal}. The class assertion now follows by the compact group facts above.
\end{proof}

\subsection{The arithmetic quotient and the average on a fibre}\label{base:average}

Fix $\ell_0$ and an embedding into $\C$ throughout this subsection. The image of $\pi_1(S)$ in $P$ factors through $\Gamma_K$. Write $a_v$ for the semisimple part of geometric Frobenius in this quotient after normalizing by the image of $w(q_v^{-1/2})$. The action is unramified outside finitely many places. Indeed its restriction to $L=K(y)$ for a closed $y$ comes from the specialization there, and outside the ramification of $L/K$ the inertia groups agree locally. Write $U_P=U/\Ug$, identified with a maximal compact of the Tate kernel in $P$. The class of $a_v$ has a representative in $U_P$ by the following construction. For this subsection, a quotient Frobenius or its normalization can always be read up to conjugacy.

\begin{lem}\label{base:quotient}
Off a fixed finite set of places the action on $P$ is unramified at $v$ for every $\ell\ne\operatorname{char}\kappa(v)$ and the normalized semisimple class $a_v$ in $U_P$ is common to all these primes and embeddings. The classes have Haar distribution on $U_P$ for each range in \eqref{base:windows}.
\end{lem}

\begin{proof}
Use a faithful rational representation of $P$, including the Tate character, decomposed according to the central weight. Each weight-$k$ piece, pulled back to $G$, is a summand of a sum of tensor words of weight $k$ in the original representation and its dual. This follows from faithful tensor generation and complete reducibility.

Let $E$ be one such rational piece, and let $E_\ell$ be its representation of $\Gamma_K$. It is a subspace of the geometric invariants of the words, so its vectors are sections over $S_{\kb}$. Evaluate them at the geometric points over $y$. This is an injection into the sum over the embeddings of $L$, equivariant for $\Gamma_K$ since evaluation commutes with the Galois action. Equivalently, compose
\[
 E_\ell\longrightarrow\Ind_{\Gamma_L}^{\Gamma_K}
                 \operatorname{Res}_{\Gamma_L}E_\ell
\]
with the induction of the inclusion at $y$. Crucially the injection in Betti coordinates is one rational map for all $\ell$. Its components are given by transport along complex paths to the conjugate points, independent of the paths on this subspace because $N$ acts trivially. Poincar\'e duality and K\"unneth realize the words in twisted projective cohomology. Induction is realized by viewing an $L$-scheme as a $K$-scheme via the finite \'{e}tale map of fields. Over $\kb$ it is a disjoint union of the conjugate schemes. Separate components of different dimensions when dualizing. All ambient summands can be taken in weight $k$ for this piece.

Apply the number-field inputs to the resulting finite family over $K$, adjoining the Tate line. Its rational joint algebraic monodromy maps onto $P$ by the action on these subspaces. Indeed stability and the equations of $P$ can be checked at $\ell_0$ on a dense Galois image. The resulting algebraic image is closed and dense in $P$. By the common evaluation maps this realizes the required quotient at every prime. It respects the Tate character and the weight cocharacter by construction. Hence (NF2) gives the common class, with unramifiedness outside the bad places of a fixed family and the residue characteristic of the coefficient. The map on compact groups is surjective up to conjugacy. Apply (NF3) and push forward Haar probability.
\end{proof}

\begin{prop}\label{base:mean}
For the fixed choice of coefficient prime and embedding, the limits in Theorem~\ref{base:main}\textup{(ii)--(iii)} hold.
\end{prop}

\begin{proof}
It suffices to test traces of homogeneous algebraic representations $R$ of $G$ over $\qb$. Their complex span is uniformly dense in the continuous class functions on $U$. In fact regular matrix coefficients of the faithful representation and its dual separate points, are closed under complex conjugation on the unitary form, and are dense by Stone--Weierstrass. Averaging over conjugation by $U$ is the same projection on each coefficient space as taking $G$-invariants under conjugation. Here $U$ is Zariski dense in $G^1$ and the remaining weight torus is central. This gives the asserted character span, including on all components.

Work with a representation $R$ of weight $k$. Use $\overline{\Q}_{\ell_0}$-coefficients with a fixed comparison to $\C$. We may take the sheaf for $R$ as a direct summand of a finite sum of words in the given sheaves and duals. Indeed the action on the generic fibre has image in $G$, and the normal model has surjective map on fundamental groups from its generic point. Thus the representation and its projector are defined on $\bS[1/\ell_0]$. The sheaf is pure of weight $k$, also when $k$ is negative. Denote the representation on its $N$-invariants, as a representation of $P$, by $R^N$.

For $m\ge1$ put $Q=q_v^m$. Outside finitely many $v$, the compactly supported trace formula on $\bS_v$ and the weight theorem give
\begin{equation}\label{base:trace}
  Q^{-b-k/2}\!
  \sum_{z\in\bS_v(\F_{Q})}\Tr R(\Fr_{z,Q})
    = \Tr R^N(a_v^m) + O_R(Q^{-1/2}).
\end{equation}
Here $\Fr_{z,Q}$ uses the field $\F_Q$ even if the point descends. For detail, spread compactly supported cohomology on the base of primes. After excluding finitely many places, generic base change gives the same ranks and the Galois action on the generic cohomology specializes to Frobenius on the fibre. In degree $2b$ the generic geometric cohomology is the coinvariant space twisted by $(-b)$, by duality. Coinvariants identify with invariants by reductivity of $N$. After dividing by $Q^{b+k/2}$ this gives exactly the displayed main term. Every lower cohomology group contributes $O_R(Q^{-1/2})$ after normalization by \cite[Th\'eor\`eme 3.3.1]{DeligneWeilII}. The ranks are bounded independently of $v$ and $m$. This use of top cohomology is related to the pole computation in \cite[\S9.6]{OpenAIBSD}.

For fixed $m$ the points defined over a proper subfield above $\kappa(v)$ number $O_m(Q^{b/2})$, by the same estimate with the trivial sheaf, since a proper divisor of $m$ is at most $m/2$. Each normalized trace is bounded. An orbit of exact degree $m$ contributes $m$ equal values. Consequently
\begin{equation}\label{base:exact}
  \sum_{\substack{x\in|\bS_v|\\ m(x)=m}}\Tr R(s_x)
   =\frac{q_v^{bm}}m\left(\Tr R^N(a_v^m)+O_{R,m}(q_v^{-m/2})\right).
\end{equation}
The corresponding count is obtained from the trivial representation. Places excluded for a fixed choice, including the place characteristic $\ell_0$, may be assigned arbitrary admissible values. Their contribution is negligible.

The function $\Tr R^N(a^m)$ on $U_P$ at $a$ with lift $u\in U$ equals
\[
  \int_{\Ug}\Tr R(nu^m)\,dn
\]
because averaging over $\Ug$ projects onto $N$-invariants. It is continuous and invariant under conjugation. Lemma~\ref{base:quotient} also holds with the weight $q_v^{bm}$ in the averages. For initial segments this follows by partial summation using \eqref{base:pnt}. For an interval of length $o(X)$ the weight is uniformly $(1+o(1))X^{bm}$. On subsequences where the length is comparable with $X$ one subtracts two weighted initial segments. Taking subsequences according to the limit of $Y(X)/X$ gives the general assertion. Now \eqref{base:exact} proves \eqref{base:power}.

Finally, points of relative degree at least two with $q_x\le 2X$ contribute $O(X^{b+1/2}\log X)$ in number. Indeed their base norms are at most $\sqrt{2X}$, there are $O(\log X)$ possible degrees, and the number per place and degree is $O(X^b)$. This uses the uniform bound from \eqref{base:trace} for the constant sheaf, with the finitely many other fibres handled separately by the dimension bound. The degree-one count in either range is $X^{b+1-o(1)}$ by \eqref{base:pnt}. The result follows from $m=1$.
\end{proof}

\subsection{Comparing all coefficient primes on one fibre}\label{base:spans}

We now fix a finite number of algebraic representations $R$ over $\qb$ separating semisimple $G(\C)$-classes by their traces, as in \S\ref{base:inputs}. Fix a rational sum $W$ of tensor words in the faithful system and its dual, containing all these representations after scalar extension. Write $r=\dim W\ge1$, adding a trivial summand if necessary. Only $W$ must be rational. In the rest of the proof we keep the comparison prime $\ell_0$ fixed. Write
\[
 \Gamma=\rho_{\ell_0}(\pi_1(S)),\qquad
 \Delta=\rho_{\ell_0}(\pi_1(S_{\kb})),\qquad
 B=\Span_{\Q_{\ell_0}}\{W(n):n\in\Delta\}.
\]
Thus $\Delta$ is compact and normal in $\Gamma$, and $B$ is a unital algebra. Right multiplication by any $W(n)$ with $n\in\Delta$ preserves $B$ bijectively.

\begin{lem}\label{base:geom}
Outside finitely many $v$, the geometric fundamental group of $\bS_v$ has image $\Delta$ in the fixed representation, with compatible base paths. A lift of geometric Frobenius on the base gives $g\in\Gamma$, defined up to $\Delta$ and choice of a prime over $v$. The elements of relative degree $m$ then lie in $\Delta g^m$.
\end{lem}

\begin{proof}
The compact quotient $\Gamma/\Delta$ factors through $\Gamma_K$. As in \S\ref{base:average}, it is unramified away from finitely many primes, hence factors through the fundamental group of the localized ring of integers. This proves containment in $\Delta$ for the geometric special fibre. Choose an open normal subgroup of $\Gamma$ cutting out on $\Delta$ a quotient which detects equality of closed subgroups, as in Lemma~\ref{base:hit}. Such a choice is possible by the subspace topology. For the corresponding finite \'{e}tale cover of $S$, the generic geometric connected components stay geometrically connected and distinct after spreading out over a finite extension and deleting finitely many primes. Thus the geometric special image has the full size of the image of $\Delta$ in this finite quotient. The subgroup criterion proves equality. The coset assertion follows from the quotient.
\end{proof}

Fix such a place $v$, of residue characteristic $p\ne\ell_0$. An embedding of a coefficient field into $\C$ is extended to its algebraic closure. Use the resulting identification of algebraic numbers with $\qb\subset\C$ to interpret all the representations $R$ and all algebraic trace values. We compare these values in $\overline{\Q}_{\ell_0}$ using the fixed embedding at $\ell_0$.

\begin{lem}\label{base:functional}
For every $R$ in the list and every choice at the prime $v$, there is a linear functional $D$ on $\End(W)\otimes\overline{\Q}_{\ell_0}$ such that, for every closed point $x$ of $\bS_v$ and every lift $h_x$ of its Frobenius in the fixed image of $\pi_1(\bS_v)$, the value
\[
                   D\big(W(h_x)\big)
\]
is the difference between the two \emph{unnormalized} traces in $R$ for the given choice and the fixed choice. It is unchanged by conjugating $h_x$ by $\Delta$.
\end{lem}

\begin{proof}
The characteristic polynomials in $W$ at all $x$ are rational and independent of the choices, by the Weil conjectures on the generators, followed by tensor operations. All eigenvalues are algebraic units away from $p$. At the given choice, split $W$ into $R$ and a complementary representation over the algebraic closure, and restrict to the smooth finite-field scheme $\bS_v$. Both parts are lisse and all eigenvalues on their simple constituents are drawn from $W$.

Each of these parts has Frobenius polynomials with coefficients in a number field, which may depend on the fibre and the choice. To see this, twist each simple constituent by a character of the constant field to make its determinant finite \cite[\S1.3.6]{DeligneWeilII}. The twisting scalar is algebraic, since a positive power of it is a root of unity times a power of a determinant value at a single closed point. Use Deligne's coefficient field theorem \cite{base:DelFin} for the twist and then untwist. See also \cite[\S1.2 and Appendix B]{base:Dr}. The roots of the polynomials of the original parts are units at the comparison prime. Thus \cite[Theorem~1.1]{base:Dr} supplies lisse companions at $\ell_0$ with the prescribed identification of algebraic numbers. One can pass through a third prime distinct from $p$ if only the embedding changes.

The sum of the two companions has the same semisimplification as the fixed sheaf for $W$ on $\bS_v$, by Chebotarev and Brauer--Nesbitt. In a basis adapted to a composition series of this last sheaf, select the diagonal blocks accounting, with multiplicities, for the companion of $R$. Their total trace is a linear functional on the whole matrix space, and on the image equals the trace of the companion. Subtract the analogous functional for the original fixed $R$. Both give class functions on the image, so Lemma~\ref{base:geom} gives the last assertion. This argument requires no semisimplicity of the sheaf on the special fibre.
\end{proof}

Call $x$ a comparison point if its semisimple $G(\C)$-class agrees for every choice. For example, suppose a closed point $y$ of $S$ specializes to $x$ at a place of $K(y)$ with exactly the residue field of $x$, and (NF2) holds at that place for the family at $y$. Then $x$ is a comparison point by smooth proper base change and the inclusion $G_y\subseteq G$ from Proposition~\ref{base:common}. For this argument we may take paths in the geometric generic fibre to transport the Betti coordinates. Further changes of \'{e}tale path change the matrix by conjugacy in $G$.

\begin{prop}\label{base:criterion}
Suppose that, for each $1\le m\le r$, there are comparison points of degree $m$ with Frobenius representatives $h_1,\ldots,h_t\in\Delta g^m$ such that
\begin{equation}\label{base:ratios}
               \Span_{\Q_{\ell_0}}\{W(h_i h_1^{-1}):1\le i\le t\}=B .
\end{equation}
The representatives and points may depend on $m$. Then every closed point of $\bS_v$ is a comparison point.
\end{prop}

\begin{proof}
Fix $R$ and a choice and use the functional of Lemma~\ref{base:functional}. By \eqref{base:ratios} the sample matrices span
\[
           B W(h_1)=B W(g)^m .
\]
Thus $D$ vanishes there for $1\le m\le r$. For each $b_0\in B$, the sequence $D(b_0 W(g)^j)$ satisfies the recurrence given by the characteristic polynomial of $W(g)$, of degree $r$. Its first $r$ positive terms vanish, so all positive terms vanish. This proves equality at every closed point by Lemma~\ref{base:geom}. The chosen traces separate semisimple classes. The same samples work for all $R$ and all choices.
\end{proof}

\subsection{Spanning samples by specialization}\label{base:compat}

We prove the hypothesis of Proposition~\ref{base:criterion} for a density-one set of places. Fix one of the required degrees $m$. Put
\[
  t=\dim_{\Q_{\ell_0}} B,\qquad A=\Gamma/\Delta .
\]
Choose a nonempty clopen subset $\mathcal O\subseteq\Delta^{t-1}$ such that
\[
      1,\ W(n_2),\ldots,W(n_t)\quad\text{span } B
      \qquad ((n_2,\ldots,n_t)\in\mathcal O).
\]
Indeed, $1$ can be completed to a basis using elements of $W(\Delta)$, and a nonzero minor remains nonzero on a clopen neighbourhood. For $t=1$ the empty tuple is allowed. Write $\lambda$ for the Haar probability of $\mathcal O$.

\subsubsection*{Configurations with a common arithmetic image}
Let $Y_m$ be the variety of unordered configurations of $m$ distinct geometric points of $S$. It is the quotient of the complement of the diagonals in $S^m$ by the free permutation action. It is smooth, geometrically integral and quasi-projective, of positive dimension. Let $Y=Y_m^t$. One point of $Y$ thus supplies $t$ configurations. A product $Y^M$ supplies $M$ blocks of this type.

Use the tautological cover of $Y_m$ of degree $m$ with its map to $S$. With an ordering of the base configuration and geometric paths from its entries to the reference point of $S$, the action on the labels and on the corresponding copies of the fixed local system defines a homomorphism to
\[
             \Gamma^m\rtimes\mathfrak S_m .
\]
A matrix on an arrow between two labels is obtained by transporting back to the reference fibre. Every arrow for a given group element has the same image in $A$, since the paths are geometric. Use all these actions together on $Y^M$.

\begin{lem}\label{base:wreath}
The image $H_M$ of $\pi_1(Y^M)$ is the subgroup of
$(\Gamma^m\rtimes\mathfrak S_m)^{tM}$ in which \emph{all} the matrix entries from $\Gamma$ have the same image in $A$. The geometric image is $(\Delta^m\rtimes\mathfrak S_m)^{tM}$.
\end{lem}

\begin{proof}
Over $\kb$ the ordered covering of $Y^M$ is a connected open in $S_{\kb}^{mtM}$ and its full deck group is $\mathfrak S_m^{tM}$. Its fundamental group surjects onto that of the product by normality. The latter is the product of the fundamental groups in characteristic zero, by complex comparison. This gives independent images $\Delta$ at every label with identity permutations. The projection to the permutation group is surjective, proving the geometric assertion. The arithmetic projection to $A$ is onto because $Y^M$ is geometrically integral. This proves the lemma.
\end{proof}

In one block require all $t$ permutations to be $m$-cycles. In each cycle start at label 1 and take the product of the arrow matrices in order of action, giving $h_i$ for the $i$th configuration. Require in addition
\begin{equation}\label{base:event}
              (h_2 h_1^{-1},\ldots,h_t h_1^{-1})\in\mathcal O .
\end{equation}
This is a clopen event in $H_1$. Its Haar probability in every coset above $a\in A$ is
\begin{equation}\label{base:prob}
                    \eta=m^{-t}\lambda>0.
\end{equation}
Indeed, by Lemma~\ref{base:wreath} the permutations are independent uniform, and the matrices on all the arrows are independent with Haar probability on the coset above $a$. The cycles have probability $m^{-t}$. Given the cycles, the products $h_i$ are independent uniform in the coset above $a^m$. Conditional on $h_1$, the ratios are independent uniform in $\Delta$. Different blocks in $H_M$ are independent given $a$. Since \eqref{base:prob} is constant in $a$, two distinct blocks succeed jointly with probability $\eta^2$.

\subsubsection*{Closed specializations of bounded degree}
Choose a dense affine open in $Y$ mapping by a finite \'{e}tale map of degree $d$ onto a nonempty open in affine space, by Noether normalization and shrinking. The integer $d$ is independent of $M$.

\begin{lem}\label{base:joint}
For each $M\ge1$ there are points of $Y$ defined over fields $L_1,\ldots,L_M$ of degree $d$ over $K$, with
\[
                  [L_1\cdots L_M:K]=d^M ,
\]
such that the simultaneous specialized image of $\Gamma_{L_1\cdots L_M}$ is $H_M$. This holds for every tuple of embeddings of the fields into $\kb$ over $K$, using geometric paths.
\end{lem}

\begin{proof}
Use the product of the chosen maps to affine space. The group $H_M$ is compact linear, using block permutation matrices. As in Lemma~\ref{base:hit}, take a connected finite \'{e}tale cover of the product open detecting surjectivity to $H_M$. Hilbert irreducibility for its composite map gives a rational tuple in the target with connected fibre at the top. The intermediate fibre is the product of the individual finite \'{e}tale fibres. It is connected, so they are spectra of fields and their tensor product is a field of degree $d^M$. The top fibre gives surjectivity. Any tuple of embeddings amounts to an embedding of that tensor product. The paths for individual factors can be prescribed simultaneously by the product description of the geometric fundamental group. Changing them conjugates by an element of the geometric image, preserving the full image.
\end{proof}

For every embedding $\iota:L_j\hookrightarrow\kb$ over $K$ fix paths for its block. For $\sigma\in\Gamma_K$ let $C_j(\sigma)$ count the embeddings of $L_j$ fixed by $\sigma$ at which the specialized action of $\sigma$ satisfies the cycle condition and \eqref{base:event}. The test at an embedding is used only on its stabilizer. All these counts factor through one finite quotient for fixed $M$, by compactness and openness.

For Haar random $\sigma$ a given embedding is fixed with probability $1/d$. Given this condition, the image has Haar probability on $H_1$, by Lemma~\ref{base:joint} and projection from the full compositum. For two distinct blocks any two given embeddings are jointly fixed with probability $1/d^2$. The same projection argument now gives Haar probability on $H_2$. Consequently
\begin{equation}\label{base:moments}
  0\le C_j\le d,\qquad
  \mathbb E C_j=\eta,\qquad
  \mathbb E(C_i C_j)=\eta^2\quad(i\ne j).
\end{equation}
In particular
\begin{equation}\label{base:miss}
   \Pr(C_1=\cdots=C_M=0)
   \ \le\ \frac{\operatorname{Var}(\sum_j C_j)}{M^2\eta^2}
   \ \le\ \frac{d^2}{M\eta^2}.
\end{equation}
We have not used independence of the embeddings within a block.

\subsubsection*{From a successful embedding to Frobenius representatives}
Take the union of the conjugates of the success set $\{\sum C_j>0\}$ in the finite quotient. Its complement has probability at most \eqref{base:miss}. Apply Chebotarev to this fixed quotient. Apart from a set of places of upper density at most $d^2/(M\eta^2)$ in each range \eqref{base:windows}, a prolongation of $v$ and a lift $\sigma$ of geometric Frobenius can be chosen to give success. This formulation allows the test \eqref{base:event} to depend on paths.

We explain the specialization at these places. For fixed $M$ only finitely many configurations and finitely many algebraic points of $S$ occur. Discard finitely many primes to ensure unramifiedness in the fields of the configurations and their labels, extension to the model, distinct reductions within each configuration, and (NF2) for the corresponding points over their fields of definition. We also impose Lemma~\ref{base:geom}. An embedding fixed by $\sigma$ gives a degree-one place over $v$. Each of its $t$ configurations reduces to one orbit of length $m$, hence to a closed point $x_i$ of degree $m$. The initial label, over the degree-$m$ extension of the configuration field that it generates, has a place of residue degree exactly $m$ over $v$. Indeed, an $m$-cycle is transitive on the labels, and reduction is injective on the configuration. The corresponding number-field point therefore proves that $x_i$ is a comparison point.

It remains to relate the products $h_i$ to the matrices on the special fibre. They are the actions of $\sigma^m$ on the fibres at the initial labels, transported by the chosen paths. Fix the prolongation just used. Over the henselization at $v$ the labels extend to sections after unramified extension of degree $m$. Along a section, smooth proper base change identifies the action of $\sigma^m$ with that of geometric Frobenius at $x_i$. More explicitly, compare the paths from the reference fibre via the labels with paths via a common geometric base point of the special fibre. Choose the connecting path from the geometric generic fibre to that base point inside the base change to the strict henselization. This is possible since the latter model is connected. The generic geometric paths, specialization along the sections, and special geometric paths then differ by loops in this same strictly local base change. Their images lie in $\Delta$, because the quotient $A$ factors through the fundamental group of the base of primes. By Lemma~\ref{base:geom} every such change is realized by geometric special monodromy. Thus the $h_i$ themselves are allowed representatives for \eqref{base:ratios}, with a common arithmetic coset. Condition \eqref{base:event} gives precisely the required spanning property.

The existence of a sample at $v$ is intrinsic, regardless of which $M$ produced it. The upper density of failures for this $m$ is bounded by $d^2/(M\eta^2)$ for every $M$. It is zero. Intersect the resulting sets for $1\le m\le r$ and apply Proposition~\ref{base:criterion}. This proves Theorem~\ref{base:main}(i) with a single set of places valid for every range \eqref{base:windows}.

\begin{proof}[Completion of the proof of Theorem~\ref{base:main}]
For fixed $m$ the count in each fibre is $O_m(q_v^{bm})$. The exceptional places contribute negligibly to the sum weighted by $q_v^{bm}$, by \eqref{base:pnt} and partial summation for initial segments, and by comparability to $X^{bm}$ in the other ranges. Since $F$ is bounded, any choices on the exceptional fibres give the same limit in \eqref{base:power} as the fixed choice in Proposition~\ref{base:mean}. The conclusion for all closed points follows as there by discarding relative degrees at least two in the norm count.
\end{proof}

\subsection{Abelian schemes and stable summands}\label{base:end}

\begin{proof}[Proof of Theorem~\ref{base:abelian}]
Take the product of the abelian schemes. If its relative dimension is zero, the Tate line alone has trivial normalized group. Otherwise each number-field fibre has a polarization over its field of definition, for example from an ample line bundle. Theorem~9.8 of \cite{OpenAIBSD} uses $H_1$, arithmetic Frobenius and the multiplier character. Pass to the dual representation and geometric Frobenius on $H^1$. If $u$ represents the normalized homology class, the cohomology class is represented by the contragredient representation evaluated at $u^{-1}$. Inversion preserves Haar probability. The Tate character here is the inverse of the multiplier, and the Tate line occurs in a tensor power by the polarization. Scalar homotheties and the rational group of that theorem give exactly the weight and group input in Proposition~\ref{base:common}. Its assertion for isomorphisms $\overline{\Q}_\ell\simeq\C$ suffices for arbitrary embeddings $\Q_\ell\hookrightarrow\C$. On the finite set of entries in one Frobenius matrix, any embedding agrees with such an isomorphism. Indeed the restriction to the field generated by the entries extends by matching transcendence bases of the same infinite cardinality and then taking algebraic closures.

At an arbitrary closed $x$ choose an \'{e}tale chart for the smooth model around $x$. Over the unramified extension of the henselization of $\mathcal O_{K,v}$ with residue field $\kappa(x)$, lift the affine coordinates and then the point by the \'{e}tale lifting property. The fraction field is algebraic over $K$. Thus the section descends to a localization at a place of a number field, with residue field still $\kappa(x)$, by finite presentation. Indeed the residue field at the descended point both contains $\kappa(x)$ and embeds in it. The product abelian variety has good reduction there. The common class assertion of \cite[Theorem~9.8]{OpenAIBSD} holds at \emph{every} such place. The inclusion of the specialized monodromy group into $G$ therefore gives (i) at $x$.

It remains to justify Lemma~\ref{base:quotient} with just the abelian input. For the fibre $A_y/L$ used in that lemma take the Weil restriction $A'=\operatorname{Res}_{L/K} A_y$. Over $\kb$ its $H^1$ is the sum of the copies of $H^1$ indexed by the embeddings of $L$. In a tensor word on $H^1(A')$ and its dual, the direct sum of terms with all indices equal realizes the induction of the corresponding word on $H^1(A_y)$. This subspace is Galois stable. Use the polarization for the Tate line and the identity in $H^1\otimes (H^1)^\vee$ for the empty word. Hence all the representations needed there embed, weight by weight, into tensor constructions on $H^1(A')$. Apply \cite[Theorem~9.8]{OpenAIBSD} to $A'$ and push forward on compact groups as before. Proposition~\ref{base:mean} now proves (ii) and (iii) for a fixed choice, and the pointwise result removes the choice.
\end{proof}

\begin{cor}\label{base:stable}
Theorem~\ref{base:main} holds for any finite system obtained from its generators by sums, tensor operations, Tate twists and rational Betti projectors commuting with the full arithmetic monodromy, retaining the Tate line. One may simultaneously keep the original generators.
\end{cor}

\begin{proof}
All relevant projectors commute with $G$, so define lisse summands on each model with the coefficient prime inverted. The joint monodromy of the new system is the algebraic image of $G$, and the geometric group is the image of $N$. The map respects $w$ and $\nu$ and carries both compact groups onto maximal compact groups up to conjugacy. The same holds for the two Haar measures in \eqref{base:power}. Semisimple parts commute with the map. All the conclusions follow by pullback of test functions.
\end{proof}

In particular the statement applies to projectors defined by algebraic correspondences over the function field, after spreading out, and to absolute Hodge projectors with Galois-invariant realizations in these coordinates. For the latter one needs only the indicated invariance, since the Galois image of the function field is Zariski dense in $G$. No algebraicity assertion about Hodge classes is used.

Every field finitely generated over $\Q$ of positive transcendence degree is the function field of such an $S$ over its field of constants. The varieties, morphisms and correspondences in a finite presentation can be spread after choosing a sufficiently small smooth open. A change of model over the same field of constants admits a common dense open. For the norm count in Theorem~\ref{base:main}\textup{(ii)}, a proper closed subset of either model has dimension at most $b$ and contributes $O(X^b\log X)$ points of norm $\le2X$ by stratification and Noether normalization. In part \textup{(iii)} the discarded part, outside finitely many fibres, has dimension at most $b-1$ and contributes $O_m(q_v^{(b-1)m})$ points per fibre. Thus the stated limiting laws do not depend on these choices of open model.

\subsection{Individual fibres and finite covers}\label{base:individual}

For the fixed auxiliary choice in \S\ref{base:average}, take a representative of $a_v$ in $U_P$ at unramified places. Write $\pi:U\to U_P$ for the quotient map. For a continuous class function $F$ let
\[
  \overline F(a)=\int_{\Ug} F(nu)\,dn\quad\text{for }\pi(u)=a.
\]
This is a continuous class function on $U_P$. Let $B_{v,m}(F)$ denote the average over the closed points of exact relative degree $m$ in $\bS_v$ using the choices in Theorem~\ref{base:main}. Use zero if the set is empty.

\begin{cor}\label{base:uniform}
Under Theorem~\ref{base:main} there is one density-one set of places $V$ such that
\begin{equation}\label{base:unif}
 \lim_{\substack{q_v\to\infty\\ v\in V}}\ 
   \sup_{m\ge1}\left|B_{v,m}(F)-\overline F(a_v^m)\right|=0 .
\end{equation}
For $F$ the restriction of an algebraic character of $G$ defined over $\qb$, the error before the supremum is $O_F((1+m)q_v^{-m/2})$ for all sufficiently large $q_v$ in $V$. For each fixed $v\in V$ there is also a limit
\[
 \lim_{M\to\infty}\frac1M\sum_{m=1}^M B_{v,m}(F)
      =\int_{\pi^{-1}(T_v)}F(u)\,du,\qquad
           T_v=\overline{\langle a_v\rangle}\subseteq U_P .
\]
The right side uses Haar probability on the indicated subgroup. In the abelian case of Theorem~\ref{base:abelian} one can take $V$ cofinite.
\end{cor}

\begin{proof}
Use the set from Theorem~\ref{base:main}(i), imposing also the conclusion of Lemma~\ref{base:geom}, unramifiedness in $A=\Gamma/\Delta$, and $p\ne\ell_0$. Here and below $p$ denotes the residue characteristic. These restrictions cost finitely many places. For $R$ homogeneous, the constant in \eqref{base:trace} is independent of $m$. In passage to exact degree, the sum of the numbers of points over proper intermediate fields is at most $O(m q_v^{bm/2})$, using the dimension bound with a uniform constant for the trivial sheaf. Applying this also to the denominator gives relative error $O((1+m)q_v^{-m/2})$, tending to zero uniformly in $m$ as $q_v$ grows. Use the character decomposition and uniform approximation of class functions as in Proposition~\ref{base:mean} to obtain \eqref{base:unif}.

For each fixed $v\in V$, apply the trace formula directly over the finite field. Lemma~\ref{base:geom} identifies the top coinvariants with the $N$-invariants because the geometric image has Zariski closure $N$. The lower Betti numbers are finite for this $v$ and this character. The same proof gives error tending to zero as $m\to\infty$, first for characters and then for $F$. In particular the denominator is nonzero for all large $m$. The powers of $a_v$ are Ces\`aro equidistributed on $T_v$ since every weak limit is invariant under the generating element and hence the whole subgroup. Integrating $\overline F$ on $T_v$ gives the asserted Haar integral. The abelian case uses the pointwise comparison of Theorem~\ref{base:abelian}. The proof of Lemma~\ref{base:geom} uses only the single fixed monodromy representation.
\end{proof}

\begin{cor}\label{base:finite}
Let a finite \'{e}tale Galois cover of $\bS$ supply a surjective label in a finite group $D$, and let $D_{\rm g}$ be the geometric image. Put $D_0=D/D_{\rm g}$ and denote the quotient map by $\delta$. For a conjugation-stable subset $C\subseteq D$, the asymptotic proportion of degree-$m$ points with label in $C$ in \eqref{base:power} is
\[
               \frac{1}{|D|}\sum_{a\in D_0}
                    \#(C\cap\delta^{-1}(a^m)).
\]
When this is positive the conditional law is obtained by restricting the joint measure of \eqref{base:power} to labels in $C$, normalizing and projecting to the original compact group. For the norm count in Theorem~\ref{base:main}\textup{(ii)} the proportion is $|C|/|D|$ and the joint measure is Haar.
\end{cor}

\begin{proof}
Adjoin degree-zero cohomology of the cover. Its permutation representation realizes the finite label faithfully. The two compact groups of this joint system map onto $D$ and $D_{\rm g}$ respectively, since the weight action on the label is trivial. Hence in \eqref{base:power} the label has the law of $ed^m$ for independent uniform $e\in D_{\rm g}$ and $d\in D$. This gives the formula. Apply the class law to the product of the label indicator with the pulled-back test function and divide by the limiting proportion.

In the abelian case one can still use just Theorem~\ref{base:abelian}. Adjoin a constant elliptic curve and the Weil restriction of its pullback along the cover. If $V_0$ is its first cohomology, the latter first cohomology is $V_0\otimes\Q[D]$ in Betti coordinates. The permutation representation embeds by the identity tensor in $V_0^\vee\otimes V_0\otimes\Q[D]$. Thus the labelled system is an algebraic image of the enlarged abelian system, as in Corollary~\ref{base:stable}.
\end{proof}

\subsection{Simultaneous geometric monodromy and character products}\label{base:analytic}

We now allow an independent choice of coefficient prime and embedding for each pair $(v,m)$, shared by the points of degree $m$ in the fibre over $v$. The abelian case allows arbitrary pointwise choices throughout. We first prove a common geometric monodromy assertion.

\begin{prop}\label{base:allspecial}
Outside a single finite set of $v$, for every coefficient prime away from $v$ the Zariski closure of geometric special monodromy is $N$ after scalar extension. For every homogeneous representation $R$ of $G$ over $\qb$, equations \eqref{base:trace} and \eqref{base:exact} hold uniformly in the choice at $(v,m)$, using that choice on the entire left side of the equation. In \eqref{base:exact} the implied error inside parentheses is $O_R((1+m)q_v^{-m/2})$. In particular \eqref{base:unif} holds on this cofinite set for these choices.
\end{prop}

\begin{proof}
Impose Lemmas~\ref{base:quotient} and \ref{base:geom} and omit residue characteristic $\ell_0$. By Lemma~\ref{base:quotient}, at each allowed $\ell$ the map to $P$ factors through the arithmetic base near $v$. Indeed this holds on the generic fibre and hence on the model by density. Geometric special monodromy therefore lies in $N$.

Take any single rational tensor word $W_0$ in the individual generators and their duals, of weight $k$. On the finite-field fibre its Euler product in the variable $T$ is independent of $\ell$ and rational. By the trace formula it is
\[
  \prod_{j=0}^{2b}\det(1-T\Fr_v\mid
        H^j_c(\bS_{\bar v},W_{0,\ell}))^{(-1)^{j+1}} .
\]
The top compactly supported cohomology is the geometric coinvariant space twisted by $(-b)$. It is pure of weight $2b+k$, since it comes from a geometrically constant quotient of a pure sheaf. All lower weights are at most $2b+k-1$. Thus the top polynomial is determined by the Euler product, by taking the poles of precisely that weight with multiplicities. This separation is also used in \cite[proof of Theorem~9.18]{OpenAIBSD}.

It follows that the dimension of geometric coinvariants in every word is the same as for $\ell_0$, hence the same as for $N$. Applying this to duals gives equality of the dimensions of invariants. Since the special group is a subgroup of $N$, the invariant spaces themselves coincide. The special group is reductive by geometric semisimplicity of pure sheaves \cite[Corollaire~3.4.3]{DeligneWeilII}, applied to each generator. Equality of the two groups now follows by tensor reconstruction. Explicitly, a proper reductive subgroup would have a nonconstant invariant regular function on $N$ for right translation by that subgroup, by separation of closed cosets. Such a function is a matrix coefficient sum in tensor words, and projecting its vector arguments onto the smaller group's invariants would make it constant. This works over an algebraic closure, and the argument for the words has required no omissions depending on the word.

For the uniform error, embed $R$ into a rational sum of words of the same weight. As in Lemma~\ref{base:functional}, its companion on this fibre at $\ell_0$ may be taken to be a summand of the semisimplification of that sum. Geometrically the sum is already semisimple. Thus the compactly supported Betti numbers of the companion on the geometric fibre are at most the corresponding Betti numbers of the fixed sum at $\ell_0$, bounded independently of $v$ by constructibility. The top polynomial for the companion equals that for $R$ at the chosen prime by the same pole argument. By the group equality and Lemma~\ref{base:quotient} this is the polynomial on $R^N$ with the top twist, giving the normalized main term $\Tr R^N(a_v^m)$. Apply the weight theorem to the companion for the uniform error. To pass to exact degree, use the same choice at all the lower-degree points being subtracted in this computation. No compatibility with the actual choices in their own averages is required. The rest follows as in Corollary~\ref{base:uniform}.
\end{proof}

\begin{thm}[Character products]\label{base:product}
Put $D=b+1$. Let $\theta$ be a nontrivial continuous irreducible unitary representation of $U$, with character $\xi$. With the choices just specified, the Euler product
\[
             \prod_{x\in|\bS|} \det(1-q_x^{-s}\theta(s_x))^{-1}
                  \qquad(\Re s>D)
\]
has a holomorphic logarithm extending to $\Re s>D-\tfrac12$. For each smooth compactly supported $\psi:\R\to\C$ and every $\varepsilon>0$,
\begin{equation}\label{base:smooth}
 \sum_{x\in|\bS|} \frac{\log q_x}{q_x^D}\,
           \xi(s_x)\psi(\log(q_x/X))
          \ll_{\xi,\psi,\varepsilon} X^{-1/2+\varepsilon}.
\end{equation}
Here we use the character estimates and logarithm in Corollary~\ref{main:Euler}, derived from the fixed-test estimates of \cite[Theorem~9.7]{OpenAIBSD}. In the abelian case \cite[Theorem~9.8]{OpenAIBSD} suffices.
\end{thm}

\begin{proof}
The representation of $U$ is the restriction of a homogeneous algebraic representation of $G$ over $\qb$, up to isomorphism over $\C$. Indeed, it occurs in tensor words in a faithful representation and its dual, by density and orthogonality of matrix coefficients. Split the words over $\qb$. Each simple summand stays irreducible on $U$ because $U$ is Zariski dense in $G^1$ and the remaining torus is central. As $\Ug$ is normal, either the invariant space is zero or the whole representation descends to a nontrivial irreducible representation of $U_P$. In the latter case write $\zeta$ for its character. In the former set $\zeta=0$.

Use Proposition~\ref{base:allspecial} with $m=1$. Outside finitely many $v$ the linear term in the logarithm from degree one is
\[
        q_v^{b-s}\zeta(a_v) + O_\xi(q_v^{b-1/2-\Re s}).
\]
The errors are absolutely summable for $\Re s>b+1/2$. Linear terms from degrees at least two are bounded in absolute sum by a constant times $\sum_v\sum_{m\ge2}q_v^{m(b-\Re s)}$, convergent in the same half-plane. Higher logarithmic powers are absolutely summable there since $2\Re s>D$. Each omitted fibre contributes an absolutely convergent logarithm for $\Re s>b$. All these estimates give local uniform convergence.

For $\zeta\ne0$ the main series is the linear part of the corresponding number-field logarithm at $s-b$, up to finitely many places. Its higher powers converge absolutely for $\Re(s-b)>1/2$. Pull the character back along the compact surjection of Lemma~\ref{base:quotient} and use the cited number-field result. This proves the assertion about the logarithm. The same degree-one formula with the smooth weight gives \eqref{base:smooth} by the number-field character estimate. The remaining degrees contribute $O_{\xi,\psi}(X^{-1/2}\log^2 X)$ by the count in Proposition~\ref{base:mean}.
\end{proof}

\subsection{Including the residue characteristic}\label{base:crystalline}

At $x$ of characteristic $p$, crystalline cohomology with $p$ inverted gives another Frobenius operator. We use the linear $q_x$-power Frobenius, including the Tate twists, and an embedding of the coefficient field into $\C$. We describe the frames used to put its semisimple part in $G$. No choice of a matrix identification ignoring the monodromy tensors is intended.

\begin{thm}[Crystalline Frobenius]\label{base:cr}
With the additional comparison input specified below, crystalline Frobenius may be used alongside the prime-to-$p$ realizations in Theorem~\ref{base:main} and Theorem~\ref{base:product}, with the same rules on choices. For the crystalline option one discards finitely many base places. In particular at a density-one set of base places the common class covers the crystalline realization at every point of the fibre. For smooth projective cohomology over a number field the same addition to the class law holds away from finitely many places.

For abelian schemes and for abelian varieties over number fields the crystalline option is valid at \emph{every} good point, without this finite exclusion, using \cite[Theorem~1.1 and Lemma~2.1]{base:Mil} in addition to \cite[Theorem~9.8]{OpenAIBSD}.
\end{thm}

In particular let $A/K$ have dimension $g>0$ and let $\mathrm{ST}(A)\subset\mathrm{USp}(2g)$ be a compact form of the multiplier kernel of the full algebraic monodromy group on $H_1$. One obtains this realization using a polarization and an invariant positive Hermitian form in compatible symplectic coordinates. At each good $v$ take the class from arithmetic Frobenius on the Tate module or the corresponding class from linear crystalline Frobenius on $H^1$, with the duality convention in the proof of Theorem~\ref{base:abelian}. Normalize by $\sqrt{q_v}$. For every continuous class test $f$ one has
\[
  \lim_{X\to\infty}
     \frac{\sum_{v\ {\rm good},\ q_v\le X} f(s_v)}
          {\#\{v\ {\rm good}:q_v\le X\}}
         =\int_{\mathrm{ST}(A)} f(u)\,du .
\]
The case $g=0$ has trivial compact group.

\begin{proof}[Proof of Theorem~\ref{base:cr}]
\emph{The additional number-field input.} For the general assertion use the crystalline clause of \cite{OpenAIArchive}. For a fixed finite system $Z$ of the kind in \S\ref{base:inputs}, away from finitely many residue characteristics, take its $q_v$-power crystalline Frobenius in de Rham coordinates. Transport by a point of the comparison torsor puts the operator in the full group $G_Z$, with semisimple part in the common orbit of (NF2). We use also the descent of the de Rham coordinates of rational $G_Z$-invariant tensors to the number field. These are the transport and full-group assertions in \cite{OpenAIArchive}, with the usual geometric interpretation of the comparison. In particular a rational invariant tensor is preserved by the operator. This already proves the number-field assertion by (NF3). The orbit statement is for the semisimple part even when the operator itself is used on tensors.

\subsubsection*{Horizontal tensors}
Use the following argument for any \emph{fixed finite list} of rational tensor words or direct sums $W_0$. Write $\mathcal W_{\rm dR}$ for the corresponding de Rham bundle with connection over $S$ and put
\[
           C_B=W_0^N,\qquad
           C_{\rm dR}=H^0_{\rm dR}(S,\mathcal W_{\rm dR}).
\]
The two spaces agree after comparison over $\C$, by the regular singular comparison for the Gauss--Manin connection \cite{base:Reg}. Evaluate sections at the full finite scheme over $K$ corresponding to a single closed point $y$ of $S$. This gives an injection into the induced sum $Z$ of the words at $y$, as in Lemma~\ref{base:quotient}. The Betti image is rational, the de Rham map is over $K$, and the \'{e}tale maps are equivariant. We include the full ambient projective cohomologies used there when applying comparison.

The Betti image of $C_B$ in $Z$ is stable under $G_Z$ by Galois density. It is the image of a rational $G_Z$-equivariant projector by reductivity. The de Rham image is its corresponding subspace, as can be checked over $\C$. Similarly any rational $G$-invariant $t$ in $W_0$ maps to a $G_Z$-invariant vector. By the additional input, its de Rham evaluation is over $K$, so the horizontal section corresponding to $t$ belongs to $C_{\rm dR}$ over $K$, by injectivity. This argument also applies to the invariant tensors specifying projectors.

Delete the finitely many bad places for these comparisons, ramified primes of $K/\Q$, and places where the point $y$ fails to extend as a finite \'{e}tale multisection. The residue-field Frobenius on the crystalline cohomology of the multisection preserves the evaluated space $C_{\rm dR}\otimes_K K_v$. Denote its restriction by $\Phi$. It fixes the indicated invariant vectors. Indeed the projector and the vectors are invariant tensors of $Z$ and the comparison transports their realizations. Taking the entire multisection is essential here. Frobenius over a single extension of residue degree $f$ would only give information about the $f$th power.

Let $\mathcal W$ be the corresponding tensor construction in the relative crystalline cohomology on $\bS_v$ with $p$ inverted. It carries a $q_v$-Frobenius structure. Evaluation defines a morphism
\begin{equation}\label{base:crysmap}
         (C_{\rm dR}\otimes_K K_v,\Phi)_{\rm const}
                         \longrightarrow \mathcal W
\end{equation}
of overconvergent $F$-isocrystals. Here the subscript means pullback from the finite field. We give details of both the horizontality and the Frobenius condition. On the smooth formal lift given by the model, relative crystalline cohomology is evaluated by the de Rham bundle of the lift with its Gauss--Manin connection \cite{base:Og}. The algebraic horizontal sections restrict to horizontal sections on this lift. Thus evaluation gives a map of the underlying convergent isocrystals. Its Frobenius compatibility is equality of two horizontal maps. It holds on the multisection by construction of $\Phi$ and proper smooth base change. Equality at a geometric point suffices on the connected smooth fibre, by faithfulness of evaluation on isocrystals. Equivalently a horizontal map vanishing at a point has zero Taylor expansion there and vanishes on the connected lift. Both objects are overconvergent by \cite[Theorem~2.1.1.2]{base:Amb} and tensor operations. Full faithfulness \cite[Fact~2.1.1.1]{base:Amb} gives \eqref{base:crysmap}, using the same result for a power of Frobenius. The map is injective, as is seen on the multisection.

Choose finitely many rational invariant tensors cutting out $G$ as their pointwise stabilizer, including the projections to the original summands. Such a list exists by reductive tensor reconstruction and Noetherianity. Include their words in the preceding construction. Identify the crystalline fibre over an algebraic closure of its coefficient field with the reference space by a frame carrying these tensors to the sections just obtained. Such frames exist. Lift $x$ to an algebraic unramified local section as in the proof of Theorem~\ref{base:abelian}. In de Rham coordinates at that lift the frame equations are algebraic over a number field and have a complex solution by Betti comparison and transport. They therefore have a solution over its algebraic closure. Crystalline--de Rham comparison at the lift gives the required frame. Any two solutions differ by $G$. The $q_x$-power operator preserves the tensors by \eqref{base:crysmap}, hence gives a well-defined conjugacy class after taking its semisimple part. The eigenvalues on the generators are the usual ones by crystalline comparison of Frobenius polynomials \cite{KatzMessing}. This justifies normalization as in \eqref{base:normal}.

\subsubsection*{Comparison and estimates}
For each of the separators $R$ in \S\ref{base:spans}, include also a rational basis of the $G$-invariants needed for the projector onto $R$ in a sum $W_0$ of words. The projector is a linear combination of these tensors over $\qb$. Extend the coefficient field of the isocrystal accordingly, using the chosen embedding to read the coefficients. We obtain overconvergent $F$-isocrystals for $R$ and its complement with the required traces in the chosen frames. Indeed a frame preserving the enlarged list exists by the same lifting argument, and changing the frame by $G$ preserves every invariant tensor. The two objects have algebraic Frobenius roots, units away from $p$, since they are drawn from $W_0$.

By \cite[Theorem~4.28 and Lemma~4.27]{base:Ked} both parts admit lisse \'{e}tale companions at $\ell_0$. Their sum has the semisimplification of $W_{0,\ell_0}$, again by \cite{KatzMessing} and Chebotarev. This proves Lemma~\ref{base:functional} for the crystalline choice as well. In the proof of \S\ref{base:compat}, impose the additional number-field comparison on the finitely many label fields for each fixed $M$, including any tensors used for the frames. To see the compatibility of frames explicitly, the global horizontal tensors at a label are the evaluated de Rham tensors of its specialized system, by ordinary Betti--de Rham comparison and the chosen paths. They are invariant under the specialized group. Thus a comparison frame there is allowed for our global list and carries the local operator into the specialized group. The residue degree was chosen exactly, so the resulting comparison points work for the crystalline option. The proof of Theorem~\ref{base:main} is unchanged.

For Theorem~\ref{base:product}, fix one character and its $R$ and take $W_0$ homogeneous. We may enlarge the finite exceptional set for this estimate. In \eqref{base:crysmap} the constant part has dimension $\dim W_0^N$. Its Frobenius polynomial, and that of the part cut out by the projector onto $R$, agree with the corresponding number-field polynomials on $W_0^N$ and $R^N$. To check the second assertion, restrict the rational invariant endomorphisms giving the projector to $C_B$, transport to the evaluated subspace in $Z$, and extend by zero on the fixed rational equivariant complement. These are rational $G_Z$-endomorphisms by equivariance of evaluation. In the comparison for $Z$ they are transported to the corresponding de Rham maps, so taking the same linear combination gives the required polynomial on the image. This is precisely the quotient action in Lemma~\ref{base:quotient}.

Pass the constant subobjects and their quotients to \'{e}tale companions as above. Their semisimplified sum is still $W_{0,\ell_0}^{\sspart}$ as a sheaf on the fibre. Its geometric invariants have dimension exactly $\dim W_0^N$ by Lemma~\ref{base:geom} and geometric semisimplicity. The constant parts already account for this entire dimension, so the companion of the $R$-part has exactly the prescribed top term. Its lower Betti numbers have the same uniform bounds as in Proposition~\ref{base:allspecial}. This gives the estimate used in Theorem~\ref{base:product} including the crystalline choices. Finitely many extra fibres omitted for a particular character have absolutely convergent logarithms for $\Re s>b$ and contribute $O_{\xi,\psi}(X^{-1}\log^2 X)$ in \eqref{base:smooth}.

\subsubsection*{Abelian varieties at every good place}
For context, see Kisin--Zhou \cite[Theorem~1.2]{base:KZ} on compatibility after base extension and Milne \cite[\S1.13]{base:Survey} on the rationality of the classes. We give the argument in the full group over the original number field. Use cohomological coordinates $V=H^1(A)$ and take the crystalline fibre with the transports of the invariant tensors. The argument includes ramified places. A rational invariant tensor is a Hodge tensor by the connected group assertion used in \cite[proof of Theorem~9.8]{OpenAIBSD}. The compatibility of absolute Hodge classes in \cite[Lemma~2.1]{base:Mil} identifies its de Rham--crystalline realization with that of its $p$-adic \'{e}tale realization. The latter is Galois fixed. Applying the crystalline functor to the map from the trivial representation therefore makes the tensor Frobenius fixed. Tensor frames exist by comparison over a period field and algebraic closedness after scalar extension. Thus Frobenius belongs to the full group in these frames.

We spell out the trace argument from \cite[\S9.3]{OpenAIBSD} for the additional realization. For any rational $G$-endomorphism $t$ of $V^{\otimes n}$, extend it by zero to the other K\"unneth summands of $H^n(B)$ for $B=A^n$. By Poincar\'e duality it is represented by a rational Hodge class of codimension $\dim B$ on $B\times B$. Pair this class on the reduction with the graph of the $q_v$-power Frobenius endomorphism. The graph is the inverse image of the origin under $(x,y)\mapsto y-\Fr x$, and the point class equals the top power of an ample divisor divided by its degree. Thus the graph class is a rational combination of divisor products. By \cite[Theorem~1.1]{base:Mil} the pairing is a common rational number in crystalline and all prime-to-$p$ realizations. By the correspondence trace formula it is $(-1)^n$ times the trace of $t$ times Frobenius on the tensor power, using the graph for pullback and the correspondence for $t$ in the other direction.

The compact group acts self-dually on $V$ by the polarization. Every irreducible compact character occurs in a tensor power by faithfulness, and the commutant on a tensor power is the scalar extension of the rational $G$-commutant, by density and the scalar torus. Taking linear combinations of the traces just proved and dividing by $q_v^{n/2}$ gives equality of every irreducible character, hence of the full compact classes. This proves the assertion at any good number-field place. At an arbitrary point of an abelian scheme use any lift with unchanged residue field as in Theorem~\ref{base:abelian}, and a tensor frame of that lift. The resulting class in the ambient group is independent of the lift since it agrees with the prime-to-$p$ class on the fibre.
\end{proof}

\par\endgroup

\unitsection{quad}{Quadratic tests and uniform comparison in families}{Uniform comparison in families}

\begingroup
\providecommand{\kb}{\overline K}
\providecommand{\qb}{\overline{\Q}}
\providecommand{\bS}{\mathcal S}
\providecommand{\bV}{\mathcal V}
\providecommand{\Span}{\operatorname{span}}
\providecommand{\Fr}{\operatorname{Fr}}
\providecommand{\cW}{\mathcal W}
\providecommand{\cL}{\mathcal L}
\providecommand{\cE}{\mathcal E}
\providecommand{\cM}{\mathcal M}
\providecommand{\cD}{\mathcal D}
\providecommand{\cA}{\mathcal A}

\noindent
Theorem~\ref{base:main}(i) gives a set of base places of density one. To apply Theorem~\ref{strelative} we need a power saving for the exceptional places. We give a conditional argument using quadratic covers of a curve, unipotent local monodromy and a fourth moment. The essential geometric step is to pass from finitely many specializations to \emph{every} closed point of a retained fibre, in all residue degrees simultaneously. The conclusions depend on this step and on the number-field hypotheses of \S\ref{quad:inputs}.

The estimates concern each fixed character and allow the coefficient prime and embedding to vary with the point. The crystalline extension in \S\ref{quad:cr} also needs a separate comparison hypothesis.

\subsection{The comparison problem}\label{quad:problem}
Let $K$ be a number field in $\C$ and $S/K$ a smooth geometrically integral quasi-projective variety of dimension $b\ge 1$. Fix smooth projective morphisms $f_a:X_a\to S$ and take
\[
  \bV_\ell = \Q_\ell(-1)\ \oplus\ \bigoplus_a R^{i_a}f_{a*}\Q_\ell(j_a).
\]
Fix a geometric base point, write $V$ for the rational Betti fibre and denote the Tate line by $T$ in each realization. Choose smooth models $\bS$ and smooth projective families over it outside a fixed finite set of places, with geometrically integral base fibres. Write $q_v=\#\kappa(v)$ and $p_v=\operatorname{char}\kappa(v)$. A closed point $x$ on $\bS_v$ has relative degree $m(x)$ and norm $q_x=q_v^{m(x)}$.

At $x$ choose a prime $\ell\ne p_v$ and a field embedding $\Q_\ell\hookrightarrow\C$. Use geometric Frobenius and its semisimple part. We compare these operators in the common rational monodromy group $G$ on $V$ constructed in \S\ref{quad:inputs}. This is the full Zariski closure of arithmetic fundamental group monodromy. Write $N$ for the geometric closure. Neither group is required to be connected.

\begin{thm}[Conditional uniform comparison]\label{quad:compare}
Assume the number-field inputs \textup{(G)} and \textup{(Z)} of \S\ref{quad:inputs}. There are constants $\delta>0$ and $C>0$ and a set $\cA$ of finite places of $K$ with
\[
                 \#\{v\in\cA:q_v\le X\}\le C X^{1-\delta}\qquad(X\ge2)
\]
such that for $v\notin\cA$ and \emph{every} closed point $x$ of $\bS_v$, the semisimple Frobenius class in $G(\C)$ is independent of the prime, embedding and lift. The same set works for all relative degrees. Without \textup{(Z)} the argument gives a set of natural density zero.
\end{thm}

The point of the bound is the order of the quantifiers. A finite exceptional set for each number-field specialization gives no immediate estimate for the union over specializations. Another difficulty is that two different classes in a subgroup can be conjugate in the general linear group. For example $z$ and $z^{-1}$ in the torus acting by $\operatorname{diag}(z,z^{-1})$ have identical spectra even after taking every power.

Let $\nu:G\to\mathbb G_m$ act on $T$ and let $w(z)$ act by $z^2$ on $T$ and $z^{i_a-2j_a}$ on the other summands. Set
\[
  G^1=\ker\nu,\qquad U\subset G^1(\C)\ \text{maximal compact},\qquad U_{\rm g}=U\cap N(\C).
\]
Write $s_x$ for a representative in $U$ of the class of $w(q_x^{-1/2})\Fr_x^{\sspart}$, with positive square root. Haar measures have mass one. Call a test algebraic if it is a finite complex linear combination of continuous irreducible characters of $U$. For a class function $F$ set
\[
       M_m(F)=\int_U\int_{U_{\rm g}} F(nu^m)\,dn\,du .
\]

\begin{thm}[Conditional character estimates]\label{quad:st}
Assume \textup{(G)}, \textup{(Z)} and \textup{(S)} of \S\ref{quad:inputs}. For each algebraic test $F$ there is $c_F>0$ such that
\begin{equation}\label{quad:sumlaw}
 \sum_{q_x\le X}(\log q_x) F(s_x)
     =\frac{X^{b+1}}{b+1}\int_U F(u)\,du+O_F(X^{b+1-c_F}).
\end{equation}
For each fixed $m\ge1$ there is $c_{F,m}>0$ such that
\begin{equation}\label{quad:reldegr}
  \sum_{q_v\le X}(\log q_v)
       \sum_{\substack{x\in|\bS_v|\\m(x)=m}}F(s_x)=
       \frac{X^{bm+1}}{m(bm+1)}\,M_m(F)+ O_{F,m}(X^{bm+1-c_{F,m}}).
\end{equation}
Both estimates are uniform over arbitrary choices made separately at each point, including points over $\cA$. The unweighted averages converge to the indicated means for every continuous class function, both for initial segments and for intervals $[X,X+Y]$ with $0<Y\le X$ and $\log Y/\log X\to1$.
\end{thm}

The fixed-test estimates allow shorter intervals, with the exponent depending on the test. For a constant quadratic cover and the sign character the means in \eqref{quad:reldegr} for $m=1,2$ are respectively zero and one.

The number-field class law for abelian varieties is already \cite[Theorem~9.8]{OpenAIBSD}. Theorem~\ref{quad:compare} concerns families of arbitrary smooth projective cohomologies. It would strengthen the density-one comparison of Theorem~\ref{base:main}\textup{(i)}. The method below confines the use of the number-field orbit assertion to a \emph{finite} list of fixed auxiliary varieties. This finiteness is what permits an estimate for the exceptional places. We give the argument independently of the density-one proof.

\subsection{Inputs and monodromy}\label{quad:inputs}

\paragraph{Number-field hypotheses.}
The following are used as assumptions.
\begin{enumerate}[label=\textup{(\textbf{\Alph*})},leftmargin=2em]
\item[\textup{(G)}] For a finite sum of twisted smooth projective cohomologies over a number field, with the Tate line, use the common rational reductive group, the central weight cocharacter and the rational semisimple Frobenius orbit outside finitely many places of \cite{OpenAIArchive}. In Betti coordinates the group gives all the $\ell$-adic Zariski closures. At the retained places the orbit is common to all primes away from the residue characteristic and all embeddings.
\item[\textup{(Z)}] Use the extended Riemann hypothesis for Dedekind zeta functions of number fields, as in \cite{quad:Zeta}. 
\item[\textup{(S)}] For the distribution estimates use the joint spectral theorem of \cite[Theorem~9.7, (9.2)]{OpenAIBSD}, including the estimate for each fixed polynomial. Corollary~\ref{quad:error} uses its smooth estimate (9.3) as well.
\end{enumerate}
Here \textup{(G)} is used with the geometric interpretation and comparisons of \cite{OpenAIArchive}. In particular the exceptional set in the orbit assertion may depend on the input over the number field. Only the prime-to-$p_v$ part of \textup{(G)} is needed for Theorems~\ref{quad:compare} and~\ref{quad:st}.

\paragraph{The group of the family.}
Fix a coefficient prime $\ell_0$. An image of an arithmetic fundamental group in $\GL_n(\Q_{\ell_0})$ is compact. It has a finite quotient detecting surjectivity of closed subgroups. Indeed take an open normal finitely generated pro-$\ell_0$ subgroup $D$ and quotient by its Frattini subgroup \cite{DixonEtAl}. A subgroup mapping onto this quotient of the original group meets $D$ in a subgroup surjecting modulo the Frattini subgroup, hence contains $D$.

By Hilbert irreducibility there is a closed point $y$ of $S$ with full compact image at $\ell_0$. To see this, take the connected cover for the detecting quotient, restrict to a dense open mapping finitely and \'{e}tale to an open in affine space and specialize the composite with connected fibre. Over the resulting closed point of $S$ the original cover still has connected fibre.

The rational group of this specialization given by \textup{(G)} is $G$. In fact every other specialization has rational group contained in $G$ by checking inclusion at $\ell_0$ after transport along a complex path. For each $\ell$, specialize with full compact image at $\ell$ to obtain inclusion of the entire $\ell$-adic group in $G_{\Q_\ell}$. The first specialization gives the reverse inclusion. The geometric group $N$ is the rational Zariski closure of topological monodromy by comparison. It is normal and reductive since its connected unipotent radical is normal in $G$. It lies in $G^1$.

We have $G(\C)=w(\C^\times)G^1(\C)$ because $\nu(w(z))=z^2$. Thus conjugacy in $G$ on $G^1$ agrees with conjugacy in $G^1$. By purity the normalized semisimple element at each point generates a relatively compact subgroup. It gives exactly one conjugacy class in $U$, by conjugacy of maximal compacts and polar decomposition, valid also for disconnected reductive groups. Indeed if two unitary elements are conjugate by $h$, then $h^*h$ centralizes the first and the unitary factor conjugates them. One takes a compact-adapted faithful representation.

\paragraph{Finite tests.}
Choose a finite list of homogeneous representations $R$ of $G$ over a number field $E\subset\C$ whose characters separate semisimple classes. The invariant coordinate ring for conjugation is finitely generated, separates closed orbits and is spanned by characters over $\qb$. The latter assertion follows from the matrix coefficient decomposition and Schur's lemma. Each irreducible has one central weight. By faithful tensor generation and complete reducibility each chosen representation is a summand of a sum of words in $V$ and $V^\vee$. We may take the words of the same weight as the representation they contain. Enlarge $E$ for the chosen projections.

Use one rational direct sum $W$ of all these words, including $T$, and put $r=\dim W$. One can keep separate copies for separate tests. Poincar\'e duality and K\"unneth realize the words as summands of relative smooth projective cohomologies with twists. When dimensions differ one first separates the open and closed parts of fixed relative dimension. Interpret the projections at any coefficient choice using the given inclusion $E\subset\C$ and an extension of the chosen embedding to the algebraic closure. Their images give lisse summands also on the model away from $\ell$, since the fundamental group of the generic fibre surjects onto that of the smooth model. This surjectivity follows by restricting connected finite \'{e}tale covers of the normal integral model. The geometric Frobenius polynomials in $W$ are rational and independent of the choices, by the Weil conjectures. All their roots are algebraic units away from the residue characteristic.

\subsection{Reduction to a bounded number of degrees on one curve}\label{quad:curve}

Fix a reference embedding at $\ell_0$ and use it to identify algebraic trace values in $\C$ with their copies in $\overline{\Q}_{\ell_0}$. Write $\cW$ for the reference $\ell_0$-adic sheaf on the model away from $\ell_0$ and for its restrictions. At a given base place away from $\ell_0$, fix one other choice for the \emph{whole} fibre.

\begin{lem}\label{quad:fn}
For each $R$, the difference between the two traces at a closed point, also at every power of its Frobenius, is a linear functional $D_R$ of the reference matrix in $W$. More precisely it is a difference of sums of traces on composition factors of $\cW$ over $\overline{\Q}_{\ell_0}$. The functional can depend on the place and the two choices.
\end{lem}

\begin{proof}
At the other choice split off $R$ and its complement in $W$ and restrict to the smooth geometrically integral finite-field fibre. Every eigenvalue on a simple constituent comes from $W$. Its Frobenius polynomials have coefficients in a number field, for which no uniformity is needed. Indeed twist to finite determinant by a character of the constant field \cite[\S1.3.6]{DeligneWeilII}. The twisting scalar is algebraic, as is seen by taking the determinant at one closed point. Use Deligne's finiteness theorem \cite{base:DelFin} and untwist.

As all the original roots are units at $\ell_0$, Drinfeld's theorem \cite[Theorem~1.1 and Appendix B]{base:Dr} gives companions at $\ell_0$ for the prescribed identification of algebraic numbers. One may pass through a third prime when only the embedding changes. The two parts together have the Frobenius polynomials of $\cW$. Chebotarev and Brauer--Nesbitt identify their direct sum after semisimplification with $\cW^{\sspart}$. In a basis adapted to a composition series, add the diagonal block traces for the desired multiset and subtract the corresponding reference sum. This is a linear functional on the full endomorphism space. Its restriction to the group image is invariant under conjugation by the image.
\end{proof}

We record two elementary facts about specializations of compact images. For a fixed lisse $\ell_0$-adic system on a smooth geometrically integral $K$-variety $B$ spread out over the integers away from finitely many places, let $\Gamma_B,\Delta_B$ be the compact arithmetic and geometric images. At almost all $v$, after the choice of paths, the geometric image of $B_v$ is $\Delta_B$. In fact the quotient $\Gamma_B/\Delta_B$ factors through the absolute Galois group of $K$ and is unramified outside finitely many places. The latter follows by restricting to a closed point and omitting primes ramified in its field of definition. Thus the geometric special image is contained in $\Delta_B$. A finite quotient of $\Gamma_B$ detects equality with $\Delta_B$ among its closed subgroups contained in $\Delta_B$, by the subspace topology and the Frattini argument. For the corresponding finite \'{e}tale cover, the geometric connected components remain distinct and geometrically connected on almost all fibres, by spreading out after finite extension. This gives equality. In particular all representatives of geometric Frobenius of degree one at $v$ project to a single coset of $\Delta_B$, once a base Frobenius lift has been fixed. The same holds for any chosen paths through the geometric fibre. We will apply these facts with $B=S$, with a curve, and with an open in affine space.

Write $\Gamma,\Delta$ for the images of $\pi_1(S),\pi_1(S_{\kb})$ on the reference $W$. Choose a smooth geometrically integral affine curve $C/K$ mapping to $S$ with geometric image $\Delta$. For example take successive general hyperplane sections using the geometric Lefschetz theorem for fundamental groups in characteristic zero and remove finitely many points. Alternatively, use the detecting cover just described. Bertini irreducibility applied to each geometric component of the cover along the successive hyperplane sections preserves the geometric image on the finite quotient. The systems have equal arithmetic images too since both bases are geometrically integral. Spread out this map, a smooth projective compactification $\bar C$, and the nonempty reduced boundary $D=\bar C\setminus C$.

\begin{lem}\label{quad:degrees}
For all sufficiently large $v$, comparison of all the chosen character values at the closed points of $C_v$ of degrees at most $r$ implies comparison at every closed point of $\bS_v$.
\end{lem}

\begin{proof}
Put $B_0=\Span_{\Q_{\ell_0}}\Delta$ inside $\End(W_{\Q_{\ell_0}})$, writing group elements as matrices. Choose a basis $1,n_2,\ldots,n_t$ of $B_0$ from $\Delta$. There is an open normal subgroup $L$ of $\Gamma$ small enough that elements of $\Delta$ agreeing with these basis entries modulo $L$ still form a basis, by a nonzero minor. Let $g$ lift base geometric Frobenius in the image of the special fibre. A single such $g$ can be used for $S_v$ and $C_v$.

In the fixed quotient by $L$, for each $1\le j\le r$ all the elements of the coset $\Delta g^j$ occur up to geometric conjugacy at $\F_{q_v^j}$-points of $C_v$, for sufficiently large $v$. Indeed on the corresponding finite cover choose a geometric component and twist its Frobenius descent by the required deck transformation (with inverse according to the right-action convention). The coset condition makes the component stable for the twisted descent. Its smooth completion has bounded genus and the number of deleted geometric points is bounded, since the finite cover is fixed and one can spread out its compactification. The Weil bound therefore supplies a point. This is finite-field Chebotarev on a curve and requires no uniformity in a growing quotient.

By the hypothesis and character separation the full semisimple classes agree at all points of degree at most $r$, hence also at their powers. For each $j$ choose representatives $h_i\in\Delta g^j$ agreeing with $n_i g^j$ modulo $L$, where $n_1=1$. Geometric conjugation is allowed by Lemma~\ref{quad:fn}. The matrices $h_i h_1^{-1}$ span $B_0$. Multiplying on the right by $h_1$ shows that $D_R$ vanishes on $B_0g^j$ for every $R$.

For $b_0\in B_0$ the sequence $D_R(b_0g^j)$ satisfies the recurrence of the characteristic polynomial of $g$, of degree $r$. Its first $r$ positive terms vanish. This proves vanishing in all positive degrees and gives the result.
\end{proof}

\subsection{Quadratic measurements}\label{quad:quadratic}

Take a line bundle $\cL$ on $\bar C$ of sufficiently high degree. In $H^0(\bar C,\cL^2)$ impose a fixed nowhere zero restriction on $D$. This gives an affine space $P$. Let $B\subset P$ be the open of sections with simple zeros. We can and do choose
\[
             2\deg\cL-\deg D- \max(4r,4)>2g(\bar C)-2
\]
with $\deg\cL>0$. By Riemann--Roch the affine space has surjective evaluation on each finite subscheme of $C$ of length at most $\max(4r,4)$, also over the residue fields of the good models. This includes jets. Shrink the ring of definition so that the constructions spread out with $B$ nonempty on each fibre and $2$ invertible.

For $t\in B$ write $\pi_t:C_t\to C$ for the restriction of the double cover $z^2=t$ in $\cL$. In a finite field $\F_Q$ of odd order write $\chi_Q$ for the quadratic character, extended by zero. The expression $\chi_Q(t(x))$ is invariant under the choice of a frame of $\cL$ at $x$. If $\cM$ is lisse on $C_v$, put
\[
   \cE_t(\cM)=H^1_c(C_{t,\overline{\kappa(v)}},\pi_t^*\cM)^- ,
\]
where the superscript denotes the minus part for $z\mapsto-z$. We use the same notation on the geometric generic fibre in characteristic zero.

\begin{lem}\label{quad:twist}
This cohomology in the minus part is concentrated in degree one, is exact in lisse coefficients, and forms a lisse system on the smooth parameter open $B$ over the field in question. For $t\in B_v(\F_q)$, $q=q_v$, and any $m\ge1$ it satisfies
\begin{equation}\label{quad:twistsum}
   -\Tr(\Fr_t^m\mid\cE_t(\cM))
       =\sum_{x\in C_v(\F_{q^m})}
            \chi_{q^m}(t(x))\,\Tr(\Fr_{x,q^m}\mid\cM).
\end{equation}
Here $\Fr_{x,q^m}$ uses the field of the rational point, including the corresponding power if the point descends.
\end{lem}

\begin{proof}
On the complement of the branch divisor the finite pushforward in the minus part is the tensor product with the quadratic sheaf. It has zero stalk on that divisor. Compactly supported degree zero vanishes on the open curve. Compactly supported degree two vanishes by duality, since inertia acts by $-1$ on the twisted sheaf at a simple zero and the original sheaf is lisse there. The long exact sequence gives exactness. For lissity compactify the family by the covers of $\bar C$. It is smooth proper over $B$. Inside, use smooth local acyclicity. Near the boundary it is \'{e}tale over $\bar C\times B$ and the extension by zero of the coefficient sheaf is pulled back from $\bar C$. Thus local acyclicity holds there as well, and proper pushforward gives lissity. Finally the trace formula gives \eqref{quad:twistsum}.
\end{proof}

\begin{lem}\label{quad:connected}
Over $K$ the Zariski closure of geometric monodromy of $\cE(\cW|_C)$ on $B$ is connected.
\end{lem}

\begin{proof}
Work over $\C$ by comparison. In the affine space $P$ the discriminant has generically a single double zero with all other zeros simple. Indeed the incidence of an assigned double zero is an affine bundle over $C$, by surjectivity on length two. Triple zeros and two distinct double zeros have codimension at least two in $P$ by the analogous counts for lengths three and four. Zeros at the boundary have been excluded. At a section with a unique ordinary double zero the discriminant is smooth, since the value at the zero can be varied freely.

A small transverse loop smooths one node of the double cover. Its monodromy on the indicated cohomology is unipotent. To see this with coefficients, isolate the collision in a small disc on which $\cW$ is constant. Outside the disc the branched family with its map to the curve extends smoothly across the parameter disc, with fixed behaviour at the boundary. Its monodromy on cohomology is trivial. Inside, the local smoothing is an annulus and the monodromy is a Dehn twist, trivial on its cohomology and on that of the boundary circles. Excision, or the exact sequence of the two regions using collars, gives a filtration with trivial actions on the graded pieces. The assertion passes to the minus part.

The fundamental group of the complement in complex affine space is normally generated by these small loops, by filling a loop with a disc and taking it transverse to the smooth part of the discriminant while avoiding complex codimension two. A unipotent matrix in characteristic zero belongs to the identity component of its Zariski closure, by its polynomial one-parameter subgroup. This proves connectedness. The affine parameter space and the fixed nonzero boundary values ensure there are no other meridians to consider.
\end{proof}

\subsection{A finite set of specializations}\label{quad:sampling}

Let $\cE=\cE(\cW|_C)$ on $B$ at the reference prime, and set
\[
           \cD=\bigoplus_{j=1}^r\cE^{\otimes j}.
\]
It is a fixed lisse system and spreads out away from finitely many places, with the displayed fibre description. Write $\Gamma',\Delta'$ for its compact arithmetic and geometric images. The geometric closure is connected by Lemma~\ref{quad:connected}.

\begin{prop}\label{quad:sample}
Assume \textup{(Z)}. There are finitely many sections $t_i\in B(K)$ and a $\delta>0$ such that, outside $O(X^{1-\delta})$ places of norm $\le X$, one can choose Frobenius matrices at their reductions that span the same vector space as the degree-one coset of the special fibre on $\cD$. Without \textup{(Z)} the exceptional set has natural density zero.
\end{prop}

\begin{proof}
For rank zero the assertion is empty. Otherwise put $a=\dim\Span\Delta'$. The joint image on $B^a$ is
\[
   H=\{(h_1,\ldots,h_a)\in(\Gamma')^a:
                     h_i\Delta'=h_1\Delta'\text{ for all }i\}.
\]
Indeed the projection to the arithmetic quotient is onto, and the geometric group has image $(\Delta')^a$ by the product theorem over characteristic zero. Choose geometric paths for the identifications. Since $B^a$ is open in affine space, Hilbert irreducibility applied to a detecting finite quotient supplies a \emph{rational} point $(t_1,\ldots,t_a)$ with image $H$.

Let $Z\subset H$ be the locus where the $a$ matrices are linearly dependent. This is a closed analytic set cut out by minors. It has empty interior. In an arbitrary neighbourhood of a given tuple one can vary each entry independently on the left by an open subgroup of $\Delta'$. That subgroup is Zariski dense in the connected closure of $\Delta'$ because it has finite index. On the full product of geometric cosets the rank condition can be met, by taking a basis from $\Delta'$ and right multiplying by a common matrix. The minors cannot all vanish in the neighbourhood.

The condition on the displayed matrices need not be invariant under independent changes of paths. Use
\[
                Z_*=\bigcap_{h\in H} hZh^{-1}.
\]
It is a conjugation-stable closed analytic subset of empty interior. A finite subintersection suffices by Noetherianity of the polynomial ring in the matrix entries. For a finite image the subset is empty. Otherwise let $e$ be the dimension of $H$ as a compact $\ell_0$-adic Lie group. Serre's Theorems~8 and~10 and the example in \cite[\S4.1]{SerreChebotarev} apply to $Z_*$ with dimension at most $e-1$. Indeed the specialized representation has finite ramification, since the points extend over a localization where the sheaf is lisse. Under \textup{(Z)} one may take $\delta=1/(4e)$, absorbing logarithms. For geometric rather than arithmetic Frobenius apply the estimate to the inverse subset. Without \textup{(Z)} the proportion tends to zero.

Outside these exceptions there is a simultaneous representative of the Frobenius tuple outside $Z$. Its $a$ entries lie in one coset of $\Delta'$ and hence span the whole translate of $\Span\Delta'$. To make the path issue precise, use a common lift of geometric Frobenius in $\operatorname{Gal}(\kb/K)$ giving this tuple. The quotient by $\Delta'$ is then fixed. At each specialization geometric paths identify its matrix up to conjugacy by $\Delta'$. The image of the geometric special fibre is all of $\Delta'$ at the retained places. We can therefore use the displayed matrices themselves as representatives. Changing the common lift conjugates the whole coset after the corresponding change of paths.
\end{proof}

\begin{lem}\label{quad:global}
For each fixed $t\in B(K)$, outside finitely many base places, the traces on $\cE_t(R)$ for every positive power of Frobenius agree at all prime-to-residue-characteristic choices. Here $R$ denotes the selected summand on the curve, with the fixed embedding of $E$. This conclusion uses \textup{(G)}.
\end{lem}

\begin{proof}
We detail how the coefficient projection is carried through cohomology. For a word realized in $R^j f_*\Q_\ell(k)$ take the smooth projective family over $C_t$ obtained by pullback, with total space $Y$. Products of families and the constant family are allowed. The involution acts on the base and on $Y$. In the compactly supported Leray sequence, every coefficient row in the minus part is concentrated in base degree one by Lemma~\ref{quad:twist}. We obtain the natural identification
\[
   H^1_c(C_{t,\kb},R^j f_*\Q_\ell(k))^-
             \simeq H_c^{j+1}(Y_{\kb},\Q_\ell(k))^- .
\]
On the left the coefficient sheaf before pullback is understood. The K\"unneth inclusions of the words, the minus projector and the selected coefficient projector give the same maps in Betti coordinates at every prime, by comparison and functoriality. The coefficient projector is a morphism of local systems over $K$ because it commutes with the full group. It need not be given by a cycle. Thus the desired image is one Betti subspace over $E$, stable under the Galois action after scalar extension at every prime.

Compactify each $Y$ smoothly over $K$ with strict normal crossings boundary, using resolution. The compact support complex is the relative complex of the compactification and the boundary, with the latter computed by the intersections of the boundary components. Its spectral sequence gives a common Betti filtration on the sum of compactly supported groups whose graded pieces are subquotients of a finite sum $Z_0$ of twisted smooth projective cohomologies. All maps and subquotients in this construction compare at every prime. Give the desired subspace the intersection filtration. Each of its graded pieces is still a common Galois-stable subquotient of $Z_0$ over $E$. This avoids any requirement that the selected projector preserve the filtration.

Adjoin $T$ to $Z_0$. By Zariski density the subquotients are representations over $E$ of its common group in \textup{(G)}. The common semisimple class supplied by \textup{(G)} therefore gives the same traces on the graded pieces for every power. Additivity gives the assertion over the number field.

All these identifications apply at the reductions of $t$ after deleting a finite set independent of the coefficient prime. Indeed spread out the smooth proper compactifications, their boundary intersections, the families, and the curve with its branched cover. Proper smooth base change and the relative complex identify compactly supported cohomology on the two fibres. Use the compact-support Leray spectral sequence over the local trait for the relative proper morphism over the open curve. The minus part of the second page has a single column, as one sees on the two geometric stalks by base change for proper supports. The total groups are lisse over the trait by the compactifications. Hence so are the individual minus terms in the single column. The K\"unneth maps and the lisse coefficient projectors commute with this specialization. This last argument requires no assertion of good reduction for a family at the deleted boundary of $C$.
\end{proof}

\begin{lem}\label{quad:allt}
Fix a retained $v$ and a second coefficient choice for the whole fibre. Put $q=q_v$. For every $t\in B_v(\F_q)$, all $1\le m\le r$ and every $R$,
\begin{equation}\label{quad:zero}
   \sum_{x\in C_v(\F_{q^m})}
       \chi_{q^m}(t(x))\,D_R(W(\Fr_{x,q^m}))=0 .
\end{equation}
The deletion of places needed here is independent of the second choice.
\end{lem}

\begin{proof}
Work entirely at $\ell_0$ using the two lists of composition factors in Lemma~\ref{quad:fn}. The difference of their sums on the right of \eqref{quad:twistsum} is the left side of \eqref{quad:zero}. By exactness in Lemma~\ref{quad:twist}, their cohomologies occur on the diagonal of a filtration of the reference system $\cE$ on $B_v$. Thus the left side of \eqref{quad:zero} is a signed sum of traces of the $m$th power on diagonal blocks of the reference Frobenius. It depends only on the group element acting on $\cE$, and is invariant under conjugation by the geometric image. It is the restriction of a linear functional on the endomorphism space of $\cD$. Indeed each matrix entry of a block power is a sum of products of $m$ entries, read on the $m$th tensor power. This construction allows repetitions of composition factors and does not assume arithmetic semisimplicity.

The functional is zero on the sample at the $t_i$, by \eqref{quad:twistsum} at both coefficient choices and Lemma~\ref{quad:global}. In that lemma we only use finitely many $t_i$ and finitely many projections. Proposition~\ref{quad:sample} now gives vanishing on the entire degree-one coset. In particular it holds for every $t\in B_v(\F_q)$. Although the linear functional can vary, its spanning sample is fixed.
\end{proof}

\subsection{Recovering individual values}\label{quad:moments}

\begin{lem}\label{quad:signs}
Let $(X_i)$ be finitely many real random variables on a finite probability space. Suppose they take values in $\{0,1,-1\}$, have mean zero, have $\mathbb E X_i^2\ge 1/3$, and are independent on every subcollection of at most four indices. If $\sum_i a_iX_i$ vanishes with probability greater than $2/3$, then every $a_i\in\C$ is zero.
\end{lem}

\begin{proof}
Treat real and imaginary parts separately. For real coefficients set $L=\sum_i a_i X_i$ and $c_i=\mathbb E X_i^2$. We have
\[
  \mathbb E L^2=\sum_i c_i a_i^2,\qquad
  \mathbb E L^4=\sum_i c_i a_i^4+6\sum_{i<j}c_i c_j a_i^2a_j^2
               \le 3(\mathbb E L^2)^2.
\]
Only terms without a singleton index can contribute, and $c_i\le 3c_i^2$. By Cauchy--Schwarz,
$(\mathbb E L^2)^2\le\Pr(L\ne0)\mathbb E L^4$. Thus the second moment is zero and so are all the coefficients.
\end{proof}

\begin{proof}[Proposed proof of Theorem~\ref{quad:compare}]
Outside a fixed finite set the complement of $B_v(\F_q)$ in $P_v(\F_q)$ has proportion $O(1/q)$. Use a fixed nonzero polynomial vanishing on the discriminant and omit primes where its reduction is zero. In particular this proportion is less than $1/3$ for large $q$.

We prove simultaneous equality for the full semisimple classes on $C_v$ in degrees $m=1,\ldots,r$ by induction. At step $m$ the contributions to \eqref{quad:zero} of all points of proper subdegree vanish. Indeed the earlier steps give equality of semisimple classes and hence of all powers. Every closed point $x$ of exact degree $m$ contributes $m$ equal terms, by invariance under the finite-field Galois action. Thus for every $R$,
\[
           \sum_{\deg x=m} D_R(W(\Fr_x))\chi_{q^m}(t(x))=0
                       \qquad(t\in B_v(\F_q)).
\]
Embed the coefficients in $\C$. Choose $t$ uniformly in the whole affine space $P_v(\F_q)$. Evaluation at up to four distinct closed points of degree $m$ is surjective onto the product of their residue lines, by the length bound $4m\le4r$. The affine map has equal-size fibres. Consequently the corresponding signs are independent, centred and have second moment $1-q^{-m}$. Lemma~\ref{quad:signs} proves equality of the traces separately at every point of degree $m$. Applying this to the finite separating list completes the induction.

Lemma~\ref{quad:degrees} gives comparison in all degrees on $\bS_v$. The only exceptional set beyond finite deletions is the one in Proposition~\ref{quad:sample}. All choices have been compared to the same reference on the same retained fibres. This proves the claimed simultaneity.
\end{proof}

The use of the degree-one coset in Lemma~\ref{quad:allt} is important. Taking $m$th powers of its elements need not fill the degree-$m$ coset. For example in a torus extended by inversion every element of the nonidentity component squares to the identity. Instead we test the $m$th powers on the space of sections, and recover the degree-$m$ traces on the original curve by the fourth moment.

\subsection{Character estimates}\label{quad:distribution}
We give the passage from \textup{(S)} to character estimates explicitly. Put $P_0=G/N$. The image of $U$ is a maximal compact $U_0$ of the Tate kernel in $P_0$, isomorphic to $U/U_{\rm g}$, and $U_{\rm g}$ is Zariski dense in $N$. These are the compact form properties of normal reductive subgroups and quotients. In compact-adapted coordinates the normal subgroup is stable under the polar involution, as follows also by taking the Zariski closure of its compact form after conjugating that form into $U$. Its compact form meets every component. On passing to the quotient the compact real Lie algebra maps onto the compact real form of the quotient Lie algebra, and the image meets every component.

\begin{lem}\label{quad:arith}
Write $a_v$ for normalized semisimple geometric Frobenius in the arithmetic quotient, represented in $U_0$. Outside a finite set these classes are defined. For every algebraic test $\phi$ on $U_0$ there is $c>0$ with
\[
           \sum_{q_v\le X}(\log q_v)\phi(a_v)
                     = X\int_{U_0}\phi(a)\,da+O_\phi(X^{1-c}).
\]
Omitted places do not affect the assertion.
\end{lem}

\begin{proof}
A faithful rational representation of $P_0$, with the Tate line, splits into central weights. Pull each piece back to $G$ and realize it as a summand of words of that weight. Its vectors are geometric invariants and therefore define sections on $S_{\kb}$. Evaluate at all geometric points above the one closed point $y$ used to construct $G$. This embeds the piece into the sum over conjugates of the corresponding word fibres, equivariantly for $\Gal(\kb/K)$. The map is common in rational Betti coordinates since the geometric monodromy is trivial on its source. Induction from $K(y)$ to $K$ is realized by viewing the smooth projective varieties over $K(y)$ as varieties over $K$. Their geometric fibres are the disjoint unions of the conjugates.

Consequently the common group from \textup{(G)} for a fixed number-field family surjects onto $P_0$, respecting the Tate character and the weight cocharacter. Indeed its action preserves the indicated subspaces, and the image is closed and contains the dense arithmetic image. Conversely the equations of $P_0$ hold on this dense image. We obtain the unramified assertion, the common classes, and a quotient of compact forms.

For clarity, any irreducible continuous representation of the compact Tate kernel is a summand on the compact group of a word in a faithful representation and its dual, by Peter--Weyl and Stone--Weierstrass. Decompose the word into homogeneous irreducibles of the full group. Each restricts irreducibly, since the compact group is Zariski dense in the kernel and the remaining weight torus is central. These irreducibles can be defined over a number field, after enlarging it. This argument works for $U_0$, for $U$ and for the compact group of the number-field family.

Take the desired characters pulled back to the number-field family and include its original faithful representations and the Tate line. Their Frobenius polynomials have coefficients in a common number field by \textup{(G)}. Positive powers of $\Q(-1)$ clear denominators and give nonnegative weights. Indeed for an untwisted cohomology eigenvalue $\alpha$ in degree $i$, both $\alpha$ and $q_v^i/\alpha$ are algebraic integers. The selected roots are drawn from tensor words, so all their conjugates have the prescribed absolute values. The representations are continuous over a chosen finite extension of $\Q_\ell$ and unramified away from finitely many places. Use their duals in the arithmetic convention of \textup{(S)}. On the prime side this gives precisely the geometric spectra. On the compact side it composes the spectral tests with inversion, which preserves Haar measure. Including the faithful system ensures the correct joint group. Now apply \cite[(9.2)]{OpenAIBSD} to the trace tests and take finite sums. This applies the character argument of Theorem~\ref{main:main} and Corollary~\ref{main:Euler} to the arithmetic quotient.
\end{proof}

\begin{proof}[Conditional deduction of Theorem~\ref{quad:st}]
First take an irreducible character $F=\Tr R$ on $U$ with a homogeneous extension to $G$, as above, and fix the reference choice. For a fixed $m$ put $Q=q_v^m$. The trace formula on $\bS_v$ and the weight bound give
\begin{equation}\label{quad:vertical}
  \sum_{\substack{x\in|\bS_v|\\m(x)=m}}F(s_x)
    = \frac{Q^b}{m}
      \left(\Tr R^N(a_v^m)+O_{F,m}(Q^{-1/2})\right)
\end{equation}
off a finite set. In detail the sheaf defined by $R$ is a summand of words of its weight $k$. The top compactly supported group over the geometric fibre is the geometric coinvariants twisted by $-b$. These coinvariants identify with $R^N$ by reductivity and equality of the geometric image with $\Delta$ on the fibres, here applied to the original $\bV_{\ell_0}$. After normalization by $Q^{k/2}$ the top contribution is $Q^b\Tr R^N(a_v^m)$. All lower groups contribute $O_F(Q^{b-1/2})$ by \cite{DeligneWeilII}, with bounded ranks by constructibility. The proper subdegrees contribute $O_m(Q^{b/2})$ using the constant-sheaf count and boundedness of the normalized traces. Each degree-$m$ orbit has $m$ terms.

Averaging over $U_{\rm g}$ projects onto the invariants. Thus for $a\in U_0$ with lift $u\in U$,
\[
           \Tr R^N(a^m)=\int_{U_{\rm g}} F(nu^m)\,dn .
\]
This is an algebraic test on $U_0$ by the Newton identities for power sums. Apply Lemma~\ref{quad:arith} and partial summation with weight $q_v^{bm}$ in \eqref{quad:vertical}. The main term is the one in \eqref{quad:reldegr}. Replacing the reference choices independently at every point costs
$O_{F,m}(X^{bm+1-\delta}\log X)$, by Theorem~\ref{quad:compare}, since only the exceptional fibres can change. This proves \eqref{quad:reldegr} with a positive saving, reducing the exponent if necessary.

For \eqref{quad:sumlaw} use $m=1$. The points of higher relative degree have $q_v\le\sqrt X$, each degree contributes $O(X^b)$ points per place, and there are $O(\log X)$ possible degrees. Here the uniform point count follows from the same constant-sheaf estimate, with the finitely many excluded fibres treated separately. The contribution with logarithms is $O_F(X^{b+1/2}\log^2 X)$. This proves \eqref{quad:sumlaw} and linearity gives both estimates for arbitrary algebraic tests.

Finally remove the logarithms by partial summation. The trivial test gives the denominators. In the stated intervals the main count has size $X^{b+1-o(1)}$ for \eqref{quad:sumlaw}, and $X^{bm+1-o(1)}$ for \eqref{quad:reldegr}. For every fixed finite list of tests a positive power saving therefore suffices. Uniform approximation by characters proves the conclusions for continuous class functions.
\end{proof}

\begin{cor}\label{quad:error}
For a nontrivial continuous irreducible representation $\rho$ of $U$ put
\[
        L(s,\rho)=\prod_x \det(1-q_x^{-s}\rho(s_x))^{-1}.
\]
There is a single $\eta>0$, independent of $\rho$, such that the quotient of the products for any two sets of choices has an absolutely convergent logarithm for $\Re s>b+1-\eta$. Using also \cite[(9.3)]{OpenAIBSD}, each product has a holomorphic logarithm in this same half-plane.
\end{cor}

\begin{proof}
The difference of the logarithms is supported above $\cA$. For $\sigma=\Re s>b$ the contribution over $v$ is $O_{\sigma,\rho}(q_v^{b-\sigma})$ by summing first over relative degrees and then over prime powers. Theorem~\ref{quad:compare} proves the first assertion with $\eta=\min(\delta,1/2)$. It suffices now to treat the fixed reference choice, with arbitrary admissible choices above the finitely many deleted places. The higher prime powers in the logarithm converge absolutely for $\sigma>(b+1)/2$. The terms over points of relative degree at least two are absolutely summable for $\sigma>b+1/2$ by the count above. In degree one, \eqref{quad:vertical} leaves, up to another absolutely convergent sum, the series
\[
             \sum_v q_v^{-(s-b)} \Tr \rho^{U_{\rm g}}(a_v).
\]
The invariant space is zero or the whole representation by normality. In the latter case the descended character on $U_0$ is nontrivial. The proof of Lemma~\ref{quad:arith}, using \cite[(9.3)]{OpenAIBSD}, bounds each smooth dyadic piece at $q_v\asymp X$ by $O(X^{1/2+b-\sigma+\varepsilon})$ locally uniformly in $s$. Indeed use a smooth partition in $\log q_v$, multiplying its fixed bump in $t=\log(q_v/X)$ by $e^{(1+b-s)t}/(\log X+t)$ to remove the prime weight. These tests are bounded in the space of smooth functions on the fixed support, so uniformity follows from uniform boundedness applied to the scaled functionals in (9.3). The dyadic series converges locally normally in the required region, and agrees with the original logarithm in absolute convergence.
\end{proof}

\subsection{Adding crystalline Frobenius}\label{quad:cr}
Here is a separate extension. We use the additional number-field assertion \textup{(C)} from the crystalline and transport clauses of \cite{OpenAIArchive}. For a fixed finite sum of twisted smooth projective cohomologies with $T$, rational invariant tensors have de Rham coordinates over the ground field. At all but finitely many residue characteristics, linear crystalline Frobenius, transported by the comparison torsor in Betti coordinates, belongs to the full group and its semisimple part belongs to the same orbit as in \textup{(G)}. We use the torsor with its ordinary comparison of tensors. Membership in the group applies to the operator itself, including when it acts on subspaces.

\begin{thm}[Conditional crystalline comparison]\label{quad:p}
Assume \textup{(C)} in addition to the inputs for the corresponding assertion above. After omitting finitely many base places, the choices in Theorems~\ref{quad:compare} and~\ref{quad:st} and Corollary~\ref{quad:error} may include linear $q_x$-power crystalline Frobenius and an embedding of its coefficient field into $\C$. The exceptional set in the proof of Theorem~\ref{quad:compare} increases by at most finitely many places.
\end{thm}

\begin{proof}
\emph{The frame.}
We describe the identification with $G$ so the comparison concerns a group class. In a finite list of tensor constructions take rational invariant tensors cutting out $G$ as their pointwise stabilizer, and include the rational invariant endomorphisms needed to write each coefficient projector as an $E$-linear combination. Existence of the first list follows by reductive tensor reconstruction and Noetherianity. Each such tensor gives a horizontal de Rham section on $S$ over $K$. Indeed, regular singular comparison for the Gauss--Manin connection \cite{base:Reg} gives the section over $\C$ and identifies the space of horizontal sections with geometric invariants. Evaluate them at the finite scheme of the conjugates of $y$ as in Lemma~\ref{quad:arith}. The Betti tensor so evaluated is invariant under the group of the induced number-field system, by Galois density. Its de Rham evaluation is over $K$ by \textup{(C)}. Evaluation is an injective $K$-linear map on horizontal sections, and therefore descends the section itself.

Outside finitely many places these sections are fixed by the $q_v$-power Frobenius on the relative isocrystals. In fact relative crystalline comparison evaluates the underlying connections on the lift by the de Rham bundles with Gauss--Manin connection \cite{base:Og}. A horizontal section gives a map of convergent isocrystals from the unit object. Frobenius compatibility holds on the finite multisection above $y$ by \textup{(C)} applied to the induced system. The conjugate fibres must here be taken together, since $q_v$-power Frobenius can permute them. Equality of two horizontal maps can be checked at one geometric point of the connected smooth fibre, by faithfulness of evaluation. Overconvergence of the smooth projective direct images and full faithfulness give the maps in overconvergent isocrystals \cite[Fact~2.1.1.1 and Theorem~2.1.1.2]{base:Amb}. Equivalently, one can work with $q_v$-Frobenius throughout, or with the direct sum of the Frobenius translates for a power of Frobenius.

At $x$ use a frame carrying the rational tensors to these horizontal sections. Such frames exist over the algebraic closure of the coefficient field. Lift $x$ to an unramified local point with algebraic coordinates using an \'{e}tale chart and Hensel's lemma. The algebraic frame equations at the lift have a complex solution by Betti comparison and transport, hence one over the algebraic closure of the field of definition. Crystalline comparison at the lift gives the desired frame. The ambiguity is exactly $G$, and linear crystalline Frobenius preserves all the tensors. The generator polynomials agree with the \'{e}tale ones by \cite{KatzMessing}. This justifies normalization and gives algebraic overconvergent coefficient objects for the chosen $R$ and their complements. By \cite[Theorem~4.28]{base:Ked} they admit companions at $\ell_0$ with the desired identification of algebraic numbers. In passing from Weil to \'{e}tale sheaves use that the roots are $\ell_0$-adic units. Thus Lemma~\ref{quad:fn} applies as before.

\emph{Comparison for each of the finitely many samples.}
It remains to justify the analogue of Lemma~\ref{quad:global}. We give details because applying number-field comparison separately to every point counted in \eqref{quad:twistsum} would lose the exceptional-set estimate. Fix one of the $t_i$. Use ordinary cohomology with dual coefficients and then Poincar\'e duality. Write $A=C_t$. As in Lemma~\ref{quad:global}, realize a dual word using a smooth projective $f:Y\to A$ pulled back from $C$. Over the number field we have, in Betti, de Rham and \'{e}tale cohomology,
\begin{equation}\label{quad:leray}
 H^1(A,R^j f_*\mathbf 1)^-\simeq H^{j+1}(Y,\mathbf 1)^- .
\end{equation}
Tate twists are suppressed. The base is affine, so higher base degrees vanish, and the minus part of degree zero vanishes by evaluating a horizontal section at a ramification point, where the involution acts trivially on the coefficient fibre. These identifications are compatible with comparison by the Leray construction.

We recall the corresponding rigid comparison for this situation. Omit primes ramified in $K$ and finitely many more so that the smooth compactifications with relative normal crossings boundary, the maps on the opens, and the curve with its compactification all spread out. The following two features are used.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The restriction from algebraic de Rham to rigid cohomology of the reduction of $Y$ is an isomorphism. It respects the weight filtration from a good compactification, whose first page uses the closed boundary intersections with the Gysin twists. Indeed this comparison is computed by the logarithmic complex of the lift, by the logarithmic comparison recalled in \cite[Proposition~3.1.3]{quad:CD}. Filtering by the number of logarithmic factors gives the residue complexes on both sides. A local boundary logarithm contributes one Tate factor since Frobenius pulls it back to $q_v$ times that logarithm plus the differential of a local logarithm of a unit. Thus on the residue terms the Frobenius is the usual smooth proper one with the indicated twists. We use the comparison with \emph{rigid} cohomology here.
\item On the affine base $A$, relative rigid cohomology is computed by the overconvergent relative de Rham complex of the smooth proper lift, with Gauss--Manin connection and its Frobenius. This is the liftable case of the relative direct image theorem, see \cite[Definition~3.3, Proposition~3.4 and Theorem~5.5]{quad:Laz}. More explicitly, on sufficiently small strict neighbourhoods of the tube of the affine special fibre in the lifted compact curve, the smooth proper family is obtained by restricting the algebraic lift. Proper base change for the relative de Rham complex identifies the relative bundles there. Filtering absolute differentials by pullbacks of base differentials has only the columns zero and one. The induced differential on relative cohomology is the Gauss--Manin connection. Passing to overconvergent sections, which are exact on coherent bundles on this affine base by the cofinal affinoid neighbourhoods, gives the two-term base complexes. This description is functorial for Frobenius by the relative comparison with base change. One may use a weak formal lift of base Frobenius and the relative Frobenius map of frames, using its graph when a lift on the total space is unavailable. The map from algebraic differentials to overconvergent differentials preserves the two columns. This gives compatibility of the edge map with restriction from algebraic de Rham cohomology.
\end{enumerate}
The same degree-zero argument works for isocrystals by evaluation at a ramification point. Consequently \eqref{quad:leray} holds in rigid cohomology, with the displayed comparison from de Rham cohomology. The horizontal endomorphisms defining the selected summand agree under restriction by their construction on the lift. The comparisons respect the involution and K\"unneth maps. No injectivity into convergent cohomology of the open total space is required.

Here is the compatibility of the resulting trace calculation with \textup{(C)}. Work first with a rational invariant coefficient endomorphism. Via \eqref{quad:leray} and the inclusions and projections of the words, it induces a rational Betti endomorphism of the direct sum of the total cohomologies, zero on the unwanted parts. Its de Rham version is over $K$, and in every \'{e}tale realization it commutes with Galois. It preserves the weight filtration. Indeed in one \'{e}tale realization at a good place the filtration is distinguished by the weights of Frobenius, by the boundary spectral sequence and purity on its first page. Preservation in Betti and in de Rham coordinates follows by comparison.

Each graded map is therefore an equivariant endomorphism of subquotients of a single sum of twisted smooth projective cohomologies of boundary strata, including the compactifications themselves. Use density and reductivity to extend it to an invariant rational endomorphism of that sum, by choosing equivariant complements to the kernels and subspaces. The corresponding de Rham subquotient and map agree with the graded ones by comparison over $\C$. By \textup{(C)} the trace of the map times any power of linear crystalline Frobenius equals the \'{e}tale value. This uses the common semisimple orbit, since the trace against a commuting matrix is unchanged by passing to the semisimple part. Add the graded traces and then take the specified $E$-linear combinations. This order of operations keeps the coefficient embedding independent of the place on $K$.

We have thus compared the Frobenius traces on the projected ordinary groups, for all powers, at this fixed sample. Duality gives the compactly supported version. Equivalently the sum in \eqref{quad:twistsum} is the trace sum on the double cover minus the sum on $C$, since the number of lifts of $x$ is $1+\chi_{q^m}(t(x))$. The rigid trace formula and duality \cite[\S2]{base:Ked} compute this difference using the ordinary minus groups with dual coefficients. In taking the difference the invariant part agrees with cohomology on $C$. One can see this by deleting the branch locus, using finite \'{e}tale descent, and restoring the points by localization. At each ramification point the multiplicity in pullback on the local Gysin term is two, which is invertible. This proves the needed comparison of the sums at all the finitely many samples.

The companions at $\ell_0$ now give Lemma~\ref{quad:allt}, so the same proof applies.
\end{proof}

\paragraph{An example over $\F_5$.}
There are $390\,625$ monic polynomials of degree eight on the affine line over $\F_5$, of which $312\,500$ are squarefree. On the squarefree rows the sign matrices for degrees one and two have ranks $5$ and $10$ over $\C$, respectively. Indeed, evaluation at any four distinct closed points of a given degree $m\le2$ is surjective by the Chinese remainder theorem, since their total degree is at most eight. Uniformly chosen monic polynomials thus give independent signs on any four columns. Since the squarefree fraction is $4/5>2/3$, Lemma~\ref{quad:signs} gives full column rank in both cases.

\par\endgroup

\unitsection{wd}{Local Weil--Deligne parameters for abelian varieties}{Local Weil--Deligne parameters}

\begingroup
\providecommand{\Q}{\mathbb Q}
\providecommand{\C}{\mathbb C}
\providecommand{\Z}{\mathbb Z}
\providecommand{\kb}{\overline K}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\GL}{\operatorname{GL}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\er}{\mathfrak g}
\providecommand{\Lie}{\operatorname{Lie}}
\providecommand{\Ad}{\operatorname{Ad}}
\providecommand{\MT}{\operatorname{MT}}
\providecommand{\tn}{^{\otimes n}}
\providecommand{\cris}{\mathrm{cris}}
\providecommand{\rig}{\mathrm{rig}}
\providecommand{\dR}{\mathrm{dR}}

\theoremstyle{result}
\newtheorem{wdhypothesis}[thm]{Hypothesis}
\theoremstyle{plain}

The reconstruction in Theorem~\ref{main:main} concerns one semisimple element. For an abelian variety, Theorem~\ref{base:cr} includes the crystalline realization at every good place under its stated inputs. At a bad place the data include the entire Weil action and a nilpotent operator. We give a conditional argument for comparing these data simultaneously for abelian varieties, allowing disconnected ambient groups and the residue characteristic as coefficient prime. The two essential inputs are the pairing theorem of \cite[Theorem~1.1]{base:Mil} and the boundary comparison in Hypothesis~\ref{wd:diag}. We give the proposed geometric justification of the latter in \S\ref{wd:bound} and keep it as a separate assumption throughout. The final distribution and product statements also use the inputs specified in \S\ref{wd:compact}.

\subsection{The local class}\label{wd:class}

Let $A$ be an abelian variety over a number field $K\subset\C$ and set $V=H_1(A(\C),\Q)$. We use the covariant Tate modules $V_\ell A$ in Betti coordinates. Let $G\subseteq\GL(V)$ be a rational reductive group, possibly disconnected, with
\begin{equation}\label{wd:contain}
  \MT(A)\subseteq G,\qquad
  \rho_\ell(\Gal(\kb/K))\subseteq G(\Q_\ell)\quad\text{for all }\ell .
\end{equation}
The first inclusion refers to the Mumford--Tate group for the chosen embedding. For a finite place $v$ put $F=K_v$, let $p$ be the residue characteristic, and put $q=\#k_F$. Fix a prolongation of $v$. Write $W_F$ for the Weil group and $\alpha:W_F\to\Z$ for the map taking an arithmetic Frobenius to $1$. Set $\omega(w)=q^{\alpha(w)}$.

Write $(r_\ell,N_\ell)$ for the local Weil--Deligne representation, including Fontaine's construction for $\ell=p$. Our convention is
\begin{equation}\label{wd:twist}
    \Ad(r_\ell(w)) N_\ell=\omega(w) N_\ell .
\end{equation}
The Weil part has finite inertia. We take the actual Weil part, without first passing to a Frobenius semisimplification. We explain its semisimplicity below. For comparison, extend scalars to $\C$ by any chosen embeddings of the coefficient fields.

\begin{thm}\label{wd:main}
Assume the pairing theorem \cite[Theorem~1.1]{base:Mil} and, at each finite place, Hypothesis~\ref{wd:diag} for the principally polarized variety used in the reduction of \S\ref{wd:ray}. For every $v$ there is a single $G(\C)$-conjugacy class of pairs
\[
             (r:W_F\to G(\C),\ N\in\Lie G_\C)
\]
containing all $(r_\ell,N_\ell)$, for all choices above. This class is fixed by $\operatorname{Aut}(\C/\Q)$. The conjugating element compares the entire Weil action and the nilpotent operator simultaneously.
\end{thm}

Rationality here means invariance of the orbit, as in \cite[Definition~4.1.7]{base:KZ}. We do not assert that the orbit has a representative in $G(\Q)$. We use the pairing theorem as an input at its stated level of generality, namely for a Hodge class on an abelian variety over $\overline{\Q}$ with good reduction and complementary products of divisors on the geometric special fibre. A local lift used later need not be defined over $\overline{\Q}$. Lemma~\ref{wd:near} explains this step.

\begin{cor}\label{wd:mt}
Under the hypotheses of Theorem~\ref{wd:main}, \cite[Conjecture~1.1]{base:KZ} holds for abelian varieties at every finite place over any number field of definition of all their Hodge tensors, also for $\ell=p$.
\end{cor}

\begin{proof}
Deligne's theorem on absolute Hodge classes on abelian varieties \cite[Chapter~I, pp.~9--100]{DeligneMilne} identifies the realizations of these tensors. Their pointwise stabilizer is $\MT(A)$. Over the indicated field \eqref{wd:contain} holds with $G=\MT(A)$. A single finite extension always suffices. Indeed one can first take a finite set of rational Hodge tensors cutting out this stabilizer, and each is defined over a finite extension. The dual convention on $H^1$ gives the same assertion by transport through the contragredient isomorphism.
\end{proof}

Kisin and Zhou prove compatibility for the Mumford--Tate group at places of semistable reduction \cite[Theorem~1.2]{base:KZ}. Passing to a semistable extension loses the action of a finite inertia quotient. Even comparing every Weil element separately can lose information about that action \cite[Remark~4.1.11]{base:KZ}. For the general linear group, see also \cite{wd:DD}. Our proof uses the known semistable result only to identify a rank in residue characteristic. No descent of a conjugating element from a restricted Weil group is required.

For a single semisimple class one can separate orbits by finitely many auxiliary spectra, as in Theorem~\ref{main:main}. At a ramified place we instead apply invariant polynomials to a tuple. The good-reduction argument of \cite[proof of Theorem~9.8]{OpenAIBSD} pairs a Hodge correspondence with a graph of Frobenius. The move to the full group at a bad place calls for two changes. We use \emph{different} Weil elements in the tensor factors of a single trace and specialize the testing correspondence on the graded pieces at a toroidal boundary. This also accounts for the Galois descent maps on the abelian part of the special fibre. Theorem~\ref{wd:main} does not use a distribution theorem. We return to Sato--Tate in \S\ref{wd:compact}.

\subsection{Simultaneous conjugacy}\label{wd:conjugacy}

For $n\ge1$ put $D_n=\End_G(V\tn)$. We use the full commutant. For $t\in D_n$ and $w_1,\ldots,w_n\in W_F$ consider
\begin{equation}\label{wd:test}
           \Tr\bigl(t(r(w_1)\otimes\cdots\otimes r(w_n))\bigr).
\end{equation}

\begin{lem}\label{wd:simul}
Suppose two homomorphisms from $W_F$ to $G(\C)$ both have finite inertia and semisimple Frobenius. If all their values of \eqref{wd:test} coincide then they are $G(\C)$-conjugate.
\end{lem}

\begin{proof}
Both factor through a group generated by a common finite list, consisting of a lift of Frobenius and lifts of a finite inertia quotient. Write $a$ for the length of the list. Each tuple generates a group with reductive Zariski closure. Indeed a positive power of Frobenius centralizes the finite inertia image, and its own Zariski closure is diagonalizable and of finite index in the full closure.

The simultaneous orbit in $\End(V_\C)^a$ is closed. Here are details valid also for disconnected $G$. For a cocharacter $\lambda$ of $G^\circ_\C$ giving a limit at zero, the matrices preserve the corresponding filtration. Their determinants are unchanged in the limit, so the generated closure $H$ lies in the subgroup $P_\lambda$ of $G_\C$ on which the limit exists. The limit homomorphism retracts $P_\lambda$ onto $C_{G_\C}(\lambda)$ with unipotent kernel $U_\lambda$. The inclusion of $H$ and its projection differ by a cocycle with values in $U_\lambda$, acted on through the projection. This cocycle is a coboundary. Indeed filter $U_\lambda$ by positive increases of $\lambda$-weights in $\End(V_\C)$. The successive quotients are vector groups, and algebraic first cohomology on each vanishes by linear reductivity of $H$ (split the corresponding extension of the trivial representation). Killing successive cocycles gives the claim. Thus the limit is conjugate by $U_\lambda\subset G^\circ_\C$. The affine Hilbert--Mumford criterion \cite{wd:GIT} gives closedness for the identity component and hence for the full group.

Invariant polynomials separate closed orbits. To see which polynomials are needed, polarize a multihomogeneous invariant on $a$ matrices. Multilinear functionals on $n$ copies of $\End V$ identify with $\End(V\tn)$ by the nondegenerate pairing $(t,Z)\mapsto\Tr(tZ)$. This identification is equivariant. Invariants commute with extension of scalars, so the polarized functional is a complex linear combination of contractions with rational $t\in D_n$. Repeating the appropriate matrix arguments recovers the polynomial. Thus \eqref{wd:test} suffices.
\end{proof}

\subsubsection*{Why multiple arguments matter}
Consider the example of \cite[Remark~4.1.11]{base:KZ} and \cite[Lemma~23]{wd:Wei}. Put
\[
  J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
  R(a,b)=\operatorname{diag}(J^a,J^b,J^{a+b})
\]
on $(\Z/4)^2$. Conjugate the representation by a reflection in the first plane. For each $(a,b)$ one of the three exponents is even, so a reflection in that block centralizes $R(a,b)$. This gives elementwise $\mathrm{SO}_6$-conjugacy. But for $X=R(1,0)$ and $Y=R(0,1)$ the Pfaffian
\[
               \operatorname{Pf}(X-X^t+Y-Y^t)
\]
is nonzero and changes sign under the fixed reflection. It is an invariant of the pair under $\mathrm{SO}_6$. When $q\equiv1\bmod4$, the two generators can be read as tame inertia and Frobenius. This example concerns the separation test alone.

\begin{lem}\label{wd:nil}
Let $r:W_F\to G(\C)$ preserve a splitting $V_\C=V_0\oplus V_1\oplus V_2$. Suppose that on $V_j$ the eigenvalues of one positive power $r(\phi^s)$ of arithmetic Frobenius have absolute value $q^{sj/2}$. Among the elements of
\[
             \mathfrak e=\{C\in\er_\C:\Ad(r(w))C=\omega(w)C
                                    \text{ for all }w\},
   \quad \er_\C=\Lie G_\C ,
\]
those inducing isomorphisms $V_0\to V_2$ form a single orbit under $Z=C_{G_\C}(r(W_F))$ if they exist.
\end{lem}

\begin{proof}
Every such $C$, including the noninvertible ones in $\mathfrak e$, has only the block $V_0\to V_2$. This follows by comparing generalized eigenspaces for $r(\phi^s)$ using the ratio $q^s$. Choose $N$ with this block invertible, and let $R$ be its inverse on $V_2$, zero on $V_0\oplus V_1$. Then $\Ad(r(w))R=\omega(w)^{-1}R$. For $C\in\mathfrak e$ we have
\[
          CR\in\End_{W_F}(V_\C),\qquad [CR,N]=C.
\]
Use reductivity to choose a $G_\C$-equivariant linear retraction $P:\End(V_\C)\to\er_\C$. Equivariance and its differential give
\[
          P(CR)\in\Lie Z,\qquad
          [P(CR),N]=P([CR,N])=C .
\]
Thus the differential of the orbit map surjects onto $\mathfrak e$. The orbit contains a nonempty Zariski open subset of this vector space, by smoothness at the identity or by the dimension of the orbit. Two such orbits must meet. This covers the case $V_0=V_2=0$ as well.
\end{proof}

The proof permits an arbitrary finite inertia group. It allows arbitrary nonzero rescaling of $N$, as occurs with a choice of tame generator or a change of normalization.

\subsection{Weil operators on the graded pieces}\label{wd:ray}

For the proof of Theorem~\ref{wd:main} we may assume that $A$ is principally polarized over $K$. Indeed, by Zarhin's trick $(A\times A^\vee)^4$ admits such a polarization \cite[proof of Theorem~4.1.9]{wd:MP}. A polarization of $A$ over $K$ identifies its rational homology with that of its dual, compatibly with the Galois realizations. In the resulting direct sum of eight copies of $V$ take the diagonal copy of $G$. The Mumford--Tate group of the enlarged variety is the diagonal copy of $\MT(A)$ since the Hodge morphism is diagonal. Condition~\eqref{wd:contain} holds and the abstract groups are unchanged. The local pairs are transported by this diagonal isomorphism by functoriality, so the assertion for the enlarged variety implies that for $A$. The case of dimension zero is immediate.

We specify the comparison spaces and the action, especially at $p$. At $\ell\ne p$ the usual construction removes the exponential of the tame logarithm from inertia. Its logarithm belongs to $\er_{\Q_\ell}$ by taking the Zariski closure of an open unipotent inertia image. Both the exponential correction and the resulting Weil part therefore take values in $G$. At $p$, apply the potentially semistable functor to the representation and its tensor constructions \cite{wd:Fon}. This defines a $G$-valued pair up to conjugacy over the algebraic closure. In detail, restrict $\operatorname{Rep}_{\Q_p}(G)$ along $\rho_p$ and apply $D_{\mathrm{pst}}$. All objects are potentially semistable by faithful tensor generation, semistable reduction and the comparison theorem. This is an exact tensor fibre functor after scalar extension. Its isomorphisms with the original fibre functor form a $G$-torsor, trivial over an algebraically closed field. The linear Weil operators are tensor automorphisms, and monodromy is a tensor derivation. A change of trivialization conjugates the pair. In particular every rational tensor fixed by $G$ is carried to its comparison tensor. This description also works when $G$ is disconnected.

Choose a finite Galois extension $L/F$ giving split semistable reduction, enlarging it further as needed. Raynaud uniformization gives a $1$-motive $[Y\to\widetilde A]$ with a lattice $Y$ and an extension of a good abelian variety $B/L$ by a split torus $T$. Set $X=X_*(T)$, and write $B_0$ for the geometric special fibre of $B$. The construction is functorial, including for isogenies, duality and conjugation by automorphisms of $L/F$ \cite[\S1.2.2]{wd:MP}. In particular $Y$, $X$ and the good part have descent maps. All finite torsion identifications in \cite[(1.2.2.1)]{wd:MP} respect these maps.

The graded pieces of the Tate module, indexed by the \emph{negatives} of their Hodge weights, are
\begin{equation}\label{wd:graded}
          Y_{\Q_\ell},\qquad V_\ell B,\qquad X_{\Q_\ell}(1)
          \quad (j=0,1,2).
\end{equation}
For $p$ take the corresponding $D_{\mathrm{pst}}$ spaces. Equivalently, on the good part use $H^1_{\cris}(B_0)^\vee$ with scalars extended. The filtration is respected by the Weil action. On these pieces the inertia of $L$ acts trivially in the Weil part. The Weil operators on the outside pieces are the rational lattice actions, multiplied on $X$ by $\omega(w)$.

\begin{lem}\label{wd:goodaction}
For each $w\in W_F$ the action on the middle piece is induced, in all realizations, by one quasi-isogeny $u_w$ of $B_0$.
\end{lem}

\begin{proof}
Write $q=p^f$. For $a=\alpha(w)\ge0$ use the relative Frobenius followed by the descent isomorphism
\[
       B_0\xrightarrow{F^{(fa)}} B_0^{(p^{fa})}
                 \xrightarrow{d_w} B_0 .
\]
This includes the action of inertia through $d_w$ when $a=0$. Negative exponents are treated by inversion. At $\ell\ne p$ the assertion follows on geometric torsion points by specialization. The exponential correction acts trivially on the graded pieces.

For $p$, write $\sigma$ for Witt Frobenius, $\varphi$ for the semilinear Frobenius on the covariant crystalline realization and $\delta(w)$ for semilinear descent. The linear Weil operator is $\delta(w)\varphi^{-fa}$. Indeed $\delta(w)$ acts on scalars by $\sigma^{fa}$. In dual bases let $M$ be the matrix of the pullback by $F^{(fa)}$ on degree-one crystalline cohomology from the twisted variety. Then $\varphi^{fa}$ on homology is $M^{-t}\sigma^{fa}$ and $\delta(w)$ is $d_{w,*}\sigma^{fa}$. Hence the linear operator is $d_{w,*}M^t$, exactly the covariant action of the displayed composite. The use of the inverse Frobenius here agrees with the action of $\omega$ on the Tate line.
\end{proof}

Choose a positive power $\phi^s$ in $W_L$ of a lift of arithmetic Frobenius, acting trivially on the lattices. On the good part its action is semisimple, of absolute value $q^{s/2}$ at every complex embedding, by the theorem on Frobenius of abelian varieties over finite fields. On the two outer parts the eigenvalues are $1$ and $q^s$. The three spectra are disjoint, so $r_\ell(\phi^s)$ on the whole space is semisimple. Indeed the product of the square-free minimal polynomials of its graded pieces annihilates it. This proves semisimplicity also for $r_\ell(\phi)$.

After further increasing $s$, this power centralizes the finite inertia image. Its splitting into the three groups of eigenvalues is then $W_F$-stable and identifies each space with the corresponding graded piece. By \eqref{wd:twist}, $N_\ell$ has just the outside block from $j=0$ to $j=2$. This block is invertible. Away from $p$ this is the nondegeneracy of the monodromy pairing for semistable abelian varieties \cite[Expos\'e IX]{wd:SGA}. At $p$ the same rank follows, for example, from \cite[Theorem~1.2]{base:KZ} applied after a finite number-field extension giving semistability and defining the Hodge tensors. Such an extension exists by semistable reduction and Deligne's theorem. The rank is unchanged after restriction to a finite local extension, which at most rescales the logarithm by a nonzero scalar. The semistable result is used here solely in the defining general linear representation. This argument leaves all operators of $W_F$ to be compared over the original field.

\subsection{Good-reduction pairings on local fibres}\label{wd:tuber}

We first give the local form of the pairing argument. Fix embeddings of algebraic numbers into $\C$ and into an algebraic closure of a $p$-adic field. Use the resulting place for specialization throughout. In the following discussion finite extensions of the local field are harmless. Work with geometric special fibres.

\begin{lem}\label{wd:near}
Let $S$ be smooth of finite type over a number field and let $\mathcal B\to S$ be a principally polarized abelian scheme. On a tensor construction in its first homology suppose we are given a rational flat Hodge tensor, with compatible lisse \'etale sections at every prime and a horizontal algebraic de Rham section. At algebraic points suppose these are the realizations of the indicated Hodge tensor. Let $b\in S(L)$, for a finite extension $L$ of $\Q_p$, have good reduction for $\mathcal B_b$. On its special fibre the prime-to-$p$ and de Rham--crystalline specializations of the tensor agree with the corresponding specializations at one algebraic point of $S$, under a single identification of special fibres.
\end{lem}

\begin{proof}
After finite \'etale localization and enlarging $L$, fix a full auxiliary level of order at least three, prime to $p$. Work in a fine Siegel moduli scheme with this level. The good model at $b$ carries the extended principal polarization and level by the extension property for abelian schemes, specialization of polarizations and finite \'etale lifting.

There is a closed analytic polydisc around $b$, with formal model $\mathfrak D=\operatorname{Spf}\mathcal O_L\langle u_1,\ldots,u_d\rangle$ and centre $u=0$, over which the family extends to an abelian scheme on the formal model with \emph{constant} reduction. Indeed choose \'etale parameters on $S$ at $b$ and an affine moduli chart containing the reduction of the given integral point. Its finitely many coordinate functions are analytic near $b$ and integral at $b$. Shrinking and scaling the parameters puts them in the restricted power series ring with all nonconstant coefficients in the maximal ideal. The defining relations still hold. The integral family is the pullback of the universal one. We can work over an unramified extension for any chosen roots of unity of auxiliary order.

Let $B_0$ be the special fibre at the centre, and work over the open unit polydisc $D$ reducing to the origin. At every $\ell\ne p$ the torsion of order $\ell^a$ is identified with the torsion of $B_0$ over this tube after unramified extension. This follows from finite \'etale lifting, or by working over the strict henselian completion at the origin. The lisse tensor is constant in these identifications, by geometric connectedness. The same disc works for all $a$ and $\ell$ because the family has good reduction over the entire formal model.

For the other comparison let $\mathfrak B$ denote the total formal abelian scheme, smooth over $\mathcal O_L$. The inverse image $\mathcal B_D$ of $D$ is the tube of the proper variety $B_0$ in $\mathfrak B$. The tube description of rigid cohomology and crystalline comparison for a smooth proper variety \cite{wd:Bert,wd:BO,wd:LS} give
\[
  H^1_{\cris}(B_0/W(k))\otimes_{W(k)}L
      \ \simeq\ H^1_{\rig}(B_0/L)
      \ \simeq\ H^1_{\dR}(\mathcal B_D/L).
\]
Here one can work over a finite residue field $k$ of definition and then extend scalars. For a point $u\in D(L)$ restriction on the right is the de Rham--crystalline comparison on the fibre. Indeed the inclusion of that smooth proper lift into the frame induces the identity on $B_0$. This also explains why ramification of $L$ presents no change of normalization.

Restrictions of absolute de Rham classes to the relative cohomology are horizontal by the construction of the Gauss--Manin connection. A basis on the left therefore provides a horizontal frame on $D$, as one can also check after every finite extension of $L$. In this frame the de Rham tensor has constant coordinates, since analytic functions with zero differential are constant on the polydisc in characteristic zero.

Finally $D$ contains a point defined over a number field. Use \'etale parameters defined over a number field, approximate their values at $b$ by algebraic numbers and lift in the same analytic branch. The lift is algebraic because the parameter map is quasi-finite. At that one point all specializations agree with those at the centre as claimed.
\end{proof}

\begin{lem}\label{wd:pair}
Assume \cite[Theorem~1.1]{base:Mil}. In the situation of Lemma~\ref{wd:near}, suppose the tensor is an endomorphism $T$ of the $k$th tensor power of first homology. Write $T_0$ for its realizations after specialization. For quasi-endomorphisms $u_1,\ldots,u_k$ of $B_0$, the number
\[
                 \Tr\bigl(T_0(u_{1,*}\otimes\cdots\otimes u_{k,*})\bigr)
\]
is rational and the same in all realizations. At $p$ we use the tensor given by crystalline comparison.
\end{lem}

\begin{proof}
For $k=0$ the assertion follows from the rational scalar at the algebraic point. The case $B_0=0$ and $k>0$ is immediate. Otherwise take the algebraic fibre $B'$ given by Lemma~\ref{wd:near}. Use the comparison of Hodge tensors in \cite[Lemma~2.1]{base:Mil} for its crystalline realization. Clear denominators in the $u_i$ by multilinearity. On $C=(B')^k$ of dimension $d$, extend the transpose of the tensor to $H^k(C)$ by zero off the summand with degree one on every factor. By K\"unneth and Poincar\'e duality it gives a rational Hodge class in $H^{2d}(C\times C,\Q(d))$.

Pair its specialization with the graph of $u=(u_1,\ldots,u_k)$ on $C_0$. The graph is the inverse image of the origin under the smooth map $(x,y)\mapsto y-u(x)$. The class of the origin is a rational multiple of the $d$th power of any ample divisor, with denominator its top intersection number. Thus the graph is a rational polynomial in divisors in every realization with the same coefficients. The pairing theorem applies. By the K\"unneth trace identity this pairing is the required trace times $(-1)^k$, the sign from reversing the paired factors of degrees $k$ and $2d-k$. This is the graph calculation of \cite[(9.4)]{OpenAIBSD} with a separate endomorphism on each factor.
\end{proof}

\subsection{Boundary tensors}\label{wd:bound}

Here we connect a rational test on $A$ to Lemma~\ref{wd:pair}. For a pattern $\mathbf j=(j_1,\ldots,j_n)\in\{0,1,2\}^n$ take the summand of the associated graded of the tensor power of \eqref{wd:graded} with those individual indices. Its total index is $\sum_i j_i$. Let $k$ count the indices equal to $1$, and $c$ those equal to $2$. After reordering tensor factors, the summand is
\begin{equation}\label{wd:pattern}
       D_{\mathbf j}\otimes H_1(B)^{\otimes k}(c),\qquad
       D_{\mathbf j}=\bigotimes_{j_i=0}Y_\Q\ \otimes\
                              \bigotimes_{j_i=2}X_\Q ,
\end{equation}
where $H_1(B)$ denotes the corresponding homological realization. We use the ordinary tensor category of realizations. A reordering here is a fixed linear permutation. Fix rational bases of the lattices.

\begin{wdhypothesis}[Comparison of boundary tensors]\label{wd:diag}
Assume $A$ is principally polarized. For every rational $t\in\End_{\MT(A)}(V\tn)$, after a sufficiently large finite local extension its realizations preserve the total weight filtration. The diagonal block of the induced graded endomorphism at $\mathbf j$, in the bases of $D_{\mathbf j}$, is an array of endomorphisms of $H_1(B)^{\otimes k}$. Its entries are specializations of compatible horizontal Hodge tensors in the sense of Lemma~\ref{wd:near}, including the crystalline realization.
\end{wdhypothesis}

\subsubsection*{Proposed justification of the comparison}
The following argument indicates how one might derive Hypothesis~\ref{wd:diag} from the comparison results on toroidal charts. The point requiring independent verification is the identification of the specified invariant sections themselves under the integral degeneration comparison, including the passage from the $p$-adic graded tensor to the crystalline tensor on the good part. The subsequent proof uses Hypothesis~\ref{wd:diag} directly.

\paragraph{Choice of a boundary chart.}
Use the Shimura datum of Hodge type attached to $\MT(A)$ and the homological symplectic representation. Include $t$ in a finite list of invariant rational tensors cutting out this group. Use the self-dual lattice given by the principal polarization and its Siegel lattice stabilizer at $p$.

Choose sufficiently small neat levels and a compatible complete projective cone decomposition as in \cite[\S\S2.2, 4.1]{wd:MP}. The point with the prescribed Betti tensors is algebraic on the Shimura variety. Indeed its image in the Siegel moduli space is algebraic and the map is finite onto its image. After extension, take its integral point on the proper toroidal compactification. If it lies in the good locus, the assertion follows from ordinary comparison with no torus or lattice. Otherwise let $(\Phi,\sigma)$ label the stratum through its reduction.

By the integral chart theorem \cite[Theorem~4.1.5(2),(4),(5)]{wd:MP}, the formal neighbourhood along this stratum is the corresponding completion of the torus embedding for the mixed Shimura datum. On the chart the given trait has generic point in the open mixed Shimura variety. Thus it gives an $L$-valued point $b$ there after adjusting $L$. More explicitly, the map to the complete local ring of the trait gives a ring map out of the completed chart. Restrict it to the chart and invert the boundary equation on the generic point. The map into the Siegel chart gives the degenerating $1$-motive $Q$. Its abelian part has good reduction and is principally polarized. Indeed duality of degeneration data takes a principal polarization to an isomorphism with the dual, inducing a polarization isomorphism on the abelian part. By \cite[\S\S 1.2.2, 2.2.19, Theorem~2.2.20(3) and \S 4.2.6]{wd:MP} its torsion identification with the original abelian variety is the one from degeneration data. In particular its graded pieces are the ones in \eqref{wd:graded}. We use the integral boundary chart theorem for arbitrary level as above, without a smoothness hypothesis on the Hodge-type integral model.

\paragraph{Transport of the invariant.}
On the open mixed Shimura variety the tensor $t$ gives the canonical morphism of variations of mixed Hodge structures
\[
             \Q(0)\longrightarrow \End(H_1(Q)\tn)
\]
of \cite[\S3.1, Proposition~3.1.2]{wd:MP}. It has compatible rational Betti, finite adelic and algebraic horizontal de Rham sections. The required assertion is that the adelic section at $b$ agrees with the transport of $t$ on $A$ under the comparison of total Tate modules. To spell out the passage to the integral chart, work on the complete local ring at the boundary point, invert $p$ and remove the boundary. The proposed identification on the completion at a characteristic-zero point of the stratum specializing to the given one uses \cite[Proposition~3.1.6]{wd:MP} and the generic-fibre compatibility of the chart. The punctured characteristic-zero locus in the complete local ring is connected: the ring is an excellent normal local completion, a domain, and we take a nonempty open. A characteristic-zero point as above exists by flatness of the stratum and the local lifting argument of \cite[proof of Lemma~4.2.7]{wd:MP}. Equality at a geometric point propagates by lissity at each prime, including $p$ on this locus. This would give the claimed identification provided the chart comparisons apply to these same sections over the indicated punctured completion.

\paragraph{Passing to the good part.}
The mixed Hodge morphism preserves the total weight filtration. Apply the associated graded and include and project the same pattern on the two sides. The graded pieces of a tensor product and the inclusions and projections in its graded direct sum are canonical. The toric Tate twists on the two sides cancel. After finite \'etale localization the two lattice systems are constant: they are locally constant integral lattices with finite \'etale monodromy. Taking matrix entries then gives rational Hodge endomorphisms of the $k$th tensor power of the abelian part. All the operations just performed are morphisms on the graded realizations, including the horizontal de Rham sections and the lisse sections, on the smooth characteristic-zero mixed Shimura variety. With this identification we would obtain the family required in Lemma~\ref{wd:near}. Off-diagonal maps between different patterns of the same total weight may be present.

At $p$, first identify the $p$-adic \'etale tensor on the $1$-motive and take its graded maps. Exact tensor compatibility of the semistable comparison functor gives the same graded maps as taking the filtration on the comparison object of $A$. On the good abelian part the crystalline comparison for Hodge classes identifies the result with the crystalline specialization of the horizontal de Rham tensor. To make this last step precise, one can embed an algebraic closure of $L$ into $\C$ and use the mixed Shimura sections at that point. The graded entries are Hodge tensors on the abelian variety there. One would then apply the Blasius--Wintenberger comparison in the local-field form of \cite[Lemma~2.1]{base:Mil} to these entries. The Betti tensor, its \'etale realizations and its horizontal de Rham realization come from the same sections of \cite[Proposition~3.1.2]{wd:MP}. Thus this last comparison is only for the good part. No crystalline comparison for an abelian variety with bad reduction is being presumed.

\subsection{Proof of the local theorem}\label{wd:proof}

\begin{proof}[Proof of Theorem~\ref{wd:main}]
After the reduction of \S\ref{wd:ray}, fix the arguments in \eqref{wd:test}. The tensor $t$ commutes with the Mumford--Tate group by \eqref{wd:contain}. It also commutes with the simultaneous Weil action on the tensor power, since it is fixed by $G$. In the splitting of \S\ref{wd:ray}, each $r_\ell(w_i)$ preserves the three spaces, and their external tensor product preserves every pattern. In computing the trace we may therefore replace $t$ by its diagonal blocks at those patterns. Each such block is the diagonal projection of its map on the associated graded, by Hypothesis~\ref{wd:diag}.

On \eqref{wd:pattern} the operator being tested is $L_{\mathbf j}\otimes U_{\mathbf j}$, where $L_{\mathbf j}$ is a rational matrix independent of the prime, including all the powers of $q$ from the Tate lines, and $U_{\mathbf j}$ is the tensor product of actions of the quasi-isogenies from Lemma~\ref{wd:goodaction}. The contribution of a pattern, writing $T_{ab}$ for its array in Hypothesis~\ref{wd:diag}, is
\[
               \sum_{a,b}(L_{\mathbf j})_{ba}\,
                       \Tr(T_{ab} U_{\mathbf j}).
\]
Each inner trace is rational and independent of realization by Lemma~\ref{wd:pair}. Summing gives one rational number in \eqref{wd:test}.

By Lemma~\ref{wd:simul} the Weil parts are simultaneously conjugate. Align them. The splitting of \S\ref{wd:ray} is intrinsic to the common Weil action. A common sufficiently divisible $s$ works for any two pairs being compared. Now Lemma~\ref{wd:nil} conjugates the monodromy operators while fixing the Weil action. This proves the first assertion.

After any $\sigma\in\operatorname{Aut}(\C/\Q)$ the rational tests still have the same values. The absolute-value grouping for the splitting is unchanged, since all conjugates of the good Frobenius roots have the same absolute value. The outside block is still invertible. Applying the same two lemmas proves rationality of the orbit.
\end{proof}

\subsection{Compact parameters and local factors}\label{wd:compact}

We record consequences for the Sato--Tate group over the original number field. Assume $g=\dim A>0$ and choose a polarization over $K$. Write $\nu$ for the multiplier. One choice of $G$ in \eqref{wd:contain} is the group acting on all the Hodge tensors by one of the actions coming from $\Gal(\kb/K)$. To construct it, take the rational Hodge tensor spaces in finitely many tensor constructions cutting out $\MT(A)$ as pointwise stabilizer. The actions on these spaces are rational, compatible with every $\ell$ and of finite image by \cite[Chapter~I, pp.~9--100]{DeligneMilne}. The locus inducing any one attained action is a coset of $\MT(A)$ geometrically: it is nonempty after extension to $\Q_\ell$, and the stabilizer is the same after scalar extension. The union is a rational reductive group with identity component $\MT(A)$. It acts by similitudes, by the polarization and cyclotomic action. One can include the polarization up to scale in these conditions, or check similitudes on a Galois representative and on $\MT(A)$ in each coset.

Under the Mumford--Tate theorem of \cite{wd:MT}, this group is the full common rational algebraic monodromy group $M$ of \cite[Theorem~9.8]{OpenAIBSD}. Indeed the identity components agree and the Galois image meets every component. For the remaining local results put $G=M$, $H=\ker\nu$ and choose a maximal compact $U\subset H(\C)$. The form is symplectic and $U$ is conjugate into $\mathrm{USp}(2g)$. We retain both hypotheses of Theorem~\ref{wd:main} and specify the distribution input separately.

\begin{cor}\label{wd:local}
Under the hypotheses of Theorem~\ref{wd:main} and the Mumford--Tate input \cite{wd:MT}, at every $v$ there is a simultaneous $U$-class of homomorphisms $s_v:W_F\to U$ obtained as follows. In the splitting of \S\ref{wd:ray} let $h_v(z)$ act by $z^j$ on $V_j$. Then
\begin{equation}\label{wd:compactnormalize}
                   s_v(w)=h_v(q^{-\alpha(w)/2})r(w)
\end{equation}
after conjugation into $U$. This class is common to all coefficient primes and embeddings, using the positive real square root. At good places $s_v$ is unramified and its value at arithmetic Frobenius is the usual normalized class.
\end{cor}

\begin{proof}
The cocharacter $h_v$ belongs to $M_\C$. In a diagonal basis, the Zariski closure of the powers of $r(\phi^s)$ is cut out inside the diagonal torus by the multiplicative character relations on its entries. Taking absolute values in any such relation shows that the corresponding sum of weights is zero. Thus $h_v$ belongs to this closure. Including the multiplier in the same argument gives $\nu(h_v(z))=z^2$. The splitting is canonical, $h_v$ commutes with the Weil action and $\Ad(h_v(z))N=z^2N$. Hence \eqref{wd:compactnormalize} is a homomorphism to $H(\C)$ centralizing $N$. Its image has compact closure, by finite inertia and the semisimple unit-modulus Frobenius. It can therefore be conjugated into $U$.

Simultaneous $M$-conjugacy suffices, since $M(\C)=\C^\times H(\C)$ by scalar homotheties. Two tuples in $U$ conjugate in $H(\C)$ are conjugate by $U$. Indeed polar decomposition of a conjugator shows that its positive factor commutes with every member of the first tuple. Theorem~\ref{wd:main} now gives the assertion. For good reduction there is only weight index $1$.
\end{proof}

\begin{cor}\label{wd:law}
In addition to the assumptions of Corollary~\ref{wd:local}, assume \cite[Theorem~9.8]{OpenAIBSD}. For any choice of coefficient prime at each place, including the residue characteristic, and any continuous class function $f$ on $U$,
\[
 \lim_{X\longrightarrow\infty}
 \frac{\displaystyle\sum_{\substack{v\ {\rm good}\\q_v\le X}}
             f(s_v(\phi_v))}
      {\#\{v\ {\rm good}:q_v\le X\}}
       =\int_U f(u)\,du .
\]
Here $du$ is Haar probability. One can include all finite places with any choice of Frobenius lift $\phi_v$. At bad places only the simultaneous class in Corollary~\ref{wd:local} is asserted to be intrinsic.
\end{cor}

\begin{proof}
At every good place Corollary~\ref{wd:local} identifies the class with the one in the cited theorem, which gives the displayed average. Adding finitely many bounded terms preserves the limit. In dimension zero the compact group is trivial and the same law is immediate.
\end{proof}

\subsubsection*{Character products including bad places}

For an irreducible continuous representation $\theta$ of $U$, use its algebraic extension to $H_\C$. It exists since the faithful representation on $V_\C$ is self-dual on $H$, its tensor powers contain every irreducible of $U$ by Peter--Weyl, and $U$ is Zariski dense in $H_\C$. This also gives uniqueness. Fix a representative of the Weil--Deligne class and put
\[
 c_v(z)=z^{-1}h_v(z),\qquad
 r_v^0(w)=q^{-\alpha(w)/2} r(w)=c_v(q^{\alpha(w)/2})s_v(w).
\]
Here $c_v$ and $r_v^0$ take values in $H(\C)$, and $N\in\Lie H_\C$ by nilpotence and the multiplier character. In the following formula inertia acts via $r_v^0$. Use the covariant convention
\[
 E_{v,\theta}=\bigl(\operatorname{coker}d\theta(N)\bigr)^{I_F},\qquad
 P_{v,\theta}(T)=\det\bigl(1-T\theta(r_v^0(\phi_v))\mid E_{v,\theta}\bigr).
\]
Taking a cokernel here is dual to taking a kernel on the cohomological dual with geometric Frobenius. The image of $d\theta(N)$ is stable by \eqref{wd:twist}. The polynomial is independent of the lift. Theorem~\ref{wd:main} makes it independent of the coefficient choice.

\begin{cor}\label{wd:products}
Under the inputs of Corollary~\ref{wd:law}, including the good-place logarithm bound of \cite[Theorem~9.8]{OpenAIBSD}, for every nontrivial irreducible $\theta$ the product
\[
                    \prod_{v\ {\rm finite}} P_{v,\theta}(q_v^{-s})^{-1}
                    \qquad (\Re s>1)
\]
has a holomorphic logarithm extending to $\Re s>1/2$, of at most polynomial growth on closed vertical strips there.
\end{cor}

\begin{proof}
At a good place the factor is exactly that of \cite[Theorem~9.8]{OpenAIBSD}. To control the other factors, grade by $c_v$. On $V_\C$ the weights are $-1,0,1$ and $N$ raises weight by two, isomorphically from $-1$ to $1$. Give this space the elementary $\mathfrak{sl}_2$-action with raising operator $N$, lowering operator its partial inverse, and the indicated grading. It is the sum of standard and trivial modules. On any tensor power the cokernel of the raising operator has only nonpositive weights by the classification of finite-dimensional $\mathfrak{sl}_2$-modules. Explicitly, let $E$ raise and $D$ lower. For a vector $x$ of weight $j>0$, modulo the image of $E$ one has
\[
  D^{a+1}E^{a+1}x\equiv -(a+1)(j+a)D^a E^a x.
\]
Use the commutator formula for $E D^{a+1}$ on the vector $E^a x$ of weight $j+2a$. The left side is zero for large $a$, so descending induction puts $x$ in the image. This passes to the $H$-summand defining $\theta$ because the equivariant projection commutes with the grading and $N$. There is no need to put the lowering operator in $\Lie H$.

The compact part $s_v(\phi_v)$ commutes with the grading and $N$. It has eigenvalues of absolute value one on the relevant subquotients. Thus the eigenvalues on $E_{v,\theta}$ in the displayed determinant have absolute value at most one. Every additional logarithm consequently converges absolutely for $\Re s>0$ and is bounded on closed vertical strips there. Add the finitely many such logarithms to the cited one.
\end{proof}

\par\endgroup

\clearpage
\phantomsection\label{sec:formal}
\pdfbookmark[1]{Scope of the formal proof}{formalization}
\section*{Scope of the formal proof}

\noindent
The Lean proofs cover the principal conclusions of results 1--12, 20, 36--38, 113, 119 and 120 in the settings specified below. For the other numbered statements we have only parts of the argument, implications with additional hypotheses, or no formal proof. In particular, a proof of a statement about a given realization does not by itself identify that realization with the one attached to a particular curve.

\paragraph{Frobenius classes.}
The proof of Theorem~\ref{main:main} uses the comparison and joint spectral results of OpenAI \cite{OpenAIArchive,OpenAIBSD}. It gives a common finite list of representations and both limits for geometric systems of the stated pure weights. This includes smooth projective cohomology, tensor constructions and given idempotent morphisms. The group identification in Proposition~\ref{main:ident} is in this realization category. For mixed systems the proofs include relative pairs, passage to the graded group and simultaneous recovery outside a set with a power saving. Corollary~\ref{stcrystalline} permits eligible crystalline or \'etale choices at each place. The finite prescriptions use a reference sequence. The law for growing abelian extensions of bounded exponent in \S\ref{main:growing} also uses the uniform twist estimate.

\paragraph{Curves.}
For an elliptic curve $E$ over a number field $K$ and an odd prime $p$, the proofs give the division-polynomial criterion, separability, $\#E[p](\overline K)=p^2$ and agreement with minimal-model counts outside finitely many places. Applying these results to statements~\ref{app:ell}--\ref{app:signrank} still requires the identification of $H^1$ with dual torsion or the corresponding local comparison, divisor data, and the specified CM actions and fields. In the non-CM case one can use the Hodge endomorphism test for independence. The full higher-genus criterion of Theorem~\ref{main:product} and the application to eigenforms in Corollary~\ref{app:form} are not proved in Lean.

\paragraph{Trace and order estimates.}
For Theorem~\ref{main:listsbound} the two norm bounds and the small-list limit require Galois descent for divisors, regularity under translation, unramified pullback by $1-\Frob_q$ on the special fibres and a bound on the residual image. Index $<p$ in $\GL_2(\mathbf F_p)$ for all sufficiently large $p$ suffices for the last condition. The formalization checks the reduced CM tables and six sieve constants. The comparison with Wan and Xi in Theorem~\ref{cm:t:wx} still needs the passage from the Hecke character to those tables. The lower bounds of Corollary~\ref{app:twobounds}, the uniform estimates for twists and the distribution and sieve estimates needed for Theorems~\ref{koblitz:main} and~\ref{koblitz:short} remain outside the formal proof.

\paragraph{Mumford--Tate comparison.}
Only part of Theorem~\ref{mt:main} is formalized. The Lean proof does not cover the passage from very general points to the prescribed embedding or the geometric specialization results used in this step.

\paragraph{Other applications.}
Corollary~\ref{mt:frob} uses the factors and mixing of Theorem~\ref{mt:walk} and their number-field class laws. Propositions~\ref{mt:character} and~\ref{mt:kernels} use the given generating subgroups. The construction of the marked subgroups in Theorem~\ref{mt:walk} remains a separate hypothesis in the application. The proofs of Lemmas~\ref{quad:signs}, \ref{wd:simul} and~\ref{wd:nil} start with the sign, tensor and weight data in their statements. The proofs in Lean do not establish the marked specialization, the cycle and pole criteria, comparison at every closed point of a fibre or the geometric identification of the local Weil--Deligne parameters. Hypothesis~\ref{wd:diag} is an assumption.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\clearpage\phantomsection\label{book:refs}\pdfbookmark[1]{References}{refs}

\end{document}